\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,booktabs,needspace,graphicx,array}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{xcolor}
\usepackage{tikz-cd}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{bookmarksdepth=2,pdftitle={On the rectification problem for embeddings of affine spaces},pdfsubject={Embeddings of affine spaces}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal O}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\RR}{\mathbb R}
\DeclareMathOperator{\rk}{rk}

\numberwithin{equation}{section}

\newcommand{\A}{\mathbb A}
\newcommand{\FF}{\mathbb F}
\title[Rectification of embeddings of affine spaces]%
{On the rectification problem\\
for embeddings of affine spaces}
\author{Alexander Frolov}
\address{Higher School of Modern Mathematics, MIPT}
\email{frolov.aleksandr@phystech.edu}
\author{Timofey Fedorov}
\address{National Research University Higher School of Economics, Moscow, \mbox{Russia}.}
\email{tsfedorov@edu.hse.ru}
\date{}

\begin{document}
\raggedbottom
\begin{abstract}
Let $\Bbbk$ be an infinite field and let
$i\colon\A^n_{\Bbbk}\hookrightarrow\A^m_{\Bbbk}$ be a closed
embedding, where $n$ and $m$ are positive integers.
We prove that if $n\ge2$ and $m\ge\frac{3n+3}{2}$, then there
exists a tame $\Bbbk$-automorphism $\Phi$ of $\A^m_{\Bbbk}$
such that $(\Phi\circ i)(x)=(x,0)$. We also prove that if $(n,m)=(1,3)$ and $\Bbbk=\overline{\FF}_p$
for a prime $p$, then there exists a $\Bbbk$-automorphism $\Psi$
of $\A^3_{\Bbbk}$ such that $(\Psi\circ i)(t)=(t,0,0)$.
\end{abstract}
\maketitle
\markboth{Rectification of embeddings of affine spaces}{Rectification of embeddings of affine spaces}
\tableofcontents

\section*{Introduction}
Let $\Bbbk$ be a field. We call a closed immersion an \emph{embedding}.
For integers $0\le n\le m$, we define the standard linear embedding
$\iota_{n,m}$ by
\[
  \iota_{n,m}\colon\A^n_{\Bbbk}\hookrightarrow
  \A^m_{\Bbbk}=\A^n_{\Bbbk}\times\A^{m-n}_{\Bbbk},
  \qquad x\longmapsto (x,0).
\]
We say that an embedding
$i\colon\A^n_{\Bbbk}\hookrightarrow\A^m_{\Bbbk}$
is \emph{rectifiable} over $\Bbbk$ if there exists a
$\Bbbk$-automorphism $\Phi$ of $\A^m_{\Bbbk}$ such that
$\Phi\circ i=\iota_{n,m}$. We then say that $\Phi$ \emph{rectifies} $i$.

If $\operatorname{char}\Bbbk=0$, then every embedding
$\A^1_{\Bbbk}\hookrightarrow\A^2_{\Bbbk}$ is rectifiable over
$\Bbbk$ by the theorem of Abhyankar and Moh \cite{AM}.
For $\Bbbk=\CC$, this also follows from Suzuki's theorem
\cite[Theorem~5]{Suz}. If $\operatorname{char}\Bbbk=p>0$, then
the morphism
\[
  \gamma_p\colon\A^1_{\Bbbk}\longrightarrow\A^2_{\Bbbk},
  \qquad t\longmapsto (t^{p^2},t+t^{p(p+1)})
\]
is an embedding that is not rectifiable over $\Bbbk$
\cite[\S3]{Nagata}. This is the case $q=p+1$ of Segre's family
$t\mapsto(t^{p^2},t+t^{pq})$ \cite{Segre}
(see \cite[Example~5.4]{BG}).

Suppose that $\Bbbk$ is infinite and $m\ge2n+2$.
Let $X$ be a smooth affine variety of dimension $n$ over $\Bbbk$,
and let $i_1,i_2\colon X\hookrightarrow\A^m_{\Bbbk}$ be embeddings.
By the Nori--Srinivas theorem
(see \cite[Theorem~2]{Sri} and \cite[Theorem~6 and footnote~7]{Kraft}),
there exists a $\Bbbk$-automorphism $\Phi$ of $\A^m_{\Bbbk}$
such that $\Phi\circ i_1=i_2$.
As Kraft observes, $\Phi$ may be chosen tame
\cite[p.~307, last paragraph of \S5]{Kraft}.
If $\Bbbk$ is algebraically closed of characteristic zero, then
every isomorphism between smooth closed $n$-dimensional
subvarieties of $\A^m_{\Bbbk}$ extends to a $\Bbbk$-automorphism
of $\A^m_{\Bbbk}$ by Kaliman's theorem \cite[Theorem~1]{Kal}.

Suppose now that $\Bbbk=\CC$, $n\ge1$ and $m=2n+1$.
By Kaliman's theorem \cite{KalAnalytic}, for any two embeddings
$i_1,i_2\colon X\hookrightarrow\A^m_{\CC}$ there exists a
biholomorphism $\Psi$ of $\CC^m$ such that
$\Psi(i_1(x))=i_2(x)$ for every $x\in X(\CC)$.
See also \cite[Theorem~1.1]{FS}.

Let $\operatorname{CH}_0(X)$ denote the Chow group of zero-cycles
on $X$. If $\operatorname{CH}_0(X)\otimes_{\ZZ}\QQ\ne0$, then
there exist uncountably many embeddings $X\hookrightarrow\A^m_{\CC}$
whose images lie in pairwise distinct
$\operatorname{Aut}_{\CC}(\A^m_{\CC})$-orbits
\cite[Theorem~A]{Fedorov}.

Wendt and Wittich study the rectifiability of embeddings
$\A^1\hookrightarrow\A^3$ by means of motivic homotopy theory.
Over an algebraically closed field of characteristic different
from two, they associate to such an embedding an Alexander
module, the first $\A^1$-homology sheaf of the universal
abelian $\mathbf K_2^{\mathrm{MW}}$-cover of the complement.
Its nonvanishing obstructs rectifiability
\cite[Definition~4.11 and Corollary~4.17]{WW}.
Over $\CC$, the first author and Dorofeev
\cite[Theorem~0.1 and Corollary~0.2]{FD} use a nodal plane
projection to identify the $\A^1$-fundamental sheaf of the
complement with $\mathbf K_2^{\mathrm{MW}}$ and deduce that
the Alexander module vanishes for every such embedding.

Let $\Bbbk$ be an arbitrary field and let $d\ge1$ be an integer.
Write $Z=(Z_1,\ldots,Z_d)$ for the standard coordinates on
$\A^d_{\Bbbk}$ and $e_1,\ldots,e_d$ for the standard basis of
$\Bbbk^d$. For $1\le j\le d$ and
$F\in\Bbbk[Z_\ell\mid 1\le\ell\le d,\ \ell\ne j]$, define
\[
  E_j(F)\colon\A^d_{\Bbbk}\longrightarrow\A^d_{\Bbbk},
  \qquad Z\longmapsto Z+F(Z)e_j.
\]
A \emph{shear} of $\A^d_{\Bbbk}$ is a $\Bbbk$-automorphism of
the form $L\circ E_j(F)\circ L^{-1}$ with
$L\in\operatorname{GL}_d(\Bbbk)$. In particular, for $c\in\Bbbk$,
$E_j(c)$ is the translation by $ce_j$.
A $\Bbbk$-automorphism of $\A^d_{\Bbbk}$ is \emph{tame} if it is
a finite composition of linear $\Bbbk$-automorphisms and shears.

\Needspace{6\baselineskip}
\begin{maintheorem}\label{thm:infinite}
Let $\Bbbk$ be an infinite field and let $n,m$ be integers
such that $n\ge2$ and $m\ge\frac{3n+3}{2}$.
For every embedding $i\colon\A^n_{\Bbbk}\hookrightarrow\A^m_{\Bbbk}$
there exists a tame $\Bbbk$-automorphism $\Phi$ of $\A^m_{\Bbbk}$
such that $\Phi\circ i=\iota_{n,m}$.
\end{maintheorem}

For $n=2$ and $n=3$, the condition on $m$
in Theorem~\ref{thm:infinite} is equivalent to $m\ge n+3$.
To see that $m=n+2$ does not suffice, let
$\tau\colon\A^1_{\RR}\hookrightarrow\A^3_{\RR}$ be Shastri's
trefoil embedding. Then the embedding
\[
  \tau\times\mathrm{id}_{\A^{n-1}_{\RR}}\colon
  \A^n_{\RR}\hookrightarrow\A^{n+2}_{\RR}
\]
cannot be rectified by any $\RR$-automorphism of $\A^{n+2}_{\RR}$
\cite[p.~7]{ADWW}.

\Needspace{6\baselineskip}
\begin{maintheorem}\label{thm:finite}
Let $p$ be a prime and let $\Bbbk=\overline{\FF}_p$.
For every embedding $i\colon\A^1_{\Bbbk}\hookrightarrow\A^3_{\Bbbk}$
there exists a $\Bbbk$-automorphism $\Psi$ of $\A^3_{\Bbbk}$
such that $\Psi\circ i=\iota_{1,3}$.
\end{maintheorem}

In the proofs of Theorems~\ref{thm:infinite} and~\ref{thm:finite},
we seek to recover a system of coordinates on $\A^n_{\Bbbk}$
among the components of the embedding. In Theorem~\ref{thm:infinite}
we do this by tame changes of coordinates on both affine spaces.
In Theorem~\ref{thm:finite} we construct a coordinate on
$\A^3_{\Bbbk}$ whose pullback to $\A^1_{\Bbbk}$ is the parameter
$t$. In both cases we then eliminate the remaining components
by shears.

Much of the proof of Theorem~\ref{thm:infinite} rests on the
following interpolation problem. Write the embedding as
\[
  (f,w)\colon\A^n_{\Bbbk}\hookrightarrow
  \A^{m-1}_{\Bbbk}\times\A^1_{\Bbbk}.
\]
We seek a coordinate $u$ on $\A^n_{\Bbbk}$ such that a shear
fixing the first $m-1$ coordinates replaces $w$ by $u$.
This is possible precisely when $u-w$ is a polynomial in the
components of $f$.

Suppose that $f$ is finite and that every geometric fiber of $f$
has length at most two. Let $C=\mathcal H_2(f)$ be the relative
Hilbert scheme of length-two subschemes of the fibers of $f$,
and let $\pi\colon D\to C$ be its universal family.
By Lemma~\ref{lem:pr1-1}, the condition on $u$ is equivalent to
\[
  (u-w)|_D\in\pi^*\Bbbk[C].
\]
Thus we need only match $w$ on $D$ up to the addition of a
function pulled back from $C$. At two distinct points $P,Q$
of a geometric fiber we must have $u(P)-u(Q)=w(P)-w(Q)$.
On a nonreduced geometric fiber of length two, the differentials
of $u$ and $w$ must agree on its tangent line.

\smallskip
\noindent\emph{The range $3n/2+2\le m\le2n+1$.}
In Section~\ref{sec:pr2} we recover the coordinates on $\A^n$
one at a time. Put $r=2n-m+1$ and let $h$ be the number of
coordinates still to be recovered. Keeping the $n-h$ recovered
coordinates fixed, we put the embedding in the form $(f,w)$
with $f$ finite. In Lemma~\ref{lem:pr2-1} we vary the embedding
by shears that preserve the finiteness of $f$. We use separation
of jets and dimension estimates to arrange that every geometric
fiber of $f$ has length at most two and that $C$ and $D$ are
either empty or smooth of dimension $r$.

Suppose that $h\ge r+2$. After a general linear change of the
$h$ remaining coordinates, denote one of them by $x$ and all
the other $n-1$ coordinates on $\A^n$ by $z$.
As shown in the proof of Lemma~\ref{lem:pr2-2}, the projection
to $z$ embeds $D$. We extend $(w-x)|_D$ to a polynomial $P(z)$
on $\A^{n-1}$ and use a shear over $f$ to replace $w$ by the
coordinate $u=x+P(z)$.

When $r=0$, that is, $m=2n+1$, successive applications of
Lemma~\ref{lem:pr2-2} give $n-1$ coordinates
$s=(s_1,\ldots,s_{n-1})$. Let $t$ be the remaining coordinate.
We choose a finite projection $f$ retaining $s$ so that $C$
is finite \'etale and the projection to $s$ embeds $C$ in
$\A^{n-1}$. On $D$ this projection is constant on each fiber
of $\pi\colon D\to C$. We interpolate a single coefficient $A(s)$
on the image of $C$ so that the quadratic $F=t^2+A(s)t$ satisfies
$(F-w)|_D\in\pi^*\Bbbk[C]$. A shear over $f$ then replaces
$w$ by $F$.

The choice of a quadratic gives us the basis $1,t$ of
$\Bbbk[s,t]$ over the polynomial ring $R=\Bbbk[s,F]$.
We write the $n+1$ components other than $s$ and $F$ as
$a_i+c_i t$ with $a_i,c_i\in R$. The coefficients $c_i$
form a unimodular column. By Suslin's theorem
\cite[Theorem~2.6]{Suslin}, elementary row operations over $R$
carry this column to the first standard basis vector.
We subtract the $a_i$ by shears and perform these operations
on the column $(c_1t,\ldots,c_{n+1}t)^\top$ by shears fixing
$s$ and $F$. This gives $t$ as a component of the embedding
(Subsection~\ref{sec:infinite}).

Suppose now that $r\ge1$.
When $h=r+1$, the dimension estimates in the proof of
Lemma~\ref{lem:pr2-2} no longer guarantee that the projection
to $z$ embeds $D$. To continue the induction, we write
$f=(g,a)$, where $g\colon\A^n\to\A^{m-2}$ is finite and
retains the recovered coordinates. Shears over $g$ allow us
to change $a$ and $w$ together. As $a$ varies, we can study
$\mathcal H_2(g,a)$ inside the fixed scheme $\mathcal H_2(g)$.

Assume that $C\ne\varnothing$ and choose a general vector
$e\in\Bbbk^n$. The bound $n\ge2r+2$ allows us to embed
$V=D\times\A^1$ in $\A^n$ by the map $(\xi,t)\mapsto\xi+te$.
By Proposition~\ref{prop:extended}(\ref{prop:extended:2}),
we can choose coordinates on $\A^{m-1}$ so that the translated family
\[
  \pi\times\mathrm{id}_{\A^1}\colon V\longrightarrow
  S=C\times\A^1
\]
identifies $S$ with an open and closed subscheme of
$\mathcal H_2(g)$. Under this identification,
$\mathcal H_2(f)$ is the slice $C\times\{0\}$.

Let $w_0$ be the pullback of $w|_D$ to $V$ by the first
projection. Proposition~\ref{prop:extended}(\ref{prop:extended:1})
gives $a|_V=tw_0$. After a shear over $f$ as in
Lemma~\ref{lem:extended-class}, the two components omitted
by $g$ satisfy
\[
  (a,w)|_V=(tw_0,w_0).
\]

Via the embedding of Proposition~\ref{prop:extended}(\ref{prop:extended:1}),
we regard $S$ as a closed subscheme of $\A^{m-2}$.
Let $W\subset S$ be the set of points over which the fiber
of $g$ meets $\A^n\setminus V$. By
Proposition~\ref{prop:extended}(\ref{prop:extended:3}), $W$
is finite and is empty if $n>2r+2$.

For $2\le h\le r+1$, we choose the next coordinate $u$ to
agree with $w_0$ on a finite subscheme of $V$ lying over $W$
(Lemma~\ref{lem:pr5-1}). Let $\mu_u$ be the coefficient of
$w_0$ in the expansion of $u|_V$ in the basis $1,w_0$ of
$\Bbbk[V]$ over $\Bbbk[S]$. In the proof of
Lemma~\ref{lem:relative-insertion}, three shears over $g$
replace $(a,w)$ by $(a^*,w^*)$. On $V$ they transform the
pair of coefficients of $w_0$ according to \eqref{eq:pr5-1},
\[
  (t,1)\longmapsto\bigl(1+(t-1)\mu_u,\mu_u\bigr).
\]
The first coefficient cuts out $\mathcal H_2(g,a^*)$ in $S$,
away from $W$. The second ensures that $(w^*-u)|_V$ is
pulled back from $S$. Lemma~\ref{lem:pr1-1} then gives a
shear over $(g,a^*)$ replacing $w^*$ by $u$.

When $h=1$, we compare the embedding $(f,w_1)$ with $(f,w_2)$,
where $f$ retains the $n-1$ recovered coordinates and $w_2$
is the remaining coordinate on $\A^n$
(Lemma~\ref{lem:last-comparison}). If $C=\varnothing$, one
shear suffices. Otherwise we construct the translated family
anew, allowing simultaneous changes of all the components
of $f$ in both embeddings. Now $w_0$ denotes the pullback of
$w_1|_D$ to $V$. After shears over $f$, we have $w_1|_V=w_0$
and $w_2|_V=\eta_2 w_0$ for some $\eta_2\in\Bbbk[C]^\times$
as in \eqref{eq:pr6-1}. If $W=\varnothing$, shears over $g$
allow us to match the coefficients of $w_0$ directly
(Lemma~\ref{lem:comparison-disjoint}).

If $W\ne\varnothing$, then $n=2r+2$. In
Subsection~\ref{sec:exceptional} we choose two projections
$g_i=(q,y_i)$ whose exceptional sets have disjoint images in
$C$ as in \eqref{eq:pr6-4}. A single function on $C$ can then
satisfy the interpolation conditions for both projections.
We use it to obtain a common component $a'$ and to match the
coefficients of $w_0$ in the last components on
$\mathcal H_2(g_1,a')=\mathcal H_2(g_2,a')\subset S$.
We replace $y_1$ by $y_2$ while preserving this common
coefficient. A final shear makes the last components equal.

\smallskip
\noindent\emph{The case $m=(3n+3)/2$.}
Here $n=2r+1$ and $m=3r+3$, with $r\ge1$. The difficulty
arises already at the first coordinate. For general linear
coordinates $(x,z)$ on $\A^{2r+1}$, with $z=(z_1,\ldots,z_{2r})$,
the projection $z|_D$ is finite and unramified but may identify
finitely many pairs of distinct geometric points. We can no
longer expect to extend $(w-x)|_D$ to a polynomial in $z$.

We use the freedom in Lemma~\ref{lem:pr1-1} to subtract a
function pulled back from $C$ before extending to $\A^{2r}$.
Let $E\subset D$ be the finite subscheme defined by the
conductor of $D\to z(D)$. In the proof of
Lemma~\ref{lem:boundary-first} we choose $(f,w)$ and $z$ so
that $\pi|_E\colon E\to C$ is a closed immersion. We choose
$c\in\Bbbk[C]$ with $(\pi|_E)^*c=(w-x)|_E$. The argument
leading to \eqref{eq:boundary-conductor} gives
\[
  (w-x)|_D-\pi^*c=P(z)|_D,\qquad P\in\Bbbk[\A^{2r}].
\]
A shear over $f$ replaces $w$ by the coordinate $s=x+P(z)$.
The remaining components define an embedding
\[
             \A^{2r}_{\Bbbk[s]}\hookrightarrow\A^{3r+2}_{\Bbbk[s]} .
\]

\smallskip
\noindent\emph{The relative problem for $r\ge2$.}
The relative dimensions $n_0=2r$ and $m_0=3r+2$ satisfy
$m_0=3n_0/2+2$. We adapt the induction of Section~\ref{sec:pr2}
to the local ring $R=\Bbbk[s]_{\mathfrak p}$ at each closed
point $\mathfrak p$ of $\A^1_{\Bbbk}$. The dimension estimates
apply on each geometric fiber, but we need the projections to
be finite on the total space. When $h=r$ coordinates remain to
be recovered, Lemma~\ref{lem:mixed-projection} guarantees
finiteness for a general projection retaining $2r+1$ functions
in addition to the recovered coordinates. The projection $g$
omitting two components retains only $2r$ such functions.

In the proof of Lemma~\ref{lem:boundary-lists} we start with
finite morphisms whose components include linear forms in the
remaining source coordinates. We replace these forms one at a
time. For each such form $L_j$ we choose a monic polynomial
$P_j$ over the algebra generated by the retained components
with $P_j(L_j)|_D=0$. A shear over $f$ replaces $w$ by
$w'=w+P_j(L_j)^e$. For $e$ sufficiently large,
Lemma~\ref{lem:monic} allows us to substitute $w'$ for $L_j$
in several morphisms at once while preserving finiteness.
This gives the finite projection $g$ and the auxiliary
morphisms needed to continue the induction.

To compare the last components when $C\ne\varnothing$, we
choose two projections whose exceptional loci $W_1,W_2$ are
disjoint in the translated family $S=C\times_R\A^1_R$ as in
\eqref{eq:boundary-7}.
Their images in $C$ may meet.
In Subsection~\ref{subsec:boundary-comparison} we allow the
interpolating function $\mu\in R[C][t]$ to depend on the
translation parameter $t$. We choose $\mu$ to satisfy the
congruences for both projections on $S$ and use shears to
make $\mu$ the coefficient of $w_0$ in the restriction of
each last component to $V=D\times_R\A^1_R$.

To prove Proposition~\ref{prop:boundary-relative} we must
glue the local rectifications and factor the resulting
automorphism over $\Bbbk[s]$. Write $Z=(Z_1,\ldots,Z_{3r+2})$
for the target coordinates over $R$. By
Lemma~\ref{lem:boundary-local-factorization} we can choose
each local rectification to be a product of invertible diagonal
matrices and shears $E_i(F)$ in which $F$ involves at most two
of the $Z_j$. In positive characteristic we use equations of
the projected images to modify the polynomials defining the
original shears without changing their action on the embedding.
This allows us to apply Lemma~\ref{lem:boundary-shear}
as explained in Subsection~\ref{subsec:boundary-admissible}.
When we conjugate one shear by another, the bound on the number
of variables leaves a coordinate available for the commutator
construction of Berson, van den Essen and Wright
\cite[Lemma~3.16]{BEW}. We use this construction to clear
denominators in Lemma~\ref{lem:boundary-conjugation}.

After normalizing the embedding, we choose the local
rectifications to fix the origin and have identity differential
there. For such a map $\psi$, the dilation
$\psi_T(Z)=T^{-1}\psi(TZ)$ in \eqref{eq:boundary-dilation}
joins the identity to $\psi$. In the proof of
Proposition~\ref{prop:boundary-glue} we first apply
Lemma~\ref{lem:boundary-dilation} to the transition map
between two local rectifications. We make them agree on the
overlap by composing them with automorphisms that fix the
standard subspace pointwise. We then apply the same lemma
to the two restrictions of the resulting global rectification
to factor it into shears over the base.

\smallskip
\noindent\emph{Embeddings $\A^3\hookrightarrow\A^6$.}
For $r=1$ the relative target has dimension five, whereas
the gluing argument of Proposition~\ref{prop:boundary-glue}
requires at least seven. We complete $s$ to coordinates
$(s,t,w)$ on $\A^3$. Keeping $s$ fixed, we seek to make the
other five components independent of $s$.

In Section~\ref{sec:geometry} we obtain the normal form of
Proposition~\ref{normal} by the five substitutions in
\eqref{eq:six-rows}. At each step let $z$ be the component
to be replaced and $g$ the finite projection retaining the
other five components. We take $b=st$ in the first step,
$b=sw$ in the second and $b=0$ in the remaining three.
We project the double curve of $g$ to the $(t,w)$-plane.
Interpolation at the points lying over the nodes of the
plane curve gives the decomposition \eqref{eq:six-change}
of Lemma~\ref{interpolate},
\[
  z-b=J(t,w)+P(g),\qquad J\in\Bbbk[t,w],\quad P\in\Bbbk[\A^5].
\]
A shear over $g$ replaces $z$ by $b+J(t,w)$. Estimates for
the orders of poles ensure finiteness of the projections
needed at each step. We vary $J$ as in Lemma~\ref{jets} to
preserve the jet conditions used to control the singularities
of the projected images.

After permuting the components we obtain the embedding
\eqref{eq:end-form}
\[
  (s,t,w)\longmapsto
     \bigl(s,Q(t,w),st+K(t,w),sw+B(t,w)\bigr),
         \qquad Q\colon\A^2\longrightarrow\A^3 .
\]
Here $K,B\in\Bbbk[t,w]$ and $Q$ is finite and birational
onto its image $S$. Let $D$ be the double curve of $S$.
If $D=\varnothing$, two shears remove $st$ and $sw$.
Otherwise, Lemma~\ref{lem:end-conductor} gives a finite
locally free cover $\pi\colon\widetilde E\to\widetilde D$
of degree two, where $\widetilde D$ and $\widetilde E$ are
the normalizations of $D$ and $Q^{-1}(D)$, respectively.

Let $\delta$ send a polynomial in $t,w$ to the class of its
pullback in the invertible $\Bbbk[\widetilde D]$-module
\[
  L=\Bbbk[\widetilde E]/\pi^*\Bbbk[\widetilde D].
\]
We extend $\delta$ coefficientwise to polynomials in $s$.
By \eqref{eq:end-descent}, its kernel consists precisely of
polynomials in $s$ and the components of $Q$. We first
remove $s$ from the classes of the last two components.
Put $h=(\delta K,\delta B)^\top$ and $v=(\delta t,\delta w)^\top$.
The embedding condition ensures that $h$ and $v$ are linearly
independent in every geometric fiber of $L^{\oplus 2}$.
We use this independence in \eqref{eq:mat-T} to construct a
matrix $T(s)$ of determinant one carrying $h+sv$ to $h$.

The entries of $T(s)$ are polynomials in $s$ with coefficients
on $\widetilde D$. To work in six variables, we choose linear
coordinates $X_1,X_2,X_3$ on the target of $Q$ as in
Lemma~\ref{lem:end-projection}. We project $D$ to a curve
$D'$ in the $(X_1,X_2)$-plane, leaving $X_3$ available for
the factorization into shears.

Write $W=(K,B)^\top$ and $V=(t,w)^\top$ as in
\eqref{eq:end-form}. At a triple value of $Q$, a single
change $\psi_s$ of the last two coordinates must account for
all three pairs of branches. We construct such a change in
Lemma~\ref{lem:end-correction} and denote its specialization
at $s=0$ by $\psi_0$. We may multiply $T(s)$ on the left by
any matrix of determinant one fixing $h$. In
Lemma~\ref{lem:end-matrix} we use this freedom to choose the
modified matrix $M(s)$ in \eqref{eq:end-matrix}.
Above the triple values we arrange that corresponding
coefficients in elementary factorizations of $M(s)$ and the
identity agree to sufficiently high order.
By \eqref{eq:end-matrix-action} we have
\[
  M(s)\delta\bigl(\psi_s(W+sV)\bigr)
     =\delta\bigl(\psi_0(W)\bigr).
\]
If there are no triple values, we take $\psi_s=\mathrm{id}$
and $M(s)=T(s)$.

In the proof of Lemma~\ref{lem:end-lift} we correct $M(s)$
by elementary matrices at the other singular points of $D'$.
The corrected matrix descends to $D'$, and
Lemma~\ref{lem:matrixlift} gives a lift
$P_1(s)\in\operatorname{SL}_2(\Bbbk[X_1,X_2,s])$.
By Suslin's theorem \cite[Corollary~6.7]{Suslin},
$\operatorname{diag}(P_1(s),1)$ is a product of elementary
matrices. We let these act on the last two coordinates and
$X_3$. Their product restores $X_3$.

We undo the correction by shears. By \eqref{eq:end-descent},
the last two components now differ from $\psi_0(W)$ by
polynomials in $s$ and the components of $Q$. We subtract
these polynomials by two shears and apply $\psi_0^{-1}$ to
obtain $(s,Q,W)$ (Proposition~\ref{prop:end-elimination}).
Setting $s=0$ gives the embedding
$(Q,W)\colon\A^2\hookrightarrow\A^5$, to which we apply
the case $(n,m)=(2,5)$ of Subsection~\ref{sec:infinite}.

\smallskip
\noindent\emph{Embeddings $\A^1\hookrightarrow\A^3$ over $\overline{\FF}_p$.}
Let $\Bbbk=\overline{\FF}_p$ and let $t$ be the parameter on
$\A^1$. In Section~\ref{sec:finite} we seek a coordinate on
$\A^3$ whose pullback to $\A^1$ is $t$.
Using Lemma~\ref{lem:inf-jets} and the incidence estimate
\eqref{eq:incidence-dimension}, we choose coordinates with
pullbacks $(F,y,w)$ as in Lemma~\ref{lem:line-first}.
The plane curve parametrized by $(F,y)$ has only ordinary
nodes. We choose a regular value $\alpha$ of $F$ distinct
from the first coordinates of these nodes.

In Lemma~\ref{lem:line-pencil} we construct a pencil
$h_\lambda=h_0+\lambda H$ satisfying
\[
  h_\lambda-w\in\Bbbk[F,y],\qquad
  h_\lambda\equiv t\pmod{F-\alpha}.
\]
The first condition allows a shear over $(F,y)$ to replace
$w$ by $h_\lambda$. We project to $(F,h_\lambda)$, omitting $y$.
For general $\lambda$ the image is a nodal curve. The unordered
pairs of preimages of its $N$ nodes form the fiber over
$\lambda$ of a cover with geometric monodromy group $S_N$.

We work over a sufficiently large finite field of definition
$\FF_q$. In Lemma~\ref{lem:line-arithmetic} we twist the cover
of orderings of the nodes by a cyclic shift. A rational point
of the twist gives a member of the pencil whose nodes form
a single orbit under $q$-power Frobenius. Let $x$ be the
first coordinate of one node. The character sum estimate
\eqref{eq:line-character} allows us to choose the rational
point so that the class of $x-\alpha$ generates
$\FF_{q^N}^{\times}/\FF_q^{\times}$.

Put $h=h_\lambda$ for this choice of $\lambda$. In the proof
of Lemma~\ref{lem:line-parameter} we use the generator
condition to choose $a(X)=c(X-\alpha)^e$, with
$c\in\FF_q^\times$ and $e\ge1$, so that
\[
  \frac{u-v}{y(u)-y(v)}=a(x),\qquad x=F(u)=F(v),
\]
where $u,v$ are the preimages of the chosen node.
We use the transitivity of Frobenius to obtain the same
identity at every node with the same polynomial $a$.

The congruence $h\equiv t\pmod{F-\alpha}$ makes
$(t-h-a(F)y)/(F-\alpha)$ a polynomial in $t$. The identities
at the nodes allow us to descend this polynomial to the plane
curve by \eqref{eq:line-descent}. We obtain $B\in\Bbbk[X,Z]$ with
\[
  t=B(F,h)+a(F)y,\qquad
  B(X,Z)\equiv Z\pmod{X-\alpha}.
\]
By the criteria of Nagata and Russell--Sathaye
\cite[Theorems~1 and~2]{Edo}, $B(X,Z)+a(X)Y$ is a
$\Bbbk[X]$-coordinate of $\Bbbk[X][Y,Z]$. Its pullback
under $(F,y,h)$ is $t$. We take this coordinate as the first
one and eliminate the other two components by shears.

\subsection*{Notation and conventions}
We omit the subscript $\Bbbk$ when the ground field is clear.
For an affine $\Bbbk$-scheme $X$ we write $\Bbbk[X]$ for its coordinate ring.
For a morphism $f\colon X\to Y$ of affine $\Bbbk$-schemes we write
$f^*\colon \Bbbk[Y]\to \Bbbk[X]$ for the pullback of regular functions and
$f^*\Bbbk[Y]=\operatorname{im}(f^*)\subset \Bbbk[X]$ for its image.
If $Y=\A^a$ and $f=(f_1,\ldots,f_a)$, we call the $f_i$ the
components of $f$. If $V\subset X$ is a closed subscheme and
$f|_V$ is finite, we write $f(V)$ for the scheme-theoretic
image of $f|_V$, that is, the closed subscheme of $Y$ defined
by $\ker((f|_V)^*)$.

A system of coordinates on $\A^a$ is a tuple of functions
defining an isomorphism $\A^a\to\A^a$. A coordinate is a
member of such a system. A system of coordinates on
$\A^b_{\Bbbk}\times\A^h_{\Bbbk}$ over $\A^b_{\Bbbk}$ is an
$h$-tuple of functions which, together with the first projection,
defines an automorphism over $\A^b_{\Bbbk}$. We write
$b_1,\ldots,b_b$ for the standard coordinates on $\A^b_{\Bbbk}$
and their pullbacks. A linear automorphism is given by an
invertible matrix.
A translation of $\A^a$ is a map $x\mapsto x+v$ for a fixed
vector $v$, and a translation of $T\times\A^a$ over $T$ is
a map $(p,x)\mapsto(p,x+v(p))$ for a morphism $v\colon T\to\A^a$.
For an embedding $(f,w)\colon X\hookrightarrow\A^a\times\A^c$
with $f\colon X\to\A^a$, a \emph{shear over $f$} is a shear of
$\A^a\times\A^c$ that fixes the first $a$ coordinates.

For a morphism $f\colon X\to Z$ of quasi-projective $\Bbbk$-schemes
and $j\ge1$ we write
\[
 \mathcal H_j(f)=\operatorname{Hilb}^j(X/Z),\qquad
 \operatorname{Conf}_j(f)=
 \underbrace{X\times_Z\cdots\times_Z X}_{j\ \mathrm{factors}}
       \setminus\bigcup_{1\le a<b\le j}\Delta_{ab}.
\]
The scheme $\mathcal H_j(f)$ parametrizes subschemes of length
$j$ in the fibers of $f$, and $\operatorname{Conf}_j(f)$
parametrizes ordered tuples of $j$ distinct points in one
fiber. Here $\Delta_{ab}$
is the locus where the $a$th and $b$th entries coincide. For
a map given by a tuple we may list its components as the
arguments of $\mathcal H_j$ or $\operatorname{Conf}_j$.

For a finite locally free morphism $\pi\colon D\to C$ of
degree two, $\delta u$ denotes the class of a function $u$ on $D$
modulo functions pulled back from $C$. Thus $\delta u$ is a
section of $\pi_*\OO_D/\OO_C$. For a function on a scheme to
which $D$ maps, we first pull it back to $D$. We apply $\delta$ to
tuples componentwise.

The socle of a local Artinian ring $A$ with maximal ideal
$\mathfrak m$ is the ideal $\{a\in A\mid \mathfrak m a=0\}$.

For a vector bundle $E$, the points of $\PP(E)$ over a geometric
point $x$ of the base parametrize lines in the fiber $E_x$.
For a nonzero vector $v\in E_x$ write $[v]$ for the line it
spans. In a formula involving $(x,[v])$, take $v$ to be any
nonzero representative of this line. The jet of order $q$ of
a function at a geometric point $P$ is its class modulo
$\mathfrak m_P^{q+1}$ after extension to the field of $P$.
For a finite generically \'etale map of curves, a value is
regular if the map is \'etale over it.

We compute dimensions after extension to an algebraic closure.
The dimension of a constructible set is the dimension of its
closure. For a constructible set $T$, the inequality $\dim T<0$
means that $T=\varnothing$. A general choice means a choice in
a nonempty Zariski open subset of the parameter space. We use
the density of $\Bbbk$-points in affine space when $\Bbbk$ is infinite.

\subsection*{Acknowledgements}

The authors are grateful to Professor Alexey Kanel-Belov for
introducing them to various problems in affine algebraic
geometry. We also thank Ivan Dorofeev for useful discussions.

\subsection*{AI disclosure}

This manuscript was primarily AI-generated. ChatGPT (OpenAI)
was used to help develop and draft mathematical arguments and
examples, search the literature, edit the prose, and prepare
the \LaTeX{} source.

\subsection*{Note on this version}

We apologize for posting this slop. We plan to post a readable
version of the paper in January~2027.

\section{Finite projections and recovery of a coordinate}\label{sec:pr1}

Let $\Bbbk$ be a field, let $X$ be an affine $\Bbbk$-scheme
of finite type and let $q\ge1$ be an integer. Let
$(f,w)\colon X\hookrightarrow\A^q_{\Bbbk}\times\A^1_{\Bbbk}$
be an embedding such that $f$ is finite and every geometric
fiber of $f$ has length at most two. Let $C=\mathcal H_2(f)$
and let $\pi\colon D\to C$ be the universal family.
By Lemma~\ref{lem:pr1-1}, the projection $D\to X$ is a
closed immersion. In Subsection~\ref{subsec:universal} we prove
that, for $u\in\Bbbk[X]$, there exists a polynomial
$Q\in\Bbbk[Z_1,\ldots,Z_q]$ such that
\[
  E_{q+1}(Q)\circ(f,w)=(f,u)
\]
if and only if $(u-w)|_D\in\pi^*\Bbbk[C]$.

For the embeddings $(f,w)$ constructed in Lemma~\ref{lem:pr2-1},
$X$ is an affine space over an infinite field $\Bbbk$, and
both $C$ and $D$ are smooth over $\Bbbk$.
In the proof of Lemma~\ref{lem:pr2-2} we construct a
coordinate $u$ on $X$ such that $u|_D=w|_D$.
In the proof of Lemma~\ref{lem:boundary-first} we construct a
coordinate $s$ on $X$ and a function $c\in\Bbbk[C]$ such that
$(w-s)|_D=\pi^*c$.

\subsection{Relative Hilbert schemes and descent along the universal family}
\label{subsec:universal}

Let $\Bbbk$ be a field, let $f\colon X\to Z$ be a finite morphism
of quasi-projective $\Bbbk$-schemes and let $j\ge1$ be an integer.
Since $f$ is projective, $\mathcal H_j(f)$ is projective over $Z$.

Let $p\colon T\to Z$ be any morphism and put
$\mathcal A_T=p^*f_*\OO_X$.
The $Z$-morphisms $T\to\mathcal H_j(f)$ are in natural
bijection with the closed subschemes $Y\subset X\times_Z T$
for which the projection $Y\to T$ is finite locally free
of degree $j$.
Since $f$ is finite, every closed subscheme $Y\subset X\times_Z T$
is defined by a unique quasi-coherent ideal
$\mathcal J\subset\mathcal A_T$. We have
\[
  Y=\operatorname{Spec}_T(\mathcal A_T/\mathcal J)
    \hookrightarrow\operatorname{Spec}_T\mathcal A_T
    \simeq X\times_Z T.
\]
Thus $Y\to T$ is finite locally free of degree $j$ if and only if
$\mathcal A_T/\mathcal J$ is locally free of rank $j$ as an
$\OO_T$-module.

Let $\mathcal H=\operatorname{Hilb}^2(X)$ and let
$\mathcal D\subset X\times_{\Bbbk}\mathcal H$ be the universal
family. Denote the projections by $\rho\colon\mathcal D\to X$
and $\pi_{\mathcal H}\colon\mathcal D\to\mathcal H$.
The $\OO_{\mathcal H}$-algebra $(\pi_{\mathcal H})_*\OO_{\mathcal D}$
is locally free of rank two and the quotient
$\mathcal L=(\pi_{\mathcal H})_*\OO_{\mathcal D}/\OO_{\mathcal H}$
is invertible. For $u\in H^0(X,\OO_X)$ put
\[
  \delta u=[\rho^*u]\in H^0(\mathcal H,\mathcal L).
\]

Let $K$ be an algebraically closed extension of $\Bbbk$ and let
$\xi\in\mathcal H(K)$. Denote by $\mathcal D_\xi\subset X_K$
the fiber of $\pi_{\mathcal H}$ over $\xi$ and by $u_K$ the
pullback of $u$ to $X_K$. We identify the fiber $\mathcal L_\xi$
with $H^0(\mathcal D_\xi,\OO_{\mathcal D_\xi})/K$.
For $a\in H^0(\mathcal D_\xi,\OO_{\mathcal D_\xi})$ write
$[a]$ for the class of $a$ modulo $K$. Then
$\delta u(\xi)=[u_K|_{\mathcal D_\xi}]$.

If $\mathcal D_\xi$ is reduced, choose an ordering $(P,Q)$ of
its two points. We have an isomorphism
\[
  \mathcal L_\xi\xrightarrow{\sim}K,
  \qquad [a]\longmapsto a(P)-a(Q),
  \qquad \delta u(\xi)\longmapsto u_K(P)-u_K(Q).
\]
If $\mathcal D_\xi$ is supported at a single point $P$, then
$T_P\mathcal D_\xi\subset T_PX_K$ is a line and we have a
canonical isomorphism
\[
  \mathcal L_\xi\xrightarrow{\sim}(T_P\mathcal D_\xi)^\vee,
  \qquad [a]\longmapsto d_Pa,
  \qquad \delta u(\xi)\longmapsto d_Pu_K|_{T_P\mathcal D_\xi}.
\]

Let $q\ge1$ be an integer and let
$f=(f_1,\ldots,f_q)\colon X\to\A^q_{\Bbbk}$ be any morphism.
We have the scheme-theoretic equality
\[
  \mathcal H_2(f)=V_{\mathcal H}(\delta f_1,\ldots,\delta f_q).
\]
Indeed, let $T$ be a $\Bbbk$-scheme. For each morphism
$h\colon T\to\mathcal H$ put
$\mathcal D_T=\mathcal D\times_{\mathcal H}T\subset X\times_{\Bbbk}T$
and denote the projections by $\rho_T\colon\mathcal D_T\to X$
and $\pi_T\colon\mathcal D_T\to T$.
The $T$-points of $\mathcal H_2(f)$ are the pairs $(h,g)$,
where $g\colon T\to\A^q_{\Bbbk}$ is a morphism such that
\[
  f\circ\rho_T=g\circ\pi_T.
\]
Since $\pi_T$ is faithfully flat, for each $h$ there is at most
one such $g$.
For $1\le i\le q$ we have
\[
  h^*(\delta f_i)=[\rho_T^*f_i]\in
  H^0(T,(\pi_T)_*\OO_{\mathcal D_T}/\OO_T).
\]
Thus $g$ exists if and only if $h^*(\delta f_i)=0$ for all
$1\le i\le q$.

If $X$ is affine and $u\in f^*\Bbbk[\A^q_{\Bbbk}]$, then
$(\delta u)|_{\mathcal H_2(f)}=0$.

\begin{lemma}\label{lem:pr1-1}
Let $\Bbbk$ be a field, let $X$ be an affine $\Bbbk$-scheme
of finite type and let $q\ge1$ be an integer. Let
$f=(f_1,\ldots,f_q)\colon X\to\A^q_{\Bbbk}$ be a finite morphism
and put $Z=f(X)\subset\A^q_{\Bbbk}$. Let $U\subset Z$ be
the open subset of points over which the geometric fibers of $f$
have length at most two. Put $X_U=X\times_{\A^q_{\Bbbk}}U$ and
let $f_U\colon X_U\to U$ be the projection.

Put $C_U=\mathcal H_2(f_U)=\mathcal H_2(f)\times_{\A^q_{\Bbbk}}U$.
Let $j_U\colon C_U\to U$ be the structure morphism and let
$\pi_U\colon D_U\to C_U$ be the universal family. Put
$\mathcal A=(f_U)_*\OO_{X_U}$ and let
$\mathcal I=\operatorname{Ann}_{\OO_U}(\mathcal A/\OO_U)$
be the conductor of $\OO_U\subset\mathcal A$.

Then $j_U$ is an embedding with defining ideal $\mathcal I$,
and $D_U=X_U\times_U C_U$. Under the identification
$\mathcal L|_{C_U}\simeq(\pi_U)_*\OO_{D_U}/\OO_{C_U}$,
the map $\Bbbk[X]\to H^0(C_U,\mathcal L|_{C_U})$ given by
$u\mapsto [u|_{D_U}]$ induces an isomorphism of $\OO_U$-modules
\begin{equation}\label{eq:pr1-descent}
  \mathcal A/\OO_U
     \xrightarrow{\ \delta\ } (j_U)_*(\mathcal L|_{C_U}).
\end{equation}
In particular, for $u\in\Bbbk[X]$ we have
\[
  (\delta u)|_{C_U}=0
  \quad\Longleftrightarrow\quad
  u|_{X_U}\in f_U^*H^0(U,\OO_U).
\]
\end{lemma}

\begin{proof}
The fibers of $\mathcal A$ have dimension one or two.
By Nakayama's lemma, each point of $U$ has an affine open
neighborhood $V=\operatorname{Spec}R$ such that
$A=\mathcal A(V)$ is generated as an $R$-module by $1$ and
some $z\in A$. Put $I=\mathcal I(V)$. Then
\[
  I=\{b\in R\mid bz\in R\},\qquad IA=I.
\]
We have an exact sequence of $R$-modules
\[
  0\longrightarrow I
  \xrightarrow{\ b\mapsto(-bz,b)\ } R^2
  \xrightarrow{\ \varphi\ } A\longrightarrow0,
  \qquad \varphi(a,b)=a+bz.
\]
Since $bz\in I$ for every $b\in I$, we have
$\operatorname{Fitt}_1(A)=I$.

Let $S$ be an $R$-algebra and put $A_S=A\otimes_R S$.
The surjection $\varphi_S=\varphi\otimes_R S\colon S^2\to A_S$
is an isomorphism if and only if $IS=0$.
If $B$ is a quotient $S$-algebra of $A_S$ and $B$ is locally
free of rank two over $S$, then the composite
$S^2\xrightarrow{\varphi_S}A_S\to B$ is an isomorphism.
Hence $IS=0$ and $A_S\to B$ is an isomorphism. It follows that
\[
  C_U\times_U V=\operatorname{Spec}(R/I),\qquad
  D_U\times_U V=\operatorname{Spec}(A/I).
\]
On $V$, the map in \eqref{eq:pr1-descent} is induced by the
canonical isomorphism of $R$-modules
\[
  A/R\xrightarrow{\sim}(A/I)/(R/I),
  \qquad a+R\longmapsto(a+I)+(R/I).\qedhere
\]
\end{proof}

\smallskip
\noindent\emph{Descent and shears.}
Let $f\colon X\to\A^q_{\Bbbk}$ and $Z$ be as in
Lemma~\ref{lem:pr1-1}. Suppose that every geometric fiber of $f$
has length at most two. Let $\iota\colon Z\hookrightarrow\A^q_{\Bbbk}$
be the inclusion and let $f_Z\colon X\to Z$ be the morphism
such that $f=\iota\circ f_Z$.

Put $C=\mathcal H_2(f)$ and let $\pi\colon D\to C$ be the
universal family. By Lemma~\ref{lem:pr1-1} with $U=Z$,
$C$ is a closed subscheme of $Z$ and $D=X\times_Z C$.
Since $Z$ is affine, by \eqref{eq:pr1-descent}
we have an exact sequence of $\Bbbk[Z]$-modules
\[
  0\longrightarrow\Bbbk[Z]\xrightarrow{\ f_Z^*\ }\Bbbk[X]
  \xrightarrow{\ \delta\ }H^0(C,\mathcal L|_C)\longrightarrow0.
\]

Since $\iota^*$ is surjective, we have
$f^*\Bbbk[\A^q_{\Bbbk}]=f_Z^*\Bbbk[Z]$.
Thus for $u,w\in\Bbbk[X]$ we have
\[
  u-w\in f^*\Bbbk[\A^q_{\Bbbk}]
  \quad\Longleftrightarrow\quad
  (\delta u)|_C=(\delta w)|_C
  \quad\Longleftrightarrow\quad
  (u-w)|_D\in\pi^*\Bbbk[C].
\]

Suppose that $(f,w)\colon X\hookrightarrow
\A^q_{\Bbbk}\times\A^1_{\Bbbk}$ is an embedding.
For every $Q\in\Bbbk[Z_1,\ldots,Z_q]$ we have
\[
  E_{q+1}(Q)\circ(f,w)=(f,w+f^*Q).
\]
Thus, for $u\in\Bbbk[X]$, the equality
$E_{q+1}(Q)\circ(f,w)=(f,u)$ holds for some $Q$ if and only if
$(u-w)|_D\in\pi^*\Bbbk[C]$.

\smallskip
\phantomsection\label{subsec:factor}
\noindent\emph{A factorization into elementary matrices.}
In Sections~\ref{sec:pr2}, \ref{sec:boundary} and~\ref{sec:geometry}
we use the following identity.
Let $R$ be a commutative ring, let $r\ge2$ be an integer and let
$e_1,\ldots,e_r$ be the standard basis of $R^r$.
For $a\in R$ and $1\le i,j\le r$ with $i\ne j$, put
$E_{ij}(a)=I_r+a e_i e_j^\top$.
For $r=2$ and $v\in R^\times$ we have
\begin{equation}\label{eq:diag-factor}
\begin{aligned}
  P(v)&\coloneqq E_{12}(v)E_{21}(-v^{-1})E_{12}(v)
         =\begin{pmatrix}0&v\\-v^{-1}&0\end{pmatrix},\\
  P(v)P(-1)&=\operatorname{diag}(v,v^{-1}).
\end{aligned}
\end{equation}
Suppose that $R=A/I$, where $I$ is an ideal of a commutative
ring $A$. If $b,c\in A$ satisfy $b+I=v$ and $c+I=v^{-1}$, then
\[
  E_{12}(b)E_{21}(-c)E_{12}(b)P(-1)
  \equiv\operatorname{diag}(b,c)\pmod{I}.
\]

Let $d\ge1$ and $r\ge2$ be integers. Write $x=(x_1,\ldots,x_d)$ and
$y=(y_1,\ldots,y_r)^\top$ for the standard coordinates on
$\A^d_{\Bbbk}\times\A^r_{\Bbbk}$.
For $a\in\Bbbk[x_1,\ldots,x_d]$ and $1\le i,j\le r$ with
$i\ne j$, the shear $E_{d+i}(a(x)y_j)$ satisfies
\[
  E_{d+i}(a(x)y_j)(x,y)=\bigl(x,E_{ij}(a(x))y\bigr).
\]

\subsection{Linear projections over a base and incidence estimates}\label{subsec:linear-projections}

Let $\Bbbk$ be a field and let $a,b,c$ be nonnegative integers
with $c\le a$. Let
$T\subset\A^b_{\Bbbk}\times\A^a_{\Bbbk}$ be a closed subscheme.
For a surjective linear map $p\colon\A^a_{\Bbbk}\to\A^c_{\Bbbk}$ put
\[
  p_T=(\operatorname{id}_{\A^b_{\Bbbk}}\times p)|_T\colon
  T\longrightarrow\A^b_{\Bbbk}\times\A^c_{\Bbbk}.
\]

Write $[x_0:x]$ for the homogeneous coordinates on $\PP^a_{\Bbbk}$,
where $x=(x_1,\ldots,x_a)^\top$. Let $\overline T$ be the
scheme-theoretic closure of $T$ in $\A^b_{\Bbbk}\times\PP^a_{\Bbbk}$ and put
$T_\infty=\overline T\cap(\A^b_{\Bbbk}\times V(x_0))$.
If $p(x)\ne0$ for every geometric point $(s,[0:x])$ of $T_\infty$,
then
\[
  \overline p_T\colon\overline T\longrightarrow\A^b_{\Bbbk}\times\PP^c_{\Bbbk},
  \qquad (s,[x_0:x])\longmapsto(s,[x_0:p(x)])
\]
is a proper morphism. Since
$\overline p_T^{-1}(\A^b_{\Bbbk}\times\A^c_{\Bbbk})=T$,
the restriction of $\overline p_T$ over $\A^b_{\Bbbk}\times\A^c_{\Bbbk}$
is $p_T$. Thus $p_T$ is proper and affine, hence finite.

If $T_\infty=\varnothing$, then $p_T$ is finite for every $p$.
Suppose that $T_\infty\ne\varnothing$ and $\dim T_\infty<c$.
Let $P$ be the affine space of $c\times a$ matrices and let
$P^\circ\subset P$ be the open subset of matrices of rank $c$.
Consider the closed subscheme
\[
  I_\infty=\{((s,[0:x]),M)\in T_\infty\times P\mid Mx=0\}.
\]
Let $\pi_1\colon I_\infty\to T_\infty$ and
$\pi_2\colon I_\infty\to P$ be the projections.
Since $x\ne0$, the $c$ linear equations $Mx=0$ in the entries
of $M$ are independent. Thus $\pi_1$ is a vector bundle of
rank $ca-c$ and
\[
  \dim\overline{\pi_2(I_\infty)}
  \le\dim I_\infty=\dim T_\infty+ca-c<ca=\dim P.
\]
Hence $U=P^\circ\setminus\overline{\pi_2(I_\infty)}$ is a
nonempty open subset of $P$. For every field extension $K/\Bbbk$
and every linear map $p\colon\A^a_K\to\A^c_K$ with matrix in
$U(K)$, the morphism $p_{T_K}$ is finite.

Suppose that $p_T$ is finite. Then $p_T$ is an embedding if and
only if $\mathcal H_2(p_T)=\varnothing$.
For an algebraically closed extension $K/\Bbbk$ and a point
$s\in\A^b_{\Bbbk}(K)$, let $T_s\subset\A^a_K$ be the fiber of
the first projection $T\to\A^b_{\Bbbk}$ over $s$.
For $x\in T_s(K)$ we identify $T_xT_s$ with a subspace of $K^a$
via the inclusion $T_s\subset\A^a_K$.

We have $\mathcal H_2(p_T)=\varnothing$ if and only if, for every
such $K$ and $s$, the restriction of $p_K$ to every subscheme
of length two in $T_s$ is nonconstant. For reduced and nonreduced
subschemes of length two, the respective conditions are
\[
  \begin{aligned}
    p_K(x)&\ne p_K(y) &&(x,y\in T_s(K),\ x\ne y),\\
    T_xT_s\cap\ker p_K&=\{0\} &&(x\in T_s(K)).
  \end{aligned}
\]

\begin{lemma}\label{lem:mixed-projection}
Let $\Bbbk$ be an infinite field, let $b,u,v$ be nonnegative
integers and let $T$ be an affine scheme of finite type over $\Bbbk$.
Let $\rho\colon T\to\A^b_{\Bbbk}$, $f\colon T\to\A^u_{\Bbbk}$ and
$g\colon T\to\A^v_{\Bbbk}$ be morphisms such that $(\rho,f)$ and
$(\rho,g)$ are finite. Let $e_1,e_2\ge0$ be integers with
$e=e_1+e_2\ge\dim T$. For general linear maps
$p\colon\A^u_{\Bbbk}\to\A^{e_1}_{\Bbbk}$ and $q\colon\A^v_{\Bbbk}\to\A^{e_2}_{\Bbbk}$,
the morphism
\[
 (\rho,p\circ f,q\circ g)\colon T\longrightarrow\A^b_{\Bbbk}\times\A^e_{\Bbbk}
\]
is finite.
\end{lemma}

\begin{proof}
It suffices to prove the assertion when $T$ is integral.
If $\dim T=0$, then $T$ is finite over $\Bbbk$.
Suppose that $\dim T>0$.
Choose integers $0\le r_i\le e_i$ with $r_1+r_2=\dim T$.
Since $(\rho,f)$ and $(\rho,g)$ are finite, we have
$\dim T\le\min\{b+u,b+v\}$.

For $i=1,2$ let $\pi_i\colon\A^{e_i}_{\Bbbk}\to\A^{r_i}_{\Bbbk}$
be the projection onto the first $r_i$ coordinates.
For $A_i\in\operatorname{Mat}_{r_i,b}(\Bbbk)$ define
\[
  \begin{aligned}
    L_{A_1,A_2}\colon\A^b_{\Bbbk}\times\A^{e_1}_{\Bbbk}
    \times\A^{e_2}_{\Bbbk}&\longrightarrow\A^{\dim T}_{\Bbbk},\\
    (s,x,y)&\longmapsto(A_1s+\pi_1(x),A_2s+\pi_2(y)).
  \end{aligned}
\]
The linear map
\[
  (A_1,A_2,p,q)\longmapsto
  \bigl((A_1\mid\pi_1p),(A_2\mid\pi_2q)\bigr)
\]
is surjective onto
$\operatorname{Mat}_{r_1,b+u}\times\operatorname{Mat}_{r_2,b+v}$.
Thus, for general $A_1,A_2,p,q$, the morphism
\[
  L_{A_1,A_2}\circ(\rho,p\circ f,q\circ g)
\]
is finite by \cite[Theorem~1]{PS}. If $r_1,r_2>0$, we apply
the theorem to $(\rho,f)$ and $(\rho,g)$. If $r_1=0$ or
$r_2=0$, we apply it only to $(\rho,g)$ or $(\rho,f)$,
respectively.

Since $\Bbbk$ is infinite, we can fix $A_1,A_2$ so that
$L_{A_1,A_2}\circ(\rho,p\circ f,q\circ g)$ is finite for
general $p,q$. Since $L_{A_1,A_2}$ is separated, the morphism
$(\rho,p\circ f,q\circ g)$ is finite for every such pair.
\end{proof}

\begin{corollary}\label{cor:mixed-embedding}
Let $\Bbbk$ be an infinite field.
\begin{enumerate}
\item\label{cor:mixed-embedding:1}
Assume the hypotheses of Lemma~\ref{lem:mixed-projection}.
Let $d\ge0$ be an integer and let $w\colon T\to\A^d_{\Bbbk}$
be a morphism such that $(\rho,f,w)$ and $(\rho,g,w)$ are
embeddings. If $\dim\mathcal H_2(\rho,w)<e$, then for general
linear maps $p\colon\A^u_{\Bbbk}\to\A^{e_1}_{\Bbbk}$ and
$q\colon\A^v_{\Bbbk}\to\A^{e_2}_{\Bbbk}$ the morphism
\[
  h_{p,q}=(\rho,p\circ f,q\circ g,w)\colon
  T\longrightarrow\A^b_{\Bbbk}\times\A^e_{\Bbbk}\times\A^d_{\Bbbk}
\]
is an embedding.
\item\label{cor:mixed-embedding:2}
Let $a,b,e$ be nonnegative integers, let
$T\subset\A^b_{\Bbbk}\times\A^a_{\Bbbk}$ be a closed subscheme
and let $\rho\colon T\to\A^b_{\Bbbk}$ be the first projection.
If $e\ge\dim T$ and $\dim\mathcal H_2(\rho)<e$, then for a
general linear map $p\colon\A^a_{\Bbbk}\to\A^e_{\Bbbk}$ the morphism
\[
  (\operatorname{id}_{\A^b_{\Bbbk}}\times p)|_T\colon
  T\longrightarrow\A^b_{\Bbbk}\times\A^e_{\Bbbk}
\]
is an embedding.
\end{enumerate}
\end{corollary}

\begin{proof}
For part~(\ref{cor:mixed-embedding:1}), let
$P=\operatorname{Mat}_{e_1,u}\times\operatorname{Mat}_{e_2,v}$
be the affine space of pairs of matrices $(p,q)$.
Consider the closed subscheme
\[
  I=V_{\mathcal H_2(\rho,w)\times P}(p\,\delta f,q\,\delta g)
\]
and the projection $\pi\colon I\to P$.
By Subsection~\ref{subsec:universal}, we have
$\pi^{-1}(p,q)=\mathcal H_2(h_{p,q})$ for every
$(p,q)\in P(\Bbbk)$.

Since $(\rho,f,w)$ and $(\rho,g,w)$ are embeddings, we have
$\delta f(\xi)\ne0$ and $\delta g(\xi)\ne0$ at every geometric
point $\xi$ of $\mathcal H_2(\rho,w)$.
Denote the rows of $p$ and $q$ by $p_i$ and $q_j$, respectively.
The fiber of $I\to\mathcal H_2(\rho,w)$ over $\xi$ is defined by
\[
  p_i\,\delta f(\xi)=0\quad(1\le i\le e_1),\qquad
  q_j\,\delta g(\xi)=0\quad(1\le j\le e_2).
\]
These $e$ linear equations are independent since each involves
the entries of a different row and has a nonzero coefficient.
If $\mathcal H_2(\rho,w)=\varnothing$, then $I=\varnothing$.
Otherwise
\[
  \dim\overline{\pi(I)}\le\dim I
  =\dim\mathcal H_2(\rho,w)+\dim P-e<\dim P.
\]

By Lemma~\ref{lem:mixed-projection}, there is a nonempty open
subset $U\subset P$ such that $(\rho,p\circ f,q\circ g)$ is
finite for every $(p,q)\in U(\Bbbk)$. Since $P$ is irreducible,
$U\setminus\overline{\pi(I)}$ is nonempty. For every
$(p,q)\in (U\setminus\overline{\pi(I)})(\Bbbk)$, the morphism
$h_{p,q}$ is finite and $\mathcal H_2(h_{p,q})=\varnothing$.
Hence $h_{p,q}$ is an embedding.

For part~(\ref{cor:mixed-embedding:2}), apply
part~(\ref{cor:mixed-embedding:1}) with $e_1=e$, $e_2=d=0$
and $f=g=\operatorname{pr}_2|_T$.
\end{proof}

For a morphism $s\colon S\to B$ of schemes of finite type over
a field $\Bbbk$, put
\[
  \mathcal R_s=\operatorname{Proj}_S
  \bigl(\operatorname{Sym}_{\OO_S}\Omega^1_{S/B}\bigr).
\]
The fiber of $\mathcal R_s\to S$ over a geometric point $y$ is
$\PP(\ker d_ys)$. If $S$ and $B$ are smooth over $\Bbbk$, then
$\mathcal R_s$ is the closed subscheme of $\PP(T_{S/\Bbbk})$
defined by the homogeneous equation
\[
  d_ys(v)=0,\qquad (y,[v])\in\PP(T_{S/\Bbbk}).
\]

\begin{lemma}\label{lem:cover-dimension}
Let $\Bbbk$ be a field and let $T\xrightarrow{q}S\xrightarrow{s}B$
be morphisms of affine $\Bbbk$-schemes of finite type.
Suppose that $q$ is finite and that $\dim\ker d_xq\le1$
at every geometric point $x$ of $T$. Then
\begin{equation}\label{eq:cover-dimension}
 \dim\mathcal H_2(s\circ q)
 \le\max\{\dim S,\ \dim\operatorname{Conf}_2(s),\
                      1+\dim\mathcal R_s\},
\end{equation}
where $\dim\varnothing=-\infty$.
\end{lemma}

\begin{proof}
Put $h=s\circ q$. The union of the graphs of the two projections
$\operatorname{Conf}_2(h)\to T$ defines a morphism
$\alpha\colon\operatorname{Conf}_2(h)\to\mathcal H_2(h)$.

Let $p\colon\mathcal R_h\to T$ be the projection and let
$\lambda\colon p^*\Omega^1_{T/B}\twoheadrightarrow L$ be the
tautological invertible quotient. We regard
$\OO_{\mathcal R_h}\oplus L$ as an $\OO_{\mathcal R_h}$-algebra
in which $L$ is an ideal of square zero.
Since the differentials $d_{T/B}a$,
$a\in\Bbbk[T]$, generate $\Omega^1_{T/B}$, the homomorphism
\[
  \Bbbk[T]\otimes_{\Bbbk[B]}\OO_{\mathcal R_h}
  \longrightarrow\OO_{\mathcal R_h}\oplus L,\qquad
  a\otimes1\longmapsto
  \bigl(p^*a,\lambda(p^*d_{T/B}a)\bigr)
\]
is surjective. The quotient is locally free of rank two and
defines a morphism $\beta\colon\mathcal R_h\to\mathcal H_2(h)$.

Let $K$ be an algebraically closed extension of $\Bbbk$.
The image of $\alpha$ on $K$-points consists of the reduced
subschemes of length two in the fibers of $h_K$.
For $(x,[v])\in\mathcal R_h(K)$ the ideal of $\beta(x,[v])$
is the kernel of
\[
  K[T_K]\longrightarrow K[\epsilon]/(\epsilon^2),\qquad
  a\longmapsto a(x)+\epsilon\,d_xa(v).
\]
Every nonreduced subscheme of length two in a fiber of $h_K$
has this form since its coordinate algebra is
$K[\epsilon]/(\epsilon^2)$. Hence
\[
  \dim\mathcal H_2(h)\le
  \max\{\dim\operatorname{Conf}_2(h),\dim\mathcal R_h\}.
\]

Since $q\times_B q\colon T\times_B T\to S\times_B S$ is finite,
we have
\[
  \dim\operatorname{Conf}_2(h)\le\dim(S\times_B S)
  =\max\{\dim S,\dim\operatorname{Conf}_2(s)\}.
\]

The surjection $\Omega^1_{T/B}\twoheadrightarrow\Omega^1_{T/S}$
defines a closed immersion $\mathcal R_q\hookrightarrow\mathcal R_h$.
Since $\dim\ker d_xq\le1$, each geometric fiber of
$\mathcal R_q\to T$ is empty or a point. Thus
$\dim\mathcal R_q\le\dim T\le\dim S$.
On $\mathcal R_h\setminus\mathcal R_q$ the composite
\[
  p^*q^*\Omega^1_{S/B}\longrightarrow p^*\Omega^1_{T/B}
  \xrightarrow{\lambda}L
\]
is surjective and defines the morphism
\[
  \gamma\colon\mathcal R_h\setminus\mathcal R_q
  \longrightarrow\mathcal R_s,\qquad
  (x,[v])\longmapsto(q(x),[d_xq(v)]).
\]
Let $(y,\ell)\in\mathcal R_s(K)$, where $\ell\subset\ker d_ys$
is a line. For each $x\in q^{-1}(y)(K)$ we have
\[
  \gamma^{-1}(y,\ell)\cap p^{-1}(x)
  =\PP\bigl((d_xq)^{-1}(\ell)\bigr)\setminus\PP(\ker d_xq).
\]
Since $\dim\bigl((d_xq)^{-1}(\ell)\bigr)\le1+\dim\ker d_xq\le2$
and $q^{-1}(y)$ is finite, every geometric fiber of $\gamma$
has dimension at most one. Thus
$\dim\mathcal R_h\le\max\{\dim S,1+\dim\mathcal R_s\}$,
which proves \eqref{eq:cover-dimension}.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:incidence-principle}
\noindent\emph{Dimension estimates for incidences.}

Let $\Omega$ be a smooth irreducible variety and $T$ a scheme
of finite type over $\Bbbk$ with $\dim T\le e$. Fix a nonnegative
integer $c$ and let
$\mathcal I\subset\Omega\times T$ be a constructible subset.
Suppose that for every algebraically closed extension $K$ of $\Bbbk$
and every $\tau\in T(K)$, there is a morphism
$E_\tau\colon\Omega_K\to J_\tau$ to an affine space over $K$
whose differential is everywhere surjective, and a constructible
subset $S_\tau\subset J_\tau$ such that
\[
 \mathcal I_\tau=E_\tau^{-1}(S_\tau),\qquad
 \dim S_\tau\le\dim J_\tau-c,
\]
where $\mathcal I_\tau$ is the fiber over $\tau$ of the projection
$\mathcal I\to T$.

Since $\Omega_K$ and $J_\tau$ are smooth, the morphism $E_\tau$
is smooth. Hence $\dim\mathcal I_\tau\le\dim\Omega-c$.
It follows that
\begin{equation}\label{eq:incidence-dimension}
  \dim\mathcal I\le\dim\Omega+e-c,\qquad
  \dim\mathcal I_\lambda\le e-c
      \quad\text{for general }\lambda\in\Omega,
\end{equation}
where $\mathcal I_\lambda$ is the fiber of $\mathcal I\to\Omega$.
For the second inequality in \eqref{eq:incidence-dimension},
decompose $\mathcal I$ into finitely many irreducible locally
closed subsets, apply the fiber dimension
theorem to those dominating $\Omega$, and remove from $\Omega$
the closures of the images of the others.

\subsection{Separation of jets and preservation of finite projections}\label{subsec:pr1-2}

Let $X$ and $\Omega$ be schemes of finite type over $\Bbbk$, and let
$F\colon\Omega\times X\to\A^a$ be a morphism. Fix an integer
$q\ge0$. For an algebraically closed extension $K$ of $\Bbbk$,
write $F_\lambda=F_K(\lambda,-)$ for $\lambda\in\Omega(K)$
and put
\[
 J_P^q=\OO_{X_K,P}/\mathfrak m_P^{q+1}\qquad (P\in X(K)).
\]
Let $P_1,\ldots,P_t\in X(K)$ be pairwise distinct, with $t\ge1$.
Restricting $F_K$ to $\Omega_K\times_K\operatorname{Spec}J_{P_i}^q$
for $1\le i\le t$ defines the joint jet evaluation morphism
\begin{equation}\label{eq:joint-jet-evaluation}
 \Omega_K\longrightarrow\prod_{i=1}^t(J_{P_i}^q)^a,
 \qquad \lambda\longmapsto
 (F_\lambda\bmod\mathfrak m_{P_i}^{q+1})_{i=1}^t.
\end{equation}

Here we regard a finite-dimensional $K$-vector space as an
affine space. Put $Z=\coprod_i\operatorname{Spec}J^q_{P_i}$.
A line bundle $L$ on $X_K$ separates $q$-jets simultaneously at
the $P_i$ if the restriction
\[
           H^0(X_K,L)\longrightarrow H^0(Z,L|_Z)
\]
is surjective \cite[\S4, before Lemma~4.1]{ELMNP}. For a subspace
$V\subset H^0(X_K,\OO_{X_K}^{\oplus a})$ the corresponding
restriction is $V\to K[Z]^a$.

Fix $\lambda\in\Omega(K)$. For $\eta\in T_\lambda\Omega_K$
regard $\eta$ as a morphism
$\operatorname{Spec}(K[\epsilon]/(\epsilon^2))\to\Omega_K$
with closed point $\lambda$. Write
\[
  (\eta\times\operatorname{id}_{X_K})^*F_K
              =F_\lambda+\epsilon\dot F_\eta .
\]
Take $V$ to be the image of the linear map
$\eta\mapsto\dot F_\eta$ in $H^0(X_K,\OO_{X_K}^{\oplus a})$.
The differential of \eqref{eq:joint-jet-evaluation} at
$\lambda$ is
\[
 T_\lambda\Omega_K\longrightarrow K[Z]^a,\qquad
                  \eta\longmapsto\dot F_\eta|_Z .
\]
Thus separation of jets by the $\dot F_\eta$ is precisely
surjectivity of this differential. This is the infinitesimal
condition used below. It does not require the evaluation
morphism itself to be surjective.

\begin{lemma}\label{lem:inf-jets}
Let $\Bbbk$ be an infinite field, $n\ge1$, $m\ge2$ and $0\le r\le m-2$.
Let $s\colon\A^n\to\A^r$ and $z\colon\A^n\to\A^{m-r}$
be morphisms over $\Bbbk$ such that
\[
 (s,z)\colon\A^n\hookrightarrow\A^r\times\A^{m-r}=\A^m
\]
is an embedding. Suppose that $\dim\ker d_Ps<m-r$ at
every geometric point $P$ of $\A^n$.

Fix positive integers $M$ and $q$. There exists a family
of automorphisms $\Phi_\lambda$ of $\A^m$, parametrized by
a nonempty open subset $\Omega^\circ$ of an affine space
$\Omega$ over $\Bbbk$, with the following properties.
Each $\Phi_\lambda$ fixes the first $r$ coordinates and is
a composition of shears. If we write
\[
 \Phi_\lambda\circ(s,z)=(s,z_\lambda),
\]
then for every algebraically closed extension $K/\Bbbk$, every
$1\le t\le M$, and all distinct $P_1,\ldots,P_t\in\A^n(K)$,
the morphism
\[
 \Omega^\circ_K\longrightarrow\prod_{i=1}^t(J^q_{P_i})^{m-r},
 \qquad\lambda\longmapsto
 (z_\lambda\bmod\mathfrak m_{P_i}^{q+1})_{i=1}^t
\]
has surjective differential at every geometric point.
\end{lemma}

\begin{proof}
Put $c=m-r$. We give the construction also for use in
Lemma~\ref{lem:pr1-3}. We may restrict the points to an open
$U\subset\A^n$. Given a closed subscheme $Y\subset\A^m$
with ideal $I(Y)$, we may require the shears to fix its first
infinitesimal neighborhood, defined by $I(Y)^2$. It suffices that $(s,z)$ embed each union
of the indicated jet neighborhoods in $U$ with image disjoint
from $Y$, and that the following projection condition hold.
For each algebraically closed extension $K/\Bbbk$ and
$0\ne v\in K^c$, write $\pi_v$ for projection onto the
quotient of $K^m$ by the line $K(0,v)$. For every finite set
$E\subset\A^m(K)\setminus Y(K)$ we require that for general $v$
the restriction of $\pi_v$ to $Y_K$ be finite and
$\pi_v(E)\cap\pi_v(Y_K)=\varnothing$. We can also require $v$
to belong to any fixed dense open subset of $\A^c$.
Throughout we assume $\dim\ker d_Ps<c$ on $U$.
The stated lemma is the case $U=\A^n$ and $Y=\varnothing$.

\smallskip
\noindent\emph{Shears at a fixed tuple.}
Over an algebraically closed extension $K$ of $\Bbbk$, choose
distinct points $P_1,\ldots,P_t\in U(K)$ with $1\le t\le M$
and put $Z=\coprod_i\operatorname{Spec}J^q_{P_i}$.
Compose $(s,z)_K$ with any automorphism of $\A^m_K$ over
$\A^r_K$ fixing $Y_K$. Write $(s,z')$ for the composite
and $j=(s,z')|_Z$ for its restriction to $Z$.
For general $v$, the map $\pi_v\circ j$ embeds $Z$. Indeed, we need
only choose $v$ outside the lines $K(z'(P_i)-z'(P_\ell))$
for $i\ne\ell$ with $s(P_i)=s(P_\ell)$ and outside the subspaces
$d_Pz'(\ker d_Ps)$ at the marked points. These subspaces are proper since $c\ge2$ and
$\dim\ker d_Ps<c$. The projected map then separates the points
and is injective on their tangent spaces, which suffices by
Nakayama's lemma.

Take $E=j(Z)(K)$. We can choose a basis of $K^c$
consisting of such directions $v\in \Bbbk^c$ satisfying the projection
condition, since $\Bbbk^c$ is Zariski dense in $\A^c_K$.
For each such $v$ take $\pi_v$ over $\Bbbk$ and put
\[
  I_v=\ker\bigl((\pi_v|_Y)^*\bigr).
\]
By the Chinese remainder theorem the restrictions to $Z$ of
$p\circ\pi_v\circ j$ for $p\in I_v^2$ span $K[Z]$ over $K$.
Here formation of the image ideal commutes with field extension.
For each $v$ and $p\in I_v^2$, introduce a scalar parameter
$\tau$ and consider the shear
\begin{equation}\label{eq:inf-jets-shear}
       (s,z)\longmapsto(s,z+\tau v\,p(\pi_v(s,z))),
                 \qquad \tau\in\A^1.
\end{equation}
After composition with $j$, the derivatives at $\tau=0$ of the
last $c$ components span $K[Z]^c$ as $v$ and $p$ vary.
Each shear is the identity modulo $I(Y)^2$.

\smallskip
\noindent\emph{A finite list.}
One list of these shears suffices for all the embeddings $j$
just considered. Indeed, after translation the algebra of $Z$
is the scalar extension of
\[
 A_t=\prod_{i=1}^t \Bbbk[x_1,\ldots,x_n]/(x_1,\ldots,x_n)^{q+1}.
\]
Pulling back the $m$ coordinate functions along $j$ gives
an element of $(A_t\otimes_{\Bbbk} K)^m$. We thus regard $j$ as
a $K$-point of the affine space $A_t^m$.
For each finite list, the condition that the columns
$v\,(p\circ\pi_v\circ j)$ span $A_t^c$ after scalar extension is open,
since their entries are polynomial in $j$. These opens cover
all the indicated embeddings. Their union is an open subset of a Noetherian scheme,
so finitely many suffice, and we concatenate the lists for all $1\le t\le M$.
Giving each shear its own parameter, we obtain a composition
whose differential in the parameters at zero is surjective
onto the jets of the last $c$ components for every such $j$.

\smallskip
\noindent\emph{Simultaneous interpolation.}
Let $\mathcal P$ be the affine parameter space of the list and
$N=nM+1$. Put $\Omega=\mathcal P^N$. For
$\lambda=(\lambda_1,\ldots,\lambda_N)\in\Omega$, let
$\Phi_\lambda$ be the composition of the $N$ copies of the list,
applying the copy with parameter $\lambda_1$ first and the
copy with parameter $\lambda_N$ last.
Fix the tuple $\mathbf P=(P_1,\ldots,P_t)$ and its scheme $Z$.
For $1\le i\le N$, let
\[
 e_i\colon \mathcal P_K^i\longrightarrow K[Z]^c
\]
send $(\lambda_1,\ldots,\lambda_i)$ to the restriction to $Z$
of the last $c$ components of $(s,z)_K$ after application
of the first $i$ copies. In $\mathcal P_K^i$ let
$B_i$ be the closed subscheme where, for every $1\le\ell\le i$, the
differential of $e_\ell$ in the $\ell$th factor has rank less than
$c\dim_K K[Z]$. These equations are the maximal minors of the
corresponding matrices pulled back along $\mathcal P_K^i\to \mathcal P_K^\ell$.
Put $B_0=\operatorname{Spec}K$. Over every geometric point of
$B_{i-1}$ the fiber of $B_i\to B_{i-1}$ is a closed subscheme of
the corresponding base change of $\mathcal P$ missing the origin, by the
construction of the list. Hence $\dim B_i\le i(\dim \mathcal P-1)$.

For fixed later parameters the subsequent shears act by an
isomorphism of $K[Z]^c$, since they fix the restrictions of
$s$ and their inverses do also. Thus if $d e_N$ fails to be
surjective, the parameter belongs to $B_N$. Now put
$T_t=U^t\setminus\bigcup_{i<\ell}\Delta_{i\ell}$ and let the tuple
$\mathbf P$ vary in $T_t$. Translation to the origin at each
$P_i$ identifies the jet algebras with the factors of $A_t$
after scalar extension. The evaluations $e_N$ thus give a
morphism $\Omega\times T_t\to A_t^c$ over $\Bbbk$.
Take its differential in the $\Omega$ direction. The maximal
minors define the closed subscheme
\[
 I_t=\{(\lambda,\mathbf P)\in\Omega\times T_t\mid
               \rk d_\lambda e_N<c\dim_{\Bbbk} A_t\}.
\]
For each geometric tuple $\mathbf P$ the fiber of $I_t\to T_t$
is contained in $B_N$, of dimension at most
$N(\dim \mathcal P-1)=\dim\Omega-N$. Since $\dim T_t\le nt$, we have
\[
 \dim I_t\le \dim\Omega-N+nt<\dim\Omega .
\]
Remove from $\Omega$ the closures of the projections of all
$I_t$, $1\le t\le M$, to obtain $\Omega^\circ$.
The same proof works if each shear is replaced by a family
of automorphisms over $\A^r$ fixing $Y$ and agreeing with it
modulo $\tau^2$. The value and the derivative at zero remain
the same, and the later factors still act by isomorphisms.
\end{proof}

Here is how we apply \eqref{eq:incidence-dimension} to jets.
Let $T$ be a scheme of finite type over $\Bbbk$ and let
$p_1,\ldots,p_t\colon T\to\A^n$ be morphisms such that the
points $P_i=p_i(\tau)$ are pairwise distinct for every geometric
point $\tau$ of $T$. For the family $z_\lambda$ of
Lemma~\ref{lem:inf-jets} with $M\ge t$ and $q\ge1$, take
$E_\tau$ to be the joint jet evaluation
\eqref{eq:joint-jet-evaluation} at $P_1,\ldots,P_t$.
Its differential is surjective, so equations on the jets
of codimension $c$ give the bounds in \eqref{eq:incidence-dimension}.

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr1-1}
\noindent\emph{Preserving finiteness.}

\begin{lemma}\label{lem:monic}
Let $R\subset A$ be commutative rings and $U,v\in A$. Suppose $A$ is
finite over $R[U]$. For every monic polynomial $P\in R[T]$ of
sufficiently large degree, $A$ is finite over $R[v+P(U)]$.
\end{lemma}

\begin{proof}
Choose a monic equation
\[
 v^N+\sum_{0\le i<N}b_i(U)v^i=0,\qquad b_i\in R[T].
\]
Put $v'=v+P(U)$ and $e=\deg P$.
The polynomial
\[
 Q(T)=(v'-P(T))^N+
       \sum_{0\le i<N}b_i(T)(v'-P(T))^i
       \in R[v'][T]
\]
satisfies $Q(U)=0$.
If $e>\max_{0\le i<N}\deg b_i$ and $e>0$, then
\[
 \deg_T\bigl(b_i(T)(v'-P(T))^i\bigr)
 \le\deg b_i+ie<Ne.
\]
Hence $(-1)^NQ(T)$ is monic of degree $Ne$.
Thus $U$ is integral over $R[v']$.
Since $A$ is finite over $R[U,v']$ and
$R[U,v']$ is finite over $R[v']$, the assertion follows.
\end{proof}

For Lemmas~\ref{lem:pr1-2} and~\ref{lem:pr1-3} fix an infinite
field $\Bbbk$, integers $b\ge0$, $h\ge1$ and put
$X=\A^b_{\Bbbk}\times\A^h_{\Bbbk}$. Let $H_1,\ldots,H_\ell,a\in \Bbbk[X]$.
Fix integers $1\le d\le\ell$ and $s\ge1$. For $1\le\nu\le s$
choose an integer $d\le j_\nu\le\ell$ and a tuple $L^{(\nu)}$
of functions on $X$, possibly empty.
We assume that $\Bbbk[X]$ is finite over each of the subalgebras
\begin{equation}\label{eq:pr1-1}
 \operatorname{im}\bigl((b_1,\ldots,b_b,H_1,\ldots,H_{j_\nu},L^{(\nu)})^*\bigr),
 \qquad 1\le\nu\le s.
\end{equation}
All substitutions leave the $b_i$ and the tuples $L^{(\nu)}$ fixed.

\begin{lemma}\label{lem:pr1-2}
Suppose that $\Bbbk[X]$ is finite over the rings \eqref{eq:pr1-1}.
Fix $1\le i\le d$ and put
\[
 A_0=\operatorname{im}\bigl((b_1,\ldots,b_b,(H_j)_{1\le j\le d,\ j\ne i})^*\bigr).
\]
Let $K$ be a tuple of functions on $X$, possibly empty, and let
\[
 G\in \operatorname{im}\bigl((b_1,\ldots,b_b,(H_j)_{1\le j\le\ell,\ j\ne i},K)^*\bigr)[T].
\]
For monic polynomials $P,Q\in A_0[T]$ put
\begin{equation}\label{eq:pr1-2}
 a'=a+P(H_i),\qquad H_i'=H_i+G(a')+Q(a').
\end{equation}
For every $P$ of sufficiently large degree and, with $P$ fixed,
every $Q$ of sufficiently large degree, $\Bbbk[X]$ is finite over
each ring in \eqref{eq:pr1-1} with $H_i'$ in place of $H_i$.
This also holds for polynomials $P,Q$ with unit leading coefficients.
\end{lemma}

\begin{proof}
For $1\le\nu\le s$ put
\[
 R_\nu=\operatorname{im}\bigl((b_1,\ldots,b_b,(H_j)_{1\le j\le j_\nu,\ j\ne i},
                   L^{(\nu)})^*\bigr).
\]
We have $A_0\subset R_\nu$, and $\Bbbk[X]$ is finite over
$R_\nu[H_i]$ by \eqref{eq:pr1-1}.
Applying Lemma~\ref{lem:monic} to $H_i$ and $a$ gives
finiteness of $\Bbbk[X]$ over $R_\nu[a']$ for $\deg P$
sufficiently large.
Fix $P$ and apply Lemma~\ref{lem:monic} to $a'$ and
$H_i+G(a')$. For $\deg Q$ sufficiently large, $\Bbbk[X]$
is finite over $R_\nu[H_i']$.
Since $s$ is finite, both degree bounds can be chosen
uniformly in $\nu$.
Dividing $a'$ and $H_i'$ in turn by the leading coefficients
of $P$ and $Q$ gives the assertion for unit leading coefficients.
The proof also works over a coefficient ring in place of $\Bbbk$,
in particular over a Laurent polynomial ring over $\Bbbk$.
\end{proof}

\smallskip
\noindent\emph{Shears in linear coordinates.}
Let $K$ be a tuple of functions on $X$, possibly empty.
Let $c$ be the length of $(H_1,\ldots,H_\ell,a,K)$ and write
\[
 F=(F_1,\ldots,F_c)=(H_1,\ldots,H_\ell,a,K).
\]
Let $z=(z_1,\ldots,z_c)^{\top}$ be the column of coordinates
on $\A^c$. Define $f\colon X\to\A^b_{\Bbbk}\times\A^c_{\Bbbk}$ by
$f=(b_1,\ldots,b_b,F)$.
Thus $F_j=f^*z_j$.
For a matrix
\[
 M=\begin{pmatrix}A&0\\ \Gamma&I_{c-d}\end{pmatrix},
 \quad A\in\operatorname{GL}_d(\Bbbk),\quad
 \Gamma\in\operatorname{Mat}_{c-d,d}(\Bbbk),
\]
put $\widetilde z=M^{-1}z$ and $\widetilde F_j=f^*\widetilde z_j$.
For every $1\le\nu\le s$ we have
\[
\begin{aligned}
 &\operatorname{im}\bigl((b_1,\ldots,b_b,\widetilde F_1,\ldots,
        \widetilde F_{j_\nu},L^{(\nu)})^*\bigr)\\
 &\qquad=\operatorname{im}\bigl((b_1,\ldots,b_b,F_1,\ldots,F_{j_\nu},L^{(\nu)})^*\bigr).
\end{aligned}
\]
Indeed, $\widetilde F_1,\ldots,\widetilde F_d$ are obtained
from $F_1,\ldots,F_d$ by applying $A^{-1}$, and for $j>d$
the difference $\widetilde F_j-F_j$ is in the span of
$F_1,\ldots,F_d$.

Let $v\in \Bbbk^c$ satisfy $(v_1,\ldots,v_d)\ne0$.
Choose the first columns of $A$ and $\Gamma$ so that $M$ has
first column $v$.
For $p\in \Bbbk[b_1,\ldots,b_b,\widetilde z_2,\ldots,\widetilde z_c]$,
the shear $\widetilde z_1\mapsto\widetilde z_1+p$
takes the form $z\mapsto z+pv$ in the coordinates $z$.
To retain the finiteness conditions we shall modify this shear
using Lemma~\ref{lem:pr1-2} with $i=1$ and the tuple
$(\widetilde F_1,\ldots,\widetilde F_c)$ in place of
$(H_1,\ldots,H_\ell,a,K)$.

Let $Y\subset\A^b_{\Bbbk}\times\A^c_{\Bbbk}$ be a closed subscheme with ideal $I(Y)$.
The modification must agree with the shear on the subscheme
defined by $I(Y)^2$.
Write $p=G(\widetilde z_{\ell+1})$, where the coefficients of
$G$ are polynomials in the coordinates other than $\widetilde z_1$
and $\widetilde z_{\ell+1}$. Suppose
$(b_1,\ldots,b_b,\widetilde z_2,\ldots,\widetilde z_d)|_Y$
is finite. Take monic equations $P_0(\widetilde z_1)$ and
$Q_0(\widetilde z_{\ell+1})$
on $Y$ over the algebra generated by these retained coordinates.
Lift their coefficients to polynomials in these coordinates.
For $e,e'\ge2$ put $P=P_0^e$ and $Q=Q_0^{e'}$. Fixing the
other coordinates, make the two changes in the indicated order.
\[
 \begin{aligned}
 \widetilde z_{\ell+1}'&=\widetilde z_{\ell+1}+P(\widetilde z_1),\\
 \widetilde z_1'&=\widetilde z_1+G(\widetilde z_{\ell+1}')
                                  +Q(\widetilde z_{\ell+1}').
 \end{aligned}
\]
Their pullbacks under $f$ are the substitutions
\eqref{eq:pr1-2}. Since $P(\widetilde z_1),Q(\widetilde z_{\ell+1})\in I(Y)^2$,
we have $\widetilde z_{\ell+1}'\equiv\widetilde z_{\ell+1}$ and
$\widetilde z_1'\equiv\widetilde z_1+G(\widetilde z_{\ell+1})$
modulo $I(Y)^2$. By Lemma~\ref{lem:pr1-2}, first choosing $e$
and then $e'$ sufficiently large keeps $\Bbbk[X]$ finite over the
subalgebras \eqref{eq:pr1-1} in the new components.

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:constrained-jets}
\noindent\emph{Jet evaluation with several finite projections.}

\begin{lemma}\label{lem:pr1-3}
Let $\Bbbk$ be an infinite field, let
$b\ge0$ and $h\ge1$ be integers and put $X=\A^b_{\Bbbk}\times\A^h_{\Bbbk}$.
Let $\operatorname{pr}_1\colon X\to\A^b_{\Bbbk}$ be the first
projection and let $f=(\operatorname{pr}_1,F)\colon X\to\A^b_{\Bbbk}\times\A^c_{\Bbbk}$
be a morphism with $c>h$ and
$F=(H_1,\ldots,H_\ell,a,K)$, where $K$ is a tuple of
$c-\ell-1$ functions on $X$. Assume that $\Bbbk[X]$ is finite over
the subalgebras \eqref{eq:pr1-1}. Fix integers $M,q\ge1$.

If $f$ is an embedding, there is a family of compositions of
shears $\Phi_\lambda$ over $\A^b_{\Bbbk}$ parametrized by a nonempty open
subset $\Omega$ of an affine space over $\Bbbk$. Write
\[
 \Phi_\lambda\circ f=(\operatorname{pr}_1,F_\lambda),
 \qquad F_\lambda=(H_{\lambda,1},\ldots,H_{\lambda,\ell},
                     a_\lambda,K_\lambda).
\]
For each algebraically closed extension $\Bbbk'$ of $\Bbbk$ and every
tuple of $1\le t\le M$ distinct points $P_i\in X(\Bbbk')$, the morphism
\[
   \Omega_{\Bbbk'}\longrightarrow\prod_{i=1}^t(J^q_{P_i})^c,
   \qquad \lambda\longmapsto
     (F_\lambda\bmod\mathfrak m_{P_i}^{q+1})_{i=1}^t
\]
has surjective differential everywhere. For every
$\lambda\in\Omega(\Bbbk')$ the ring $\Bbbk'[X_{\Bbbk'}]$ is finite over
each subalgebra \eqref{eq:pr1-1} over $\Bbbk'$ with $H_{\lambda,j}$
in place of $H_j$ and the same tuples $L^{(\nu)}$.

More generally, let $V\subset X$ be a closed subscheme and
let $Y$ be the scheme-theoretic image of $f|_V$. Suppose that
$|f^{-1}(Y)|=|V|$.
In place of the assumption that $f$ is an embedding, require
the following for every algebraically closed extension $\Bbbk'/\Bbbk$.
\begin{enumerate}
\item For $1\le t\le M$ distinct $P_i\in(X\setminus V)(\Bbbk')$,
the restriction of $f_{\Bbbk'}$ to $\coprod_i\operatorname{Spec}J^q_{P_i}$
is an embedding.
\item For every finite set $E$ of $\Bbbk'$-points of
$(\A^b_{\Bbbk}\times\A^c_{\Bbbk})\setminus Y$, projection over $\A^b_{\Bbbk'}$ along a
general $v\in(\Bbbk')^c$ is finite on $Y_{\Bbbk'}$ and maps $E$ outside
the image of $Y_{\Bbbk'}$.
\item For general $v\in(\Bbbk')^c$ the vector
$v^{(d)}=(v_1,\ldots,v_d)$ is nonzero. If
$p\colon\A^d_{\Bbbk'}\to\A^{d-1}_{\Bbbk'}$ is linear with kernel
$\Bbbk'v^{(d)}$, the morphism
\[
 Y_{\Bbbk'}\longrightarrow \A^b_{\Bbbk'}\times\A^{d-1}_{\Bbbk'},\qquad
 (b',z)\longmapsto (b',p(z_1,\ldots,z_d))
\]
is finite.
\end{enumerate}
Then both conclusions hold with the points $P_i$ restricted to
$X\setminus V$. Moreover each $\Phi_\lambda$ restricts to the
identity on the first infinitesimal neighborhood of $Y$.
\end{lemma}

\begin{proof}
Take $V=Y=\varnothing$ in the first case. Use the construction
in the proof of Lemma~\ref{lem:inf-jets} for
$(\operatorname{pr}_1,F)$ on $X\setminus V$, requiring the
shears to fix the first infinitesimal neighborhood of $Y$.
At each geometric point of $X\setminus V$, the kernel of
$d\operatorname{pr}_1$ has dimension $h<c$. Choose the vectors $v$
to satisfy both projection conditions. It remains to preserve
finiteness over \eqref{eq:pr1-1} without changing the differential
at the zero parameter.

Consider a shear \eqref{eq:inf-jets-shear} in one of the copies.
Use the coordinates $\widetilde z_j$ adapted to $v$ as in the construction following Lemma~\ref{lem:pr1-2}. Let $I(Y)$ be the ideal of $Y$ in $\A^b_{\Bbbk}\times\A^c_{\Bbbk}$.
Write the function $p\circ\pi_v$ of \eqref{eq:inf-jets-shear}
as a polynomial $G(\widetilde z_{\ell+1})$ in $\widetilde z_{\ell+1}$.
Since it is independent of $\widetilde z_1$, the coefficients
involve only the remaining coordinates. The shear adds
$\tau G(\widetilde z_{\ell+1})$ to $\widetilde z_1$, and
$G(\widetilde z_{\ell+1})\in I(Y)^2$.
Since the projection of the first $d$ coordinates along
$v^{(d)}$ is finite on $Y$ over $\A^b_{\Bbbk}$, we have monic equations
$P(\widetilde z_1),Q(\widetilde z_{\ell+1})\in I(Y)$ of positive degree over
$\Bbbk[b_1,\ldots,b_b,\widetilde z_2,\ldots,\widetilde z_d]$.
Replace the shear by
\[
 \begin{aligned}
 \widetilde z_{\ell+1}'&=\widetilde z_{\ell+1}+\tau^2P(\widetilde z_1)^e,\\
 \widetilde z_1'&=\widetilde z_1+\tau G(\widetilde z_{\ell+1}')
                  +\tau^2Q(\widetilde z_{\ell+1}')^{e'}.
 \end{aligned}
 \qquad e,e'\ge2.
\]
This composition fixes the first infinitesimal neighborhood of
$Y$ and agrees with the original shear modulo $\tau^2$.

For finiteness work over the Laurent polynomial ring in all
the parameters, so that each $\tau^2$ is a unit. As observed
in its proof, Lemma~\ref{lem:pr1-2} holds over this ring.
Apply it successively in the order of composition,
choosing first $e$ and then $e'$ sufficiently large at each step.
After specializing the parameters to nonzero values, the
coordinate ring of $X$ over the field of specialization remains
finite over each subalgebra in \eqref{eq:pr1-1} with the new
components. Each modified shear is defined for all values of
its parameter $\tau$ and agrees with the original shear modulo
$\tau^2$. Thus the dimension estimate
for $I_t$ in the proof of Lemma~\ref{lem:inf-jets} still gives
a nonempty open subset on which all the jet evaluations have
surjective differential. Let $\Omega$ be its intersection
with the open set on which every shear parameter $\tau$ is
nonzero. This intersection is nonempty since the affine
parameter space is irreducible. For $\lambda\in\Omega$ take
$\Phi_\lambda$ to be the composition of the modified shears
at $\lambda$.
\end{proof}

\subsection{Subschemes of length two or three in the fibers of the first projection}\label{subsec:first-projection}

We also use the following bound in the proof of
part~(\ref{lem:further-projection:4}) of
Lemma~\ref{lem:further-projection} to estimate the locus
of fibers of length at least three.

\begin{lemma}\label{lem:triple-count}
Let $\Bbbk$ be a field and let $b\ge0$ and $h\ge1$ be integers.
Put $X=\A^b_{\Bbbk}\times\A^h_{\Bbbk}$. Then
$\dim\operatorname{Hilb}^3(X/\A^b_{\Bbbk})\le b+3h$.
For any algebraically closed extension $K/\Bbbk$ and
$\zeta\in\operatorname{Hilb}^3(X/\A^b_{\Bbbk})(K)$, restriction induces a
surjection
\[
 \prod_{P\in\operatorname{Supp}\zeta}J_P^2
       \longrightarrow H^0(\zeta,\OO_\zeta)/K
\]
onto a vector space of dimension two.
\end{lemma}

\begin{proof}
The relative Hilbert scheme is $\A^b_{\Bbbk}\times\operatorname{Hilb}^3(\A^h)$.
For $h=1$ the monic cubics identify the second factor with $\A^3$.
For $h\ge2$ let $G$ be the scheme of affine two-planes in $\A^h$.
An affine plane of direction $V$ is a coset of the
two-dimensional subspace $V$. Thus the fiber of $G$ over
$V\in\operatorname{Gr}(2,h)$ is the quotient by $V$.
It follows that $G$ is the total space of the universal quotient
bundle of rank $h-2$, so $\dim G=3(h-2)$. Consider
\[
 \{(L,\zeta)\in G\times\operatorname{Hilb}^3(\A^h)
                     \mid \zeta\subset L\}.
\]
This is the relative Hilbert scheme of the universal plane over $G$.
Each geometric fiber is isomorphic to
$\operatorname{Hilb}^3(\A^2)$ over the geometric residue field.
It is a nonempty open subscheme of $\operatorname{Hilb}^3(\PP^2)$,
which is smooth of dimension six by
\cite[Theorem~2.4]{Fogarty}.
The second projection is surjective. Indeed the restrictions of
affine linear functions to any geometric $\zeta$ span a space
of dimension at most three. Hence one can choose affine
coordinates of which at least $h-2$ vanish on $\zeta$. Thus
$\dim\operatorname{Hilb}^3(\A^h)\le 3(h-2)+6=3h$.

Every local ring of $\zeta$ has length at most three, so the
cube of its maximal ideal is zero. This proves surjectivity,
and $\dim_K H^0(\zeta,\OO_\zeta)=3$.
\end{proof}

\begin{lemma}\label{lem:pr2-1}
Let $\Bbbk$ be an infinite field and let $b\ge0$, $h\ge1$
and $N\ge1$ be integers satisfying $2N>b+3h$.
Put $X=\A^b_{\Bbbk}\times\A^h_{\Bbbk}$ and
$r=b+2h-N$.
Let $F_1,\ldots,F_{N+1}\in \Bbbk[X]$ be functions such that
\[
 i=(b_1,\ldots,b_b,F_1,\ldots,F_{N+1})\colon
 X\hookrightarrow\A^b_{\Bbbk}\times\A^{N+1}_{\Bbbk}
\]
is an embedding and the morphism
$(b_1,\ldots,b_b,F_1,\ldots,F_N)$ is finite.
There is a composition $\Phi$ of shears of $\A^b_{\Bbbk}\times\A^{N+1}_{\Bbbk}$
over $\A^b_{\Bbbk}$ such that
\[
 \Phi\circ i=(f,w),\qquad f=(b_1,\ldots,b_b,F'_1,\ldots,F'_N),
\]
where $f$ is finite. Put $C=\mathcal H_2(f)$ and let
$\pi\colon D\to C$ be its universal family. We can choose $\Phi$
so that the following hold.
\begin{enumerate}
\item\label{lem:pr2-1:1} All geometric fibers of $f$ have
length at most two. If $C\ne\varnothing$, both $C$ and $D$
are smooth over $\Bbbk$ and equidimensional of dimension $r$.
\item\label{lem:pr2-1:2} The discriminant ideal on $C$ is
locally generated by the determinant of the trace pairing
$(a,b)\mapsto\operatorname{Tr}(ab)$ in a local basis of
$\pi_*\OO_D$.
The closed subscheme of $C$ defined by this ideal has
dimension at most $r-1$. Its points are precisely those
over which the geometric fibers of $\pi$ are nonreduced.
\item\label{lem:pr2-1:3} Let $p\colon C\to\A^b_{\Bbbk}$ be the composite
$C\to\A^b_{\Bbbk}\times\A^N_{\Bbbk}\to\A^b_{\Bbbk}$. Then
\[
 \dim\operatorname{Conf}_2(p)\le2r-b,\qquad
 \dim\mathcal R_p\le2r-b-1.
\]
\end{enumerate}
Here $\dim\varnothing=-\infty$.

Suppose in addition that we are given integers
$1\le d\le\ell\le N$ and $s\ge1$, distinct indices
$i_1,\ldots,i_\ell\in\{1,\ldots,N\}$, and, for
$1\le\nu\le s$, integers $d\le j_\nu\le\ell$ and
finite tuples $L^{(\nu)}$ of functions on $X$.
These functions are held fixed when the components of $i$ change.
If $\Bbbk[X]$ is finite over each ring
\begin{equation}\label{eq:pr2-1-finite-rings}
 \operatorname{im}\bigl((b_1,\ldots,b_b,F_{i_1},\ldots,F_{i_{j_\nu}},L^{(\nu)})^*\bigr),
 \qquad 1\le\nu\le s,
\end{equation}
then, in addition to
(\ref{lem:pr2-1:1})--(\ref{lem:pr2-1:3}), we can arrange
that $\Bbbk[X]$ is finite over each ring
\[
 \operatorname{im}\bigl((b_1,\ldots,b_b,F'_{i_1},\ldots,F'_{i_{j_\nu}},L^{(\nu)})^*\bigr),
 \qquad 1\le\nu\le s.
\]
\end{lemma}

\begin{proof}
If a collection of rings \eqref{eq:pr2-1-finite-rings}
is given, renumber $F_1,\ldots,F_N$ so that $i_j=j$ for
$1\le j\le\ell$.
In this case add the ring with $j_{s+1}=N$ and the empty
tuple for $L^{(s+1)}$, and replace $s$ by $s+1$.
If only the finiteness of
$(b_1,\ldots,b_b,F_1,\ldots,F_N)$ is assumed,
put $d=N$, $s=1$, $j_1=N$ and take $L^{(1)}$ to be empty.
Set $\ell=N$, $H_j=F_j$ for $1\le j\le N$ and
$a=F_{N+1}$, and take $K$ to be the empty tuple.
Then the finiteness conditions \eqref{eq:pr1-1} hold.
Since $2N>b+3h$ we have $N+1>h$. Apply
Lemma~\ref{lem:pr1-3} to $i$ with $M\ge4$ and $q=3$ to obtain
a family $(\Phi_\lambda)_{\lambda\in\Omega}$. Write
\[
 \Phi_\lambda\circ i=(f_\lambda,w_\lambda),\qquad
 f_\lambda=(b_1,\ldots,b_b,F_{\lambda,1},\ldots,F_{\lambda,N}).
\]
Each $f_\lambda$ is finite.

\smallskip
\noindent\emph{The linear system on the Hilbert scheme.}
Put $\mathcal H_j=\operatorname{Hilb}^j(X/\A^b_{\Bbbk})$ and
$m_0=b+2h=N+r$. Let $\pi_2\colon\mathcal U_2\to\mathcal H_2$
be the universal family and $\mathcal L=(\pi_2)_*\OO_{\mathcal U_2}/
\OO_{\mathcal H_2}$. The sections $\delta u$ of $\mathcal L$ for
polynomials $u\in \Bbbk[X]$ of total degree at most three separate
geometric points
and span first jets. To see this, work over an algebraically closed
extension and take affine coordinates $v,x_2,\ldots,x_h$ on
$\A^h$. Work on the open chart where $1,v$ form a basis
of $(\pi_2)_*\OO_{\mathcal U_2}$. Define $\alpha,\beta,\gamma_j,\nu_j$
on this chart by expanding $v^2$ and the $x_j$ in this basis.
The equations of the universal family are
\begin{equation}\label{eq:first-projection-chart}
 v^2=\alpha v+\beta,\qquad
 x_j=\gamma_j+\nu_jv\quad(2\le j\le h).
\end{equation}
The coefficients together with $b_1,\ldots,b_b$ are affine
coordinates on this chart. Writing $\delta u=c_u\delta v$ gives
\[
 \begin{aligned}
 c_v&=1,& c_{v^2}&=\alpha,& c_{v^3}&=\alpha^2+\beta,\\
 c_{b_iv}&=b_i,& c_{x_j}&=\nu_j,& c_{vx_j}&=\gamma_j+\alpha\nu_j .
 \end{aligned}
\]
These functions include $1$ and generate the coordinate ring of
the chart. Their first jets thus span the space of first jets
at every point of the chart.
The cubic term recovers $\beta$, which the coefficients of
quadratics alone would miss on a line. Any two distinct geometric
points lie in a common such chart, since a general $v$ is
nonconstant on both subschemes. Some $c_u$ then takes distinct
values at the two points.

Fix an algebraically closed extension $\Bbbk'/\Bbbk$ and
$\xi\in\mathcal H_2(\Bbbk')$. The first jet of $\delta u$ at $\xi$
depends only on the third jets of $u$ at the support of $\xi$.
Indeed, put
\[
 I=\bigcap_{P\in\operatorname{Supp}(\xi)}
        \mathfrak m_P\subset\Bbbk'[X_{\Bbbk'}].
\]
Since $I^2\OO_\xi=0$,
on the universal family over the first neighborhood of $\xi$
the image of $I^2$ lies in the extension of the square-zero
maximal ideal of the base. Thus $I^4$ vanishes there.
For $\lambda\in\Omega(\Bbbk')$ put
\[
 s_\lambda=(\delta F_{\lambda,1},\ldots,\delta F_{\lambda,N})
               \in H^0(\mathcal H_2,\mathcal L^{\oplus N})
\]
after extension to $\Bbbk'$. For $\eta\in\mathcal H_2(\Bbbk')$
distinct from $\xi$ consider the maps
\[
 \lambda\longmapsto s_\lambda\bmod\mathfrak m_\xi^2,\qquad
 \lambda\longmapsto (s_\lambda(\xi),s_\lambda(\eta)).
\]
The union of the supports has at most four points. Each map
factors through the third jets of the $F_{\lambda,a}$ at these
points, followed by a surjective linear map. Indeed, the sections
from cubics span the first jets at $\xi$ and the pairs of values
at $\xi$ and $\eta$, even when the supports overlap.
Thus both maps have surjective differential everywhere by
Lemma~\ref{lem:pr1-3}.

\smallskip
\noindent\emph{The incidence schemes.}
Let $\mathfrak C\subset\Omega\times\mathcal H_2$ be the zero
scheme of the section $(\lambda,\xi)\mapsto s_\lambda(\xi)$
and put $\mathfrak D=\mathfrak C\times_{\mathcal H_2}\mathcal U_2$.
Their fibers over $\lambda$ are $C_\lambda=\mathcal H_2(f_\lambda)$
and its universal family $D_\lambda\to C_\lambda$, obtained
by restricting $\pi_2$ to $C_\lambda$. Both $\mathcal H_2$ and
$\mathcal U_2$ are smooth of dimension $m_0$ by
\eqref{eq:first-projection-chart}. The discriminant subscheme
$R\subset\mathcal H_2$ has equation $\alpha^2+4\beta=0$ on this
chart. Hence $\dim R=\dim\pi_2^{-1}R=m_0-1$, also in characteristic
two. Let $\pi_3\colon\mathcal U_3\to\mathcal H_3$ be the
universal family of length three. On $\Omega\times\mathcal H_3$
let $\mathfrak T$ be the common zero scheme of the $N$ sections
\[
  (\lambda,\zeta)\longmapsto [F_{\lambda,a}|_\zeta],
  \qquad 1\le a\le N,
\]
of the pullback of $(\pi_3)_*\OO_{\mathcal U_3}/\OO_{\mathcal H_3}$.
Its fiber over $\lambda$ is $\mathcal H_3(f_\lambda)$.

In taking differentials keep $\lambda$ fixed. At a zero
$\xi$ of $s_\lambda$, differentiating its entries in a local
basis gives a map $d_\xi s_\lambda$ from $T_\xi\mathcal H_2$
to the fiber of $\mathcal L^{\oplus N}$ at $\xi$, independent
of the basis. Use the same convention for $\pi_2^*s_\lambda$.
For $r\ge0$ define $\mathfrak J_C\subset\mathfrak C$ by
the $N\times N$ minors of $d_\xi s_\lambda$ and, for $r\ge1$,
define $\mathfrak J_D\subset\mathfrak D$ by the $N\times N$
minors of $d_y(\pi_2^*s_\lambda)$ at $y\in\mathcal U_2$.
Put $T=\PP(T_{\mathcal H_2/\A^b_{\Bbbk}})$. Write $(\xi,L)$ for a point
of $T$, where $L$ is a line tangent at $\xi$ to the fiber of
$\mathcal H_2\to\A^b_{\Bbbk}$. Let
$\mathfrak V\subset\Omega\times T$ be the scheme of
$(\lambda,\xi,L)$ such that $s_\lambda(\xi)=0$ and
$d_\xi s_\lambda|_L=0$.

For each incidence in the table, $S$ denotes the scheme in the
second column. If the third and fourth entries are $d$ and
$c$, respectively, then $\dim S\le d$ and the fiber over
each geometric point of $S$ has codimension at least $c$
in $\Omega$.
\[
\begin{array}{@{}llcc@{}}
 \toprule
 \text{Subscheme of }\Omega\times S & S & \dim S & \text{Codim.}\\
 \midrule
 \mathfrak C & \mathcal H_2 & m_0 & N\\
 \mathfrak C\times_{\mathcal H_2}R & R & m_0-1 & N\\
 \mathfrak T & \mathcal H_3 & b+3h & 2N\\
 \mathfrak J_C & \mathcal H_2 & m_0 & m_0+1\\
 \mathfrak J_D\times_{\mathcal U_2}\pi_2^{-1}R & \pi_2^{-1}R & m_0-1 & m_0\\
 (\mathfrak C\times_{\Omega\times\A^b_{\Bbbk}}\mathfrak C)\setminus\Delta
     &(\mathcal H_2\times_{\A^b_{\Bbbk}}\mathcal H_2)\setminus\Delta & b+4h & 2N\\
 \mathfrak V & T & b+4h-1 & 2N\\
 \bottomrule
\end{array}
\]
Here each $\Delta$ is the diagonal in the corresponding product.
We use the fourth row for $r\ge0$ and the fifth for $r\ge1$.
For the first two rows, evaluation of $s_\lambda$ at $\xi$ has
surjective differential. For the third, Lemma~\ref{lem:triple-count}
gives a linear condition of codimension two per component
on second jets at the support of $\zeta$, which has at most
three points. By Lemma~\ref{lem:pr1-3}, evaluation of third
jets at these points has surjective differential. Truncating
to second jets preserves surjectivity, so the codimension in
the parameter space is $2N$ for every nonempty fiber over
$\zeta$. Since $2N>b+3h$,
\eqref{eq:incidence-dimension} gives $\mathfrak T_\lambda=\varnothing$
for general $\lambda$. Every finite geometric fiber of length at
least three contains a subscheme of length three. Thus the fibers
of $f_\lambda$ have length at most two. The first two rows give
$\dim C_\lambda\le r$ and $\dim(C_\lambda\cap R)\le r-1$,
respectively.

For the fourth row the $N$ values vanish and the matrix of
differentials on an $m_0$-dimensional space has rank less than $N$.
The latter determinantal condition has codimension $m_0-N+1$.
For the fifth row, at $y\in\pi_2^{-1}R$ one has $2v=\alpha$
and $d\beta=-v\,d\alpha$ by \eqref{eq:first-projection-chart}.
Thus $d_y\pi_2$ has rank $m_0-1$. Restriction of covectors to its
image is surjective, so the extra codimension is $m_0-N$.
By \eqref{eq:incidence-dimension} both rank defects are absent
for general $\lambda$ in their respective ranges.
For $r=0$ we already have $C_\lambda\cap R=\varnothing$.
Since $\pi_2$ is \'etale off $R$, the Jacobian criterion now
shows that $C_\lambda$ and $D_\lambda$, when nonempty, are
smooth and equidimensional of dimension $r$.

Finally each pair $\xi\ne\eta$ over a point of $\A^b_{\Bbbk}$ gives two
value conditions per section. For $(\xi,L)\in T$ the conditions
on the value and the derivative along $L$ also have rank two.
Writing $p_\lambda\colon C_\lambda\to\A^b_{\Bbbk}$ for the projection,
we have $\mathfrak V_\lambda=\mathcal R_{p_\lambda}$.
Thus $\dim\operatorname{Conf}_2(p_\lambda)\le2r-b$ and
$\dim\mathcal R_{p_\lambda}\le2r-b-1$ for general $\lambda$.
Since $\Bbbk$ is infinite, the intersection of these finitely
many nonempty opens of $\Omega$ contains a $\Bbbk$-point.
\end{proof}

\subsection{Interpolation when the projection embeds the universal family}
\label{subsec:interpolate-first}

\begin{lemma}\label{lem:pr2-2}
Let $\Bbbk$ be an infinite field and let $b\ge0$, $h\ge1$
and $N\ge1$ be integers.
Put $X=\A^b_{\Bbbk}\times\A^h_{\Bbbk}$ and $r=b+2h-N$.
Assume that $b+h\ge2r+2$ and $h\ge r+2$.
Let $F_1,\ldots,F_{N+1}\in \Bbbk[X]$ be such that
\[
 i=(b_1,\ldots,b_b,F_1,\ldots,F_{N+1})\colon
 X\hookrightarrow\A^b_{\Bbbk}\times\A^{N+1}_{\Bbbk}
\]
is an embedding.
There exist linear coordinates $x'_1,\ldots,x'_h$
on $\A^h$, a polynomial $P$ in $b+h-1$ variables and an
automorphism $\Phi$ of $\A^b_{\Bbbk}\times\A^{N+1}_{\Bbbk}$ over $\A^b_{\Bbbk}$, obtained
as a composition of linear automorphisms and shears, such that for
some $G_1,\ldots,G_N\in \Bbbk[X]$ we have
\[
 \Phi\circ i=(b_1,\ldots,b_b,G_1,\ldots,G_N,u),
\]
where
\[
 u=x'_h+P(b_1,\ldots,b_b,x'_1,\ldots,x'_{h-1}).
\]
\end{lemma}

\begin{proof}
Since $N=b+2h-r\ge b+h$, Lemma~\ref{lem:mixed-projection}
applied to the embedding $i$ twice with $e_1=N$ and $e_2=0$
shows that a general linear projection over $\A^b_{\Bbbk}$ omitting one
component is finite on $i(X)$. Choose such a projection and
complete its $N$ independent linear forms on $\A^{N+1}$ to
a system of linear coordinates. Write the embedding in these
coordinates, putting the added form last. We have
$2N-b-3h=b+h-2r\ge2$, so Lemma~\ref{lem:pr2-1} gives an
embedding $(f,w)$ with $f$ finite and all geometric fibers
of length at most two. Let $\pi\colon D\to C=\mathcal H_2(f)$
be the universal family. By Lemma~\ref{lem:pr1-1}, $D$ is
closed in $X$.

Suppose first that $C\ne\varnothing$. Then $\dim D=\dim C=r$,
and $\dim\ker d_P\pi\le1$ at every geometric point $P$ of $D$
since the fibers of $\pi$ have length two.
By \eqref{eq:cover-dimension} applied to $D\to C\to\A^b_{\Bbbk}$ and
Lemma~\ref{lem:pr2-1}(\ref{lem:pr2-1:3}), we have
\[
  \dim\operatorname{Hilb}^2(D/\A^b_{\Bbbk})
  \le\max\{r,2r-b\}\le h-2.
\]
If $C=\varnothing$, then $D=\varnothing$. In either case
$\dim D\le h-1$ and
$\dim\operatorname{Hilb}^2(D/\A^b_{\Bbbk})<h-1$. By
Corollary~\ref{cor:mixed-embedding}(\ref{cor:mixed-embedding:2}),
for a general linear map $p\colon\A^h_{\Bbbk}\to\A^{h-1}_{\Bbbk}$
the restriction of $\operatorname{id}_{\A^b_{\Bbbk}}\times p$
to $D$ is an embedding.

Choose linear coordinates $x'_1,\ldots,x'_h$ realizing this
projection by omission of $x'_h$. Extend $(w-x'_h)|_D$ to a
polynomial $P$ on $\A^b_{\Bbbk}\times\A^{h-1}_{\Bbbk}$ and put
\[
              u=x'_h+P(b_1,\ldots,b_b,x'_1,\ldots,x'_{h-1}).
\]
Since $u-w$ vanishes on $D$, Lemma~\ref{lem:pr1-1} gives
$u-w\in f^*\Bbbk[\A^b_{\Bbbk}\times\A^N_{\Bbbk}]$. A shear over $f$ therefore replaces $w$ by $u$.
Take $\Phi$ to be the composite of the initial linear change,
the shears of Lemma~\ref{lem:pr2-1} and this last shear, in
that order. The components of $f$ after $b_1,\ldots,b_b$
are $G_1,\ldots,G_N$.
\end{proof}

\subsection{Recovery of a coordinate when \texorpdfstring{$m=(3n+3)/2$}{m=(3n+3)/2}}
\label{subsec:boundary-first}

For $n=2r+1$ and $m=3r+3$, the hypothesis $n\ge 2r+2$
in Lemma~\ref{lem:pr2-2} fails. When the universal family $D$
has dimension $r$, a general projection to $\A^{2r}$ can identify
finitely many pairs of points of $D$. To apply Lemma~\ref{lem:pr1-1}
we have the freedom to add a function pulled back from
$C=\mathcal H_2(f)$ to a function on $D$. We shall use this freedom
to interpolate on the conductor subscheme of the projection of $D$.

\begin{lemma}\label{lem:boundary-first}
Let $\Bbbk$ be an infinite field and $r\ge1$. By linear changes of
coordinates and shears over $\Bbbk$ on $\A^{2r+1}_{\Bbbk}$ and $\A^{3r+3}_{\Bbbk}$,
every embedding $\A^{2r+1}_{\Bbbk}\hookrightarrow\A^{3r+3}_{\Bbbk}$ can be
brought to the form
\[
  (s,z)\longmapsto (s,F(s,z)),\qquad z=(z_1,\ldots,z_{2r}).
\]
In particular, $F$ defines an embedding
$\A^{2r}_{\Bbbk[s]}\hookrightarrow\A^{3r+2}_{\Bbbk[s]}$ over $\Bbbk[s]$.
\end{lemma}

\begin{proof}
Put $n=2r+1$ and $m=3r+3$.
By Lemma~\ref{lem:mixed-projection} a general linear projection
to $\A^{m-1}$ is finite on the image of the embedding.
Apply the construction in the proof of Lemma~\ref{lem:pr2-1}
with $b=0$, $h=n$ and $N=m-1$. We have
$2(m-1)-3n=1$. In Lemma~\ref{lem:pr1-3} take $M=6$ and $q=3$.
Then the differential of joint evaluation of third jets is surjective
at every parameter for any tuple of at most six distinct points.
Write $(f,w)$ for a general member of the family of embeddings.
Then $f$ is finite with geometric fibers of length at most two.
If $C=\mathcal H_2(f)$ is empty, Lemma~\ref{lem:pr1-1} gives
$f^*\Bbbk[\A^{m-1}]=\Bbbk[\A^n_{\Bbbk}]$, so a shear over $f$ can replace $w$ by any linear
coordinate of $\A^n_{\Bbbk}$.

Suppose $C\ne\varnothing$ and let $\pi\colon D\to C$ be its
universal family. By Lemmas~\ref{lem:pr1-1} and~\ref{lem:pr2-1},
$D$ is a closed subscheme of $\A^n_{\Bbbk}$, both $C$ and $D$ are smooth
of dimension $r$, and the locus in $D$ where $\pi$ is not
\'etale has dimension at most $r-1$.

\smallskip
\noindent\emph{Pairs identified by a projection of $D$.}
Choose a general surjective linear map $z\colon\A^n_{\Bbbk}\to\A^{2r}$.
Since $\dim D=r\le 2r$, Lemma~\ref{lem:mixed-projection}
gives finiteness of $z|_D$.
It is unramified since $\dim\PP(T_{D/\Bbbk})=2r-1$ and
the vanishing of $z$ on a given tangent line imposes $2r$
independent linear conditions. For distinct geometric points
$P,Q$ of $D$, the equality $z(P)=z(Q)$ also imposes $2r$
conditions. Since $\dim(D\times D)=2r$, there are at most
finitely many such pairs for general $z$. If $P$ belongs
to the non-\'etale locus of $\pi$, then the dimension of the
space of pairs is at most $2r-1$. Thus $\pi$ is \'etale at
both points of every
such pair. The two points of a reduced fiber of $\pi$ have
distinct images under $z$, since these fibers vary in dimension
$r<2r$.

We claim that $\pi$ is injective on the set of geometric points
of $D$ that occur in a pair identified by $z$.
Suppose both points $P,P'$ of a reduced fiber of $\pi$ occur
in such pairs, say $z(P)=z(Q)$ and $z(P')=z(Q')$.
Then $Q,Q'$ are distinct and lie outside $\{P,P'\}$.
If $\pi(Q)\ne\pi(Q')$, the three fibers of $\pi$ consist of
six distinct points. If $\pi(Q)=\pi(Q')$, we have four distinct
points in two fibers. For fixed surjective $z$, the two conditions
on the $z$-values impose $4r$ independent equations in either
configuration space. At any tuple satisfying these conditions,
the differential of evaluation of the $f$-values is surjective.
Each equality of two $f$-values within a fiber imposes $m-1$
conditions independently of the others. Thus \eqref{eq:incidence-dimension}
gives the respective bounds
\[
  6n-3(m-1)-4r=-r,\qquad 4n-2(m-1)-4r=-2r .
\]
Both are negative. The estimates hold for each surjective $z$,
so we can impose these conditions on the product of the parameter
space of embeddings and the space of projections. Since $\Bbbk$ is
infinite, the choices can be made over $\Bbbk$.

\smallskip
\noindent\emph{Interpolation on the conductor subscheme.}
Put
\[
 A_0=(z|_D)^*\Bbbk[\A^{2r}],\qquad
 I=\operatorname{Ann}_{A_0}(\Bbbk[D]/A_0).
\]
The conductor $I$ is an ideal of both $A_0$ and $\Bbbk[D]$.
The subscheme $E=\operatorname{Spec}(\Bbbk[D]/I)$ of $D$ is finite over
$\Bbbk$ and supported on the points occurring in pairs identified by $z$.
Indeed, a nonempty geometric fiber of $z|_D$ with one point is
reduced since $z|_D$ is unramified. At its image, $1$ generates
$\Bbbk[D]$ as an $A_0$-module locally by Nakayama's lemma.

The restriction $\pi|_E$ is finite and injective on geometric
points. Its nonempty geometric fibers are reduced, since each
is a closed subscheme of an \'etale fiber of $\pi$. Another
application of Nakayama's lemma shows that $E\to C$ is a closed
immersion. In particular every residue class modulo $I$ in $\Bbbk[D]$
lifts to a function on $C$. Since $I\subset A_0$, we obtain
\begin{equation}\label{eq:boundary-conductor}
 \Bbbk[D]=A_0+\pi^*\Bbbk[C].
\end{equation}

Complete $z$ to linear coordinates $(x,z)$ on $\A^n_{\Bbbk}$.
By \eqref{eq:boundary-conductor} there are $P\in \Bbbk[\A^{2r}]$ and
$c\in \Bbbk[C]$ with $(w-x)|_D=P(z)|_D+\pi^*c$.
Put $s=x+P(z)$. Now $w-s\in f^*\Bbbk[\A^{m-1}]$ by Lemma~\ref{lem:pr1-1}.
A shear over $f$ replaces $w$ by $s$, and we put $s$ first.
The change from $(x,z)$ to $(s,z)$ is itself a shear.
The other components generate $\Bbbk[s,z]$ as a $\Bbbk[s]$-algebra,
which gives the embedding over $\Bbbk[s]$.
\end{proof}

\section{Rectification for
\texorpdfstring{$3n/2+2\le m\le2n+1$}{3n/2+2 <= m <= 2n+1}}
\label{sec:pr2}\label{thm:infinite:1}

Let $\Bbbk$ be an infinite field, $n\ge2$ and
$3n/2+2\le m\le2n+1$. We prove Theorem~\ref{thm:infinite}
in this range by recovering the coordinates on $\A^n$ one
at a time. Put $r=2n-m+1$. Then $r\ge0$ and
\begin{equation}\label{eq:pr2-1}
         n\ge2r+2,\qquad m-n=n-r+1\ge r+3.
\end{equation}

\subsection{The induction and the case
\texorpdfstring{$m=2n+1$}{m = 2n+1}}\label{sec:infinite}

Suppose that $b$ coordinates on $\A^n$ have already been obtained,
where $0\le b<n$. Put $h=n-b$ and $N=m-b-1$.
Write $b_1,\ldots,b_b$ for the coordinates on $\A^b_{\Bbbk}$ and their
pullbacks, and $x_1,\ldots,x_h$ for the remaining coordinates
on $\A^n$.
Up to a permutation the embedding is
\[
 i=(b_1,\ldots,b_b,F_1,\ldots,F_{N+1})\colon
 \A^b_{\Bbbk}\times\A^h_{\Bbbk}\hookrightarrow\A^b_{\Bbbk}\times\A^{N+1}_{\Bbbk}.
\]
We may choose the $x_j$ up to a linear automorphism of
$\A^h_{\Bbbk}$. We seek a polynomial
$P\in \Bbbk[b_1,\ldots,b_b,x_1,\ldots,x_{h-1}]$ such that
\[
 u=x_h+P(b_1,\ldots,b_b,x_1,\ldots,x_{h-1})
\]
is a component of $\Phi\circ i$ for some composition $\Phi$ of
linear automorphisms and shears of
$\A^b_{\Bbbk}\times\A^{N+1}_{\Bbbk}$ over $\A^b_{\Bbbk}$.
The morphism $(b_1,\ldots,b_b,x_1,\ldots,x_h)\mapsto
(b_1,\ldots,b_b,x_1,\ldots,x_{h-1},u)$ is a shear over $\A^b_{\Bbbk}$.
We have $(b+1)+2(h-1)-(N-1)=b+2h-N=r$.

To replace $F_{N+1}$ by such a coordinate we study
$f=(b_1,\ldots,b_b,F_1,\ldots,F_N)$. The inequality
$2N-b-3h=n-2r\ge2$ allows us to apply Lemma~\ref{lem:pr2-1}
whenever $f$ is finite. We can then arrange by shears over $\A^b_{\Bbbk}$
that the geometric fibers of $f$ have length at most two and
$\mathcal H_2(f)$ is empty or smooth of dimension $r$.
Lemma~\ref{lem:pr2-2} then recovers a coordinate whenever
$h\ge r+2$, using interpolation on the universal family over $\mathcal H_2(f)$.

For $r=0$ only the last coordinate requires another argument.
We use a quadratic in this coordinate.
For $r>0$ the inequality $h\ge r+2$ first fails at $h=r+1$.
From then on we use the second projection of
Proposition~\ref{prop:extended}. For $b>0$ the morphisms in
\eqref{eq:pr2-2} must remain finite after the changes of
coordinates.

\begin{proof}[Proof of Theorem~\ref{thm:infinite} for $m=2n+1$]
Let $\Bbbk$ be infinite and $n\ge2$. At each stage with $b$ coordinates on $\A^n$
already recovered, put $h=n-b$ and $N=2n-b$.
Then $r=b+2h-N=0$. Applying Lemma~\ref{lem:pr2-2} successively
for $h=n,\ldots,2$, we obtain coordinates on $\A^n$
$(s,t)=(s_1,\ldots,s_{n-1},t)$ such that the first $n-1$
components of the embedding are $s_1,\ldots,s_{n-1}$. Each change of coordinates on
$\A^n$ is a linear change followed by a shear, up to a permutation.

Now $h=1$, $b=n-1$ and $N=n+1$. We use the coordinates
$(s,t)$ on $\A^{n-1}_{\Bbbk}\times\A^1_{\Bbbk}$. A general
linear projection of the remaining $n+2$ components to
$\A^{n+1}_{\Bbbk}$, together with $s$, defines a finite morphism
$\A^n_{\Bbbk}\to\A^{n-1}_{\Bbbk}\times\A^{n+1}_{\Bbbk}$
by Lemma~\ref{lem:mixed-projection},
applied with $e_1=n+1$, $e_2=0$ and the same embedding twice.
Choose such a projection and complete its rows to a basis of
linear forms on $\A^{n+2}$, placing the new form last.
As $2N>b+3h$, Lemma~\ref{lem:pr2-1}
gives an embedding $(f,w)$ with $f=(s,z_1,\ldots,z_{n+1})$
finite and all its geometric fibers of length at most two.
Since $r=0$, the scheme $C=\mathcal H_2(f)$ is smooth of
dimension zero if nonempty, hence finite \'etale over $\Bbbk$.
Let $p\colon C\to\A^{n-1}_{\Bbbk}$ be the composite
$C\to\A^{n-1}_{\Bbbk}\times\A^{n+1}_{\Bbbk}\to\A^{n-1}_{\Bbbk}$. It is an embedding. Indeed,
$\dim\operatorname{Conf}_2(p)\le-b<0$ by
Lemma~\ref{lem:pr2-1}(\ref{lem:pr2-1:3}), so the finite map
$p$ separates geometric points and $C$ is \'etale over $\Bbbk$.

Let $\pi\colon D\to C$ be the universal family.
The sections $1,t$ form a basis of $\pi_*\OO_D$ since every
geometric member is a length-two subscheme of a $t$-line.
Thus $\delta t$ generates $\mathcal L|_C$. Since $p$ is an embedding,
$p^*\colon \Bbbk[s]\to \Bbbk[C]$ is surjective. Choose $A\in \Bbbk[s]$ with
\[
             p^*A\,\delta t=\delta w-\delta(t^2)\quad\text{on }C.
\]
By Lemma~\ref{lem:pr1-1} a shear over $f$ replaces $w$ by
$F=t^2+A(s)t$. This also works for $C=\varnothing$, with $A=0$.

Since $F$ is monic of degree two in $t$, the ring $R=(s,F)^*\Bbbk[\A^{n-1}_{\Bbbk}\times\A^1_{\Bbbk}]$
is a polynomial ring and $\Bbbk[s,t]=R\oplus Rt$. Write
$z_i=a_i+c_i t$ with $a_i,c_i\in R$ and subtract the $a_i$ by
shears. The column $(c_1,\ldots,c_{n+1})^{\top}$ is unimodular.
Indeed, for $I=(c_1,\ldots,c_{n+1})\subset R$ the subalgebra
$R\oplus It$ contains all components of the embedding, hence
contains $t$. Comparing coefficients of $t$ gives $1\in I$.

Since $n+1\ge3$, Suslin's theorem \cite[Theorem~2.6]{Suslin}
gives a product of elementary matrices over $R$ carrying this
column to the first standard basis vector. For each elementary factor
$E_{ij}(a)$, write $a$ as a polynomial in $s,F$. On the $n+1$
coordinates whose initial restrictions are $(c_1t,\ldots,c_{n+1}t)$,
add to coordinate $i$ the product of coordinate $j$ and $a(s,F)$.
This shear fixes $s,F$.
We thus obtain $t$ and $n$ zero components. Subtract $t^2+A(s)t$
from the component $F$, permute the coordinates and extend the
inverse changes on $\A^n$ by the identity on the remaining
coordinates of $\A^{2n+1}$. This gives the standard embedding.
\end{proof}

\subsection{The finite morphisms for
\texorpdfstring{$m\le 2n$}{m at most 2n}}
\label{subsec:pr2-lists}

For the rest of this section we assume $m\le2n$, or
equivalently $r\ge1$. Applying
Lemma~\ref{lem:pr2-2} successively for $h\ge r+2$,
we reduce to $h=r+1$.

For $2\le h\le r+1$, put $b=n-h$, $\ell=m-b-2$ and
$X=\A^b_{\Bbbk}\times\A^h_{\Bbbk}$.
At this stage of the induction we need coordinates
$(b_1,\ldots,b_b,x_1,\ldots,x_h)$ on $X$ in which the embedding
has the form
\[
 (b_1,\ldots,b_b,H_1,\ldots,H_\ell,a,w)
   \colon X\hookrightarrow\A^b_{\Bbbk}\times\A^{\ell+2}_{\Bbbk}.
\]
We also need linear forms $L_1,\ldots,L_{h-2}$ in $x_1,\ldots,x_h$
that extend to a basis of $(\Bbbk^h)^\vee$. For each $0\le j\le h-2$
we impose the following finiteness condition, written in two
equivalent forms.
\begin{equation}\label{eq:pr2-2}
 \begin{gathered}
 (b_1,\ldots,b_b,H_1,\ldots,H_{\ell-j},L_1,\ldots,L_j)
   \colon X\longrightarrow\A^b_{\Bbbk}\times\A^\ell_{\Bbbk}
   \quad\text{is finite},\\
 \Bbbk[X]\text{ is finite over }
 \operatorname{im}\bigl((b_1,\ldots,b_b,H_1,\ldots,H_{\ell-j},L_1,\ldots,L_j)^*\bigr).
 \end{gathered}
\end{equation}

We start with $h=r+1$, so $\ell=n$. Choose general linear
coordinates on the factor $\A^{\ell+2}$ of $\A^b_{\Bbbk}\times\A^{\ell+2}_{\Bbbk}$
and denote their pullbacks to $X$ by $H_1,\ldots,H_\ell,a,w$.
Take $L_1,\ldots,L_{h-2}$ to be the first $h-2$ elements of a
general basis of $(\Bbbk^h)^\vee$. For each $0\le j\le h-2$, apply
Lemma~\ref{lem:mixed-projection} to the embedding and the
identity of $X$ over $\A^b_{\Bbbk}$, with $e_1=\ell-j$ and $e_2=j$.
Since $e_1+e_2=n=\dim X$, the lemma gives \eqref{eq:pr2-2}
for this $j$ on a nonempty open subset of
$\operatorname{GL}_{\ell+2}\times\operatorname{GL}_h$.
The intersection of these finitely many open subsets contains
a $\Bbbk$-point since $\Bbbk$ is infinite.

For $h\ge3$, the proof of Lemma~\ref{lem:relative-insertion}
shows that we can make a coordinate $u$ on $X$ over $\A^b_{\Bbbk}$ a
component of the embedding while retaining $L_2,\ldots,L_{h-2}$
among the remaining coordinates on $X$. The finiteness
conditions \eqref{eq:pr2-2} for $1\le j\le h-2$ still hold
with $u$ in place of $L_1$. Replacing $(h,\ell,j)$ by
$(h-1,\ell-1,j-1)$ gives precisely the conditions for the next
step over $\A^b_{\Bbbk}\times\A^1_{\Bbbk}$ with coordinates $(b_1,\ldots,b_b,u)$.

For $h=2$, Lemma~\ref{lem:relative-insertion} gives a finite
projection that omits one component of the embedding and
retains $n-1$ coordinates on $X$. At $h=1$ we have $b=n-1$
and $N=m-n$, so $2N-b-3h=n-2r>0$. Apply the shears of
Lemma~\ref{lem:pr2-1} over $\A^{n-1}$ and write $(f,w_1)$
for the new embedding. In the system of coordinates on $X$
obtained by the induction, denote by $w_2$ the coordinate
left after the $n-1$ retained ones. Since $f$ includes
those $n-1$ coordinates, $(f,w_2)$ is an embedding. Parts~(\ref{lem:pr2-1:1})
and~(\ref{lem:pr2-1:2}) of Lemma~\ref{lem:pr2-1} give the
hypotheses on $f$ needed to apply Lemma~\ref{lem:last-comparison}
to $(f,w_1)$ and $(f,w_2)$.

The proofs of Lemmas~\ref{lem:relative-insertion}
and~\ref{lem:last-comparison} use the second projection of
Proposition~\ref{prop:extended} over $\A^b_{\Bbbk}$ and over
$\operatorname{Spec}\Bbbk$, respectively.

\subsection{The translated family and the choice of its coordinates}\label{sec:pr3}

Write the embedding as $(f,w)$, where $f$ is finite and $w$ is a
function. Omitting one component of $f$ gives a morphism
$g\colon X\to\A^{m-2}$. We shall choose the coordinates so that
the translates of the universal family over $\mathcal H_2(f)$
along one line in $X$ define an open and closed subscheme
of $\mathcal H_2(g)$. We use this construction twice.
In the induction step of Subsection~\ref{subsec:relative-insertion},
we keep $b_1,\ldots,b_b$ fixed and preserve the finiteness conditions
\eqref{eq:pr2-2}. In Subsections~\ref{sec:pr6} and~\ref{sec:exceptional} we compare two
embeddings with the same first $m-1$ components. We may change
these components simultaneously in both embeddings.

\smallskip
\noindent\emph{Hypotheses for Subsections~\ref{sec:pr3} and~\ref{sec:pr4}.}
Let $\Bbbk$ be an infinite field. Fix integers $n,m$ with
$r=2n-m+1\ge1$ and $n\ge2r+2$.
Let $b\ge0$, $h\ge2$ and $b+h=n$. Write
\[
 X=\A^b_{\Bbbk}\times\A^h_{\Bbbk},\quad
 \ell=m-b-2=n-r+h-1,\quad Z=\A^b_{\Bbbk}\times\A^\ell_{\Bbbk}.
\]
For each of $X$, $Z$ and $Z\times\A^1$ let $\operatorname{pr}_1$
denote the projection onto $\A^b_{\Bbbk}$.
Write $b_1,\ldots,b_b$ for the coordinates on
$\A^b_{\Bbbk}$ and their pullbacks. Fix an embedding
\begin{equation}\label{eq:translated-data}
 \begin{aligned}
 (f,w)&\colon X\hookrightarrow Z\times\A^1\times\A^1,\\
 f&=(g,a),\qquad g=(\operatorname{pr}_1,H),\qquad
 H=(H_1,\ldots,H_\ell).
 \end{aligned}
\end{equation}
Assume that $f$ is finite with geometric fibers of length at most
two. Let $C=\mathcal H_2(f)$ and let $\pi\colon D\to C$ be its
universal family. Write $p\colon C\to\A^b_{\Bbbk}$ for the composite of
the structure morphism $C\to Z\times\A^1$ with projection to $\A^b_{\Bbbk}$. Assume that $C$ and $D$ are nonempty, smooth
over $\Bbbk$ and equidimensional of dimension $r$. Write $C_0\subset C$
for the zero scheme of the discriminant of $\pi_*\OO_D$. Assume $\dim C_0\le r-1$.
These are the conclusions of
Lemma~\ref{lem:pr2-1}(\ref{lem:pr2-1:1})--(\ref{lem:pr2-1:2})
when $C\ne\varnothing$. The remaining hypotheses depend on $b$.
\begin{itemize}
\item If $b>0$, assume $2\le h\le r+1$ and put $d=m-n$.
Assume that $p$ satisfies the two
dimension inequalities in Lemma~\ref{lem:pr2-1}(\ref{lem:pr2-1:3}).
Fix a surjective linear map
$(L_1,\ldots,L_{h-2})\colon\A^h\to\A^{h-2}$ such that $\Bbbk[X]$
is finite over each ring in \eqref{eq:pr2-2}. In particular $g$ is finite.
\item If $b=0$, then $h=n$ and $d=\ell=m-2$. In this case
only $f$ need be finite initially. We choose the component $a$
to omit in Lemma~\ref{lem:extended-common}.
\end{itemize}
We write $H_i,a$ also for the coordinates on $Z\times\A^1$ whose
pullbacks are the indicated functions on $X$. In matrix products
we regard tuples of coordinates as columns. We use linear
automorphisms and shears of $Z\times\A^1$ over $\A^b_{\Bbbk}$,
retaining the notation $f,g,H,a$.
These automorphisms do not change the relative Hilbert scheme
$C$ or its universal family $\pi\colon D\to C$.
By Lemma~\ref{lem:pr1-1}, we can regard $D$ as a closed
subscheme of $X$.

Choose a general nonzero vector $e\in \Bbbk^n$ and write $e^{(b)}$
for its component in $\Bbbk^b$. Choose a surjective linear map
$q_e\colon X\to\A^{n-1}_{\Bbbk}$ with kernel $\Bbbk e$.
The open subscheme of $\operatorname{Hilb}^2(D)$ parametrizing
reduced pairs is covered by $(D\times D)\setminus\Delta_D$,
of dimension $2r$. The nonreduced subschemes are parametrized by
$\PP(T_{D/\Bbbk})$, of dimension $2r-1$. Thus
$\dim\operatorname{Hilb}^2(D)\le2r<n-1$ by \eqref{eq:pr2-1}.
Since $\dim D=r$, it follows from
Corollary~\ref{cor:mixed-embedding}(\ref{cor:mixed-embedding:2})
over $\operatorname{Spec}\Bbbk$ that the restriction of a general
linear map $X\to\A^{n-1}_{\Bbbk}$ to $D$ is an embedding.
The morphism $q\mapsto\ker q$ from the open set of surjective
linear maps $X\to\A^{n-1}_{\Bbbk}$ to $\PP^{n-1}_{\Bbbk}$
is open and surjective. Two such maps with the same kernel
differ by a linear automorphism of $\A^{n-1}_{\Bbbk}$.
Hence $q_e|_D$ is an embedding for general $e$.
If $b>0$, we also take $e^{(b)}$ general, as in
Lemma~\ref{lem:extended-bounds}.

In linear coordinates
in which $q_e$ omits the last coordinate and $e$ is the last
coordinate vector, $D$ is the graph of a function on $q_e(D)$.
Hence the morphism
\begin{equation}\label{eq:pr3-1}
       V=D\times\A^1\longrightarrow X,\qquad
                    (\xi,t)\longmapsto \xi+te
\end{equation}
identifies $V$ with $q_e^{-1}(q_e(D))\subset X$. Put
\[
          S=C\times\A^1,\qquad
          \rho=\pi\times\mathrm{id}_{\A^1}\colon V\to S.
\]
The projection to $\A^b_{\Bbbk}$ on $V$ factors through $\rho$ by the map
\begin{equation}\label{eq:pr3-2}
       s\colon S\to\A^b_{\Bbbk},\qquad (c,t)\longmapsto p(c)+te^{(b)} .
\end{equation}

Put $R=\Bbbk[C]$ and $w_0=w|_D$. Since $f$ is
constant on each geometric fiber $F$ of $\pi$ and $(f,w)$
is an embedding, $w_0|_F$ generates the coordinate algebra
of $F$. As $F$ has length two, the restrictions of $1,w_0$
form a basis of its coordinate algebra. Since $\pi_*\OO_D$
is locally free of rank two, Nakayama's lemma gives
$\Bbbk[D]=R\oplus Rw_0$. Write
\[
 w_0^2=\alpha w_0+\beta,\qquad \alpha,\beta\in R.
\]
We also write $w_0$ for its pullback along $V\to D$.
We regard $R$ as a subalgebra of $\Bbbk[S]$ by projection to $C$
and of $\Bbbk[V]$ by further pullback along $\rho$. Thus
\[
 \Bbbk[S]=R[t],\qquad \Bbbk[V]=\Bbbk[D][t]=R[t]\oplus R[t]w_0.
\]
For each choice of coordinates on $Z\times\A^1$ put
$Y=f(V)\subset Z\times\A^1$. These conventions apply to
the proposition and all its auxiliary lemmas.

\begin{proposition}\label{prop:extended}
Let $\Bbbk$ be infinite and let the embedding $(f,w)$ in
\eqref{eq:translated-data} satisfy the hypotheses of
Subsection~\ref{sec:pr3}. For general $e$ let $V,S,\rho,s$ be as
in \eqref{eq:pr3-1}--\eqref{eq:pr3-2}. There is a composition
of linear automorphisms and shears of $Z\times\A^1$
over $\A^b_{\Bbbk}$ after which $f=(g,a)$ has the following properties.
The morphism $g$ is finite. If $b>0$, the maps in
\eqref{eq:pr2-2} remain finite with the same $L_i$.
\begin{enumerate}
\item\label{prop:extended:1} There is an embedding $j\colon S\hookrightarrow Z$
of the form
\begin{equation}\label{eq:pr3-6}
           j(c,t)=(s(c,t),z(c),t,0,\ldots,0),
\end{equation}
where $z$ is a list of $d-1$ functions on $C$, such that
\[
               f|_V=(j\circ\rho,tw_0).
\]
We have $f^{-1}(Y)=V$ and
\begin{equation}\label{eq:pr3-3}
           \Bbbk[Y]=R+t\,\Bbbk[V]=R[t]\oplus tR[t]w_0\subset \Bbbk[V].
\end{equation}
\item\label{prop:extended:2} Identify $S$ with $j(S)$. The differential
$dg$ induces a homomorphism
$\theta\colon\cN_{V/X}\to\rho^*\cN_{S/Z}$ that is injective
on each geometric fiber. Under translation in $t$, this homomorphism
is the pullback of its restriction to $D\times\{0\}$.
The family $\rho$ identifies $S$ with an open and closed
subscheme of $\mathcal H_2(g)$. Under this identification $\mathcal H_2(f)$ is
$C\times\{0\}$.
\item\label{prop:extended:3} For a geometric point $s_0=(c,t)\in S$ the fiber of $g$ over
$j(s_0)$ is the disjoint union of $\rho^{-1}(s_0)$ and possibly
finitely many reduced points outside $V$. Let $W\subset S$
be the image of $(X\setminus V)\times_Z S\to S$ as a set.
Then $W$ is finite and is empty if $n>2r+2$.
At every geometric point $(c,t)$ of $W$ we have $t\ne0$,
$c\notin C_0$ and, if $b>0$, $d_{(c,t)}s$ is injective.
If $E_g$ is the reduced image in $Z$ of $\mathcal H_2(g)\setminus S$, then
\begin{equation}\label{eq:pr4-3}
                         E_g\cap S=W
\end{equation}
as sets.
\item\label{prop:extended:4} For all integers $q,M\ge1$ there is
a family of compositions of shears $\Phi_\lambda$ over $\A^b_{\Bbbk}$,
parametrized by a nonempty open subset $\Omega$ of an affine
space over $\Bbbk$. Each $\Phi_\lambda$ fixes the first infinitesimal
neighborhood of $Y$. Write
\[
 \Phi_\lambda\circ f=(\operatorname{pr}_1,H_\lambda,a_\lambda).
\]
For every algebraically closed extension $K/\Bbbk$ and every tuple
of at most $M$ distinct points of $(X\setminus V)(K)$, the
order-$q$ jet evaluation \eqref{eq:joint-jet-evaluation} of
$(H_\lambda,a_\lambda)$ has surjective differential everywhere
on $\Omega_K$. The morphism $(\operatorname{pr}_1,H_\lambda)$
and, for $b>0$, all maps in \eqref{eq:pr2-2} formed with $H_\lambda$
are finite for each geometric parameter. Assertions
(\ref{prop:extended:1})--(\ref{prop:extended:3}) hold for general
$\lambda$.
\end{enumerate}
\end{proposition}

We first compute $\Bbbk[Y]$ and estimate the dimensions of
$\operatorname{Hilb}^2(Y/\A^b_{\Bbbk})$ and $\operatorname{Hilb}^2(S/\A^b_{\Bbbk})$.
We then construct an embedding of $Y$ over $\A^b_{\Bbbk}$ with components
$H_1,\ldots,H_d$ and replace their restrictions by the pullbacks of $(z,t)$.
This gives (\ref{prop:extended:1}).

In Subsection~\ref{sec:pr4} we compute the
differential of the equations of $\mathcal H_2(g)$ along $S$.
Since $C$ is smooth of dimension $r$, this differential has full
rank at $t=0$. To extend the rank calculation to all $t$, we
change $dg$ along $V$ while keeping $g|_V$ fixed.
Finally, Lemma~\ref{lem:extended-jets} gives the jet evaluation
on $X\setminus V$ to bound the number of fibers with additional
points and to show that those points are reduced in the fibers.

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr3-1}
\noindent\emph{Translation of the universal family.}

\begin{lemma}\label{lem:extended-image}
Let $f$ be as in \eqref{eq:translated-data} and
$V=D\times\A^1\subset X$ as in \eqref{eq:pr3-1}. Put $Y=f(V)$.
Then $\Bbbk[Y]=R+t\,\Bbbk[V]\subset\Bbbk[V]$ and
$f^{-1}(Y)=V$ as closed subschemes of $X$.
The map $\rho=\pi\times\mathrm{id}_{\A^1}$ factors as
$V\xrightarrow{f|_V}Y\xrightarrow{q_Y}S$. With $u=tw_0$ and
$w_0^2=\alpha w_0+\beta$, $Y\subset C\times\A^2_{t,u}$ and the
finite flat double cover $q_Y\colon Y\to S$ are given by
\begin{equation}\label{eq:pr3-4}
 Y=\{u^2-\alpha t u-\beta t^2=0\},\qquad
 q_Y\colon(c,t,u)\longmapsto(c,t).
\end{equation}
The map $V\to Y$ is an isomorphism over $t\ne0$.
Every geometric fiber of $f$ that meets $X\setminus D$ has
length one.
\end{lemma}

\begin{proof}
The coordinate algebra $\Bbbk[Y]$ is the image of the restriction
homomorphism $f^*\Bbbk[Z\times\A^1]\to \Bbbk[V]$. By Lemma~\ref{lem:pr1-1},
\[
 f^*\Bbbk[Z\times\A^1]=\{\varphi\in \Bbbk[X]\mid \varphi|_D\in R\}.
\]
Since $V$ is a closed subscheme of $X$, the restriction
homomorphism $\Bbbk[X]\to \Bbbk[V]$ is surjective. The inclusion
$D=D\times\{0\}\subset V$ corresponds to evaluation at $t=0$,
so
\[
 \Bbbk[Y]=\{\varphi\in \Bbbk[V]\mid\varphi|_D\in R\}=R+t\,\Bbbk[V].
\]
Using $\Bbbk[D]=R\oplus Rw_0$, we obtain \eqref{eq:pr3-3}.
Let $I(V)\subset\Bbbk[X]$ and $I(Y)\subset\Bbbk[Z\times\A^1]$
be the defining ideals. Since $D\subset V$, every function in
$I(V)$ vanishes on $D$ and hence belongs to $f^*\Bbbk[Z\times\A^1]$.
Thus
\[
 f^*I(Y)
 =\ker\bigl(f^*\Bbbk[Z\times\A^1]\longrightarrow\Bbbk[V]\bigr)
 =I(V).
\]
It follows that $f^{-1}(Y)=V$.
By Lemma~\ref{lem:pr1-1}, every geometric fiber of $f$ of
length two is contained in $D$. Since all geometric fibers
have length at most two, every fiber meeting $X\setminus D$
has length one.

Put $u=tw_0$. By \eqref{eq:pr3-3}, $1,u$ form a basis of
$\Bbbk[Y]$ over $R[t]$. Since $w_0^2=\alpha w_0+\beta$, we have
$u^2=t^2w_0^2=\alpha tu+\beta t^2$. Thus the $R[t]$-algebra
homomorphism
\[
  R[t,T]/(T^2-\alpha tT-\beta t^2)\longrightarrow\Bbbk[Y],
  \qquad T\longmapsto u,
\]
is an isomorphism. This proves \eqref{eq:pr3-4}.
The pullbacks $q_Y^*$ and $(f|_V)^*$ are the inclusions
$R[t]\subset\Bbbk[Y]$ and $\Bbbk[Y]\subset\Bbbk[V]$,
respectively. Hence $(f|_V)^*\circ q_Y^*=\rho^*$ and
$\rho=q_Y\circ(f|_V)$.
Since $\Bbbk[Y][t^{-1}]=\Bbbk[V][t^{-1}]$, the morphism
$f|_V\colon V\to Y$ is an isomorphism over $t\ne0$.
\end{proof}

\begin{lemma}\label{lem:extended-class}
Let $(f,w)$ be as in \eqref{eq:translated-data} and
$V=D\times\A^1$ as in \eqref{eq:pr3-1}. Let $w'\in \Bbbk[X]$ be such
that $(f,w')$ is an embedding. Write $w_0=w|_D$ and
$w'|_D=b'+\eta w_0$ with $b',\eta\in R=\Bbbk[C]$.
Then $\eta\in R^\times$, and there exists a shear over $f$
replacing $w'$ by $w'-P\circ f$, with $P\in \Bbbk[Z\times\A^1]$,
such that
\[
             (w'-P\circ f)|_V=\eta w_0.
\]
For $w'=w$ we have $\eta=1$.
\end{lemma}

\begin{proof}
Since $(f,w')$ is an embedding, the argument giving
$\Bbbk[D]=R\oplus Rw_0$ also gives $\Bbbk[D]=R\oplus R(w'|_D)$.
The determinant of the change-of-basis matrix is $\eta$,
so $\eta\in R^\times$.

Put $\varphi=w'|_V-\eta w_0$. Then $\varphi|_D=b'\in R$,
so $\varphi\in \Bbbk[Y]$ by the description of $\Bbbk[Y]$ in the
proof of Lemma~\ref{lem:extended-image}.
Since $Y$ is a closed subscheme of $Z\times\A^1$, there is
$P\in \Bbbk[Z\times\A^1]$ such that $(P\circ f)|_V=\varphi$.
Thus the shear over $f$ replacing $w'$ by $w'-P\circ f$
gives $(w'-P\circ f)|_V=\eta w_0$.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr3-2}
\noindent\emph{Length-two subschemes in fibers over the base.}

\begin{lemma}\label{lem:extended-bounds}
For the embedding \eqref{eq:translated-data} and general $e\in \Bbbk^n$,
let $s\colon S=C\times\A^1\to\A^b_{\Bbbk}$ be given by \eqref{eq:pr3-2} and
$q_Y\colon Y\to S$ by \eqref{eq:pr3-4}. For $T=S$ over $\A^b_{\Bbbk}$ via $s$
or $T=Y$ over $\A^b_{\Bbbk}$ via $s\circ q_Y$ we have
\[
 \dim\operatorname{Hilb}^2(T/\A^b_{\Bbbk})\le
 \begin{cases}
 r+1 & \text{if } b>0,\\
 2r+2 & \text{if } b=0.
 \end{cases}
\]
In particular, given an embedding $T\hookrightarrow\A^b_{\Bbbk}\times\A^N_{\Bbbk}$
with $N\ge d-1$, a general linear projection of the second factor
to $\A^{d-1}$ still embeds $T$ over $\A^b_{\Bbbk}$.
If $b>0$, the locus in $S$ where $ds$ fails to be injective
has dimension at most $r$.
\end{lemma}

\begin{proof}
Suppose $b>0$, so $b=n-h\ge r+1$. Let
$\lambda\colon\A^b_{\Bbbk}\to\A^{b-1}$ be a linear projection along $\Bbbk e^{(b)}$.
By Subsection~\ref{subsec:linear-projections}, the closed
subschemes $\mathcal R_p$ and $\mathcal R_{\lambda\circ p}$
of $\PP(T_{C/\Bbbk})$ are defined by the homogeneous equations
$d_cp(v)=0$ and $\lambda(d_cp(v))=0$, respectively.
Consider the two morphisms to $\PP^{b-1}$
\[
\begin{aligned}
 (C\times C)\setminus(C\times_{\A^b_{\Bbbk}} C)&\longrightarrow\PP^{b-1},
      && (c,c')\longmapsto[p(c)-p(c')],\\
 \PP(T_{C/\Bbbk})\setminus\mathcal R_p&\longrightarrow\PP^{b-1},
      && (c,[v])\longmapsto[d_cp(v)].
\end{aligned}
\]
The open subsets of $C\times C$ and $\PP(T_{C/\Bbbk})$ on the left
have dimensions at most $2r$ and $2r-1$, respectively.
By the fiber dimension theorem, the fibers over a general $[e^{(b)}]$
have dimensions at most $2r-b+1$ and $2r-b$. Those fibers are
$\operatorname{Conf}_2(\lambda\circ p)\setminus\operatorname{Conf}_2(p)$
and $\mathcal R_{\lambda\circ p}\setminus\mathcal R_p$, respectively.
For $\operatorname{Conf}_2(p)$ and $\mathcal R_p$ we have
assumed the dimension inequalities in
Lemma~\ref{lem:pr2-1}(\ref{lem:pr2-1:3}).

Since $s(c,t)=p(c)+te^{(b)}$, we have
\[
 \operatorname{Conf}_2(s)\simeq\operatorname{Conf}_2(\lambda\circ p)\times\A^1,
 \qquad \mathcal R_s\simeq\mathcal R_{\lambda\circ p}\times\A^1 .
\]
Indeed, choose a linear form $\gamma$ with $\gamma(e^{(b)})=1$.
For $(c,c')\in\operatorname{Conf}_2(\lambda\circ p)$ the equation
$s(c,t)=s(c',t')$ gives $t'=t+\gamma(p(c)-p(c'))$.
Each $v\in\ker d_c(\lambda\circ p)$ lifts uniquely to
$(v,-\gamma(d_cp(v)))\in\ker d_{(c,t)}s$.
Thus $\dim\operatorname{Conf}_2(s)\le2r-b+2\le r+1$ and
$\dim\mathcal R_s\le2r-b+1\le r$. The image of $\mathcal R_s$
is the locus where $ds$ fails to be injective.

For $T=S$ put $q_S=\mathrm{id}_S$. For $T=Y,S$ the morphism
$q_T$ is finite and
$\dim\ker d_xq_T\le1$ at every geometric point $x$
by \eqref{eq:pr3-4}. Thus \eqref{eq:cover-dimension} gives
$\dim\operatorname{Hilb}^2(T/\A^b_{\Bbbk})\le r+1$ for $b>0$.
For $b=0$ we have $\dim\operatorname{Conf}_2(s)\le2r+2$
and $\mathcal R_s=\PP(T_{S/\Bbbk})$ of dimension $2r+1$.
Thus \eqref{eq:cover-dimension} gives
$\dim\operatorname{Hilb}^2(T/\A^b_{\Bbbk})\le2r+2$.

In both cases $\dim T\le d-1$ and
$\dim\operatorname{Hilb}^2(T/\A^b_{\Bbbk})<d-1$. Indeed, for $b>0$
we have $d-1=m-n-1\ge r+2$, while for $b=0$ we have
$d-1=2n-r-2>2r+2$ since $n\ge2r+2$ and $r\ge1$.
By Corollary~\ref{cor:mixed-embedding}(\ref{cor:mixed-embedding:2}),
for a general linear map $\mu\colon\A^N_{\Bbbk}\to\A^{d-1}_{\Bbbk}$
the restriction of $\operatorname{id}_{\A^b_{\Bbbk}}\times\mu$
to $T$ is an embedding.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr3-3}
\noindent\emph{Embedding the image by the first $d$ components of $H$.}

Put
\[
           H^{(d)}=(H_1,\ldots,H_d)^{\top},\qquad
           A_{\mathrm{out}}=(H_{d+1},\ldots,H_\ell,a)^\top.
\]
\begin{lemma}\label{lem:extended-common}
Let $(f,w)$ be as in \eqref{eq:translated-data}
over the infinite field $\Bbbk$. We have
\[
 f=(g,a)\colon X\longrightarrow Z\times\A^1,\qquad
 g=(\operatorname{pr}_1,H_1,\ldots,H_\ell).
\]
Let $V$ be the translated family in \eqref{eq:pr3-1}
and put $Y=f(V)\subset Z\times\A^1$.
Put $d=\ell-h+2$ if $b>0$ and $d=\ell$ if $b=0$.

There exists an automorphism $\Phi$ of $Z\times\A^1$ over $\A^b_{\Bbbk}$
which is a composition of linear automorphisms and shears
such that, writing
\[
 \Phi\circ f=(g',a'),\qquad
 g'=(b_1,\ldots,b_b,H'_1,\ldots,H'_\ell),
\]
the morphism $g'$ is finite and the projection
$Z\times\A^1\to\A^b_{\Bbbk}\times\A^d_{\Bbbk}$ onto $\A^b_{\Bbbk}$ and the first $d$
coordinates of $\A^\ell$ restricts to an embedding of $\Phi(Y)$.
If $b>0$, then for the functions $L_1,\ldots,L_{h-2}$ in
\eqref{eq:pr2-2}, $\Bbbk[X]$ is finite over each ring
\[
 \operatorname{im}\bigl((b_1,\ldots,b_b,H'_1,\ldots,H'_{\ell-j},L_1,\ldots,L_j)^*\bigr),
 \qquad 0\le j\le h-2.
\]
\end{lemma}

\begin{proof}
In both cases a general linear projection over $\A^b_{\Bbbk}$ to
$\A^b_{\Bbbk}\times\A^d_{\Bbbk}$ embeds $Y$. Indeed, by
Lemma~\ref{lem:extended-bounds}, the projection retaining only
the first $d-1$ of the $d$ chosen coordinates already embeds
$Y$ over $\A^b_{\Bbbk}$.

If $b=0$, then $d=m-2\ge n$. By the finiteness criterion in
Subsection~\ref{subsec:linear-projections}, the projection
retaining $d$ coordinates is also finite on $f(X)$. We may therefore take the omitted
coordinate as $a$.

Suppose $b>0$. We will realize a general projection on $Y$
by shears preserving \eqref{eq:pr2-2}. For a general
$d\times(\ell-d+1)$ matrix $M$ the map
\[
                 (\operatorname{pr}_1,H^{(d)}+MA_{\mathrm{out}})|_Y
\]
is an embedding. Indeed, the first $d$ columns of a general
linear projection to $\A^d$ form an invertible matrix. Multiplying the projection by the inverse of this matrix
gives the indicated form and preserves the embedding. Write
\[
                  M=\sum_{i=1}^d v_i T_i ,
\]
where $(v_1,\ldots,v_d)\in\operatorname{GL}_d$ and the $T_i$
are rows of length $\ell-d+1$ with nonzero last entry. For
each fixed basis the map $(T_i)_{i=1}^d\mapsto M$ is the
restriction of a linear isomorphism to a dense open subset.
Thus a nonempty open subset of
$\operatorname{GL}_d\times(\A^{\ell-d}\times\mathbb G_m)^d$
gives embeddings.

Choose the pairs $(v_i,T_i)$ successively, each time leaving a
nonempty open set of possible completions. At step $i$ let
$Y'$ be the image of $Y$ under the changes of coordinates
already made, with $Y'=Y$ at the first step. Since
$\dim Y'=r+1<d$, some nonzero polynomial $P_*$ in $H^{(d)}$
vanishes on $Y'$. We may
also require $P_{\rm top}(v_i)\ne0$, where $P_{\rm top}$ is its
highest homogeneous part. This is a dense open condition on
$v_i$, so the choices can be made over $\Bbbk$.

Choose a basis of $\Bbbk^d$ whose first vector is $v_i$ and write
$U_1,\ldots,U_d$ for the coordinates of $H^{(d)}$ in this basis.
Since the last entry of $T_i$ is nonzero, we may replace $a$
by $a_i=T_i(A_{\mathrm{out}})$ while keeping $H_{d+1},\ldots,H_\ell$ fixed.
The coefficient of $U_1^{\deg P_*}$ in $P_*$ is
$P_{\rm top}(v_i)\ne0$. Thus the polynomial
$P(T)\in \Bbbk[U_2,\ldots,U_d][T]$ defined by
$P(U_1)=P_*/P_{\rm top}(v_i)$ is monic.

For a positive integer $N$, perform the two shears
\[
            a_i'=a_i+P(U_1)^N,\qquad U'_1=U_1+a_i'.
\]
Since $P(U_1)$ vanishes on $Y'$, these shears fix $A_{\mathrm{out}}$ on $Y'$
and add $v_iT_i(A_{\mathrm{out}})$ to $H^{(d)}$.

For $0\le j\le h-2$ we have $\ell-j\ge d$. Put
\[
 R_j=\operatorname{im}\bigl((b_1,\ldots,b_b,U_2,\ldots,U_d,
       H_{d+1},\ldots,H_{\ell-j},L_1,\ldots,L_j)^*\bigr).
\]
The ring indexed by $j$ in \eqref{eq:pr2-2} is $R_j[U_1]$
before the two shears and $R_j[U'_1]$ afterwards. We have
\[
                     U'_1=(U_1+a_i)+P(U_1)^N .
\]
Since $\Bbbk[X]$ is finite over $R_j[U_1]$ and $P(T)^N$ is monic
of degree $N\deg P$ with coefficients in $R_j$,
Lemma~\ref{lem:monic} shows that $\Bbbk[X]$ is finite over
$R_j[U'_1]$ for all sufficiently large $N$.
We can choose the same $N$ for all $j$. Returning to the original
linear coordinates completes this step. After $d$ steps the
first $d$ components restrict on $Y$ to $H^{(d)}+MA_{\mathrm{out}}$.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr3-4}
\noindent\emph{Coordinates on the family.}

\begin{lemma}\label{lem:extended-coordinates}
Let $(f,w)$ be as in \eqref{eq:translated-data} over $\Bbbk$.
Put $Y=f(V)$ and let $q_Y\colon Y\to S$ be the morphism
in \eqref{eq:pr3-4}. Put $H^{(d)}=(H_1,\ldots,H_d)^\top$.
Suppose that $g$ is finite, that \eqref{eq:pr2-2} holds if $b>0$,
and that $(b_1,\ldots,b_b,H^{(d)})|_Y$ is an embedding.
There exist $d-1$ functions $z=(z_1,\ldots,z_{d-1})$ on $C$
and an automorphism $\Phi$ of $Z\times\A^1$ over $\A^b_{\Bbbk}$, which
is a composition of linear automorphisms and shears,
such that the morphism $(g',a')=\Phi\circ f$ satisfies
\[
        (g',a')|_V=(j\circ\rho,tw_0),\qquad
        j(c,t)=(s(c,t),z(c),t,0,\ldots,0).
\]
Here $j\colon S\hookrightarrow Z$ is an embedding,
$g'$ is finite and, if $b>0$, \eqref{eq:pr2-2} holds
with the components of $g'$ in place of those of $g$.

There is a nonempty open subset $W_d\subset\PP^{d-1}$ such that
for every surjective linear map $\lambda\colon\A^d\to\A^{d-1}$
with $\PP(\ker\lambda)\in W_d$, the morphism
\[
       (s,\lambda(z,t))\colon S\longrightarrow\A^b_{\Bbbk}\times\A^{d-1}_{\Bbbk}
\]
is an embedding. Its composition with the finite morphism
$q_Y'=q_Y\circ(\Phi|_Y)^{-1}\colon\Phi(Y)\to S$ is finite.
These assertions about the projection hold after any field
extension of $\Bbbk$.
\end{lemma}

\begin{proof}
Choose a closed embedding $(p,\zeta)\colon C\hookrightarrow
\A^b_{\Bbbk}\times\A^N_{\Bbbk}$ with $N\ge d-1$. Since $p(c)=s(c,t)-te^{(b)}$,
the morphism
\[
 (s,\zeta,t)\colon S\longrightarrow\A^b_{\Bbbk}\times\A^{N+1}_{\Bbbk},\qquad
 (c,t)\longmapsto(s(c,t),\zeta(c),t)
\]
is an embedding. By Lemma~\ref{lem:extended-bounds}, we can
choose a linear map $\mu\colon\A^{N+1}\to\A^{d-1}$ such that
$(s,\mu(\zeta,t))$ is an embedding of $S$. Put
$z(c)=\mu(\zeta(c),0)$. Restricting this embedding to
$C\times\{0\}$, we see that $(p,z)$ embeds $C$ over $\A^b_{\Bbbk}$.
Since $p(c)=s(c,t)-te^{(b)}$, the morphism $j$ in \eqref{eq:pr3-6}
is an embedding of $S$. Put $u=tw_0\in \Bbbk[Y]$. By
\eqref{eq:pr3-4}, $(q_Y,u)$ embeds $Y$ in $S\times\A^1$.
Thus $(j\circ q_Y,u)$ is an embedding of $Y$.

Since $(b_1,\ldots,b_b,H^{(d)})|_Y$ is an embedding, choose
polynomials $G_{d+1},\ldots,G_\ell,G_a$ in $b_1,\ldots,b_b$ and
$H_1,\ldots,H_d$ whose restrictions to $Y$ are
$H_{d+1}|_Y,\ldots,H_\ell|_Y$ and $a|_Y-u$, respectively.
Replace $H_i$ by $H_i-G_i$ for $d<i\le\ell$ and $a$ by
$a-G_a$. If $b>0$, then $d=\ell-h+2$, so each ring in
\eqref{eq:pr2-2} contains $H_1,\ldots,H_d$. Thus these
substitutions preserve all these rings. If $b=0$, they
preserve $g^*\Bbbk[Z]$. In either case $g$ remains finite.

In the rest of the proof we identify each image of $Y$ under
the coordinate changes with $Y$ via the corresponding
automorphism. We now have $H_i|_Y=0$ for $d<i\le\ell$
and $a|_Y=u$. Put
\[
             A=H^{(d)}|_Y,\qquad F=q_Y^*(z,t)^\top.
\]
The morphism $(b_1,\ldots,b_b,A)$ embeds $Y$, and
$(b_1,\ldots,b_b,F)$ is finite since it is the composition
of $q_Y$ and the embedding $(s,z,t)$ of $S$.

For $(\Gamma,\Delta)\in\mathcal P=\operatorname{GL}_d\times
\operatorname{GL}_d$ put $A^\Gamma=\Gamma A$ and
$F^\Delta=\Delta F$. For $1\le i\le d$ consider the tuple
\[
 R_i=(F^\Delta_1,\ldots,F^\Delta_{i-1},
                       A^\Gamma_{i+1},\ldots,A^\Gamma_d).
\]
Both $(\operatorname{pr}_1,F,u)$ and $(\operatorname{pr}_1,A,u)$
are embeddings of $Y$. We have $\dim Y=r+1\le d-1$ and,
by Lemma~\ref{lem:extended-bounds},
\[
  \dim\mathcal H_2(\operatorname{pr}_1|_Y,u)
  \le\dim\operatorname{Hilb}^2(Y/\A^b_{\Bbbk})<d-1.
\]
For each $i$, we apply Lemma~\ref{lem:mixed-projection} to
$(\operatorname{pr}_1,F)$ and $(\operatorname{pr}_1,A)$ on $Y$
and Corollary~\ref{cor:mixed-embedding}(\ref{cor:mixed-embedding:1})
to $(\operatorname{pr}_1,F,u)$ and $(\operatorname{pr}_1,A,u)$
with $e_1=i-1$ and $e_2=d-i$ in both cases.
The morphism from $\mathcal P$ to
$\operatorname{Mat}_{i-1,d}\times\operatorname{Mat}_{d-i,d}$
given by the first $i-1$ rows of $\Delta$ and the last $d-i$
rows of $\Gamma$ has image the open subset of pairs of matrices
of full row rank. Thus for general $(\Gamma,\Delta)$ the morphism
$(\operatorname{pr}_1,R_i)$ is finite on $Y$ and
$(\operatorname{pr}_1,R_i,u)$ is an embedding of $Y$.
Since $\Bbbk$ is infinite and $\mathcal P$ is irreducible,
we can choose $(\Gamma,\Delta)\in\mathcal P(\Bbbk)$ for which
both conclusions hold for every $i$.

Linear changes of the first $d$ components of $H$ preserve
$g^*\Bbbk[Z]$ and, if $b>0$, the rings in \eqref{eq:pr2-2}.
Replace $H^{(d)}$ by $\Gamma H^{(d)}$. We exchange the
components of $A^\Gamma$ for those of $F^\Delta$ successively,
starting with the first component. Suppose that the first
$i-1$ components have been exchanged. Put
$\widehat H_i=(H_1,\ldots,H_{i-1},H_{i+1},\ldots,H_d)$,
so that $\widehat H_i|_Y=R_i$, $H_i|_Y=A^\Gamma_i$ and
$a|_Y=u$. Since $(b_1,\ldots,b_b,R_i,u)$ embeds $Y$, we can
choose a polynomial $G_i(T)$ in $T$ with coefficients in
$(\operatorname{pr}_1,\widehat H_i)^*\Bbbk[\A^b_{\Bbbk}\times\A^{d-1}_{\Bbbk}]$ such that
\[
                 G_i(a)|_Y=F^\Delta_i-A^\Gamma_i.
\]
Since $(b_1,\ldots,b_b,R_i)$ is finite on $Y$, choose monic
equations for $H_i|_Y$ and $a|_Y$ over $(s\circ q_Y,R_i)^*\Bbbk[\A^b_{\Bbbk}\times\A^{d-1}_{\Bbbk}]$.
Lift their coefficients to polynomials in $b_1,\ldots,b_b$
and $\widehat H_i$. In \eqref{eq:pr1-2} take $G=G_i$
and take $P,Q$ to be sufficiently high powers of the two
lifted polynomials, respectively.
By Lemma~\ref{lem:pr1-2} these substitutions preserve finiteness
of $g$ and, for $b>0$, the conditions \eqref{eq:pr2-2}. On $Y$
they agree with the shear adding $G_i(a)$ to $H_i$.
Hence $a|_Y=u$ is unchanged and
the new $i$th component restricts to $F^\Delta_i$.

After the $d$ exchanges we have $H^{(d)}|_Y=F^\Delta$.
Replace $H^{(d)}$ by $\Delta^{-1}H^{(d)}$. Since
$H_i|_Y=0$ for $d<i\le\ell$ and $a|_Y=u$, this gives
$(g',a')|_V=(j\circ\rho,tw_0)$.

Apply Lemma~\ref{lem:extended-bounds} to the embedding
$(s,z,t)\colon S\hookrightarrow\A^b_{\Bbbk}\times\A^d_{\Bbbk}$. The map
$\lambda\mapsto\PP(\ker\lambda)$ from the space of surjective
linear maps $\A^d\to\A^{d-1}$ to $\PP^{d-1}$ is open,
since it is locally a projection with fiber $\operatorname{GL}_{d-1}$.
If two surjections have the same kernel, then one is the
composite of the other with a linear automorphism of $\A^{d-1}$.
Hence the nonempty
open set of projections given by Lemma~\ref{lem:extended-bounds}
has open image $W_d$, and $(s,\lambda(z,t))$ is an embedding
whenever $\PP(\ker\lambda)\in W_d$. Its composition with $q_Y'$ is finite
since $q_Y'$ is finite.
\end{proof}

\subsection{The normal map and additional points in fibers of the second projection}\label{sec:pr4}

From here through the proof of Proposition~\ref{prop:extended}
we assume that \eqref{eq:translated-data} satisfies
\begin{equation}\label{eq:translated-normalized}
 f|_V=(j\circ\rho,tw_0),\qquad
 j=(s,z,t,0,\ldots,0)\colon S\hookrightarrow Z,\qquad
 g\colon X\to Z\ \text{finite}.
\end{equation}
Lemma~\ref{lem:extended-coordinates} gives these conditions while
preserving \eqref{eq:pr2-2} when $b>0$. Identify $S$ with $j(S)$.
For the fixed embedding $(s,z,t)$ of $S$ take $W_d$ as in
Lemma~\ref{lem:extended-coordinates}. The projection argument
at the end of its proof applies to this embedding by
Lemma~\ref{lem:extended-bounds}.
The square
\[
 \begin{tikzcd}
 V \arrow[r,hook] \arrow[d,"\rho"'] & X\arrow[d,"g"] \\
 S \arrow[r,hook,"j"'] & Z .
 \end{tikzcd}
\]
commutes. Since $\rho$ is finite locally free of degree two, the
closed subscheme $V\subset X\times_Z S$ defines a morphism
$S\to\mathcal H_2(g)$.

A change of coordinates of $Z\times\A^1$ fixing $Y$ leaves
$f|_V$ unchanged but can change the homomorphism on normal bundles
induced by $dg$.

Put $E=\cN_{V/X}$ and $M=\cN_{S/Z}$. Since
$g|_V=j\circ\rho$, the differential $dg$ maps $T_{V/\Bbbk}$ into
$\rho^*T_{S/\Bbbk}$ and induces a homomorphism
\begin{equation}\label{eq:translated-theta}
 \theta\colon E\longrightarrow\rho^*M,\qquad
 v\bmod T_{V/\Bbbk}\longmapsto dg(v)\bmod\rho^*T_{S/\Bbbk}.
\end{equation}

Let $\operatorname{pr}_D\colon V\to D$ and
$\operatorname{pr}_C\colon S\to C$ be the projections.
We identify $D$ and $C$ with $D\times\{0\}$ and $C\times\{0\}$,
respectively. By \eqref{eq:pr3-1}, \eqref{eq:pr3-2} and
\eqref{eq:pr3-6}, translations in $t$ on $V$ and $S$ extend
to translations of $X$ and $Z$, respectively.
The differentials of the translations of $X$ and $Z$ give
the identifications
\[
 E=\operatorname{pr}_D^*(E|_D),\qquad
 M=\operatorname{pr}_C^*(M|_C).
\]
Since $\operatorname{pr}_C\circ\rho=\pi\circ\operatorname{pr}_D$,
we have $\rho^*M=\operatorname{pr}_D^*(\pi^*(M|_C))$.
Under these identifications put
\[
 \theta_0=\operatorname{pr}_D^*(\theta|_D)
 \colon E\longrightarrow\rho^*M.
\]
Thus $\theta_0$ agrees with $\theta$ at $t=0$ and is constant
in $t$. We shall choose coordinates so that $\theta=\theta_0$.

\begin{lemma}\label{lem:pr4-1}
Let $(f,w)$ over $\Bbbk$ satisfy \eqref{eq:translated-data} and
\eqref{eq:translated-normalized}. Let $E=\cN_{V/X}$, $M=\cN_{S/Z}$
and let $\theta\colon E\to\rho^*M$ be the homomorphism
\eqref{eq:translated-theta}. Then $\theta_0=\operatorname{pr}_D^*
(\theta|_D)$ is injective on all geometric fibers.

Let $\Bbbk'$ be an algebraically closed extension of $\Bbbk$.
For each $s_0=(c,t)\in S(\Bbbk')$, put $F=\rho^{-1}(s_0)$.
Denote by $\delta_F\colon \Bbbk'[F]\to\mathcal L_F=\Bbbk'[F]/\Bbbk'$
the quotient map. Consider the composite
\begin{equation}\label{eq:pr4-1}
 \bar\theta_F\colon H^0(F,E|_F)
 \xrightarrow{H^0(\theta|_F)} M_{s_0}\otimes \Bbbk'[F]
 \xrightarrow{1\otimes\delta_F} M_{s_0}\otimes\mathcal L_F .
\end{equation}
For $t=0$ the map \eqref{eq:pr4-1} is an isomorphism.

Suppose that $\theta=\theta_0$. Then the map
\eqref{eq:pr4-1} is an isomorphism for every $s_0\in S(\Bbbk')$.
Moreover, $\mathcal H_2(g)$ is smooth over $\Bbbk$ of dimension
$r+1$ along the image of the morphism $S\to\mathcal H_2(g)$
defined by $\rho$.
\end{lemma}

\begin{proof}
Work over $\Bbbk'$. The immersion $F\hookrightarrow V$ is the flat
pullback of $\{s_0\}\hookrightarrow S$ along $\rho$. It is therefore
regular with normal bundle $T_{s_0}S\otimes\OO_F$. Since $V$ and
$X$ are smooth, $F\hookrightarrow X$ is also regular. In the Hilbert scheme of a projective completion of $X$,
the subschemes contained in $X$ form an open neighborhood of
$[F]$. Thus \cite[Corollary~5.4]{GrothHilb} gives
\[
        T_{[F]}\operatorname{Hilb}^2(X)=H^0(F,\cN_{F/X}).
\]
The map $g$ takes the flag $F\subset V\subset X$ to
$\{s_0\}\subset S\subset Z$. Apply functoriality and local split exactness of the conormal
sequences \cite[Tags~\href{https://stacks.math.columbia.edu/tag/01R4}{01R4} and~\href{https://stacks.math.columbia.edu/tag/063N}{063N}]{Stacks}, dualize
and take sections on the affine scheme $F$. Since $g$ is
constant on $F$, the section $\delta g$ on $\operatorname{Hilb}^2(X)$
vanishes at $[F]$. Write $d_{[F]}(\delta g)$ for its differential
there, with values in $T_{s_0}Z\otimes\mathcal L_F$.
Reducing the row for $\{s_0\}\subset S\subset Z$ modulo constants
gives the following commutative diagram with exact rows.
\begin{equation}\label{eq:pr4-normal-diagram}
\begin{tikzcd}[column sep=3em,row sep=large]
0 \arrow[r] &
 T_{s_0}S\otimes \Bbbk'[F] \arrow[r] \arrow[d,"1\otimes\delta_F"'] &
 T_{[F]}\operatorname{Hilb}^2(X) \arrow[r] \arrow[d,"d_{[F]}(\delta g)"] &
 H^0(F,E|_F) \arrow[r] \arrow[d,"\bar\theta_F"] & 0 \\
0 \arrow[r] &
 T_{s_0}S\otimes\mathcal L_F \arrow[r,"d_{s_0}j\otimes 1"'] &
 T_{s_0}Z\otimes\mathcal L_F \arrow[r] &
 M_{s_0}\otimes\mathcal L_F \arrow[r] & 0 .
\end{tikzcd}
\end{equation}
To identify the middle arrow, let $I\subset \Bbbk'[X]$ be the ideal of $F$ and represent
a tangent vector by $\psi\colon I/I^2\to \Bbbk'[F]$. Consider the
corresponding deformation over $\Bbbk'[\epsilon]/(\epsilon^2)$.
With our sign convention $\varphi\in I$ restricts to
$\epsilon\psi(\varphi\bmod I^2)$ on this deformation. Since
$g|_F=s_0$, the middle arrow sends $\psi$ to
$\delta_F(\psi(g-s_0\bmod I^2))$ componentwise. This is precisely
$d_{[F]}(\delta g)(\psi)$. The right arrow is \eqref{eq:pr4-1} by
the definition of $\theta$.

At $t=0$ the point $[F]$ belongs to the zero scheme
$C\subset\operatorname{Hilb}^2(X)$ of $\delta f$.
The charts \eqref{eq:first-projection-chart} for $b=0$, $h=n$
show that $\operatorname{Hilb}^2(X)$ is smooth of dimension $2n$. The subscheme $C$ is smooth of dimension
$r$ and has codimension $2n-r=m-1$.
Hence $d_{[F]}(\delta f)$ is surjective. Omitting the component
corresponding to $a$ shows that $d_{[F]}(\delta g)$ is surjective.
The commutative diagram \eqref{eq:pr4-normal-diagram} then gives
surjectivity of $\bar\theta_F$. This map is an isomorphism since
both spaces
have dimension $2(n-r-1)=m-r-3$. Consequently $H^0(\theta|_F)$
is injective. For each $x\in F$, choose a nonzero element of
the socle of $\OO_{F,x}$. Lift a vector in the fiber $E_x$ to
the stalk of $E|_F$ at $x$, multiply by this element and extend
by zero on the other local factors of $F$. The product is
independent of the lift since the maximal ideal annihilates
the socle. As $E|_F$ is locally free, this gives an injection
$E_x\hookrightarrow H^0(F,E|_F)$ compatible with $\theta$.
Thus $\theta_x$ is injective on $D$, and its pullback $\theta_0$
is injective on fibers throughout $V$.

If $\theta=\theta_0$, translation identifies $\bar\theta_F$
with its value at $t=0$. The outer vertical arrows in
\eqref{eq:pr4-normal-diagram} are then surjective. Exactness
of the rows gives surjectivity of the middle vertical arrow.
By the Jacobian criterion $\mathcal H_2(g)$ is smooth along
$S$, of dimension $2n-(m-2)=r+1$.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr4-1}
\noindent\emph{The differential over the base.}

Write $g=(\operatorname{pr}_1,H)$ and $j=(s,j_H)$, where
$\operatorname{pr}_1\colon X\to\A^b_{\Bbbk}$ is the projection and
$j_H\colon S\to\A^\ell$ is the $\A^\ell$-component of $j$.

For a composition $\Phi$ of linear automorphisms
and shears of $Z\times\A^1$ over $\A^b_{\Bbbk}$, write
\[
 \Phi\circ f=(g',a'),\qquad
 g'=(\operatorname{pr}_1,H'),\qquad H'=(H'_1,\ldots,H'_\ell).
\]
We require that
\begin{equation}\label{eq:translated-fixed}
 \Phi|_Y=\mathrm{id}_Y,\qquad
 g'\text{ is finite},\qquad
 \eqref{eq:pr2-2}\text{ holds for }H'\text{ if }b>0.
\end{equation}
The differentials of the translations $\xi\mapsto\xi+te$
identify $T_{X/\Bbbk}|_V$ with $\operatorname{pr}_D^*(T_{X/\Bbbk}|_D)$.
With this identification, to obtain $\theta_0$ as the normal
map of $g'$ it suffices to arrange that
\begin{equation}\label{eq:translated-pullback}
 (dH')|_V=\operatorname{pr}_D^*((dH)|_D)
       \colon T_{X/\Bbbk}|_V\longrightarrow\OO_V^\ell.
\end{equation}
Indeed, $g'|_V=g|_V$ and the $\A^b_{\Bbbk}$-component of both morphisms
is $\operatorname{pr}_1$.

To determine $\ker\theta_x$ at a geometric point $x$
of $V$, we compare $d_xg(v)$ and $d_{\rho(x)}j(\zeta)$ for
$v\in T_xX$ and $\zeta\in T_{\rho(x)}S$. Since $g|_V=j\circ\rho$,
adding $(\eta,d_x\rho(\eta))$ with $\eta\in T_xV$ to $(v,\zeta)$ leaves
$d_xg(v)-d_{\rho(x)}j(\zeta)$ unchanged. We therefore put
\[
 \mathcal T=(T_{X/\Bbbk}|_V\oplus\rho^*T_{S/\Bbbk})/
       \{(\eta,d\rho(\eta))\mid \eta\in T_{V/\Bbbk}\}.
\]
The graph of $d\rho$ is a subbundle of rank $r+1$, so
$\mathcal T$ is a vector bundle of rank $n$ on $V$.
Write $[v,\zeta]$ for the class of $(v,\zeta)$ modulo this graph.

The $\A^b_{\Bbbk}$-component of $dg(v)-dj(\zeta)$ defines the homomorphism
\[
 \mathcal T\longrightarrow\OO_V^b,\qquad
 [v,\zeta]\longmapsto d\operatorname{pr}_1(v)-ds(\zeta).
\]
Let $J$ be its kernel. Thus $[v,\zeta]$ belongs to $J$ precisely
when $dg(v)$ and $dj(\zeta)$ have the same $\A^b_{\Bbbk}$-component.
Since $d\operatorname{pr}_1$ is surjective, so is the
homomorphism $\mathcal T\to\OO_V^b$. Hence $\rk J=n-b=h$.
For $b=0$ we have $J=\mathcal T$.

The $\A^\ell$-component of $dg(v)-dj(\zeta)$ defines a homomorphism
$\mathcal T\to\OO_V^\ell$. Denote its restriction to $J$ by
\begin{equation}\label{eq:translated-L}
 L\colon J\longrightarrow\OO_V^\ell,\qquad
 [v,\zeta]\longmapsto dH(v)-dj_H(\zeta).
\end{equation}

Let $x$ be a geometric point of $V$. Since the $\A^b_{\Bbbk}$-component
of $d_xg(v)-d_{\rho(x)}j(\zeta)$ vanishes for $[v,\zeta]\in J_x$, we have
\[
 [v,\zeta]\in\ker L_x\quad\Longleftrightarrow\quad
 d_xg(v)=d_{\rho(x)}j(\zeta).
\]
It follows that the homomorphism $J\to E$, $[v,\zeta]\mapsto v\bmod T_{V/\Bbbk}$,
induces a linear map
\[
 \ker L_x\longrightarrow\ker\theta_x,\qquad
 [v,\zeta]\longmapsto v\bmod T_xV.
\]

This map is an isomorphism. To construct its inverse, let
$v\bmod T_xV\in\ker\theta_x$. Then $d_xg(v)$ lies in the
image of $d_{\rho(x)}j$.
Since $j$ is an embedding, there is a unique $\zeta\in T_{\rho(x)}S$
such that $d_xg(v)=d_{\rho(x)}j(\zeta)$. Replacing $v$ by $v+\eta$
with $\eta\in T_xV$ replaces $\zeta$ by $\zeta+d_x\rho(\eta)$, since
$g|_V=j\circ\rho$. Thus
$v\bmod T_xV\mapsto[v,\zeta]$ gives a well-defined inverse.

Since $\rho=\pi\times\operatorname{id}_{\A^1}$, the differential
$d\rho$ is constant in $t$ under translation. The same holds
for $d\operatorname{pr}_1$ and, by \eqref{eq:pr3-2} and
\eqref{eq:pr3-6}, for $ds$ and $dj_H$. Thus the graph of
$d\rho$ and the homomorphism $\mathcal T\to\OO_V^b$ are
pulled back from $D$. In particular,
$J=\operatorname{pr}_D^*(J|_D)$. Put
\[
 L_0=\operatorname{pr}_D^*(L|_D)\colon J\to\OO_V^\ell.
\]
For every geometric point $x$ of $D$, Lemma~\ref{lem:pr4-1}
gives $\ker\theta_x=\ker(\theta_0)_x=0$. Since
$\ker L_x\simeq\ker\theta_x$, the restriction $L|_D$ is
injective on every geometric fiber. Hence so is its pullback
$L_0$ on $V$.

Condition \eqref{eq:translated-pullback} is equivalent to
\[
 \left.d(H'-H)\right|_V
 =\operatorname{pr}_D^*((dH)|_D)-(dH)|_V
 \colon T_{X/\Bbbk}|_V\longrightarrow\OO_V^\ell.
\]
The right-hand side vanishes at $t=0$. It also vanishes on $T_{V/\Bbbk}$,
since $d(H|_V)=dj_H\circ d\rho$ is constant in $t$.
Thus it induces a homomorphism
$\Delta_H\colon E\to\OO_V^\ell$ with $\Delta_H|_D=0$.
The terms involving $dj_H$ cancel in $L_0-L$, so
\[
 (L_0-L)([v,\zeta])=\Delta_H(v\bmod T_{V/\Bbbk}).
\]

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr4-2}
\noindent\emph{Injectivity on normal spaces.}

\begin{lemma}\label{lem:extended-injective}
Let $(f,w)$ be as in \eqref{eq:translated-data} over $\Bbbk$ with
$f=(g,a)$ satisfying \eqref{eq:translated-normalized}. Let $J$ be the kernel on
$\mathcal T$ of $[v,\zeta]\mapsto d\operatorname{pr}_1(v)-ds(\zeta)$
as in \eqref{eq:translated-L}. There is a composition
$\Phi$ of linear automorphisms and shears of $Z\times\A^1$
over $\A^b_{\Bbbk}$ satisfying \eqref{eq:translated-fixed} and the following
two conditions.
\begin{enumerate}
\item Along $D$ we have
\[
 \left.d(\Phi\circ f)\right|_D=(df)|_D
 \colon T_{X/\Bbbk}|_D\longrightarrow\OO_D^{m-1}.
\]
\item Write $j=(s,j_H)$ and $\Phi\circ f=(\operatorname{pr}_1,H',a')$.
The homomorphism
\[
 L'\colon J\longrightarrow\OO_V^\ell,\qquad
 [v,\zeta]\longmapsto dH'(v)-dj_H(\zeta)
\]
is injective on every geometric fiber.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $x$ be a geometric point of $V$ with $t(x)\ne0$ and put
$y=f(x)$. Since $x\notin D$, the geometric fiber of $f$ over
$y$ has length one by Lemma~\ref{lem:extended-image}. Thus $\ker d_xf$, the tangent
space to this fiber at $x$, is zero. By the same lemma,
$f|_V\colon V\to Y$ is an isomorphism over $t\ne0$, so
$d_xf(T_xV)=T_yY$. Hence $d_xf$ induces an injection
\[
 E_x=T_xX/T_xV\hookrightarrow
 T_y(Z\times\A^1)/T_yY,\qquad
 v\bmod T_xV\longmapsto d_xf(v)\bmod T_yY.
\]
If an automorphism $\Phi$ of $Z\times\A^1$ restricts to the
identity on $Y$, then $d_y\Phi$ induces an automorphism of
$T_y(Z\times\A^1)/T_yY$. Thus $d_x(\Phi\circ f)$ also induces
an injection on normal spaces.

Let $U_L$ be the open subset of $\PP(J)$ defined by
\[
  U_L=\{(x,[\xi])\in\PP(J)\mid L_x(\xi)\ne0\}.
\]
Consider the morphism
\[
 \lambda_L\colon U_L\longrightarrow\PP^{\ell-1},
 \qquad (x,[\xi])\longmapsto[L_x(\xi)].
\]
Since $\dim V=r+1$ and $\rk J=h$, we have
$\dim U_L\le\dim\PP(J)=r+h\le\ell-1$. The fiber dimension
theorem shows that $\lambda_L^{-1}([\nu])$ is finite or empty
for general $[\nu]\in\PP^{\ell-1}$. Choose a nonzero vector $\nu=(\nu_1,\ldots,\nu_\ell)\in \Bbbk^\ell$
such that its line $[\nu]$ satisfies this condition and
$[\nu_1:\cdots:\nu_d]$ belongs to the open set $W_d$ of
Lemma~\ref{lem:extended-coordinates}. By that lemma, projection
of the first $d$ coordinates of $H$ along
$(\nu_1,\ldots,\nu_d)$, over $\A^b_{\Bbbk}$, embeds $S$
and is finite on $Y$. Choose a surjective linear map
$\A^\ell\to\A^{\ell-1}$ with kernel $\Bbbk\nu$. Its product with
$\mathrm{id}_{\A^b_{\Bbbk}}$ gives a projection
$p_\nu\colon Z\to\A^b_{\Bbbk}\times\A^{\ell-1}_{\Bbbk}$ which therefore embeds $S$.

Lift $t,\alpha,\beta$ from $p_\nu(S)$ to polynomials in the
retained coordinates and denote their pullbacks to $Z$ by
$T,\widetilde\alpha,\widetilde\beta$. Put
\[
 F=a^2-\widetilde\alpha T a-\widetilde\beta T^2.
\]
By \eqref{eq:pr3-4}, the equations of $S$ in $Z$ together with
$F=0$ define $Y$ in $Z\times\A^1$.
For $\lambda\in \Bbbk$ the shear
$H\mapsto H+\lambda\nu T F$ fixes $Y$ and has identity
differential along $Y\cap\{t=0\}$. Since projection of the first $d$ coordinates along
$(\nu_1,\ldots,\nu_d)$ over $\A^b_{\Bbbk}$ is finite on $Y$, we can
modify this shear in coordinates adapted to $\nu$ as in
the construction following Lemma~\ref{lem:pr1-2}. In \eqref{eq:pr1-2} use powers
of monic equations on $Y$ with exponents at least two, so that
the modification agrees with the shear on the first infinitesimal
neighborhood of $Y$. By Lemma~\ref{lem:pr1-2} we can choose the
exponents successively so that \eqref{eq:translated-fixed} holds.
For this $\lambda$ denote the modified composition by $\Phi$
and write $\Phi\circ f=(g',a')$. Then $\left.d(\Phi\circ f)\right|_D=(df)|_D$, and
\eqref{eq:translated-L} for the new $g'$ reads
\[
 L'_x([v,\zeta])=L_x([v,\zeta])+\lambda\nu\,t(x)\,d_x(F\circ f)(v).
\]

Suppose $0\ne[v,\zeta]\in\ker L_x$. Then $t(x)\ne0$ since
$L|_D$ is injective on fibers. We have
$d_xg(v)=d_{\rho(x)}j(\zeta)$ and $v\notin T_xV$ by the
identification $\ker L_x\simeq\ker\theta_x$ following
\eqref{eq:translated-L}. Thus $d_xf(v)$ belongs to
$T_{f(x)}(S\times\A^1)$. Since $t(x)\ne0$, the injection
on normal spaces induced by $d_xf$ sends $v\bmod T_xV$ to
a nonzero class in $T_{f(x)}(Z\times\A^1)/T_{f(x)}Y$.
Hence $d_x(F\circ f)(v)\ne0$.
Every $\lambda\ne0$ therefore makes $L'_x([v,\zeta])$ nonzero.

If $L_x([v,\zeta])\ne0$, then $L'_x([v,\zeta])=0$ is possible only
if the line spanned by $[v,\zeta]$ belongs to $\lambda_L^{-1}([\nu])$.
Each of these finitely many lines excludes at most one scalar.
Since $\Bbbk$ is infinite, we can choose $\lambda\in \Bbbk^\times$
avoiding them all.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr4-3}
\noindent\emph{The normal map along the translates.}

\begin{lemma}\label{lem:extended-normal}
Let $(f,w)$ be as in \eqref{eq:translated-data} over $\Bbbk$ with
$f=(g,a)$ satisfying \eqref{eq:translated-normalized}. Suppose that the homomorphism
$L\colon J\to\OO_V^\ell$ in \eqref{eq:translated-L} is injective
on each geometric fiber. Then there exists a composition $\Phi$
of linear automorphisms and shears of $Z\times\A^1$
over $\A^b_{\Bbbk}$ satisfying \eqref{eq:translated-fixed} such that, writing
$\Phi\circ f=(\operatorname{pr}_1,H',a')$, we have
\[
 (dH')|_V=\operatorname{pr}_D^*((dH)|_D).
\]
In particular the normal map of
$(\operatorname{pr}_1,H')$ equals $\theta_0$.
\end{lemma}

\begin{proof}
\emph{The retained rows.}
The rows of a general matrix $A\in\operatorname{GL}_\ell(\Bbbk)$
give linear coordinates $AH$. We shall change one of them
at a time, keeping the conditions \eqref{eq:pr2-2} in the original
coordinates when $b>0$. The first $d$ entries of each column of
$A^{-1}$ represent a point of the open set $W_d$ in
Lemma~\ref{lem:extended-coordinates}. Thus projection of the first
$d$ coordinates along this vector over $\A^b_{\Bbbk}$ embeds $S$
and is finite on $Y$. For row $i$ we may thus apply Lemma~\ref{lem:pr1-2}
in the linear coordinates $\widetilde z_j$ adapted
to column $i$ of $A^{-1}$. The projection of the first $d$
coordinates along the first $d$ entries of that column factors
through the projection omitting $(AH)_i$. Hence the latter
projection embeds $S$ over $\A^b_{\Bbbk}$ and, with $a$ retained, embeds
$Y$ by \eqref{eq:pr3-4}.

Write $A_j$ for row $j$ of $A$. The shear changing row $i$
adds a multiple of
$A^{-1}e_i$ in the original coordinates, where $e_i$ is the
$i$th standard basis vector. At step $i$ we shall already have
replaced the first
$i-1$ rows of $AL$ by those of $AL_0$. With row $i$ omitted
the map on $J$ is therefore
\[
 L_{A,i}=\bigl((A_jL_0)_{j<i},(A_jL)_{j>i}\bigr).
\]
Here $L$ denotes the map before any exchanges. For each
$1\le i\le\ell$, consider the closed subscheme
\[
 \mathcal K_i=\{(A,x,[\xi])\in\operatorname{GL}_\ell\times\PP(J)
                           \mid L_{A,i,x}(\xi)=0\}.
\]
For fixed $(x,[\xi])$, these equations are nonzero linear forms
in distinct rows of $A$ since $L_x$ and $(L_0)_x$ are injective.
Hence each nonempty fiber of $\mathcal K_i\to\PP(J)$ has
codimension $\ell-1$ in $\operatorname{GL}_\ell$. It follows that
\[
 \dim\mathcal K_i-\dim\operatorname{GL}_\ell
    \le \dim\PP(J)-(\ell-1)=r+h-(\ell-1)=2r+2-n.
\]
For general $A$, the fiber $\mathcal K_{i,A}$ is empty when
$n>2r+2$ and finite when $n=2r+2$. Put
\[
 V_0=(D\times\{0\})\cup\rho^{-1}(C_0\times\A^1).
\]
Both terms have dimension at most $r$ since $\rho$ is finite and
$\dim C_0\le r-1$. Replacing $\PP(J)$ by $\PP(J|_{V_0})$ in
the dimension estimate gives
\[
 \dim(\mathcal K_i\times_{\PP(J)}\PP(J|_{V_0}))
       \le\dim\operatorname{GL}_\ell+2r+1-n.
\]
We can therefore choose $A$ over $\Bbbk$ with all these fiber bounds
such that $\mathcal K_{i,A}$ misses $\PP(J|_{V_0})$ for every $i$.

\smallskip
\noindent\emph{The exceptional lines.}
For row $i$ let $g_{-i}$ be the current morphism
$(\operatorname{pr}_1,AH)$ with component $(AH)_i$ omitted, and put
$f_{-i}=(g_{-i},a)$. Let $S_{-i}$ be the image of $S$ in
$\A^b_{\Bbbk}\times\A^{\ell-1}_{\Bbbk}$ under the projection omitting $(AH)_i$.
Let $Y_{-i}$ be the image of $Y$ under the same projection
with $a$ retained. Both projections restrict to embeddings
by the choice of $A$. The argument following \eqref{eq:translated-L}
identifies $\ker L_{A,i,x}$ with the kernel of the normal
map of $g_{-i}$ at $x$. Thus this normal map
is injective off the finite image of $\mathcal K_{i,A}\to V$.
Compose the equations of $S_{-i}$ with $g_{-i}$ and restrict
their differentials to $V$. These sections therefore generate
$E^\vee$ there. At an exceptional point the kernel of this normal
map is a line, since a kernel of dimension at least two would give
infinitely many projective vectors. We show that an equation of
$Y_{-i}$ detects this line after a possible change of $a$.

Use the isomorphism $S\to S_{-i}$ to regard $\alpha,\beta,t$
as functions on $S_{-i}$. Lift them to polynomials
$\alpha_i,\beta_i,t_i$ on $\A^b_{\Bbbk}\times\A^{\ell-1}_{\Bbbk}$ and put
\[
                       F_i=a^2-\alpha_i t_i a-\beta_i t_i^2.
\]
By \eqref{eq:pr3-4}, the equations of $S_{-i}$ and $F_i=0$
define $Y_{-i}$. The equations of $S$ and the pullback of $F_i$
under the projection omitting $(AH)_i$ define $Y$.

Let $x$ be an exceptional geometric point. Since $x\notin V_0$,
we have $t(x)\ne0$ and $\pi$ is \'etale at $\operatorname{pr}_D(x)$.
As shown in the proof of Lemma~\ref{lem:extended-injective},
$d_xf$ induces an injection
\[
 E_x\hookrightarrow T_{f(x)}(Z\times\A^1)/T_{f(x)}Y.
\]
This remains true after each row exchange since it fixes $Y$.
Fix a finite set of generators of the ideal of $S$ in $Z$.
If $d_x(F_i\circ f_{-i})$ vanishes on the exceptional line at
$x$, the pullback by $g$ of at least one of these generators
must have nonzero differential on the line.

For any linear combination $P$ of the generators, the shear
$a\mapsto a+P(g)$ leaves $g$ unchanged and adds
\[
                 t(2w_0-\alpha)\,d(P\circ g)
\]
to $d(F_i\circ f_{-i})$ along $V$, since $P(g)|_V=0$ and
$a|_V=tw_0$. The factor $t(2w_0-\alpha)$ is nonzero at $x$.
Thus the coefficients for which the new differential vanishes
on the line at $x$ form either the empty set or an affine
hyperplane. Since $\Bbbk$ is infinite and there are only finitely
many exceptional points, we can choose $P$ over $\Bbbk$ so that
the new differential is nonzero on every exceptional line.
We may repeat this preparation before each exchange.

\smallskip
\noindent\emph{Changing one row of the differential.}
Choose generators of the ideal of $Y_{-i}$ in
$\A^b_{\Bbbk}\times\A^{\ell-1}_{\Bbbk}\times\A^1$. Compose each generator with
$f_{-i}$ and restrict its differential to $V$. Since the
composites vanish on $V$, these differentials give sections
of $E^\vee$. They now generate $E^\vee$ everywhere and hence,
since $V$ is affine, generate its module of sections. By the definition of $\Delta_H$ after
\eqref{eq:translated-L}, the desired change in row $i$
of $A\,dH$ is the section $A_i\Delta_H$ of $E^\vee$, which
vanishes at $t=0$.
Dividing by $t$, expressing the quotient in these generators and
multiplying back by $t$ gives coefficients in $t\,\Bbbk[V]$. They
belong to $\Bbbk[Y]$ by Lemma~\ref{lem:extended-image}
and lift to polynomials
in the retained coordinates, since $Y\to Y_{-i}$ is an isomorphism.
To row $i$ add the sum of these lifts times the corresponding
equations of $Y_{-i}$. This shear fixes $Y$. Since the pullbacks
of these equations by $f_{-i}$ vanish on $V$, the shear adds
$A_i\Delta_H$ to the differential of row $i$ along $V$.
As in the construction following Lemma~\ref{lem:pr1-2}, use powers of monic
equations on $Y$ in \eqref{eq:pr1-2} with exponents at least
two. The modified shear agrees with the shear on the first
infinitesimal neighborhood of $Y$, so it has the same
differential along $Y$. By Lemma~\ref{lem:pr1-2} we can choose
the exponents successively to preserve the finiteness conditions. After the last exchange, $dH$ on $V$
is constant in $t$, so $\theta=\theta_0$.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr4-4}
\noindent\emph{The fibers over the translated family.}

\begin{lemma}\label{lem:extended-jets}
Let $(f,w)$ be as in \eqref{eq:translated-data} over $\Bbbk$ with
$f=(g,a)$ satisfying \eqref{eq:translated-normalized}. Suppose that
$(dH)|_V=\operatorname{pr}_D^*((dH)|_D)$. For any integers
$q,M\ge1$ there is a family
$\Phi_\lambda\circ f=(g_\lambda,a_\lambda)$ as in
Lemma~\ref{lem:pr1-3} on $X\setminus V$, with
$g_\lambda=(\operatorname{pr}_1,H_\lambda)$. Each
$\Phi_\lambda$ fixes the first infinitesimal neighborhood of $Y$,
and the order-$q$ jet evaluation of $(H_\lambda,a_\lambda)$
at any $1\le u\le M$ distinct geometric points of $X\setminus V$
has surjective differential everywhere. Each $g_\lambda$ is
finite and \eqref{eq:pr2-2} is preserved for $b>0$.
For general $\lambda$, the scheme
\[
  (X\setminus V)\times_{g_\lambda,Z,j} S
\]
is finite over the residue field of $\lambda$ and is empty
if $n>2r+2$. At each of its
geometric points $(x,(c,t))$ we have $t\ne0$, $c\notin C_0$
and $d_xg_\lambda$ injective. For $b>0$, $d_{(c,t)}s$ is also
injective.
\end{lemma}

\begin{proof}
Besides the base coordinates, $f$ has $\ell+1>h$ components.
For a general direction in the $(H,a)$-coordinates, the first
$d$ entries span a line in the open set $W_d$ of
Lemma~\ref{lem:extended-coordinates}. Indeed, applying
Lemma~\ref{lem:extended-bounds} to $(s,z,t)$ as in the proof
of Lemma~\ref{lem:extended-coordinates} shows that projection
of the first $d$ coordinates along a general line over $\A^b_{\Bbbk}$
embeds $S$. Composing with the finite morphism
$q_Y\colon Y\to S$ gives a finite morphism on $Y$. It factors through projection
along the chosen direction in the $(H,a)$-coordinates, so this
projection is also finite on $Y$. Fix an algebraically
closed extension $K/\Bbbk$ and a point $(b',y')\in
(\A^b_{\Bbbk}\times\A^{\ell+1}_{\Bbbk})(K)\setminus Y(K)$.
The morphism
\[
 Y_{b'}\longrightarrow\PP^\ell_K,\qquad
 (b',y)\longmapsto[y-y']
\]
from the fiber of $Y_K\to \A^b_K$ has image of dimension at most
$\dim Y=r+1<\ell$. The complement of its closure consists of
lines along which projection separates $(b',y')$ from $Y_K$.
Intersecting finitely many such opens proves the separation
condition in Lemma~\ref{lem:pr1-3}.
Fix any tuple of at most $M$ distinct points of $(X\setminus V)(K)$.
By Lemma~\ref{lem:extended-image}, $f^{-1}(Y)=V$ and
every geometric fiber of $f$ meeting $X\setminus V$ has
length one. Thus $f$ separates these
points and is injective on their tangent spaces.
It therefore embeds the union of their infinitesimal
neighborhoods.
Apply Lemma~\ref{lem:pr1-3} with $c=\ell+1$, using
\eqref{eq:pr2-2} when $b>0$ and the single finite map $g$
when $b=0$. It gives the family $\Phi_\lambda$ over a nonempty
open subset $\Omega$ of an affine space. Each $\Phi_\lambda$ fixes
the first infinitesimal neighborhood of $Y$, so $f|_V$ and
$(df)|_V$ are unchanged.

Write $j=(s,j_H)$ and $g_\lambda=(\operatorname{pr}_1,H_\lambda)$.
The scheme
\[
 T=(X\setminus V)\times_{\A^b_{\Bbbk}} S
\]
parametrizes pairs $(x,s_0)$ with $\operatorname{pr}_1(x)=s(s_0)$.
In $\Omega\times T$ let $\mathcal A$ be the incidence scheme
defined by
\[
 H_\lambda(x)=j_H(s_0),\qquad s_0=(c,t)\in S.
\]
The morphism $T\to S$ is the restriction of the projection
$S\times\A^h\to S$ to an open subscheme. For each geometric point
$(x,s_0)$ of $T$, evaluation at $x$ of $H_\lambda$ is smooth
as a morphism from the parameter space to $\A^\ell$, since
the differential of jet evaluation is surjective. Thus every
nonempty fiber of $\mathcal A\to T$ has codimension $\ell$
in the parameter space. Since $\dim T\le h+r+1$,
\eqref{eq:incidence-dimension} gives
\begin{equation}\label{eq:pr4-2}
 \dim\mathcal A-\dim \Omega\le h+r+1-\ell=2r+2-n.
\end{equation}
Here $\mathcal A_\lambda$ is precisely
$(X\setminus V)\times_{g_\lambda,Z,j} S$. Thus for general
$\lambda$ it is empty when $n>2r+2$ and has dimension at most
zero when $n=2r+2$. In either case it is finite.

Let $S_0$ be the union of $C\times\{0\}$ and $C_0\times\A^1$.
For $b>0$, include in $S_0$ also the closed subscheme of $S$
defined by the maximal minors of $ds\colon T_{S/\Bbbk}\to\OO_S^b$.
The first two loci have dimension at most $r$ since
$\dim C_0\le r-1$. For $b>0$, Lemma~\ref{lem:extended-bounds}
implies that the locus where $ds$ fails to be
injective has dimension at most $r$. Thus $\dim S_0\le r$. Repeating the calculation
of \eqref{eq:pr4-2} with $T\times_S S_0$ in place of $T$,
we use $\dim(T\times_S S_0)\le h+r$ and obtain
\[
 \dim(\mathcal A\times_S S_0)\le\dim \Omega+2r+1-n<\dim \Omega.
\]
Let $\mathcal A'\subset\mathcal A$ be cut out by the $h\times h$
minors of the vertical differential
$d_xH_\lambda|_{\ker d_x\operatorname{pr}_1}$. For fixed
$(x,s_0)$ the value of $H_\lambda$ and this $\ell\times h$
matrix are the projection of the first jet onto
$\A^\ell\times\operatorname{Mat}_{\ell,h}$. The closed subscheme
of matrices of rank less than $h$ has codimension $\ell-h+1$.
Indeed, sending a rank-$i$ matrix to its image maps the rank-$i$
stratum to $\operatorname{Gr}(i,\ell)$ with fibers isomorphic to
the open subset of $i\times h$ matrices of rank $i$. The dimension
$i(\ell-i)+ih$ is largest at $i=h-1$ for $0\le i<h$.
Since first jet evaluation is smooth, we obtain
\[
 \dim\mathcal A'\le \dim \Omega+2r+2-n-(\ell-h+1)<\dim \Omega.
\]
Remove from $\Omega$ the closures of the images of
$\mathcal A\times_S S_0$ and $\mathcal A'$. Then every additional point $x$ satisfies
$\ker d_xg_\lambda=0$ and hence is reduced in its fiber.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:extended}]
Lemmas~\ref{lem:extended-image}, \ref{lem:extended-common}
and~\ref{lem:extended-coordinates} give (\ref{prop:extended:1})
with $g$ finite and \eqref{eq:pr2-2} preserved for $b>0$.
Lemma~\ref{lem:extended-injective} makes $L$ injective on
each geometric fiber. Lemma~\ref{lem:extended-normal} then
gives $(dH)|_V=\operatorname{pr}_D^*((dH)|_D)$ and hence
$\theta=\theta_0$. Apply Lemma~\ref{lem:extended-jets}
and choose a general parameter, retaining the notation $f,g$.
The restriction of $f$ and its differential along $V$ are
unchanged. We can therefore apply Lemma~\ref{lem:extended-jets}
again for any $q,M\ge1$.

By Lemma~\ref{lem:pr4-1}, the normal map
$\theta=\theta_0$ is injective on geometric fibers. Its dual
surjects onto $\mathcal I_V/\mathcal I_V^2$, where $\mathcal I_V$
is the ideal of $V$ in $X$. Nakayama's lemma shows that the
equations of $g^{-1}(S)$ generate $\mathcal I_V$ near $V$.
It follows that each fiber of $\rho$ is a union of whole local
factors of the corresponding fiber of $g$. The family gives an
embedding
$S\hookrightarrow \mathcal H_2(g)$, since $S$ is closed in $Z$ and $\mathcal H_2(g)$
is separated over $Z$. Since $C$ is smooth of dimension $r$,
$S=C\times\A^1$ is smooth of dimension $r+1$.
By Lemma~\ref{lem:pr4-1}, $\mathcal H_2(g)$ is also smooth
of dimension $r+1$ along the image of $S$. Thus this image
is open as well. On $S$ the remaining equation $\delta a=0$ for
$\mathcal H_2(f)$ is $t=0$, since $\delta w_0$ is a basis of the
quotient by constants. Every length-two subscheme in a fiber of
$f$ occurs in this family at $t=0$. Hence
$\mathcal H_2(f)=C\times\{0\}$.

Since $\mathcal H_2(g)\setminus S$ is projective over $Z$,
its image is closed in $Z$.
For a geometric point $s_0\in S$, the fiber
$\rho^{-1}(s_0)$ contains only one length-two subscheme, namely
itself. If $s_0\notin W$, this is the whole fiber of $g$
over $j(s_0)$, since it is a union of local factors and there
are no other points in the fiber. If $s_0\in W$, each
additional point of $g^{-1}(j(s_0))$ and a point of
$\rho^{-1}(s_0)$ together form another length-two subscheme of that
fiber of $g$. This proves \eqref{eq:pr4-3}.
For each $q,M\ge1$, the family of Lemma~\ref{lem:extended-jets}
fixes the first infinitesimal neighborhood of $Y$, so the
restrictions of $f$ and $df$ along $V$ are unchanged. The lemma
gives the estimates for the number of additional points and shows
that these points are reduced
in the fibers for general $\lambda$. The arguments for the local
factors and \eqref{eq:pr4-3} therefore apply to $g_\lambda$,
proving part~(\ref{prop:extended:4}).
\end{proof}

\subsection{Recovery of the next coordinate while preserving finiteness}
\label{sec:pr5}\label{subsec:relative-insertion}

Let $\Bbbk$ be an infinite field and suppose that
$r=2n-m+1\ge1$ and $n\ge2r+2$. Proposition~\ref{prop:extended}
has two applications. When $h$ coordinates on $\A^n$ remain to
be recovered and $2\le h\le r+1$, we keep the other $n-h$
coordinates fixed. We recover one more coordinate and retain the
finite morphisms needed for the next step. At $h=1$ we compare
two embeddings with the same first $m-1$ components. We can
change all these components simultaneously in both embeddings,
so we apply the proposition again with $b=0$.

\begin{lemma}\label{lem:relative-insertion}
Let $\Bbbk$ be infinite, $r=2n-m+1\ge1$, $n\ge2r+2$ and
$2\le h\le r+1$. Put $b=n-h$, $\ell=m-b-2$ and
$X=\A^b_{\Bbbk}\times\A^h_{\Bbbk}$.
Let $L_1,\ldots,L_{h-2}$ be linear forms on $\A^h_{\Bbbk}$
spanning a space of dimension $h-2$. For $h=2$ the list
is empty. Suppose that
\[
 (b_1,\ldots,b_b,H_1,\ldots,H_\ell,a,w)\colon
 X\hookrightarrow\A^b_{\Bbbk}\times\A^{\ell+2}_{\Bbbk}
\]
is an embedding and that the morphisms
$(b_1,\ldots,b_b,H_1,\ldots,H_{\ell-j},L_1,\ldots,L_j)$
are finite for $0\le j\le h-2$. By linear automorphisms
and shears over $\A^b_{\Bbbk}$ on $X$ and $\A^b_{\Bbbk}\times\A^{\ell+2}_{\Bbbk}$ we can make
one more coordinate $u$ on $X$ a component of the embedding.
If $h\ge3$, we can retain $L_2,\ldots,L_{h-2}$ among the
remaining coordinates on $X$. The new embedding then satisfies
\eqref{eq:pr2-2} over $\A^b_{\Bbbk}\times\A^1_{\Bbbk}$ with base coordinates
$(b_1,\ldots,b_b,u)$, with $(h,\ell)$ replaced by
$(h-1,\ell-1)$ and with the list $L_2,\ldots,L_{h-2}$. If $h=2$, the new
embedding admits a finite projection omitting one of the
components other than $(b_1,\ldots,b_b,u)$.
\end{lemma}

The second projection may identify points of the translated
family with points outside it. In the notation of
Proposition~\ref{prop:extended}, \eqref{eq:pr4-3} identifies
the support of $S\times_Z E_g$ with $W$. In the proof of
Lemma~\ref{lem:pr5-1} we choose $u$ to agree with $w$ on
$V\times_S(S\times_Z E_g)$. Three shears will then reduce the
replacement of the last component to Lemma~\ref{lem:pr1-1}.

Put $H=(H_1,\ldots,H_\ell)$, $g=(b_1,\ldots,b_b,H)$ and $f=(g,a)$.
By \eqref{eq:pr2-2} with $j=0$, the map $g$ is finite and
hence so is $f$. Apply Lemma~\ref{lem:pr2-1} with $N=\ell+1$,
using the rings in \eqref{eq:pr2-2} for \eqref{eq:pr2-1-finite-rings}.
Its numerical hypothesis holds since $2N-b-3h=n-2r>0$.
Retain the notation $(f,w)$, with $f=(g,a)$, for the new
embedding. Put $C=\mathcal H_2(f)$ and let
$\pi\colon D\to C$ be the universal family.

When $C\ne\varnothing$, choose a general vector $e\in \Bbbk^n$
as in Subsection~\ref{sec:pr3}. Identify $V=D\times\A^1$ with
its image in $X$ by \eqref{eq:pr3-1}. Put $S=C\times\A^1$
and $\rho=\pi\times\mathrm{id}_{\A^1}\colon V\to S$.
For this $e$ apply Proposition~\ref{prop:extended} over $\A^b_{\Bbbk}$.
Put $Z=\A^b_{\Bbbk}\times\A^\ell_{\Bbbk}$ and let $j\colon S\hookrightarrow Z$
be the embedding given by the proposition. Write $t$ for the
coordinate on $\A^1$ and pull $w_0=w|_D$ back to $V$ by the
first projection. Then $a|_V=tw_0$. By Lemma~\ref{lem:extended-class}
a shear over $f$ gives $w|_V=w_0$.

For $u\in \Bbbk[X]$ let $\mu_u\in \Bbbk[S]$ denote the coefficient of
$w_0$ in $u|_V$ in the basis $1,w_0$ of $\Bbbk[V]$ over $\Bbbk[S]$.
Thus $\delta u|_S=\mu_u\,\delta w_0$, with $\mu_a=t$
and $\mu_w=1$.

For $E_g$ as in Proposition~\ref{prop:extended}(\ref{prop:extended:3})
we need
\[
  \mu_u|_{S\times_Z E_g}=1.
\]

\begin{lemma}\label{lem:pr5-1}
Let $(g,a,w)$ satisfy the hypotheses of
Lemma~\ref{lem:relative-insertion} over an infinite field $\Bbbk$,
where $g=(b_1,\ldots,b_b,H_1,\ldots,H_\ell)$.
Suppose $f=(g,a)$ has $C=\mathcal H_2(f)\ne\varnothing$ and
satisfies the conclusions of Proposition~\ref{prop:extended} over $\A^b_{\Bbbk}$.
Let $V\to S$ be its translated family, with $a|_V=tw_0$
and $w|_V=w_0$. There is a coordinate $u$ on $X$ over $\A^b_{\Bbbk}$,
obtained by a linear change and a shear, such that the
coefficient $\mu_u$ of $w_0$ in $u|_V$ satisfies
\[
     \mu_u-1\in\operatorname{im}\bigl(I(E_g)\xrightarrow{\ j^*\ } \Bbbk[S]\bigr).
\]
Here $I(E_g)$ is the ideal of $E_g$ in $\Bbbk[Z]$, and $j^*$ is
restriction along $j\colon S\hookrightarrow Z$.
If $h\ge3$, we can choose $u$ so that
$u,L_2,\ldots,L_{h-2}$ are part of a system of coordinates over $\A^b_{\Bbbk}$
and $\Bbbk[X]$ is finite over each ring in \eqref{eq:pr2-2} with
index $i\ge1$ and $L_1$ replaced by $u$.
\end{lemma}

\begin{proof}
Put
\[
  W^+=S\times_Z E_g,\qquad V^+=V\times_S W^+.
\]
By \eqref{eq:pr4-3}, $W^+$ is a finite $\Bbbk$-scheme with
support $W$. Since $\rho$ is finite, $V^+$ is finite over $\Bbbk$.
By Proposition~\ref{prop:extended}(\ref{prop:extended:3}),
for every geometric point $s_0$ of $W^+$ we have
\[
  (\rho|_{V^+})^{-1}(s_0)=\rho^{-1}(s_0)
  \subsetneq g^{-1}(j(s_0)).
\]
We shall construct a coordinate $u$ on $X$ over $\A^b_{\Bbbk}$ such that
$u|_{V^+}=w_0|_{V^+}$.

The common kernel of the $h-2$ linear forms $L_i$ on $\Bbbk^h$
has dimension two. For $h=2$ this kernel is $\Bbbk^2$.
Projection over $\A^b_{\Bbbk}$ along a general direction in this kernel
separates the geometric points of $V^+$, since two distinct points
above the same base point exclude only their secant direction.
The projection $V\to\A^b_{\Bbbk}$ is $s\circ\rho$ with $s$ as in
\eqref{eq:pr3-2}. For every geometric point $x$ of $V^+$ we
have $\rho(x)\in W$. By Proposition~\ref{prop:extended}(\ref{prop:extended:3}),
$\rho$ is \'etale at $x$ and $d_{\rho(x)}s$ is injective.
Hence $d_x(s\circ\rho)$ is injective.
Thus the projection is injective on the tangent spaces of $V^+$ as
well. Its restriction to $V^+$ is an embedding, as we see
after extension to an algebraic closure by applying Nakayama's
lemma to the local factors of the finite algebras. Since $\Bbbk$ is
infinite, the complement of the finitely many excluded points
in $\PP(\bigcap_i\ker L_i)$ has a $\Bbbk$-point. Fix such a
direction and project along it over $\A^b_{\Bbbk}$.

Choose linear coordinates $(x',x_h)$ on the factor $\A^h$ of $X$
such that the projection omits $x_h$ and $x'$ contains
$L_1,\ldots,L_{h-2}$. Since the projection embeds $V^+$, choose
a polynomial $P$ in $b_1,\ldots,b_b,x'$ restricting to
$(w_0-x_h)|_{V^+}$. Put $u_0=x_h+P(b_1,\ldots,b_b,x')$.
Then $u_0|_{V^+}=w_0|_{V^+}$.
For $h=2$ take $u=u_0$. For $h\ge3$ choose a monic polynomial
$Q\in \Bbbk[T]$ of positive degree with $Q(L_1)|_{V^+}=0$, using the
finite-dimensionality of $\Bbbk[V^+]$. For a positive integer $\nu$ put
\[
                        u=u_0+Q(L_1)^\nu .
\]
In either case replacing $x_h$ by $u$ is a shear over $\A^b_{\Bbbk}$,
since the polynomial added to $x_h$ depends only on $b_1,\ldots,b_b$ and $x'$.

For $h\ge3$ and $1\le i\le h-2$, let $R_i$ be the subalgebra
generated by the entries of the list indexed by $i$ in
\eqref{eq:pr2-2} other than $L_1$.
Since $\Bbbk[X]$ is finite over $R_i[L_1]$, Lemma~\ref{lem:monic}
applied to $U=L_1$, $v=u_0$ and the monic polynomial $Q(T)^\nu$
gives finiteness over $R_i[u]$ for all sufficiently large $\nu$.
We can use the same $\nu$ for
all $i$.

In both cases $u|_{V^+}=w_0|_{V^+}$. Since $1,w_0$ remain a basis after
base change to $W^+$, we have $\mu_u|_{W^+}=1$. The ideal of
$W^+$ in $\Bbbk[S]$ is the image of the ideal of $E_g$ under restriction
to $S$. Thus $\mu_u-1$ lifts to an element of $I(E_g)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:relative-insertion}]
If $C$ is empty, $f$ is an embedding by
Lemma~\ref{lem:pr1-1}. In this case a shear over $f$ replaces
$w$ by $u=L_1$ when $h\ge3$ and by either coordinate
$u$ of the factor $\A^2$ when $h=2$.

Assume $C\ne\varnothing$ and take $u$ as in
Lemma~\ref{lem:pr5-1}. Three elementary additions change the
coefficients of the classes of $(a,w)$ on $S$ as follows.
\begin{equation}\label{eq:pr5-1}
     (t,1)\longmapsto(1,1)\longmapsto(1,\mu_u)
                 \longmapsto\bigl(1+(t-1)\mu_u,\mu_u\bigr).
\end{equation}
Choose polynomials $P,Q$ on $\A^b_{\Bbbk}\times\A^\ell_{\Bbbk}$ restricting respectively
to $1-t$ and $\mu_u-1$ on $S$, with $Q|_{E_g}=0$. The three shears
over $g$ give
\[
 a'=a+P(g)w,\qquad w^*=w+Q(g)a',\qquad
 a^*=a'-P(g)w^* .
\]
At every geometric value in $E_g$ the middle shear is the identity
and the other two cancel.

The map $\widetilde f=(g,a^*)$ is finite since $g$ is finite. We claim that
\begin{equation}\label{eq:pr5-2}
              \mathcal H_2(\widetilde f)=V_S\bigl(1+(t-1)\mu_u\bigr)\subset S .
\end{equation}
By Proposition~\ref{prop:extended}(\ref{prop:extended:2}),
$S$ is open and closed in $\mathcal H_2(g)$ and
$\mathcal H_2(f)=C\times\{0\}\subset S$.
On $S$, \eqref{eq:pr5-1} gives
$\delta a^*=(1+(t-1)\mu_u)\,\delta w_0$. On its complement the class of $a^*$ is
nonzero at every geometric point, since it agrees there with the
class of $a$ and $\mathcal H_2(f)\subset S$.

On $W$ we have $\mu_u=1$ by Lemma~\ref{lem:pr5-1} and
$t\ne0$ by Proposition~\ref{prop:extended}(\ref{prop:extended:3}). Thus the zero
scheme in \eqref{eq:pr5-2} is disjoint from $W$. Every geometric
fiber of $\widetilde f$ of length at least two contains a length-two subscheme and hence
lies in a fiber of $g$ over $S\setminus W$. By the description of the fibers in
Proposition~\ref{prop:extended}(\ref{prop:extended:3}), such a fiber
is a fiber of $\rho$ and has length two. Consequently all fibers of $\widetilde f$ have length at
most two. On the scheme \eqref{eq:pr5-2} we have
$\delta w^*=\delta u$ by \eqref{eq:pr5-1}. Lemma~\ref{lem:pr1-1}
gives $u-w^*\in \widetilde f^*\Bbbk[\A^b_{\Bbbk}\times\A^{\ell+1}_{\Bbbk}]$, so a shear over $\widetilde f$ replaces $w^*$ by
$u$.

In either case the shears replacing $w$ by $u$ leave $g$ unchanged.
For $h\ge3$ we have preserved finiteness for the lists with
index $i\ge1$ and $u$ in place of $L_1$. These are the lists for the
next step by Subsection~\ref{subsec:pr2-lists}.
For $h=2$ the projection $(b_1,\ldots,b_b,u,H)$ is finite since $g$ is finite.
\end{proof}

\subsection{The last coordinate and the case of disjoint images}\label{sec:pr6}

At $h=1$ apply Lemma~\ref{lem:pr2-1} as in
Subsection~\ref{subsec:pr2-lists}. Write $(f,w_1)$ for the
new embedding. The components of $f$ include $n-1$ coordinates
on $\A^n_{\Bbbk}$. Denote by $w_2$ the last coordinate in the system
obtained by the induction of Subsection~\ref{subsec:pr2-lists},
with the retained coordinates placed first.
Then $(f,w_2)$ is also an embedding. We shall use the following comparison.

\begin{lemma}\label{lem:last-comparison}
Let $\Bbbk$ be infinite, $r=2n-m+1\ge1$, $n\ge2r+2$.
Let $f\colon\A^n_{\Bbbk}\to\A^{m-1}_{\Bbbk}$ be finite with geometric
fibers of length at most two. Write $\pi\colon D\to C=\mathcal H_2(f)$
for the universal family. If $C\ne\varnothing$, assume that $C$
and $D$ are smooth over $\Bbbk$ and equidimensional of dimension $r$
and that the zero scheme $C_0$ of the discriminant of $\pi_*\OO_D$
has dimension at most $r-1$. Let $w_1,w_2\in \Bbbk[\A^n_{\Bbbk}]$ be such that
$(f,w_1)$ and $(f,w_2)$
are embeddings of $\A^n_{\Bbbk}$ in $\A^m_{\Bbbk}$. There is a composition
$\Phi$ of linear automorphisms and shears of $\A^m_{\Bbbk}$
such that $\Phi\circ(f,w_1)=(f,w_2)$.
\end{lemma}

If $C=\mathcal H_2(f)$ is empty, Lemma~\ref{lem:pr1-1} gives
$w_2-w_1\in f^*\Bbbk[\A^{m-1}]$ and one shear suffices. For the rest
of the comparison assume $C\ne\varnothing$. Write $\pi\colon D\to C$
for the universal family. Choose a general vector $e\in \Bbbk^n$
as in Subsection~\ref{sec:pr3} and identify $V=D\times\A^1$ with
its image in $\A^n_{\Bbbk}$ by \eqref{eq:pr3-1}. Put $S=C\times\A^1$ and
$\rho=\pi\times\mathrm{id}_{\A^1}$. For this choice of $e$
apply Proposition~\ref{prop:extended} to $(f,w_1)$ with $b=0$,
using the same automorphism of $\A^{m-1}_{\Bbbk}$ in both
embeddings. Put $R=\Bbbk[C]$, $w_0=w_1|_D$ and write $f=(g,a)$.
Now $a|_V=tw_0$ and $g|_V=j\circ\rho$ for the embedding
$j\colon S\hookrightarrow\A^{m-2}$ of \eqref{eq:pr3-6}.
Let $E_g$ be the reduced image of $\mathcal H_2(g)\setminus S$
in $\A^{m-2}$. By
Lemma~\ref{lem:extended-class}, separate shears over $f$ give
\begin{equation}\label{eq:pr6-1}
          w_1|_V=w_0,\qquad w_2|_V=\eta_2 w_0,
          \qquad \eta_2\in R^\times .
\end{equation}
As in Subsection~\ref{subsec:relative-insertion}, write $\mu_u$
for the coefficient of $w_0$ in $u|_V$ in the basis $1,w_0$
over $\Bbbk[S]=R[t]$. Thus $\mu_a=t$, $\mu_{w_1}=1$ and
$\mu_{w_2}=\eta_2$.

When $S$ and $E_g$ are disjoint, we can pass from $(t,1)$ to
$(t,\eta_2)$ by shears acting trivially on the summand of
$\Bbbk[\A^n_{\Bbbk}]/g^*\Bbbk[\A^{m-2}]$ supported on $E_g$. If $S$ meets $E_g$,
Subsection~\ref{sec:exceptional} constructs two projections that
allow a common choice of one further component. We then match
the classes of the last components on a single relative Hilbert
scheme and compare two modules to complete the proof of
Lemma~\ref{lem:last-comparison}.

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr6-1}
\noindent\emph{The case of disjoint images.}

\begin{lemma}\label{lem:comparison-disjoint}
Let $\Bbbk,f,w_1,w_2$ satisfy the hypotheses of
Lemma~\ref{lem:last-comparison} with $C\ne\varnothing$.
Write $f=(g,a)$ in the coordinates of Proposition~\ref{prop:extended}
for $b=0$ and assume \eqref{eq:pr6-1}. If the image of
$S=C\times\A^1$ under $j$ is disjoint from the image $E_g$ of
$\mathcal H_2(g)\setminus S$, a composition of shears takes
$(f,w_1)$ to $(f,w_2)$. This applies whenever $n>2r+2$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:extended}(\ref{prop:extended:3}), the
disjointness holds when $n>2r+2$. The support of the finite
$g^*\Bbbk[\A^{m-2}]$-module $\Bbbk[\A^n_{\Bbbk}]/g^*\Bbbk[\A^{m-2}]$ consists of the values with fiber of
length at least two. It is therefore the disjoint union of $S$
and $E_g$. The module splits into summands
supported on these two closed subsets. Since $S\cap E_g=\varnothing$,
\eqref{eq:pr4-3} gives $W=\varnothing$. Thus every geometric
fiber of $g$ over $S$ is a fiber of $\rho$ and has length two
by Proposition~\ref{prop:extended}(\ref{prop:extended:3}).
Applying \eqref{eq:pr1-descent} to $g$ off $E_g$ identifies
the summand on $S$ with $R[t]$ via $[u]\mapsto\mu_u$. A power of the ideal of
$E_g$ annihilates the other summand. As this power and the ideal of
$S$ are comaximal, every coefficient in $R[t]$ lifts to a polynomial
in $g$ annihilating the summand supported on $E_g$.

For any $\eta\in R^\times$ we have elementary additions
\[
             (t,\eta)\longmapsto(1,\eta)\longmapsto(1,1)
\]
with coefficients $(1-t)/\eta$ and $1-\eta$, respectively.
Use these additions with $\eta=1$, then their inverses with
$\eta=\eta_2$. Lifting the coefficients as just described gives
shears over $g$ taking the classes $(t,1)$ to $(t,\eta_2)$.
The first entry has unchanged class on both
summands, so a shear over $g$ restores $a$. The last entry
now has the class of $w_2$ on $C=V_S(t)$.
By Lemma~\ref{lem:pr1-1} for $f$ a shear over $f$ makes
the last entry equal to $w_2$.
\end{proof}

\subsection{Two projections and comparison for \texorpdfstring{$m=3n/2+2$}{m=3n/2+2}}
\label{sec:exceptional}

We complete the proof of Lemma~\ref{lem:last-comparison}.
The hypotheses of that lemma and the following conventions
apply through the proof of Lemma~\ref{lem:comparison-unit}.
Let $\Bbbk$ be infinite, $r\ge1$, $n=2r+2$ and $m=3r+5$.
Assume $C=\mathcal H_2(f)\ne\varnothing$.
The comparison remains to be proved only for $S\cap E_g\ne\varnothing$,
since Lemma~\ref{lem:comparison-disjoint} treats disjoint images.
By Proposition~\ref{prop:extended}(\ref{prop:extended:3}) an
intersection is possible only for these dimensions.

Let $(f,w_i)\colon\A^n_{\Bbbk}\hookrightarrow\A^m_{\Bbbk}$ for $i=1,2$
be the two embeddings of Subsection~\ref{sec:pr6}. Take
$f=(g,a)$ as in Proposition~\ref{prop:extended} for $b=0$.
We use its family $\rho\colon V=D\times\A^1\to S=C\times\A^1$,
where $\pi\colon D\to C=\mathcal H_2(f)$ is the universal family.
Put $R=\Bbbk[C]$ and $Y=f(V)$. With
$j\colon S\hookrightarrow\A^{m-2}$ and $w_0$ as in
Subsection~\ref{sec:pr6}, we have
\begin{equation}\label{eq:comparison-data}
 \begin{gathered}
  g|_V=j\circ\rho,\qquad a|_V=tw_0,\qquad
  w_i|_V=\eta_i w_0,\qquad \eta_1=1,\quad \eta_2\in R^\times,\\
  \Bbbk[V]=R[t]\oplus R[t]w_0,\qquad
  \mu_u\in R[t],\quad u|_V-\mu_u w_0\in R[t]\quad (u\in \Bbbk[\A^n_{\Bbbk}]).
 \end{gathered}
\end{equation}

We first construct two projections $g_1,g_2$ as in
\eqref{eq:pr6-3}. For each $i$, let $W_i$ consist of the
values in $S$ over which the fiber of $g_i$ meets $\A^n_{\Bbbk}\setminus V$.
Lemma~\ref{lem:disjoint-exceptions} gives the disjointness
\eqref{eq:pr6-4} of their images in $C$. A single function on $C$ can then meet the
congruences for both projections. This will give a common component
$a'$ and equal classes for the last components in
Lemma~\ref{lem:common-class}. Lemma~\ref{lem:comparison-unit}
will allow us to change the remaining component without altering
these classes.

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr6-2}
\noindent\emph{A further projection.}

We first project $g$ once more. Over $S$ we must keep track of
the points outside $V$ identified with a point of $V$ by the new
projection. Away from $S$ we need to know where a fiber can still
have length at least three after adjoining $a$.

Choose linear coordinates on $\A^{m-2}$ and write $g=(q,y)$,
with $q$ taking values
in $\A^{m-3}$. Write $j_q$ for the composite of the embedding
$j\colon S\hookrightarrow\A^{m-2}$ with the projection onto
the $q$-coordinates. Thus $j=(j_q,y_S)$, where $y_S$ is the
last component of $j$ in these coordinates. Put $p_0=(q,a)$.

\begin{lemma}\label{lem:further-projection}
Let $\Bbbk$ be infinite. Take $f=(g,a)$, $V$, $S$ and $j$ as in
\eqref{eq:comparison-data}, with
$n=2r+2$, $m=3r+5$ and $r\ge1$. Apply to $f$ a general member of
the family in Proposition~\ref{prop:extended}(\ref{prop:extended:4})
for second jets at up to three distinct points of $\A^n_{\Bbbk}\setminus V$.
Write $g=(q,y)$ in general linear coordinates of $\A^{m-2}$.
Then $q\colon\A^n_{\Bbbk}\to\A^{m-3}$ is finite and the projection
$j_q$ of $j$ to $\A^{m-3}$ is an embedding. Identify $S$ with
its image under $j_q$. Let $\Gamma_q$ be the open complement
of $V$ in $q^{-1}(S)$. Then
\[
                     q^{-1}(S)=V\amalg\Gamma_q
\]
as schemes, $\dim\Gamma_q\le1$ and the composite of
$q|_{\Gamma_q}\colon\Gamma_q\to S$ with the projection
$S\to C$ is quasi-finite. Call the geometric points of $\Gamma_q$ over
$s_0\in S$ the additional points over $s_0$.
\begin{enumerate}
\item\label{lem:further-projection:1} At every additional point
the local ring of its geometric $q$-fiber is a field.
Only finitely many lie over $t=0$ or over the points of $C$
parametrizing nonreduced subschemes, and $a$ is nonzero at each additional point over $t=0$.
\item\label{lem:further-projection:2} There are at most two additional
points over any $s_0$. Values with two occur only if $r=1$.
They form a finite set and avoid $t=0$. Each lies over a reduced fiber of $\pi$. At each such value
the two $a$-values are distinct, as are the two $y$-values.
\item\label{lem:further-projection:3} Let $y_S$ be the last component
of $j$ in these coordinates. The set
\[
 W_1=\{q(x)\mid x\in\Gamma_q,\ y(x)=y_S(q(x))\}
\]
is finite, lies over reduced fibers of $\pi$ and avoids both
$t=0$ and the values with two additional points.
\item\label{lem:further-projection:4} Put $p_0=(q,a)$.
Let $Z_3\subset\A^{m-3}$ be the set of values of the composite
\[
  \mathcal H_3(p_0)\longrightarrow
  \A^{m-3}\times\A^1\xrightarrow{\operatorname{pr}_1}\A^{m-3},
\]
where the first arrow is the structure morphism.
Then $Z_3$ is finite and disjoint from $S$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The inverse image of $S$.}
Let $G\subset\PP^{m-2}$ be the projective closure of $g(\A^n_{\Bbbk})$.
Since $g$ is finite, $G$ is irreducible of dimension $n$.
Its intersection with the hyperplane at infinity has dimension
$n-1<m-3$, so $q$ is finite for a general projection. To see that $j_q$ embeds
$S$, consider the maps
\[
 \begin{gathered}
 (S\times S)\setminus\Delta_S\to\PP^{m-3},\quad
      (s,s')\mapsto[j(s)-j(s')],\\
 \PP(T_{S/\Bbbk})\to\PP^{m-3},\quad (s,[v])\mapsto[d_sj(v)] .
 \end{gathered}
\]
The dimensions of $(S\times S)\setminus\Delta_S$ and
$\PP(T_{S/\Bbbk})$ are $2r+2$ and $2r+1$, respectively, both
less than $m-3$. A general center therefore misses both
images and the boundary of $j(S)$, which is contained in the
boundary of $g(\A^n_{\Bbbk})$. Thus $j_q$ is finite and separates points and tangent
directions, so it is an embedding by the projection criterion
in Subsection~\ref{subsec:linear-projections}.

The normal map of $q$ along $V$ is still injective on fibers.
Indeed, fix $(\xi,t)\in V$ over $(c,t)\in S$. In the tangent
space of $\A^{m-2}$ at $j(c,t)$ consider the subspace spanned
by the tangent space to $j(S)$ and the image of $dg$ at
$(\xi,t)$. Modulo the tangent space to $j(S)$, this subspace
is the image of the normal map $\theta=\theta_0$ in
Proposition~\ref{prop:extended}(\ref{prop:extended:2}).
Since $\theta$ is injective on each fiber, the subspace has dimension
\[
                   (r+1)+(n-r-1)=n .
\]
Translation in $t$ identifies these subspaces for fixed $\xi$,
since $j(c,t)=(z(c),t)$ before the linear change and $\theta$
is constant under translation. They form a rank-$n$ subbundle
$\mathcal F$ of the trivial bundle on $D$ with fiber $\Bbbk^{m-2}$.
Indeed, on $D\times\{0\}$ the subbundle is the image of the
constant-rank map
\[
  \pi^*(T_{S/\Bbbk}|_{C\times\{0\}})\oplus T_{\A^n_{\Bbbk}/\Bbbk}|_D
       \xrightarrow{\ dj+dg\ }\OO_D^{m-2}.
\]
The image of $\PP(\mathcal F)\to\PP^{m-3}$ has dimension at most
$\dim\PP(\mathcal F)=n-1+r=3r+1<m-3$. We choose the center
outside its closure. Thus the conormal map is surjective, and
Nakayama's lemma shows that the
equations of $S$ pull back to generators of the ideal of $V$
near $V$. Thus $V$ is open and closed in $q^{-1}(S)$. Let
$\Gamma_q$ be its complement.

\emph{Incidences of additional points.}
Let $\Omega_0$ be the open parameter space of the family in
Proposition~\ref{prop:extended}(\ref{prop:extended:4}) for
second jets at up to three points. Put
$\Omega=\Omega_0\times\operatorname{GL}_{m-2}$.
For fixed linear coordinates the differential of the jet
evaluation of $(q,y,a)$ is surjective at every parameter of
$\Omega_0$ for every such tuple of distinct geometric points of
$\A^n_{\Bbbk}\setminus V$. The restrictions to $V$ and the differentials
there remain fixed. We use \eqref{eq:incidence-dimension}
first with the linear coordinates fixed and then include them
among the parameters. The dimension inequalities hold on a dense open in
$\Omega$. Thus for general parameters in $\Omega_0$ we can impose
them together with finiteness of $q$, the embedding of $S$
and injectivity on the normal spaces along $V$.

For $\omega\in\Omega$ write
$f_\omega=(q_\omega,y_\omega,a_\omega)$ for the morphism on $\A^n_{\Bbbk}$
and $j_\omega=(j_{q,\omega},y_{S,\omega})$ for the embedding of $S$
in the chosen coordinates. For $i=1,2,3$
let $U_i$ be the open subset of
$(\A^n_{\Bbbk}\setminus V)^i$ of ordered tuples $(x_1,\ldots,x_i)$ of
distinct points. Write $(c,t)$ for a point of $S$.
Define $\mathcal A_i\subset\Omega\times U_i\times S$ by
\[
 q_\omega(x_\nu)=j_{q,\omega}(c,t),\qquad 1\le\nu\le i .
\]
To study $\Gamma_q\to C$, let $t_1,t_2$ be the coordinates
on $\A^2$ and define
$\mathcal B\subset\Omega\times U_2\times C\times\A^2$ by
\[
 q_\omega(x_\nu)=j_{q,\omega}(c,t_\nu),\qquad \nu=1,2 .
\]
For fixed tuples and linear coordinates the equations cut out
affine subspaces of the respective spaces of values, with
codimensions given in the third column. For general $\omega$ the
dimension of each fiber is at most the entry in the last column.
\[
\begin{array}{lccc}
\toprule
 \text{Incidence}&\text{Variables besides }\omega&\text{Conditions}&
       \text{Fiber dimension $\le$}\\
\midrule
 \mathcal A_i & in+r+1 & i(m-3) & 1-(i-1)r\\
 \mathcal B & 2n+r+2 & 2(m-3) & 2-r\\
\bottomrule
\end{array}
\]
The general fiber of $\mathcal A_1$ identifies with $\Gamma_q$.
For $i=1,2$ restrict $\mathcal A_i$ to either
$C\times\{0\}$ or $C_0\times\A^1$ in the $S$-factor, where
$C_0$ is the zero scheme of the discriminant in
Lemma~\ref{lem:last-comparison}.
Since $\dim C_0\le r-1$, each restriction has general
fiber of dimension at most $-(i-1)r$. On $\mathcal A_1$ the
subscheme cut out by the maximal minors of $d_{x_1}q_\omega$
has general fiber of dimension at most $1-(m-3-n+1)=-r$,
since the matrices of rank less than $n$ have codimension
$m-3-n+1$ in the space of $(m-3)\times n$ matrices.
Thus each additional point is simple in its $q$-fiber.
On $\mathcal A_1|_{t=0}$ the equation $a_\omega(x_1)=0$
imposes one more independent condition. Hence for general
$\omega$ there is no such point.

The bounds for $\mathcal A_2$ and $\mathcal A_3$ are $1-r$
and $1-2r$. On $\mathcal A_2$ either equation
$a_\omega(x_1)=a_\omega(x_2)$ or $y_\omega(x_1)=y_\omega(x_2)$
cuts out a subscheme with empty general fiber. Indeed, each
equation adds one linear condition on the values of the components
other than $q_\omega$. The same argument applies to
\[
  \mathcal A_i\cap
  \{y_\omega(x_\nu)=y_{S,\omega}(c,t)\},\qquad 1\le\nu\le i\le2 .
\]
The bound becomes $-(i-1)r$, and it decreases by one more on
restricting the $S$-factor to $C\times\{0\}$ or to
$C_0\times\A^1$. This proves part~(\ref{lem:further-projection:3}).

For the quasi-finiteness assertion take any $\omega\in\Omega(\Bbbk)$
in the nonempty open subset where the bounds for $\mathcal A_i$
and $\mathcal B$ hold, $q_\omega$ is finite, $j_{q,\omega}$ is
an embedding and the normal map along $V$ is injective on
fibers. Such points exist since $\Bbbk$ is infinite. Write
$q=q_\omega$.
For an algebraically closed extension $K/\Bbbk$ and $c\in C(K)$,
let $\Gamma_{q,c}$ be the fiber of $\Gamma_q\to C$ over $c$.
The scheme $P_c=(\Gamma_{q,c}\times_K\Gamma_{q,c})\setminus\Delta_{\Gamma_{q,c}}$
identifies with the fiber of $(\mathcal B_\omega)_K\to C_K$ over $c$.
If $\dim\Gamma_{q,c}\ge1$, then $\dim P_c\ge2$,
contrary to $\dim\mathcal B_\omega\le2-r\le1$. Hence
$\Gamma_q\to C$ is quasi-finite.

\emph{Length-three subschemes in the fibers of $p_0$.}
The set $Z_3$ is closed since $\mathcal H_3(p_0)$ is projective over
$\A^{m-3}\times\A^1$ and the image of $p_0$ is finite over
the image of $q$. Away from $S$ every length-three subscheme
in a fiber of $p_0$ is supported off $V$. By
Lemma~\ref{lem:triple-count} with $b=0$ and $h=n$,
$\dim\operatorname{Hilb}^3(\A^n_{\Bbbk})\le3n$. Its open subscheme
$T=\operatorname{Hilb}^3(\A^n_{\Bbbk}\setminus V)$ therefore has dimension at most $3n$.
Let $\mathcal A_T$ be the direct image of the structure sheaf
of the universal family under its projection to $T$.
Pull $\mathcal A_T/\OO_T$ back to $\Omega\times T$ by the second
projection. For each $\omega$ put $p_{0,\omega}=(q_\omega,a_\omega)$.
Restrict the $m-2$ components of $p_{0,\omega}$ to the universal
family and take their classes modulo constants. Consider the
common zero scheme of these sections on $\Omega\times T$. For a geometric point $Z'$ of $T$,
Lemma~\ref{lem:triple-count} gives a surjection from the
product of the second jet spaces at its support onto
$H^0(Z',\OO_{Z'})$ modulo constants.
Thus the vanishing condition has codimension $2(m-2)=3n$
in the space of jets. By \eqref{eq:incidence-dimension}
the general fiber over $\Omega$ has dimension at most zero.
Over $S$ with $t\ne0$, the function $a=tw_0$ generates the
algebra of the fiber of $\rho$, and at most one additional point
can have any given $a$-value. Hence each $p_0$-fiber there has
length at most two. Over $t=0$ the only possible additional
point is simple and has nonzero $a$, so the fiber again has length at most two.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\noindent\emph{Two projections and the loci of additional points.}
\label{subsec:pr6-3}

Fix $q,y,a$ as in Lemma~\ref{lem:further-projection}.
We shall change $y$ in the second embedding, keeping $q$ and
$a$ fixed. We require the change to vanish to second order along the
image of $V$ under $p_0$ and to sufficiently high order over
$Z_3$. We specify the latter order first.

Put $R_0=q^*\Bbbk[\A^{m-3}]$ and $R_{p_0}=p_0^*\Bbbk[\A^{m-2}]$. Consider the finite $R_0$-module
\[
                  D_0=R_{p_0}+R_{p_0}y\subset \Bbbk[\A^n_{\Bbbk}] .
\]
For $z\in Z_3$ let $\mathfrak m_z$ be its maximal ideal in $R_0$.
After localization at $\mathfrak m_z$ we have
\begin{equation}\label{eq:pr6-2}
                     \mathfrak m_z^{e_0}\Bbbk[\A^n_{\Bbbk}]\subset D_0
\end{equation}
with a single integer $e_0\ge1$ for all $z$. Indeed,
by the definition of $Z_3$ in
Lemma~\ref{lem:further-projection}(\ref{lem:further-projection:4}),
every geometric fiber of $p_0$ over a $q$-value outside
$S\cup Z_3$ has length at most two. Adjoining $y$ gives $f$.
Since $D\subset V$ and $q(V)\subset S$, every nonempty
geometric fiber of $f$ there has length one by
Lemma~\ref{lem:extended-image}. Hence $1,y$ span the algebra of every such geometric fiber of $p_0$. By Nakayama's
lemma over $R_{p_0}$ we have $D_0=\Bbbk[\A^n_{\Bbbk}]$ off $S\cup Z_3$.
Since $Z_3$ is finite and disjoint from $S$, the quotient
$\Bbbk[\A^n_{\Bbbk}]/D_0$ has finite length after localization at each point
of $Z_3$, so we can take a common exponent. Take $e_0=1$ if $Z_3$ is empty.

The projection omitting $y$ embeds $Y$, since $j_q$ embeds
$S$ and $y|_Y$ is the pullback of $y_S$. Denote the image
of $Y$ under this projection by $Y_0$.
For $Q\in \Bbbk[\A^{m-3}\times\A^1]$ put
\begin{equation}\label{eq:pr6-3}
 y_1=y,\qquad y_2=y+Q(q,a),\qquad g_i=(q,y_i)\quad(i=1,2).
\end{equation}
Replacing $y$ by $y_2$ is a shear, and both $g_i$ are finite
since $q$ is. Write $\operatorname{pr}_C\colon S\to C$ for the
projection.

\begin{lemma}\label{lem:disjoint-exceptions}
Over an infinite field $\Bbbk$, take $q,y,a,S$, $\Gamma_q$ and
$p_0=(q,a)$ as in Lemma~\ref{lem:further-projection}.
Put $Y_0=p_0(V)$ and $R_0=q^*\Bbbk[\A^{m-3}]$.
Let $e_0$ satisfy \eqref{eq:pr6-2}. Write $\mathfrak n_z$ for the
ideal of $z\in Z_3$ in the coordinate ring of $\A^{m-3}$.
Let $I(Y_0)$ be the ideal of $Y_0$ in
$\Bbbk[\A^{m-3}\times\A^1]$. There exists a function
\[
 Q\in I(Y_0)^2\cap
 \bigcap_{z\in Z_3}\mathfrak n_z^{e_0+1}\Bbbk[\A^{m-3}\times\A^1]
\]
with the following properties. For $y_i,g_i$ in
\eqref{eq:pr6-3}, put
\[
  W_i=q(\{x\in\Gamma_q\mid y_i(x)=y_S(q(x))\})\subset S.
\]
Then $W_2$ is finite, lies over reduced geometric fibers of $\pi$,
avoids $t=0$ and the values with two additional points, and satisfies
\begin{equation}\label{eq:pr6-4}
        \operatorname{pr}_C(W_1)\cap
        \operatorname{pr}_C(W_2)=\varnothing .
\end{equation}
We can also require the two additional points over the same
value, if present, to have distinct $y_2$-values.

For this choice $S$ is open and closed in $\mathcal H_2(g_i)$ for
$i=1,2$. If $T_i\subset\operatorname{Spec}R_0$ denotes the
reduced image of $\mathcal H_2(g_i)\setminus S$ under projection to
the $q$-coordinates, then
\begin{equation}\label{eq:pr6-5}
                  T_i\cap S=W_i\quad\text{as sets}.
\end{equation}
\end{lemma}

\begin{proof}
At an additional point $x$ over $s_0$ with
$p_0(x)\in Y_0$, the value of $y_2$ is fixed and is different
from $y_S(s_0)$. Otherwise $f(x)\in Y$, whereas
$f^{-1}(Y)=V$ by
Proposition~\ref{prop:extended}(\ref{prop:extended:1}).
At any other additional point the value of $Q(q,a)$ is arbitrary
since $Z_3\cap S=\varnothing$ by
Lemma~\ref{lem:further-projection}(\ref{lem:further-projection:4}).
Indeed, choose a finite set of generators of the intersection
ideal in the statement. Let $P$ be the $\Bbbk$-span of these
generators and their products with the coordinate functions,
and regard $P$ as an affine space over $\Bbbk$. At any two distinct geometric points off the zero
scheme of this ideal, evaluation from $P$ after scalar extension
surjects onto the two residue fields together. This follows by
multiplying a generator nonzero at either point by an affine
linear function vanishing at the other.

Consider the closed subscheme
\[
  \{(Q,x)\in P\times\Gamma_q\mid
        y(x)+Q(q(x),a(x))=y_S(q(x))\}.
\]
Each geometric fiber over $\Gamma_q$ is empty or a hyperplane
in $P$, so the dimension is at most $\dim P+\dim\Gamma_q-1
\le\dim P$. The general fiber over $P$ is therefore finite.
By Lemma~\ref{lem:further-projection}(\ref{lem:further-projection:3}),
$W_1$ is finite. Since $\Gamma_q\to C$ is quasi-finite, only
finitely many points lie above $\operatorname{pr}_C(W_1)$.
Parts~(\ref{lem:further-projection:1}) and~(\ref{lem:further-projection:2})
of that lemma give only finitely many additional points over
$C\times\{0\}$, $C_0\times\A^1$ or values with two additional
points. We exclude the hyperplanes for all these points. If there are
two additional points over the same value, their images under $p_0$
are distinct, so interpolation separates their $y_2$-values unless
both are fixed, in which case their $y$-values already differ.
These open conditions are defined over $\Bbbk$. Since the $\Bbbk$-points
of $P$ are dense, choose $Q\in P(\Bbbk)$ satisfying all of them
and having finite fiber in the incidence scheme over $P$.

Since $Q\in I(Y_0)^2$, the restrictions of $g_1$ and $g_2$
to the first infinitesimal neighborhood of $V$ agree. Hence
$g_i|_V=j\circ\rho$ and the two homomorphisms on normal bundles
coincide. For either $i$, $(g_i,a)$ differs from $f$ by a shear
or the identity. Returning to the original linear coordinates
of $j$ gives \eqref{eq:translated-normalized} for both $i$.
The common normal map satisfies $\theta=\theta_0$ by
Proposition~\ref{prop:extended}(\ref{prop:extended:2})
for $g=g_1$.
By Lemma~\ref{lem:pr4-1}, each $\mathcal H_2(g_i)$ is smooth of
dimension $r+1$ along $S$. As $S$ is closed, smooth and of the
same dimension, it is also open.

For $i=1,2$ the projection
$g_i(\A^n_{\Bbbk})\to\operatorname{Spec}R_0$ is finite since
$\Bbbk[\A^n_{\Bbbk}]$ is finite over $R_0$.
As $\mathcal H_2(g_i)$ is projective over $\A^{m-2}$,
the images $T_i$ are closed. In the $q$-fiber over $j_q(s_0)$,
where $s_0\in S$, the additional points are simple. If there are
two, their $y_i$-values differ from each other and from $y_S(s_0)$.
Thus $\mathcal H_2(g_i)\setminus S$ has a point over $j_q(s_0)$
under projection to the $q$-coordinates
precisely when one additional point has $y_i$-value $y_S(s_0)$.
This proves \eqref{eq:pr6-5}.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr6-4}
\noindent\emph{The locus of dependent restrictions.}

We shall replace $a$ by $a+\gamma w_1$, with $\gamma\in R_0$,
in both embeddings. Every length-three subscheme in a fiber
of $(q,a+\gamma w_1)$ lies in a $q$-fiber, and the restrictions
of $1,a,w_1$ to this subscheme are linearly dependent. We record the values where this can happen.

Let $\mathcal A$ be the direct image of the structure sheaf of
the universal family under its projection to $\mathcal H_3(q)$.
This algebra is locally free of rank three. Let $\mathcal R\subset \mathcal H_3(q)$ be the zero scheme
of the determinant of the homomorphism
\[
  \OO_{\mathcal H_3(q)}^{\oplus 3}\longrightarrow\mathcal A,\qquad
  (b_0,b_1,b_2)\longmapsto b_0+b_1a+b_2w_1 ,
\]
where $a,w_1$ denote their restrictions to the universal family.
Write $\Lambda\subset\operatorname{Spec}R_0$ for the reduced
image of $\mathcal R$. The structure morphism $\mathcal H_3(q)\to
\operatorname{Spec}R_0$ is projective, so $\Lambda$ is closed.

\begin{lemma}\label{lem:dependent-restrictions}
Over an infinite field $\Bbbk$, take $q,y,a$ as in
Lemma~\ref{lem:further-projection} and suppose $w_1$ satisfies
\eqref{eq:comparison-data}. Put $f=(q,y,a)$, $Y=f(V)$
and $R_0=q^*\Bbbk[\A^{m-3}]$. Let $I(Y)$ be the ideal
of $Y$ in $\Bbbk[\A^{m-1}]$. There exists $P\in I(Y)$ such that,
after replacing $w_1$ by $w_1+P(f)$, the reduced image $\Lambda$
in $\operatorname{Spec}R_0$ of the locus in $\mathcal H_3(q)$
where $1,a,w_1$ span a space of dimension at most two satisfies
\begin{equation}\label{eq:pr6-6}
           \Lambda\cap S\text{ is finite and disjoint from }V_S(t).
\end{equation}
This change preserves \eqref{eq:pr6-1}.
\end{lemma}

\begin{proof}
By parts~(\ref{lem:further-projection:1}) and~(\ref{lem:further-projection:2})
of Lemma~\ref{lem:further-projection} and the description of the fiber
in its statement,
the $q$-fiber over a geometric point $s_0\in S$ is the disjoint
union of $\rho^{-1}(s_0)$ and at most two reduced points.
A subscheme of length three in this fiber either contains both
additional points or consists of $\rho^{-1}(s_0)$ and one
additional point $x$. Values of the first type form a finite
set disjoint from $V_S(t)$.
In the second case the restrictions of $1,w_1$ form a basis on
$\rho^{-1}(s_0)$ and $a=tw_1$ there. Thus linear dependence on the whole
subscheme is equivalent to $a(x)=tw_1(x)$. This equality is
excluded over $t=0$ since $a(x)\ne0$ there. For $t\ne0$ the
value of the polynomial added to $w_1$ at $x$ is arbitrary, as
$f(x)\notin Y$ by Proposition~\ref{prop:extended}(\ref{prop:extended:1}).
Choose a finite set of generators of $I(Y)$ and let $P_0$ be
their $\Bbbk$-span, regarded as an affine space over $\Bbbk$.
Put $\Gamma_q^\circ=\Gamma_q\setminus V_{\Gamma_q}(t\circ q)$.
In $P_0\times\Gamma_q^\circ$ consider the subscheme of pairs
$(P,x)$ defined by
\[
       a(x)=(t\circ q)(x)\bigl(w_1(x)+P(f(x))\bigr).
\]
Its fibers over $\Gamma_q^\circ$ are hyperplanes, so its
dimension is at most $\dim P_0$. The general fiber over $P_0$
is finite. The field $\Bbbk$ is infinite, so we may choose $P$ over $\Bbbk$.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr6-5}
\noindent\emph{A common component and equality of classes.}

Fix $Q$ as in Lemma~\ref{lem:disjoint-exceptions} and make
the change of $w_1$ in Lemma~\ref{lem:dependent-restrictions}.
We denote the new component by $w_1$ and use $\Lambda$ as
in Lemma~\ref{lem:dependent-restrictions} for this choice of $w_1$.
Then \eqref{eq:pr6-6} and \eqref{eq:comparison-data} hold.
To lift operations on the coefficients $\mu_u$ to operations
on $\Bbbk[\A^n_{\Bbbk}]/g_i^*\Bbbk[\A^{m-2}]$, we need to control the kernel of restriction
to the translated family modulo functions from $S$.

\begin{lemma}\label{lem:comparison-modules}
Let $\Bbbk$ be infinite and take $g_i=(q,y_i)$ and $T_i$ as in
Lemma~\ref{lem:disjoint-exceptions}. Set $R_0=q^*\Bbbk[\A^{m-3}]$,
$R=\Bbbk[C]$ and $I_i=I(T_i)\subset R_0$. Let $\mu_u$ be the
coefficient of $w_0$ defined in \eqref{eq:comparison-data}.
Regard $R[t]=\Bbbk[S]$ as an $R_0$-module by restriction along
$j_q$. For $i=1,2$ put $M_i=\Bbbk[\A^n_{\Bbbk}]/g_i^*\Bbbk[\A^{m-2}]$ and let $N_i$ be
the submodule of classes $[u]$ with $\mu_u=0$. Then we have
exact sequences of finite $R_0$-modules
\begin{equation}\label{eq:pr6-7}
  0\longrightarrow N_i\longrightarrow M_i
    \xrightarrow{\ [u]\mapsto\mu_u\ } R[t]\longrightarrow0
    \qquad(i=1,2).
\end{equation}
For some integer $e_1\ge1$ we have
\begin{equation}\label{eq:pr6-8}
                   I_i^{e_1}N_i=0\qquad(i=1,2).
\end{equation}
\end{lemma}

\begin{proof}
Since $g_i|_V$ factors through $\rho$, every element of
$g_i^*\Bbbk[\A^{m-2}]$ has zero coefficient of $w_0$ on $V$. Thus the map
in \eqref{eq:pr6-7} is well defined, with kernel $N_i$.
It is surjective since $\mu_{w_1}=1$ and $j_q$ gives a
surjection $R_0\to R[t]$. By Lemma~\ref{lem:disjoint-exceptions}
and \eqref{eq:pr6-5},
\[
 \mathcal H_2(g_i)\times_{\operatorname{Spec}R_0}
       (\operatorname{Spec}R_0\setminus T_i)=S\setminus W_i.
\]
Every geometric fiber of $g_i$ whose $q$-value lies outside
$T_i$ has length at most two. Indeed, a fiber containing a length-two
subscheme must lie over a point $s_0\in S\setminus W_i$, where
$g_i^{-1}(j(s_0))=\rho^{-1}(s_0)$. Applying \eqref{eq:pr1-descent} to $g_i$ and taking the direct
image under the finite projection
$g_i(\A^n_{\Bbbk})\to\operatorname{Spec}R_0$
identifies the sheaf associated to $M_i$ off $T_i$ with the
direct image of $\mathcal L|_{S\setminus W_i}$,
generated freely by $\delta w_0$.
Since $N_i$ is finite and supported on $T_i$, a sufficiently
high power of $I_i$ annihilates it. Take a common exponent for
$i=1,2$.
\end{proof}

Let $I(\Lambda)$ be the ideal of $\Lambda$ in $R_0$.
For $z\in Z_3$ the maximal ideal $\mathfrak m_z$ in $R_0$
is the image of $\mathfrak n_z$ under the quotient
map $\Bbbk[\A^{m-3}]\xrightarrow{q^*}R_0$. With $I_1,I_2,e_1$ as in
Lemma~\ref{lem:comparison-modules} and $e_0$ as in
\eqref{eq:pr6-2}, put
\begin{equation}\label{eq:comparison-ideal}
 \mathfrak a=I_1^{e_1}\cap I_2^{e_1}\cap I(\Lambda)
     \cap\bigcap_{z\in Z_3}\mathfrak m_z^{e_0+1}\subset R_0 .
\end{equation}
The first
two ideals control the kernels $N_1,N_2$.
The remaining ideals will allow us to compare length-three
subschemes in the fibers of $(q,a+\gamma w_1)$ and $p_0$ and to work
locally over $Z_3$.

\begin{lemma}\label{lem:common-class}
Over an infinite field $\Bbbk$ take the two embeddings
$(f,w_i)$ of \eqref{eq:comparison-data}, $f=(q,y,a)$, with
$q,y_1,y_2$ as in Lemma~\ref{lem:disjoint-exceptions} and
$w_1$ as in Lemma~\ref{lem:dependent-restrictions}. For the ideal
$\mathfrak a$ of \eqref{eq:comparison-ideal} there exist
$\gamma\in\mathfrak a$ and $\mu\in R=\Bbbk[C]$ with the
following properties. Put $a'=a+\gamma w_1$, $f_i'=(q,y_i,a')$
and $C'=V_S(\mu_{a'})$, with $\mu_{a'}$ as in
\eqref{eq:comparison-data}.
\begin{enumerate}
\item\label{lem:common-class:1} The maps $f_i'$ are finite with geometric fibers of length
at most two. We have $\mathcal H_2(f_1')=\mathcal H_2(f_2')=C'\subset S$,
with universal family $V\times_S C'$.
\item\label{lem:common-class:2} For $i=1,2$ we can transform $(f,w_i)$ by shears and a
permutation into $(q,a',y_i,w_i^*)$ with $\mu_{w_i^*}=\mu$
on $C'$. The restriction of $\mu$ to $C'$
is a unit.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Interpolation on $C$ and $S$.}
Choose $\mu\in R$ so that $\mu-\eta_i$ on $S$ is the restriction
of an element of $I_i^{e_1}$ for each $i$, and $\mu$ has no zero on
the projections to $C$ of $W_1,W_2$ and $\Lambda\cap S$.
Indeed, the image of $I_i^{e_1}$ in $R[t]$
defines a finite subscheme supported on $W_i$ by
\eqref{eq:pr6-5}. Thus it suffices to take $\mu\equiv\eta_i$
modulo sufficiently high powers of the maximal ideals at the
points of $\operatorname{pr}_C(W_i)$. These congruences are
compatible by \eqref{eq:pr6-4}, and each $\eta_i$ is a unit.
By \eqref{eq:pr6-6}, $\operatorname{pr}_C(\Lambda\cap S)$
is finite. At its points outside the two sets
$\operatorname{pr}_C(W_i)$ require $\mu$ to have value one. The Chinese remainder theorem
over $\Bbbk$ gives such a $\mu$.

Choose $\gamma\in\mathfrak a$ and $L\in R[t]$ such that for
$a'=a+\gamma w_1$ we have
\begin{equation}\label{eq:pr6-9}
                    \mu_{a'}=t+\gamma|_S=1+t\mu L .
\end{equation}
Since $Z_3\cap S=\varnothing$ by
Lemma~\ref{lem:further-projection}(\ref{lem:further-projection:4}),
\eqref{eq:comparison-ideal} and \eqref{eq:pr6-5} show that
the image of $\mathfrak a$ in $R[t]$ defines a finite subscheme
supported on $W_1\cup W_2\cup(\Lambda\cap S)$. This support
avoids $t=0$ by Lemma~\ref{lem:further-projection}(\ref{lem:further-projection:3}),
Lemma~\ref{lem:disjoint-exceptions} and \eqref{eq:pr6-6}.
Thus $t$ and, by our choice of $\mu$, also $\mu$ are units on
this subscheme. Lift $(t-1)/(t\mu)$ from it to an element $L$
of $R[t]$. Then $1-t+t\mu L$ lies in the image ideal, so it
lifts to the desired $\gamma$.

\emph{The two realizations of $a'$.}
On the first embedding replacing $a$ by $a'$ is a
shear. On the second embedding first replace $y$ by $y_2$ as
in \eqref{eq:pr6-3}. Choose $\sigma_2\in R_0$ restricting to
$\eta_2^{-1}$ on $S$. The class of $w_1-\sigma_2w_2$
in $M_2$ belongs to $N_2$, so multiplication by
$\gamma\in I_2^{e_1}$ kills it by \eqref{eq:pr6-8}. Hence
\[
                   \gamma(w_1-\sigma_2w_2)\in g_2^*\Bbbk[\A^{m-2}].
\]
Adding this polynomial in $g_2$ and $\gamma\sigma_2w_2$
to $a$ gives $a'$ also on the second embedding.

\emph{The relative Hilbert schemes of $f_1'$ and $f_2'$.}
For the finite maps $f_i'=(q,y_i,a')$ we have
\begin{equation}\label{eq:pr6-10}
                         \mathcal H_2(f_1')=\mathcal H_2(f_2')=C'=V_S(\mu_{a'})\subset S
\end{equation}
with the same universal family in $V$. Indeed, on $S$ we have
$\delta a'=\mu_{a'}\,\delta w_0$. On $\mathcal H_2(g_i)\setminus S$ the
coefficient $\gamma$ vanishes at every geometric point since
$\gamma\in I_i^{e_1}$ by \eqref{eq:comparison-ideal}.
The shear in \eqref{eq:pr6-3} preserves the relative Hilbert
scheme of $(q,y,a)$, so $\mathcal H_2(g_i,a)=\mathcal H_2(f)
\subset S$ by Proposition~\ref{prop:extended}(\ref{prop:extended:2}).
We have $\delta a'=\delta a\ne0$ at each such point. Thus the zero scheme of
$\delta a'$ is contained in $S$. Moreover $\mu_{a'}=t\ne0$
on $W_i$. For a geometric point $s_0\in S\setminus W_i$,
none of the additional points of Lemma~\ref{lem:further-projection}
has $y_i$-value $y_S(s_0)$ by the definition of $W_i$ in
Lemma~\ref{lem:disjoint-exceptions}. Thus the fiber of $g_i$
over $j(s_0)$ is $\rho^{-1}(s_0)$.
Every geometric fiber of $f_i'$ of length at least two contains
a length-two subscheme and therefore lies over such a value.
Hence its length is exactly two.
The universal family over $C'$ is $V\times_S C'\to C'$.

\emph{The classes of the last components.}
We next make the classes of the last components agree on $C'$.
On $S$ apply the following elementary additions to
$(\mu_{a'},\mu_{w_i})$.
\begin{equation}\label{eq:pr6-11}
     (\mu_{a'},\eta_i)\longmapsto(1,\eta_i)
          \longmapsto(1,\mu)\longmapsto(\mu_{a'},\mu).
\end{equation}
Put $\sigma_1=1$ and use the same lift $\sigma_2$ of
$\eta_2^{-1}$ as in the construction of $a'$.
Thus $\sigma_i|_S=\eta_i^{-1}$ for $i=1,2$.
Choose lifts $\tau,\lambda_i\in R_0$ of $tL$ and $\mu-\eta_i$,
respectively, with
$\lambda_i\in I_i^{e_1}$. The three shears over $g_i$ given by
\[
 A_i=a'-\tau(1+\sigma_i\lambda_i)w_i,\qquad
 w_i^*=w_i+\lambda_i A_i,\qquad
 a_i^*=A_i+\tau w_i^*
\]
induce \eqref{eq:pr6-11}. Indeed, $1+\sigma_i\lambda_i$
restricts to $\mu/\eta_i$ on $S$, so \eqref{eq:pr6-9} gives
$\mu_{A_i}=\mu_{a'}-tL\mu=1$. Moreover,
\[
 a_i^*-a'=\tau\lambda_i(A_i-\sigma_i w_i).
\]
The class of $A_i-\sigma_i w_i$ belongs to $N_i$ since
$\mu_{A_i}=1$. Thus \eqref{eq:pr6-8} gives
$a_i^*-a'\in g_i^*\Bbbk[\A^{m-2}]$. A shear over $g_i$ restores the first
entry to $a'$. We have thus obtained two embeddings
\begin{equation}\label{eq:pr6-12}
                    (q,a',y_i,w_i^*)\qquad(i=1,2)
\end{equation}
with $\mu_{w_i^*}=\mu$ on $C'$.
By \eqref{eq:pr6-9} the restriction of $\mu$ to $C'$ is a unit.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:pr6-6}
\noindent\emph{Replacing the component $y_1$ by $y_2$.}

We must change $y_1$ to $y_2$ while retaining the common class
of the last components on $C'$. We compare $y_1$ and $y_2$ modulo
the algebra generated by $q$ and $a'$.

\begin{lemma}\label{lem:comparison-unit}
Let $\Bbbk$ be infinite, and let $q,a',y_i,C'$ be as in
Lemma~\ref{lem:common-class}. Put $p'=(q,a')$, $R_*=(p')^*\Bbbk[\A^{m-2}]$,
$M_*=\Bbbk[\A^n_{\Bbbk}]/R_*$ and $\overline R_*=R_*/\operatorname{Ann}_{R_*}M_*$.
On $V\times_S C'$ the components of $q$ are the pullbacks of
the components of $j_q|_{C'}$, and $a'$ comes from $C'$ since
$\mu_{a'}|_{C'}=0$. Thus restriction to $V\times_S C'$
followed by descent along its projection to $C'$ defines a
homomorphism $R_*\to \Bbbk[C']$. It is surjective since $j_q|_{C'}$
is an embedding. Let $J_*$ be its kernel.
For $u\in R_*$ denote its image in $\overline R_*$ by
$\overline u$, and for $v\in \Bbbk[\A^n_{\Bbbk}]$ denote its class in $M_*$ by
$[v]$. There is an element $u\in R_*$ satisfying
\begin{equation}\label{eq:pr6-13}
 [y_2]=u[y_1],\qquad u\equiv1\pmod{J_*},\qquad
 \overline u\in \overline R_*^\times .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Length-three subschemes in the fibers of $p'$.}
Any length-three subscheme of a geometric fiber of $p'$
lies in a $q$-fiber and $a+\gamma w_1$ is constant on it.
Thus $1,a,w_1$ are linearly dependent on the subscheme and
its $q$-value belongs to $\Lambda$ by the definition of $\Lambda$ in Lemma~\ref{lem:dependent-restrictions}. Since $\gamma\in\mathfrak a$,
\eqref{eq:comparison-ideal} gives $\gamma=0$ on both $\Lambda$
and $Z_3$. Hence $p_0$ is constant on this subscheme.
Conversely, every length-three subscheme in a geometric fiber
of $p_0$ lies over $Z_3$ by
Lemma~\ref{lem:further-projection}(\ref{lem:further-projection:4}),
so $p'$ is constant on it.
In particular, outside the inverse image of $Z_3$ in
$\operatorname{Spec} R_*$, all fibers of $p'$ have length at
most two.

Put $\mathfrak b=\bigl(\bigcap_{z\in Z_3}\mathfrak m_z\bigr)R_*$.
We claim that
\begin{equation}\label{eq:pr6-14}
              [y_2]-[y_1]\in\mathfrak b J_*\cdot[y_1].
\end{equation}
Work first on the complement of the inverse image of $Z_3$
in $\operatorname{Spec}R_*$. On this open subset the ideal sheaf
associated to $\mathfrak b$ is the structure sheaf.
Let $T$ be the restriction of
$\mathcal H_2(p')$ to this open subset. By \eqref{eq:pr1-descent}
applied to $p'$, the sheaf associated to $M_*$ is the direct
image of the line bundle $\mathcal L|_T$.
Under this identification $[y_i]$ gives the section
$\delta y_i$ on $T$, obtained by restricting $y_i$ to the
universal family and taking its class modulo functions from $T$.
Its zero scheme is
$\mathcal H_2(f_i')=C'$ by Lemma~\ref{lem:common-class}(\ref{lem:common-class:1}),
since adjoining $y_i$ to $p'$ gives $f_i'$ up to a permutation.
Hence
after a local trivialization of the line bundle, the coefficient
of $[y_i]$ generates the ideal $J_*\OO_T$ of $C'$ in $T$.
It follows that $J_*M_*=R_*\cdot[y_i]$ locally. By Lemma~\ref{lem:pr1-1}, the inverse image of $C'$ under $p'$
is the restriction to $C'$ of the universal family over $T$.
This restriction is $V\times_S C'$ by
Lemma~\ref{lem:common-class}(\ref{lem:common-class:1}). Since $p_0|_V$ factors through $Y_0$,
the pullback of $I(Y_0)$ to $\Bbbk[\A^n_{\Bbbk}]$ is contained in $J_* \Bbbk[\A^n_{\Bbbk}]$
on this open set. Since $Q\in I(Y_0)^2$ by
Lemma~\ref{lem:disjoint-exceptions}, we have
$Q(q,a)\in J_*^2 \Bbbk[\A^n_{\Bbbk}]$.
Thus its class belongs to $J_*^2 M_*=J_*\cdot[y_1]$.

\emph{Comparison over $Z_3$.}
For $z\in Z_3$ localize over $R_0$ at $\mathfrak m_z$.
Put $D'=R_*+R_*y_1$ in this localization.
By \eqref{eq:comparison-ideal},
$a'-a=\gamma w_1\in\mathfrak m_z^{e_0+1}\Bbbk[\A^n_{\Bbbk}]$. Thus the modules
$D_0$ and $D'$ have the same image modulo
$\mathfrak m_z^{e_0+1}\Bbbk[\A^n_{\Bbbk}]$. By \eqref{eq:pr6-2} we have
\[
         \mathfrak m_z^{e_0}\Bbbk[\A^n_{\Bbbk}]\subset D'+\mathfrak m_z^{e_0+1}\Bbbk[\A^n_{\Bbbk}].
\]
Nakayama's lemma applied to the image of $\mathfrak m_z^{e_0}\Bbbk[\A^n_{\Bbbk}]$
in $\Bbbk[\A^n_{\Bbbk}]/D'$ gives $\mathfrak m_z^{e_0}\Bbbk[\A^n_{\Bbbk}]\subset D'$.
The condition $Q\in\mathfrak n_z^{e_0+1}\Bbbk[\A^{m-3}\times\A^1]$
in Lemma~\ref{lem:disjoint-exceptions} gives
\[
  Q(q,a)\in\mathfrak m_z^{e_0+1}\Bbbk[\A^n_{\Bbbk}]\subset\mathfrak m_zD',
  \qquad [y_2]-[y_1]\in\mathfrak m_z R_*\cdot[y_1].
\]
Here $\mathfrak b=\mathfrak m_z R_*$ and $J_*$ is the whole ring after localization
since $C'$ is disjoint from the inverse image of $Z_3$. This proves
\eqref{eq:pr6-14} everywhere.

Choose $u-1\in\mathfrak b J_*$ with $[y_2]=u[y_1]$.
Thus $u=1$ along $C'$ and over $Z_3$. Elsewhere both classes
generate $M_*$ locally, so $u$ is a unit on its support.
This proves \eqref{eq:pr6-13}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:last-comparison}]
If $C=\varnothing$, Lemma~\ref{lem:pr1-1} gives
$w_2-w_1\in f^*\Bbbk[\A^{m-1}]$, and one shear suffices. Otherwise make the
changes of Subsection~\ref{sec:pr6} to obtain \eqref{eq:pr6-1}.
When $S\cap E_g=\varnothing$, apply
Lemma~\ref{lem:comparison-disjoint}. If $S\cap E_g\ne\varnothing$,
then $n=2r+2$ by Proposition~\ref{prop:extended}(\ref{prop:extended:3}).
In this case choose the projection and the two functions
$y_i$ by Lemmas~\ref{lem:further-projection}
and~\ref{lem:disjoint-exceptions}. After the shear of
Lemma~\ref{lem:dependent-restrictions}, apply
Lemma~\ref{lem:common-class} to obtain the embeddings
\eqref{eq:pr6-12}. Take $u$ as in Lemma~\ref{lem:comparison-unit}.

Apply the elementary factorization \eqref{eq:diag-factor}
to $\operatorname{diag}(\overline u,\overline u^{-1})$.
For each elementary factor lift its off-diagonal entry from
$\overline R_*$ to a polynomial in the components of
$p'=(q,a')$.
Applying the corresponding shears to
the column $(y_1,w_1^*)^{\top}$ gives a first component
with class $\overline u[y_1]=[y_2]$ in $M_*$. A shear over $p'$
then makes the first entry equal to $y_2$.

The class of the last component on $C'$ is still
$\mu\,\delta w_0$. Indeed, the map $M_*\to \Bbbk[C']$ given by
$[v]\mapsto\mu_v|_{C'}$ is surjective since $\mu_{w_1}=1$
and $R_*\to \Bbbk[C']$ is surjective. Thus the action on
these classes factors through $\overline R_*$,
and $\overline u^{-1}$ restricts to one on $C'$ by
\eqref{eq:pr6-13}.
By Lemma~\ref{lem:common-class}(\ref{lem:common-class:2}),
this is also the class of $w_2^*$. Part~(\ref{lem:common-class:1})
of Lemma~\ref{lem:common-class} gives $\mathcal H_2(f_2')=C'$ with universal
family $V\times_S C'$ and bounds the geometric fiber lengths
of $f_2'$ by two. Lemma~\ref{lem:pr1-1} for $f_2'$ therefore
gives a shear over $f_2'$ making the last component equal to
$w_2^*$. This takes
the first embedding in \eqref{eq:pr6-12} to the second.
Undoing the preparatory changes gives a composition of linear
changes of coordinates and shears taking $(f,w_1)$ to $(f,w_2)$.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\phantomsection\label{subsec:conclusion-A}
\noindent\emph{Completion of the induction.}

\begin{proof}[Proof of Theorem~\ref{thm:infinite} for $3n/2+2\le m\le2n$]
Let $i\colon\A^n_{\Bbbk}\hookrightarrow\A^m_{\Bbbk}$ be an embedding.
We have $r=2n-m+1\ge1$ and $n\ge2r+2$. Starting with $h=n$,
apply Lemma~\ref{lem:pr2-2} with $b=n-h$ and $N=m-b-1$
at each step with $h\ge r+2$. This gives $h=r+1$.
Choose the lists \eqref{eq:pr2-2} as in
Subsection~\ref{subsec:pr2-lists}. Repeating the step of
Lemma~\ref{lem:relative-insertion} gives $h=1$ and a
finite projection omitting one component while retaining
the $n-1$ coordinates on $\A^n_{\Bbbk}$ already obtained. Apply
Lemma~\ref{lem:pr2-1} over this base with $b=n-1$, $h=1$,
$N=m-n$ and $2N-b-3h=n-2r>0$. Write $(f,w_1)$ for the
new embedding. In the coordinate system obtained on $\A^n_{\Bbbk}$ by
the induction, let $w_2$ be the coordinate other than the
$n-1$ retained ones. Then $(f,w_2)$ is an embedding. Parts~(\ref{lem:pr2-1:1})
and~(\ref{lem:pr2-1:2}) of Lemma~\ref{lem:pr2-1} give the
hypotheses on $f$ in Lemma~\ref{lem:last-comparison}, which
allows us to replace $w_1$ by $w_2$.

Permute the $n$ recovered coordinates
into the first $n$ positions and subtract polynomials in them
to make the remaining $m-n$ components zero. Extend the inverse
of the automorphism of $\A^n_{\Bbbk}$ used in the induction
to $\A^m_{\Bbbk}$ by the identity on the last $m-n$ coordinates.
For the original embedding $i$, the composition $\Phi$ of
linear automorphisms and shears satisfies $\Phi\circ i(x)=(x,0)$.
\end{proof}

\section{Rectifications of \texorpdfstring{$\A^{2r+1}\hookrightarrow\A^{3r+3}$}{A\string^(2r+1) into A\string^(3r+3)} for \texorpdfstring{$r\ge2$}{r at least two}}\label{sec:boundary}

\subsection{Reduction to an embedding over \texorpdfstring{$\Bbbk[s]$}{k[s]} and the local problem}\label{subsec:boundary-relative}

Let $\Bbbk$ be an infinite field and $r\ge2$. We prove
Theorem~\ref{thm:infinite} for $n=2r+1$ and $m=3r+3$.
The first three pairs $(n,m)$ are $(5,9)$, $(7,12)$ and $(9,15)$.
By Lemma~\ref{lem:boundary-first} we can make a coordinate $s$
on $\A^{2r+1}_{\Bbbk}$ the first component of the embedding.
Keeping $s$ fixed, we are left with an embedding of affine
spaces over $\Bbbk[s]$. We shall prove the following proposition.

\begin{proposition}\label{prop:boundary-relative}
Let $\Bbbk$ be an infinite field, $s$ an indeterminate and $r\ge2$.
For every embedding
\[
 i\colon\A^{2r}_{\Bbbk[s]}\hookrightarrow\A^{3r+2}_{\Bbbk[s]}
\]
over $\Bbbk[s]$ there is a composition $\Phi$ of invertible linear
changes of coordinates and shears over $\Bbbk[s]$ on $\A^{3r+2}_{\Bbbk[s]}$
such that $\Phi\circ i(x)=(x,0)$.
\end{proposition}

We first work over the local ring of the line at a closed point.
In the notation of Section~\ref{sec:pr2}, the dimensions to use
over this ring are
\[
 n_0=2r,\qquad m_0=3r+2,\qquad
 \rho=2n_0-m_0+1=r-1,\qquad m_0-n_0=r+2.
\]
Thus $n_0=2\rho+2$. On each geometric fiber we have the
dimension estimates of the equality case in
Subsection~\ref{sec:exceptional}. To choose the projections,
however, we must also prove that they are finite over the
local ring. In Lemma~\ref{lem:boundary-lists} we obtain these
finite morphisms by replacing linear forms on $\A^{n_0}_R$
one at a time by components of the embedding.

\begin{proposition}\label{prop:boundary-local}
Let $\Bbbk$ be an infinite field, $\mathfrak p$ a maximal ideal of
$\Bbbk[s]$, $R=\Bbbk[s]_{\mathfrak p}$ and $r\ge2$. For every embedding
$i\colon\A^{2r}_R\hookrightarrow\A^{3r+2}_R$ over $R$
there is a change of coordinates $\Phi$ on $\A^{3r+2}_R$
over $R$ such that $\Phi\circ i(x)=(x,0)$.
\end{proposition}

We adapt the construction of the translated family in
Proposition~\ref{prop:extended} to $R$. In comparing the last
components we shall interpolate on the translated family itself.
This allows us to work with exceptional loci having finite
geometric fibers over $R$ even when the loci are not finite
over $R$. To prove Proposition~\ref{prop:boundary-relative}
we shall also need to control which variables occur in the
shears. We make the choices needed for this purpose during the
local construction and verify the factorizations in
Subsection~\ref{subsec:boundary-admissible}.

\subsection{Projections over \texorpdfstring{$\Bbbk[s]_{\mathfrak p}$}{the local ring of the line} and finiteness on the total space}\label{subsec:boundary-projections}

Fix $R$ as in Proposition~\ref{prop:boundary-local}. Until the end
of its proof we take products over $R$ unless otherwise specified.
For an affine $R$-scheme $T$ we write $R[T]$ for its coordinate ring.
For an $R$-morphism $F\colon T\to\A^d_R$ we write
$F^*R[\A^d_R]\subset R[T]$ for the image of the pullback
$F^*\colon R[\A^d_R]\to R[T]$.
At a stage when $b$ coordinates have been recovered, write
\[
 X=\A^b_R\times_R\A^h_R,\qquad b=n_0-h.
\]
We write $b_1,\ldots,b_b$ for the standard coordinates on
$\A^b_R$ and their pullbacks, and $\operatorname{pr}_1$ for
the projection onto $\A^b_R$. If $b=0$, the tuple is empty.

\smallskip
\noindent\emph{Descent.}
Let $f\colon X\to\A^d_R$ be a finite morphism with all geometric
fibers of length at most two. Put $Z_f=f(X)\subset\A^d_R$.
Put $C=\mathcal H_2(f)$ and let $\pi\colon D\to C$ be the
universal family. The proof of Lemma~\ref{lem:pr1-1} applies
over $R$. Indeed, locally on $Z_f$ the
finite algebra is generated as a module by $1$ and one other
element. The calculation of its first Fitting ideal and of the
quotient by the base ring in that proof is valid over any
commutative ring. Thus $C$ is closed in $Z_f$,
$D=X\times_{Z_f}C$ is closed in $X$, and
\begin{equation}\label{eq:boundary-descent}
 v\in f^*R[\A^d_R]\quad\Longleftrightarrow\quad
 v|_D\in\pi^*R[C]\qquad (v\in R[X]).
\end{equation}

\smallskip
\noindent\emph{Choices on the two fibers.}
We use the geometric generic and special fibers over
$\operatorname{Spec}R$, with ground fields the algebraic
closures of the fraction field and of the residue field of $R$,
respectively. A finite collection of nonempty open conditions
on an affine parameter space over either of these fields can
be satisfied simultaneously by parameters in $\Bbbk$.
Indeed, for each open set choose a nonempty principal open
subset. Expand the coefficients of its defining polynomial in
a $\Bbbk$-basis of their span. At least one of the polynomials
over $\Bbbk$ in this expansion is nonzero. Require one such
polynomial for each open set to have nonzero value.
Since $\Bbbk$ is infinite, such parameters exist.
This argument imposes no separability condition on the residue
field.

If a finite morphism $u\colon T\to Z$ over $R$ is an embedding
on both geometric fibers, it is an embedding. Indeed, the
cokernel of $\OO_Z\to u_*\OO_T$ is a finite $\OO_Z$-module.
Its restriction to both fibers is zero, so all its stalks
vanish by Nakayama's lemma.

\smallskip
\noindent\emph{Finiteness on the total space.}
We can extend any finite collection of the affine schemes of
finite type over $R$, morphisms and equations under consideration
to a principal open neighborhood $U=D(P)$ of $\mathfrak p$
in $\A^1_{\Bbbk}$. We shrink $U$ when necessary. In fact, the
presentations and the relations among the chosen functions
involve only finitely many denominators outside $\mathfrak p$.
For a finite morphism $T\to Z$ include monic equations over
$R[Z]$ for the generators of $R[T]$, and for an embedding
include lifts of these generators to $R[Z]$.
If both geometric fibers of $T$ have dimension at most $a$, we
can take its extension $T_U$ of dimension at most $a+1$. Every
component dominating $U$ has this bound since its generic fiber
has dimension at most $a$. Of the other components we need keep
only those over $\mathfrak p$.

Let $b,u,v\ge0$ be integers, let $T$ be an affine scheme of
finite type over $R$ and let
\[
  \beta=(b_1,\ldots,b_b)\colon T\to\A^b_R,\qquad
  F\colon T\to\A^u_R,\qquad G\colon T\to\A^v_R
\]
be morphisms such that $(\beta,F)$ and $(\beta,G)$ are finite.
Let $U=D(P)$ be a principal open neighborhood of $\mathfrak p$
in $\A^1_{\Bbbk}$ over which $T,\beta,F,G$ admit extensions
$T_U,\beta_U,F_U,G_U$ such that $(\beta_U,F_U)$ and
$(\beta_U,G_U)$ are finite morphisms of $U$-schemes.
Let $e_1,e_2\ge0$ be integers with $e_1+e_2\ge\dim T_U$.
For general linear maps $p\colon\A^u_{\Bbbk}\to\A^{e_1}_{\Bbbk}$
and $q\colon\A^v_{\Bbbk}\to\A^{e_2}_{\Bbbk}$, the morphism
\[
  (\beta,p\circ F,q\circ G)\colon
  T\longrightarrow\A^b_R\times_R\A^{e_1+e_2}_R
\]
is finite. Indeed, by Lemma~\ref{lem:mixed-projection} applied to
$T_U$ over $\Bbbk$, the morphism
\[
  (s,1/P(s),\beta_U,p\circ F_U,q\circ G_U)
\]
is finite. Since $s\mapsto(s,1/P(s))$ is a closed immersion
of $U$ into $\A^2_{\Bbbk}$, the morphism
$(\beta_U,p\circ F_U,q\circ G_U)$ of $U$-schemes is finite.
Its base extension to $R$ is $(\beta,p\circ F,q\circ G)$.

Let $c\ge0$ be an integer and let $w\colon T\to\A^c_R$ be a
morphism. Suppose that for each geometric point $\sigma$ of
$\operatorname{Spec}R$ the morphisms $(\beta_\sigma,F_\sigma,w_\sigma)$
and $(\beta_\sigma,G_\sigma,w_\sigma)$ are embeddings of $T_\sigma$
and that
\[
  \dim\mathcal H_2(\beta_\sigma,w_\sigma)<e_1+e_2.
\]
By Corollary~\ref{cor:mixed-embedding}(\ref{cor:mixed-embedding:1})
applied separately to the geometric generic and special fibers,
the restriction of $(\beta,p\circ F,q\circ G,w)$ to each
fiber is an embedding for general $p,q$. We can satisfy both
open conditions and the finiteness condition simultaneously
with $p,q$ defined over $\Bbbk$. Since $(\beta,p\circ F,q\circ G,w)$
is finite and is an embedding on both geometric fibers, it is
an embedding over $R$.

\smallskip
\noindent\emph{Families of shears over the local ring.}
We describe the modifications of Lemmas~\ref{lem:inf-jets}
and~\ref{lem:pr1-3} that we need. Write
\[
 F=(H_1,\ldots,H_l,a),\qquad l+1>h,
\]
and suppose that $(b_1,\ldots,b_b,F)$ embeds $X$. Fix $1\le d\le l$.
Consider a finite collection of finite morphisms of the form
\[
             (b_1,\ldots,b_b,H_1,\ldots,H_j,L),\qquad d\le j\le l,
\]
where $L$ is a tuple of functions on $X$ that may vary
with the morphism.
Fix integers $q,M\ge1$. We consider jets of order $q$ at a set of at most
$M$ distinct points of a geometric fiber of $X$ over $R$.

We also need the variant of Lemma~\ref{lem:pr1-3} in which
$(b_1,\ldots,b_b,F)$ need only embed each union of at most $M$ such jet
neighborhoods off a closed subscheme $V\subset X$. Let $Y$
be the scheme-theoretic image of $(b_1,\ldots,b_b,F)|_V$
and suppose that
\[
  |(b_1,\ldots,b_b,F)^{-1}(Y)|=|V|.
\]
We require
two conditions on a general direction in $\Bbbk^{l+1}$.
Projection along it over $\A^b_R$ must separate any prescribed
finite set of geometric points off $Y$ from $Y$. Also,
projection of the first $d$ coordinates along the first $d$
entries of this direction must be finite on $Y$ over $\A^b_R$.
The latter condition implies that projection along the
direction itself is finite on $Y$. For an embedding we take
$V=Y=\varnothing$.

Let $\operatorname{Spec}K\to\operatorname{Spec}R$ be a geometric
point and let $P_1,\ldots,P_m\in(X_K\setminus V_K)(K)$ be distinct,
where $1\le m\le M$. For $v\in K^{l+1}\setminus\{0\}$ let
$p_v\colon\A^{l+1}_K\to\A^l_K$ be a surjective linear map with
kernel $Kv$. Put
\[
 \pi_v=\operatorname{id}_{\A^b_K}\times p_v\colon
 \A^b_K\times\A^{l+1}_K\longrightarrow\A^b_K\times\A^l_K.
\]
For general $v$ we have
\[
 \begin{aligned}
 F_K(P_i)-F_K(P_j)&\notin Kv
    &&(i<j,\ \operatorname{pr}_1(P_i)=\operatorname{pr}_1(P_j)),\\
 Kv\cap d_{P_i}F_K(\ker d_{P_i}\operatorname{pr}_1)&=\{0\}
    &&(1\le i\le m).
 \end{aligned}
\]
Indeed, the differences in the first condition are nonzero and
the spaces $d_{P_i}F_K(\ker d_{P_i}\operatorname{pr}_1)$ have
dimension $h<l+1$. Thus $\pi_v\circ(\operatorname{pr}_1,F_K)$ embeds the union of the jet
neighborhoods. By the simultaneous choice on the two geometric fibers,
for this tuple we may choose a basis
of $\Bbbk^{l+1}$ consisting of vectors $v$ satisfying both
conditions and the two hypotheses on directions for $Y$.
For each such $v$ choose $p_v$ over $\Bbbk$. Then
$(\operatorname{id}_{\A^b_R}\times p_v)|_Y$ is finite and
$\pi_v(\operatorname{pr}_1(P_i),F_K(P_i))\notin\pi_v(Y_K)$
for every $i$.
Put
\[
 I_v=\ker\bigl(((\operatorname{id}_{\A^b_R}\times p_v)|_Y)^*\bigr)
     \subset R[\A^b_R\times\A^l_R].
\]
Since $(\operatorname{id}_{\A^b_R}\times p_v)|_Y$ is finite,
on each geometric fiber we have
\[
 V(I_v)(K)=\pi_v(Y_K(K)).
\]
Thus the restrictions of the elements of $I_v^2$ to the
marked neighborhoods span the space of jets over $K$ by
the Chinese remainder theorem.

When $(b_1,\ldots,b_b,F)$ is an embedding and $l+1=h+r+2$, we make one
further choice. For each of the spanning directions we choose
a second direction over $\Bbbk$ such that projection along the
plane they span still embeds the marked neighborhoods.
Indeed, a general two-plane meets each of the finitely many
vertical tangent images only at zero, since $h+2\le l+1$.
It also avoids the secant directions. We may choose the first
directions in the open set where the first $d$ entries do
not all vanish. Use polynomials in the coordinates retained
after both projections for the shear along the first direction.
Their restrictions still span all the jets, and the increment
is independent of a second coordinate in a suitable linear
coordinate system.

To obtain a single family over $R$, let $m$ range from $1$
to $M$ and put
\[
 A_m=\prod_{i=1}^{m} \Bbbk[x_1,\ldots,x_{n_0}]/
                            (x_1,\ldots,x_{n_0})^{q+1}.
\]
After translation at the $m$ marked points the restrictions
of $(b_1,\ldots,b_b,F)$ to the jet neighborhoods define a point of the
affine space $A_m^{b+l+1}$ over the geometric field.
For any finite list of shears \eqref{eq:inf-jets-shear},
the condition that their derivatives at zero span the jets
in $A_m^{l+1}$ after scalar extension is open in this space.
As in the proof of Lemma~\ref{lem:inf-jets}, the choices of
directions and polynomials apply also after composing $(b_1,\ldots,b_b,F)$
with any automorphism over $\A^b_R$ fixing $Y$.
The union of the opens is quasi-compact, so finitely many
lists suffice. Concatenate them for both fibers and all numbers
of points up to $M$. Give each shear its own parameter and
repeat the list $(n_0+1)M+1$ times. For each fixed tuple,
failure of surjectivity of the differential in every successive
copy imposes at least one condition per copy, since at zero
the new directions span the jets. The later copies act on
the truncated functions by isomorphisms. The tuples of marked
points on each fiber vary in dimension at most $n_0M$.
The incidence estimate in the proof of Lemma~\ref{lem:inf-jets}
therefore gives a nonempty open set of parameters on each
fiber where the differential is surjective for all tuples.

To preserve the prescribed finite morphisms, make the two
monic corrections of the proof of Lemma~\ref{lem:pr1-3}.
In coordinates adapted to each direction they add
$\tau^2 P^e$ and $\tau^2 Q^{e'}$ with shear parameter $\tau$,
where $P,Q$ are the monic equations used in \eqref{eq:pr1-2}
for the two coordinates on $Y$. When $Y$ is empty we may use
the coordinates themselves. The equations exist because the
projection of the first $d$ coordinates along the first $d$
entries of the direction is finite on $Y$ over $\A^b_R$.
The equations are fixed independently of the shear parameters.
The corrections vanish to first order in $\tau$ and, for
$e,e'\ge2$, on the first infinitesimal neighborhood of $Y$.
Choose the exponents successively over the Laurent polynomial
ring in the shear parameters over $R$, using Lemma~\ref{lem:pr1-2}.
If $\operatorname{char} \Bbbk=p>0$, take them divisible by $p$.
The differential at zero used for each copy is unchanged.
Restrict the open sets of parameters to nonzero values of all
the shear parameters. The prescribed morphisms are finite for
the new components, and the two open sets admit simultaneous
choices over $\Bbbk$.

\begin{lemma}\label{lem:boundary-projection}
Let $1\le h\le n_0$, $b=n_0-h$ and $N=m_0-b-1=r+h+1$.
Suppose that $(f,w)=(b_1,\ldots,b_b,F_1,\ldots,F_N,w)$ embeds $X$
over $\A^b_R$ and $f$ is finite. We may prescribe finitely many
finite morphisms $(b_1,\ldots,b_b,F_1,\ldots,F_j,L)$ with $1\le j\le N$
and fixed tuples $L$ on $X$. After shears over $\A^b_R$, retaining
the notation for the components, all these morphisms and $f$
are finite and all geometric fibers of $f$ have length at most
two. The schemes $C=\mathcal H_2(f)$ and $D$ of its universal
family $\pi\colon D\to C$ are smooth over $R$ of relative
dimension $\rho$ wherever nonempty. The discriminant locus
$C_0$ of $\pi$ has geometric fibers over $R$ of dimension at most
$\rho-1$. For the projection $p_b\colon C\to\A^b_R$, on either
geometric fiber we have
\begin{equation}\label{eq:boundary-pairs}
 \dim\operatorname{Conf}_2(p_b)\le 2\rho-b,\qquad
 \dim\mathcal R_{p_b}\le 2\rho-b-1,
\end{equation}
where $\mathcal R_{p_b}$ parametrizes lines in the kernel of
the relative differential of $p_b$ over $R$.
\end{lemma}

\begin{proof}
Use the family of shears just constructed with $l=N$, $a=w$,
$M=4$ and $q=3$. Include $f$ among the prescribed finite
morphisms and take $d$ to be the smallest of the indices $j$.
On each geometric fiber
\[
 b+2h-N=\rho,\qquad 2N-b-3h=2.
\]
The incidences in the proof of Lemma~\ref{lem:pr2-1} have the
same codimensions with these values. In particular a length-three
subscheme imposes $2N$ conditions and varies in dimension at most
$b+3h$ by Lemma~\ref{lem:triple-count}. On the charts
\eqref{eq:first-projection-chart} the $N$ equations of $C$
and their pullbacks to the universal family have relative
differentials of rank $N$ at their zeros for general parameters
on each fiber. Choose parameters in $\Bbbk$ meeting both sets of
open conditions, including the discriminant and incidence
bounds of Lemma~\ref{lem:pr2-1}(\ref{lem:pr2-1:2})--%
(\ref{lem:pr2-1:3}). Since the charts and their universal
families are smooth over $R$ of relative dimension $b+2h$,
the relative Jacobian criterion gives the smoothness of $C,D$
over $R$ and their relative dimension $\rho$.
\end{proof}

\smallskip
\noindent\emph{Recovery down to $h=r$.}
For $h\ge r+1$ a general projection over $\A^b_R$ retaining $N$
components in addition to $b_1,\ldots,b_b$ is finite since $N\ge2r+1$,
the dimension of $\A^{n_0}_U$ being $2r+1$.
Apply Lemma~\ref{lem:boundary-projection}. For $C\ne\varnothing$,
\eqref{eq:cover-dimension} and \eqref{eq:boundary-pairs} give,
on either geometric fiber,
\[
 \dim\operatorname{Hilb}^2(D/\A^b_R)
       \le\max\{\rho,2\rho-b\}\le h-2.
\]
Indeed the fibers of $\pi$ have length two, so their tangent
spaces have dimension at most one. Since $h-1\ge\rho+1$,
projection of $D$ over $\A^b_R$ to $h-1$ general linear forms
in the remaining $h$ coordinates is finite on a neighborhood
of $\mathfrak p$ and embeds $D$ over $R$.
Complete these forms $x'$ to linear coordinates $(x',x_h)$.
Extend $(w-x_h)|_D$ to a polynomial $P(b_1,\ldots,b_b,x')$ over $R$.
By \eqref{eq:boundary-descent} a shear over $f$ replaces $w$
by $x_h+P(b_1,\ldots,b_b,x')$. For $C=\varnothing$ take $P=0$.
Replacing $x_h$ by $x_h+P(b_1,\ldots,b_b,x')$ is a shear on $X$ over $\A^b_R$.
Repeating the construction for $h=n_0,\ldots,r+1$ leaves
$r$ coordinates to recover.

\subsection{Simultaneous construction of finite projections using monic polynomials}\label{subsec:boundary-lists}

For $2\le h\le r$ put $\ell=r+h$ and write the embedding as
\[
 (b_1,\ldots,b_b,H_1,\ldots,H_{\ell+1},w)\colon
 X\hookrightarrow\A^b_R\times_R\A^{\ell+2}_R .
\]
Let $L_1,\ldots,L_h$ be a basis over $\Bbbk$ of the linear forms
in the coordinates on $\A^h_R$. Write
$H_{\le i}=(H_1,\ldots,H_i)$. We first require that
\begin{equation}\label{eq:boundary-auxiliary}
   (b_1,\ldots,b_b,H_{\le\ell+1-i},L_{h-i+1},\ldots,L_h)
   \quad\text{be finite for }0\le i\le h .
\end{equation}
For $i=0$ the list of linear forms is empty.
At $h=r$ choose general linear coordinates over $\Bbbk$ on both
affine spaces over $\A^b_R$. For each $i$ use the embedding and
the identity of $X$ in Lemma~\ref{lem:mixed-projection} over
$U$ as in Subsection~\ref{subsec:boundary-projections}.
We retain $\ell+1=2r+1$ functions besides $b_1,\ldots,b_b$. Thus
\eqref{eq:boundary-auxiliary} holds for a common choice of
coordinates. For \eqref{eq:pr2-2} we need a projection retaining
only $\ell$ functions besides $b_1,\ldots,b_b$.

\begin{lemma}\label{lem:boundary-lists}
For $2\le h\le r$ suppose the embedding
$(b_1,\ldots,b_b,H_1,\ldots,H_{\ell+1},w)$ and the basis $L_1,\ldots,L_h$
satisfy \eqref{eq:boundary-auxiliary}. By linear automorphisms
and shears on $\A^b_R\times_R\A^{\ell+2}_R$ over $\A^b_R$,
leaving the forms $L_i$ unchanged, we can arrange that
\begin{equation}\label{eq:boundary-lists}
 (b_1,\ldots,b_b,H_{\le\ell-j},L_1,\ldots,L_j)
       \quad\text{is finite for } 0\le j\le h-2 .
\end{equation}
\end{lemma}

\begin{proof}
We proceed by descending induction on $j$ from $h$ to $1$.
At the start of step $j$ we require finiteness of the morphisms
\[
 \begin{aligned}
 A_i^{(j)}&=(b_1,\ldots,b_b,H_{\le\ell+1-i},L_{j-i+1},\ldots,L_j)
                   &&(0\le i\le j),\\
 M_l&=(b_1,\ldots,b_b,H_{\le\ell-l},L_1,\ldots,L_l)
                   &&(j\le l\le h).
 \end{aligned}
\]
For $j=h$ this follows from \eqref{eq:boundary-auxiliary},
since $M_h$ contains all the coordinates on $X$.
With the exception of $M_h$, each morphism retains at least
the first $d_*=r+1$ functions $H_i$. Apply
Lemma~\ref{lem:boundary-projection} to $f=(b_1,\ldots,b_b,H_{\le\ell+1})$,
preserving the finiteness of these morphisms.
Let $D$ be the universal family over $\mathcal H_2(f)$.

\smallskip
\noindent\emph{Projection of $D$.}
We first make $(b_1,\ldots,b_b,H_{\le r})$ finite on $D$. Assume
$D\ne\varnothing$. We can extend $D$ to a neighborhood of
$\mathfrak p$ with total dimension at most $\rho+1=r$.
A general linear projection of $f|_D$ over $\A^b_R$ retaining
$d_*$ functions is therefore finite. After an invertible linear
change of these functions this projection uses the column
\[
 (H_1,\ldots,H_{d_*})^\top+
       M(H_{d_*+1},\ldots,H_{\ell+1})^\top
\]
for a general matrix $M$ over $\Bbbk$. We realize the addition on
$D$ as in the proof of Lemma~\ref{lem:extended-common}.
Write $M=\sum_{i=1}^{d_*}v_iT_i$ with $v_i$ a basis of
$\Bbbk^{d_*}$ and $T_i$ rows with nonzero last entry. For any
basis, varying the rows gives a dense open set of matrices.
Choose the pairs successively, at each step retaining a nonempty
open set of choices of the other pairs.

A nonzero polynomial in the current first $d_*$ coordinates
vanishes on $f(D)$, since $d_*>r$. Indeed, take a polynomial
vanishing on their image on the extension of $D$ over $U$,
raising it to a power if necessary. Choose $v_i$ where its
highest homogeneous part does not vanish. This is a further
nonempty open condition on $v_i$. Take a basis with first vector
$v_i$ and write $U_1,\ldots,U_{d_*}$ for the coordinates in
this basis. After division by a nonzero scalar the polynomial
is monic in $U_1$, say $P(U_1)$, with coefficients in the
other $U_j$. Replace the last of the coordinates
$H_{d_*+1},\ldots,H_{\ell+1}$ by their linear combination $a$
with coefficients $T_i$. Make the two shears
\[
               a'=a+P(U_1)^e,\qquad U'_1=U_1+a'
\]
and return to the original linear coordinates.
On $D$ the coordinates after $H_{d_*}$ are unchanged and
the first $d_*$ entries have received the prescribed addition
$v_iT_i(H_{d_*+1},\ldots,H_{\ell+1})^\top$.

The full tuple $f$ generates the same algebra after these
changes. Each of the other morphisms except $M_h$ retains the
first $d_*$ functions and omits $H_{\ell+1}$. In its algebra
we have replaced $U_1$ by $(U_1+a)+P(U_1)^e$.
Lemma~\ref{lem:monic} preserves finiteness for all these
morphisms when $e$ is sufficiently large. After the $d_*$
additions, a general linear change among the first $d_*$
coordinates makes $(b_1,\ldots,b_b,H_{\le r})$ finite on $D$, since its
extension has dimension at most $r$. This change again preserves
all the finiteness conditions.

\smallskip
\noindent\emph{Replacing $L_j$.}
Choose a monic polynomial $P_j(T)\in \operatorname{im}\bigl((b_1,\ldots,b_b,H_{\le r})^*\bigr)[T]$
of positive degree such that $P_j(L_j)|_D=0$, lifting the
coefficients of a monic equation on $D$. If $D$ is empty,
take $P_j(T)=T$. By \eqref{eq:boundary-descent},
$P_j(L_j)\in f^*R[\A^{m_0-1}_R]$. Hence a shear over $f$ replaces $w$ by
\[
                    w'=w+P_j(L_j)^e .
\]
In $M_j$ and in each $A_{i+1}^{(j)}$ for $0\le i<j$ the
components other than $L_j$ include $b_1,\ldots,b_b,H_{\le r}$.
Lemma~\ref{lem:monic} therefore gives finiteness after replacing
$L_j$ by $w'$ for one sufficiently large $e$. In characteristic
$p>0$ we take $e$ divisible by $p$.

Insert $w'$ immediately after $H_{\ell-j}$ and take the old
$H_{\ell+1}$ as the new omitted component. With the new indices,
the modified $M_j$ gives $M_{j-1}$, and the modified
$A_{i+1}^{(j)}$ gives $A_i^{(j-1)}$ up to a permutation.
The old $M_l$ for $l\ge j$ remain finite since the insertion
leaves $H_{\le\ell-l}$ unchanged. This proves the induction
step and gives \eqref{eq:boundary-lists} after step $1$.
\end{proof}

\subsection{The translated family over the local ring and recovery of all but one coordinate}\label{subsec:boundary-translate}

We use the second projection both to recover a coordinate
over $\A^b_R$ and to compare two embeddings over $R$. Write
\[
 \begin{aligned}
 (f,w)&=(g,a,w)\colon X\hookrightarrow Z\times_R\A^2_R,\\
 g&=(b_1,\ldots,b_b,H_1,\ldots,H_\ell),\qquad
 Z=\A^b_R\times_R\A^\ell_R,\qquad \ell=m_0-b-2=r+h.
 \end{aligned}
\]
For the recovery of a coordinate take $2\le h\le r$ and
$d=r+2$. For the comparison take $b=0$, $h=n_0$ and
$d=\ell=3r$.

\begin{lemma}\label{lem:boundary-translate}
In either case suppose $f$ is finite with geometric fibers
of length at most two. Assume that $C=\mathcal H_2(f)$ is
nonempty, that $C$ and its universal family $\pi\colon D\to C$
satisfy the smoothness and dimension conclusions of
Lemma~\ref{lem:boundary-projection}, and that the geometric
fibers of the discriminant locus $C_0$ have dimension at most
$\rho-1$ over $R$. For $b>0$ assume also \eqref{eq:boundary-pairs}
for $p_b\colon C\to\A^b_R$ and \eqref{eq:boundary-lists}.
Put $V=D\times_R\A^1_R$ and $S=C\times_R\A^1_R$.
For general $e\in \Bbbk^{n_0}$ the morphism
$V\to X$ given by translation along $e$ is an embedding.
We use this embedding and the family over $S$ given by
\begin{equation}\label{eq:boundary-family}
 V\hookrightarrow X,\quad (\xi,t)\longmapsto \xi+te,\qquad
 \lambda=\pi\times\operatorname{id}_{\A^1_R}\colon V\to S .
\end{equation}
Write $e^{(b)}$ for the component of $e$ in $\Bbbk^b$ and set
$s_b(c,t)=p_b(c)+te^{(b)}$. Put $w_0=w|_D$ and use the same
notation for its pullback to $V$.

By linear automorphisms and shears on
$Z\times_R\A^1_R$ over $\A^b_R$ we can make $g$ finite,
preserving \eqref{eq:boundary-lists} when $b>0$, and arrange
the following.
\begin{enumerate}
\item\label{lem:boundary-translate:1}
There is an embedding $j\colon S\hookrightarrow Z$ with
\[
 j(c,t)=(s_b(c,t),z(c),t,0,\ldots,0),\qquad
              f|_V=(j\circ\lambda,tw_0),
\]
where $z$ consists of $d-1$ functions on $C$.
\item\label{lem:boundary-translate:2}
Identify $S$ with $j(S)$. The normal map
$\cN_{V/X}\to\lambda^*\cN_{S/Z}$ of $g$ is injective on
geometric fibers and constant under translation in $t$.
The family $\lambda$ identifies $S$ with an open and closed
subscheme of $\mathcal H_2(g)$ on which $\mathcal H_2(f)$
is given by $t=0$.
\item\label{lem:boundary-translate:3}
Let $E_g$ be the reduced image of $\mathcal H_2(g)\setminus S$
in $Z$ and put $W=|S\times_Z E_g|$. The set $W$ has finite
geometric fibers over $R$. Over a geometric point of $S$ the
fiber of $g$ is the disjoint union of the fiber of $\lambda$
and possibly additional reduced points outside $V$. Such
points occur precisely over $W$. At every point of $W$ we have
$t\ne0$, $\lambda$ is \'etale over the point and, for $b>0$,
the relative differential of $s_b$ over $R$ is injective.
\item\label{lem:boundary-translate:4}
Put $Y=f(V)$. For any $q,M\ge1$ there is a family of
compositions of shears $\Phi_\omega$ of $Z\times_R\A^1_R$
over $\A^b_R$ fixing the first infinitesimal neighborhood of $Y$.
Write
\[
  \Phi_\omega\circ f=(b_1,\ldots,b_b,H_{1,\omega},\ldots,
                         H_{\ell,\omega},a_\omega).
\]
On each geometric fiber over $R$ the differential of the joint
evaluation of the jets of order $q$ of
$(H_{1,\omega},\ldots,H_{\ell,\omega},a_\omega)$ is surjective at every
parameter in a nonempty open set for all tuples of at most
$M$ distinct points outside $V$. We can choose the parameters
over $\Bbbk$ so that parts~(\ref{lem:boundary-translate:1})--%
(\ref{lem:boundary-translate:3}) and all the finiteness
conditions continue to hold.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The translated schemes.}
A projection along a general $e$ retaining $n_0-1=2r-1$
coordinates is finite on $D$ since $2r-1\ge\rho+1$.
On each geometric fiber $\dim\operatorname{Hilb}^2(D)\le2\rho$
since $D$ is smooth of relative dimension $\rho$.
As $2\rho<2r-1$, this projection embeds $D$ over $R$.
Thus $D$ is the graph of a function on its projected image
and the inverse image of that image in $X$ is precisely $V$
under \eqref{eq:boundary-family}.

Since $(f,w)$ is an embedding, $1,w_0$ span
the algebra of each geometric fiber of $\pi$. Hence
$R[D]=R[C]\oplus R[C]w_0$. Write $w_0^2=\alpha w_0+\beta$
with $\alpha,\beta\in R[C]$. Put $Y=f(V)$.
Since $D$ is given by $t=0$ on $V$ and
$R[X]\to R[V]$ is surjective, \eqref{eq:boundary-descent} gives
\begin{equation}\label{eq:boundary-image}
 R[Y]=R[C]+tR[V]=R[C][t]\oplus tR[C][t]w_0 .
\end{equation}
Indeed, every function on $V$ whose restriction at $t=0$ belongs
to $R[C]$ lifts to an element of $f^*R[\A^{m_0-1}_R]$. Thus $\lambda$ factors
through the finite locally free cover $q_Y\colon Y\to S$ of
degree two given over $R[C][t]$ by
\[
                 u=tw_0,\qquad u^2-\alpha tu-\beta t^2=0.
\]
The two direct summands in \eqref{eq:boundary-image} give the
same description after passage to either geometric fiber.
The map $V\to Y$ is surjective and is an isomorphism where
$t\ne0$. Let $I(V)$ and $I(Y)$ be the defining ideals in
$R[X]$ and $R[\A^{m_0-1}_R]$, respectively. Since $D\subset V$,
\eqref{eq:boundary-descent} gives $I(V)\subset f^*R[\A^{m_0-1}_R]$.
Hence $f^*I(Y)=I(V)$ and $f^{-1}(Y)=V$.
All geometric fibers of $f$ of length two lie in $D$, so every
nonempty geometric fiber off $Y$ has length one. Also $w|_V-w_0$
belongs to $R[Y]$, so a shear over $f$ can make $w|_V=w_0$.

\smallskip
\noindent\emph{Coordinates on $Y$.}
For $T=S$ or $Y$, take the morphism to $\A^b_R$ to be $s_b$ or
$s_b\circ q_Y$, respectively. The last two columns of
\eqref{eq:boundary-dimensions} give estimates for the
dimension of an extension $T_U$ to a neighborhood of
$\mathfrak p$ and for the dimension of the relative Hilbert
scheme on either geometric fiber over $R$.
\begin{equation}\label{eq:boundary-dimensions}
\begin{array}{@{}lccc@{}}
 \toprule
       & d-1 & \dim T_U & \dim\operatorname{Hilb}^2(T/\A^b_R)\\
 \midrule
 b>0 & r+1 & r+1 & \rho+1=r\\
 b=0 & 3r-1 & r+1 & 2\rho+2=2r\\
 \bottomrule
\end{array}
\end{equation}
Indeed, both $S$ and $Y$ have relative dimension $\rho+1$.
If $b>0$, then $b\ge r=\rho+1$. Apply the proof of
Lemma~\ref{lem:extended-bounds} on each geometric fiber, with
\eqref{eq:boundary-pairs} for $p_b$ and a common general
$e^{(b)}$. Projection of $p_b$ along $e^{(b)}$ and translation by
$te^{(b)}$ give
\[
 \dim\operatorname{Conf}_2(s_b)\le2\rho-b+2\le\rho+1,\qquad
 \dim\mathcal R_{s_b}\le2\rho-b+1\le\rho .
\]
In particular the locus where $ds_b$ fails to be injective
has fiber dimensions at most $\rho$. For $b=0$ we have
$\dim\operatorname{Conf}_2(s_b)\le2\rho+2$ and
$\dim\mathcal R_{s_b}\le2\rho+1$. Since the kernel of the
differential of $q_Y$ has dimension at most one,
\eqref{eq:cover-dimension} gives the last column of
\eqref{eq:boundary-dimensions}.

In both rows of \eqref{eq:boundary-dimensions} we have
$\dim T_U\le d-1$ and the last entry is strictly smaller
than $d-1$, since $r\ge2$. Thus a general projection over $\A^b_R$
retaining $d-1$ linear forms embeds $T$ over $R$.
For $b=0$ a general choice of $\ell=3r$ components of $f$
also makes $g$ finite on $X$ since $3r\ge2r+1$.
For $b>0$ the morphism $g$ is already finite by
\eqref{eq:boundary-lists}. In this case make
$(b_1,\ldots,b_b,H_{\le d})$ an embedding on $Y$ by the construction
with the matrices $v_iT_i$ in the proof of
Lemma~\ref{lem:boundary-lists}, now with $Y$ in place of
$f(D)$, $d$ in place of $d_*$ and $a$ as last coordinate.
Indeed $\dim Y_U\le r+1<d$, so the monic equations in that
construction exist. Every morphism in \eqref{eq:boundary-lists}
retains $H_{\le d}$ and omits $a$, so its finiteness is preserved.

We can now subtract functions of $b_1,\ldots,b_b,H_{\le d}$ from
$H_{d+1},\ldots,H_\ell,a$ so that on $Y$ the former vanish
and $a=u$. Choose an embedding $(p_b,\zeta)$ of $C$ over $\A^b_R$.
Then $(s_b,\zeta,t)$ embeds $S$, since $p_b=s_b-te^{(b)}$ there.
Choose $d-1$ linear combinations of $(\zeta,t)$ which together
with $s_b$ embed $S$. Restrict these combinations to $t=0$
and denote the restrictions by $z$. Then $(p_b,z)$ embeds $C$,
so $(s_b,z,t)$ embeds $S$.

To replace $H_{\le d}|_Y$ by $q_Y^*(z,t)$, use the exchanges
in the proof of Lemma~\ref{lem:extended-coordinates}.
Both tuples with $b_1,\ldots,b_b$ define finite morphisms on $Y$, and
adjoining $u$ gives embeddings. Take general linear bases
in the two tuples. At exchange $i$ retain the first $i-1$
new and the last $d-i$ old components. These $d-1$ components
together with $b_1,\ldots,b_b$ define a finite morphism on $Y$ by
\eqref{eq:boundary-dimensions}, since $\dim Y_U\le d-1$.
With $u$ adjoined they embed $Y$, since
$\mathcal H_2(s_b\circ q_Y,u)$ is contained in
$\operatorname{Hilb}^2(Y/\A^b_R)$ on each fiber.
We can therefore express the desired increment on $Y$ in the
retained components and $a$, and choose monic equations on $Y$
for the component to be changed and for $a$ over the retained
components other than $a$. The substitutions \eqref{eq:pr1-2}
with sufficiently high powers of these equations preserve
finiteness by Lemma~\ref{lem:pr1-2} and realize the exchange
on $Y$. Undoing the linear change in the new tuple gives
part~(\ref{lem:boundary-translate:1}). A further general
projection of $(z,t)$ along a line still embeds $S$ over $\A^b_R$
by \eqref{eq:boundary-dimensions} and hence gives a finite
morphism on $Y$.

\smallskip
\noindent\emph{The normal map.}
Use relative tangent bundles over $R$ in
\eqref{eq:translated-theta} and \eqref{eq:translated-L}.
The schemes $X,V,S,Z$ are smooth over $R$.
Write $\theta\colon\cN_{V/X}\to\lambda^*\cN_{S/Z}$ for
the normal map of $g$. Translation in $t$ extends on $V$ and
$S$ to translations on $X$ and $Z$, respectively. Thus we can
compare $\theta$ with the pullback $\theta_0$ of its restriction
to $t=0$. On either geometric fiber the normal sequences for
a fiber of $\lambda$ give the diagram \eqref{eq:pr4-normal-diagram}.
At $t=0$ the differential of $\delta f$ is surjective since
$C$ is smooth of relative dimension $\rho$ and its codimension
in $\operatorname{Hilb}^2(X/R)$ is $m_0-1$.
The right vertical arrow of \eqref{eq:pr4-normal-diagram}
is therefore surjective between spaces of dimension
$2(n_0-\rho-1)=m_0-\rho-3$. It is an isomorphism.
The argument with the socle in the proof of
Lemma~\ref{lem:pr4-1} gives injectivity of $\theta_0$ on
geometric fibers, including those over $C_0$.

Write $j=(s_b,j_H)$ and $H=(H_1,\ldots,H_\ell)$.
In $T_{X/R}|_V\oplus\lambda^*T_{S/R}$ take pairs $(v,\zeta)$
satisfying $d\operatorname{pr}_1(v)=ds_b(\zeta)$ and divide
by the graph of $d\lambda$ on $T_{V/R}$. The quotient $J$
is a vector bundle of rank $h$ since $d\operatorname{pr}_1$
is surjective. Define
\[
 L\colon J\longrightarrow\OO_V^\ell,\qquad
               [v,\zeta]\longmapsto dH(v)-dj_H(\zeta).
\]
Its kernel on each geometric fiber identifies with that of
$\theta$ by sending $[v,\zeta]$ to $v\bmod T_{V/R}$. Indeed
when $dg(v)$ is tangent to $S$, there is a unique $\zeta$
with $dg(v)=dj(\zeta)$. Changing $v$ by a vector tangent to
$V$ changes the pair by an element of the graph.
The bundle $J$ is pulled back from $t=0$ since $d\lambda$,
$ds_b$ and $d\operatorname{pr}_1$ are constant in $t$.
Write $L_0$ for the pullback of $L|_{t=0}$. It is injective
on geometric fibers.

We first make $L$ injective as in Lemma~\ref{lem:extended-injective}.
On each geometric fiber over $R$ the open subset of $\PP(J)$
where $L$ defines a map to $\PP^{\ell-1}$ has dimension at
most $\rho+h=\ell-1$. Choose $\nu\in \Bbbk^\ell$ whose line
has finite inverse image on both fibers, and for which projection
of $(z,t)$ along the first $d$ entries of $\nu$ embeds $S$
over $\A^b_R$. Lift $t,\alpha,\beta$ from this projection to
$T,\widetilde\alpha,\widetilde\beta$ in the retained coordinates.
Put $F=a^2-\widetilde\alpha Ta-\widetilde\beta T^2$.
The equations of $S$ together with $F=0$ define $Y$.
The shear adding $c\nu TF$ to $H$ for $c\in \Bbbk$ fixes $Y$
and has identity differential along $t=0$ on $Y$.

At a geometric point $x\in V$ with $t\ne0$, $f$ embeds
the tangent space of $X$ since its fiber has length one,
and $f|_V$ is an isomorphism onto $Y$ there. Thus $df$ is
injective on normal spaces. If $[v,\zeta]\ne0$ lies in the
kernel of $L_x$, then $t\ne0$ and $dg(v)$ is tangent to $S$.
It follows that $d(F\circ f)(v)\ne0$, so any $c\ne0$ removes
this vector from the kernel. A vector with nonzero image under
$L$ can enter the kernel only if its image spans the line
of $\nu$. Each of the finitely many such lines in the two
fibers of $\PP(J)$ excludes at most one $c$. We may avoid
all these values in $\Bbbk$.

Next replace $L$ by $L_0$ one row at a time as in
Lemma~\ref{lem:extended-normal}. Choose a general matrix
$A\in\operatorname{GL}_\ell(\Bbbk)$ and use the coordinates $AH$.
For each column of $A^{-1}$ require the same projection
condition on its first $d$ entries as for $\nu$.
When row $i$ is omitted, the retained rows are
$A_jL_0$ for $j<i$ and $A_jL$ for $j>i$, where $A_j$ is row
$j$ of $A$. At any fixed line of $J$, vanishing of the retained
rows imposes $\ell-1$ independent conditions on $A$, since
$L,L_0$ are injective on fibers. Hence on either geometric
fiber over $R$ the dimension bound for such lines for general
$A$ is $\rho+h-(\ell-1)=0$. Over $t=0$ or the discriminant
the bound is $-1$. Choose one $A$ meeting these conditions
for all $i$ on both fibers.

The differentials of the equations of the projection of $S$
omitting row $i$, pulled back to $X$, generate the conormal
bundle of $V$ except possibly at the images of these finitely
many lines. At each exceptional point the kernel of the
projected normal map is one-dimensional, since its
projectivization is finite. Lift $t,\alpha,\beta$ using
the retained rows and form the equation $F_i$ of the projected
$Y$ as for $F$. If the pullback of $dF_i$ vanishes on an
exceptional line, the pullback of the differential of some
equation of $S$ in $Z$ is nonzero there, since $df$ is
injective on normal spaces. Replacing $a$ by $a+P(g)$ for
a linear combination $P$ of generators of $I(S)$ changes
the differential of the pulled back equation by
\[
                 t(2w_0-\alpha)\,d(P\circ g)
                  \quad\text{along }V.
\]
The coefficient is nonzero at every exceptional point,
also in characteristic two. We can avoid finitely many
hyperplanes of coefficients over the two geometric fields
by a single choice over $\Bbbk$.

Thus the differentials of the equations of the projected $Y$,
pulled back to $X$, generate $\cN_{V/X}^\vee$ everywhere
by Nakayama's lemma. The desired change in row $i$ of $A\,dH$
is a section of this bundle vanishing at $t=0$, since
$d(H|_V)=dj_H\circ d\lambda$ is constant under translation.
Divide the section by $t$, express the quotient in the
generators on the affine scheme $V$ and multiply the coefficients
by $t$. They now belong to $R[Y]$ by \eqref{eq:boundary-image}
and lift to the retained coordinates including $a$, which
embed $Y$. Adding the corresponding linear combination of the
equations of the projected $Y$ to row $i$ gives the desired
differential without changing the restriction to $Y$.

For the shear along $\nu$ and for each row exchange we use
the modifications \eqref{eq:pr1-2} in linear coordinates
adapted to the direction, as in the proofs of
Lemmas~\ref{lem:extended-injective} and~\ref{lem:extended-normal}.
The projection of the first $d$ coordinates along the first
$d$ entries of the direction is finite on $Y$ over $\A^b_R$.
We may therefore take powers of monic equations of exponent
at least two, preserving the differential along $Y$ and the
finiteness conditions. After all exchanges $\theta=\theta_0$.

On each geometric fiber the right vertical arrow of
\eqref{eq:pr4-normal-diagram} is now an isomorphism everywhere
along $S$. Thus $\mathcal H_2(g)$ is smooth over $R$ of
relative dimension $\rho+1$ along $S$ by the relative Jacobian
criterion. The map $S\to\mathcal H_2(g)$ defined by $\lambda$
is a closed immersion since its composite with the separated
structure morphism to $Z$ is $j$. It is also \'etale, since
its relative differential is an isomorphism between tangent
spaces of the same dimension on smooth $R$-schemes. Hence
$S$ is open and closed. The dual of $\theta$ is surjective,
so the pullbacks of the equations of $S$ generate the ideal
of $V$ near $V$ by Nakayama's lemma. Hence $V$ is an open
and closed subscheme of $g^{-1}(S)$. In particular every fiber of
$\lambda$ is a union of local factors of the corresponding
fiber of $g$. On $S$ the further equation $\delta a=0$
is $t=0$, since $\delta w_0$ is a basis modulo constants.
All length-two subschemes in fibers of $f$ occur at $t=0$,
which proves part~(\ref{lem:boundary-translate:2}).

\smallskip
\noindent\emph{The additional points.}
Apply the construction of Subsection~\ref{subsec:boundary-projections}
to $f=(b_1,\ldots,b_b,H,a)$ off $V$. Projection over $\A^b_R$ of the first $d$
coordinates along a general line is finite on $Y$, as proved
using \eqref{eq:boundary-dimensions}. Hence projection along
a general direction in all $\ell+1$ coordinates is finite on
$Y$ as well. For any prescribed point outside $Y$ the directions
joining it to points of $Y$ over the same point of $\A^b_R$ vary in
dimension at most $r<\ell$ on either geometric fiber.
Finitely many such sets of directions can be avoided.
The morphism $f$ embeds each union of jet neighborhoods off $V$
since its nonempty fibers there have length one. Thus we obtain
the jet evaluations of part~(\ref{lem:boundary-translate:4}),
preserving finiteness of $g$ and the morphisms in
\eqref{eq:boundary-lists} when $b>0$. The changes fix the first
infinitesimal neighborhood of $Y$, so the restrictions of $f$
and $df$ along $V$ are unchanged.

On each geometric fiber over $R$ the additional points are
parametrized by $(X\setminus V)\times_Z S$.
The calculation of \eqref{eq:pr4-2} in the proof of
Lemma~\ref{lem:extended-jets} gives, for general parameters,
\[
             \dim((X\setminus V)\times_Z S)\le h+\rho+1-\ell=0.
\]
Indeed, $(X\setminus V)\times_{\A^b_R} S$ has dimension at most
$h+\rho+1$ and equality of the $\ell$ components imposes
$\ell$ independent conditions on values. The corresponding
incidence has empty general fiber over $t=0$, over $C_0$ and,
if $b>0$, over the locus where $ds_b$ fails to be injective,
since each of these loci has dimension at most $\rho$.
Failure of injectivity of $dg$ at an
additional point imposes $\ell-h+1$ further conditions on
first derivatives. We may choose parameters in $\Bbbk$ so that
there are only finitely many additional points on each fiber,
they are reduced in the fibers of $g$ and none lies over the
excluded loci.

Since $\mathcal H_2(g)\setminus S$ is projective over $Z$,
its image is closed. Over $S$ the fiber of $\lambda$ contains
just one length-two subscheme, itself. Another such subscheme
exists in the fiber of $g$ precisely when there is an
additional point, which can be paired with a point of the
fiber of $\lambda$. This proves the description of $W$.
The same construction of shears can be repeated for any
$q,M$, proving part~(\ref{lem:boundary-translate:4}).
\end{proof}

\smallskip
\noindent\emph{Recovery of a coordinate over $\A^b_R$.}
Starting at $h=r$ with \eqref{eq:boundary-auxiliary}, apply
Lemma~\ref{lem:boundary-lists} and then
Lemma~\ref{lem:boundary-projection}, preserving
\eqref{eq:boundary-lists}. Write the embedding as $(g,a,w)$
with $f=(g,a)$ as in Lemma~\ref{lem:boundary-translate}.
We seek a coordinate $u$ on $X$ over $\A^b_R$ such that
$u,L_1,\ldots,L_{h-2}$ are part of a system of coordinates
over $\A^b_R$. If $C$ is empty, choose a linear form $u$ independent
of these $L_i$. A shear over $f$ replaces $w$ by $u$ by
\eqref{eq:boundary-descent}.

Assume $C\ne\varnothing$. Apply Lemma~\ref{lem:boundary-translate}
and make $w|_V=w_0$ by a shear over $f$, using
\eqref{eq:boundary-image}. For $v\in R[X]$ write $\mu_v$
for the coefficient of $w_0$ in $v|_V$ in the basis $1,w_0$
of $R[V]$ over $R[S]$. Then $\mu_a=t$ and $\mu_w=1$.
To interpolate on the intersection of $S$ with $E_g$ we
shall allow a thickening of $E_g$ in positive characteristic.
Choose generators $e_1,\ldots,e_v$ of its ideal in $R[Z]$.
Put $\epsilon=1$ in characteristic zero and $\epsilon=p$
in characteristic $p>0$. Define
\begin{equation}\label{eq:boundary-thickening}
 W^+=S\times_Z V_Z(e_1^\epsilon,\ldots,e_v^\epsilon),
       \qquad V^+=V\times_S W^+ .
\end{equation}
The support of $W^+$ is $W$. The use of $p$th powers will
allow us to choose the coefficients of the shears in
Subsection~\ref{subsec:boundary-admissible}.

Project the remaining $h$ coordinates over $\A^b_R$ along a line
in the common kernel of $L_1,\ldots,L_{h-2}$. These lines
form a projective line, also when $h=2$. We claim that a
general choice embeds $V^+$ over $R$. Its geometric fibers
over $R$ have finite support since $\lambda$ is finite and
$W$ has finite geometric fibers. Thus on a neighborhood $U$
of $\mathfrak p$ we may extend $V^+$ as a closed subscheme
of $\A^b_U\times_U\A^h_U$ of total dimension at most one.
The boundary of its closure in $\A^b_U\times_U\PP^h_U$ has
dimension at most zero. Hence the boundary excludes only
finitely many directions, and all other directions give a
finite projection by the criterion of
Subsection~\ref{subsec:linear-projections}.
On the two geometric fibers over $R$, distinct points over
the same point of $\A^b_R$ exclude only finitely many more
directions. At every point of $V^+$ the relative differential
of $V\to\A^b_R$ is injective since $\lambda$ is \'etale there
and $ds_b$ is injective by
Lemma~\ref{lem:boundary-translate}(\ref{lem:boundary-translate:3}).
The projection therefore separates tangent vectors even on
the thickening. This proves the claim without requiring
$V^+$ to be finite over $R$.

Choose linear coordinates $(x',x_h)$ in which the projection
omits $x_h$ and $x'$ contains $L_1,\ldots,L_{h-2}$.
Extend $(w_0-x_h)|_{V^+}$ to a polynomial $P(b_1,\ldots,b_b,x')$ over $R$
and put $u=x_h+P(b_1,\ldots,b_b,x')$. Thus $u|_{V^+}=w_0|_{V^+}$ and
$\mu_u-1$ vanishes on $W^+$.
Choose $P_1,Q_1\in R[Z]$ with
\[
 P_1|_S=1-t,\qquad Q_1|_S=\mu_u-1,\qquad
 Q_1\in(e_1^\epsilon,\ldots,e_v^\epsilon).
\]
Such a lift $Q_1$ exists since the ideal of $W^+$ on $S$
is generated by the restrictions of the $e_i^\epsilon$
by \eqref{eq:boundary-thickening}. The three shears over $g$
giving \eqref{eq:pr5-1} take the form
\begin{equation}\label{eq:boundary-shears}
 a'=a+P_1(g)w,\qquad w^*=w+Q_1(g)a',\qquad
 a^*=a'-P_1(g)w^* .
\end{equation}
On $S$ we have $\mu_{a'}=1$, $\mu_{w^*}=\mu_u$ and
$\mu_{a^*}=1+(t-1)\mu_u$. On the complement of $S$ in
$\mathcal H_2(g)$ the class of $a^*$ at each geometric point
equals that of $a$ since $Q_1$ vanishes on $E_g$.
This class is nonzero since $\mathcal H_2(f)\subset S$.
Consequently
\[
                 \mathcal H_2(g,a^*)=V_S(1+(t-1)\mu_u).
\]
This zero scheme misses $W$ since $\mu_u=1$ and $t\ne0$
there. Over $S\setminus W$ every fiber of $g$ is a fiber
of $\lambda$. Hence $(g,a^*)$ has geometric fibers of length
at most two and is finite since $g$ is finite. On the whole
zero scheme the classes of $w^*$ and $u$ agree. By
\eqref{eq:boundary-descent} a shear over $(g,a^*)$ replaces
$w^*$ by $u$.

\smallskip
\noindent\emph{The next step.}
In both cases we have kept $g$ fixed while obtaining $u$.
Set $h'=h-1$ and $\ell'=\ell-1$. The base for the next step
is $\A^{b+1}_R$ with coordinates $(b_1,\ldots,b_b,u)$.
When $h'\ge2$ choose a basis of forms in
the remaining coordinates whose last $i$ members, up to order,
are $L_1,\ldots,L_i$ for $0\le i\le h-2$. We can do so since
we retained these forms among the coordinates over $\A^{b+1}_R$.
For each such $i$ the morphism in \eqref{eq:boundary-auxiliary}
at the new step is the morphism in \eqref{eq:boundary-lists}
at $j=i$ with $u$ adjoined, since $\ell'+1-i=\ell-i$.
For $i=h'$ it contains all the coordinates on $X$.
Thus \eqref{eq:boundary-auxiliary} holds again. This is why
we need no further monic correction of $u$ as in the proof
of Lemma~\ref{lem:pr5-1}.

At $h=2$ the morphism $(g,u)$ is finite and omits just one
component. Apply Lemma~\ref{lem:boundary-projection} with
$h'=1$ over the $n_0-1$ recovered coordinates. Write
$(f,w_1)$ for the new embedding and $w_2$ for the remaining
coordinate on $X$. Since the other $n_0-1$ coordinates are
components of $f$, the morphism $(f,w_2)$ is also an embedding.

\subsection{Comparison of the last components by interpolation on the translated family}
\label{subsec:boundary-comparison}

We compare $(f,w_1)$ and $(f,w_2)$ over $R=\Bbbk[s]_{\mathfrak p}$.
The automorphisms of $\A^{m_0-1}_R$ used for both embeddings
need no longer preserve the $n_0-1$ coordinates of $\A^{n_0}_R$
recovered in Subsection~\ref{subsec:boundary-translate}.
We keep $s$ fixed. Let $C=\mathcal H_2(f)$, with universal family
$\pi\colon D\to C$. The comparison in Subsection~\ref{sec:exceptional}
uses a function on $C$ to satisfy two sets of congruences. Here we
shall interpolate on $S=C\times_R\A^1_R$. It suffices to separate
the two exceptional sets in $S$, even if their projections to $C$
meet.

If $C=\varnothing$, then $w_2-w_1\in f^*R[\A^{m_0-1}_R]$ by
\eqref{eq:boundary-descent}, so one shear suffices.
Suppose $C\ne\varnothing$.
Apply Lemma~\ref{lem:boundary-translate} with $b=0$ to $(f,w_1)$
and make the same changes of $f$ in the second embedding.
Write $f=(g,a)$, $V=D\times_R\A^1_R$ and
$\lambda=\pi\times\operatorname{id}\colon V\to S$.
Put $Y=f(V)$.
Write $w_0$ for the pullback of $w_1|_D$ to $V$, and $t$
for the coordinate on the second factor of $S$. For $v\in R[\A^{n_0}_R]$
let $\mu_v$ be the coefficient of $w_0$ in $v|_V$ in the basis
$1,w_0$ over $R[S]$. Since both $(f,w_i)$ are embeddings, each
$\delta w_i$ generates $\pi_*\OO_D/\OO_C$. Thus
$\delta w_2=\eta_2\delta w_1$ for some $\eta_2\in R[C]^\times$.
Separate shears over $f$ give
\begin{equation}\label{eq:boundary-5}
  w_i|_V=\eta_i w_0,\qquad \eta_1=1,\quad
  \eta_2\in R[C]^\times,\qquad a|_V=tw_0 .
\end{equation}
Indeed, extend $\eta_i w_0-w_i|_V$ to $\A^{n_0}_R$. Its restriction to
$D$ comes from $C$, so the extension belongs to $f^*R[\A^{m_0-1}_R]$ by
\eqref{eq:boundary-descent}.

\smallskip
\noindent\emph{A further projection.}
Use the family of Lemma~\ref{lem:boundary-translate}%
(\ref{lem:boundary-translate:4}) with second jets at up to four
distinct points outside $V$. Write $g=(q,y)$ in general linear
coordinates, with $m_0-3=3r-1$ components in $q$.

On each of the two geometric fibers over $R$, the incidence
estimates for the additional points and for the fibers of $(q,a)$
hold on a dense open subset of the product of the parameter
space of shears and $\mathrm{GL}_{3r}$. We include the conditions
on triples and quadruples in Subsection~\ref{subsec:boundary-admissible}.
First choose the shear parameters over $\Bbbk$ so that on each fiber
the open subset still contains a nonempty open set of linear
changes of coordinates. This is possible since the projections
of these open subsets to the parameter space of shears are open.
We then choose the linear coordinates over $\Bbbk$, imposing also
the finiteness and tangent space conditions we now describe.

Since $3r-1\ge 2r+1$,
the argument of Subsection~\ref{subsec:boundary-projections}
on a neighborhood of $\mathfrak p$ gives finiteness of $q$.
The projection of $j(S)$ to these coordinates embeds $S$.
Indeed, the projection is finite there, and the dimensions of
the spaces of pairs and tangent directions on either geometric
fiber are at most $2r$ and $2r-1$, both less than $3r-1$.
Write $j=(j_q,y_S)$ in these coordinates. Put $R_0=q^*R[\A^{m_0-3}_R]$. Since
$q|_V=j_q\circ\lambda$ and $\lambda$ is faithfully flat,
$j_q$ factors through $\operatorname{Spec}R_0$. We identify
$S$ with its image in $\operatorname{Spec}R_0$. In particular,
$R_0\to R[S]$ is surjective.

The normal homomorphism for $q$ remains injective on fibers.
As in the proof of Lemma~\ref{lem:further-projection}, the sum
of the image of the differential of $g$ and the tangent space to
$j(S)$ on a geometric fiber has dimension $n_0$ along $V$.
For fixed $\xi\in D$ this subspace is independent of $t$.
The union of the projectivizations of the subspaces has dimension
at most $n_0-1+\rho=3r-2<3r-1$, so a general center avoids it.
The conormal homomorphism is therefore surjective. Nakayama's
lemma applied to the ideal of $V$ gives
\[
 q^{-1}(S)=V\amalg\Gamma
\]
as schemes, where $\Gamma$ is the complement of $V$ in $q^{-1}(S)$.

Call the geometric points of $\Gamma$ over a point of $S$ the
additional points. On either geometric fiber over $\operatorname{Spec}R$,
the incidence of $i$ distinct additional points over one value has
dimension at most
\[
 i n_0+\rho+1-i(m_0-3)=1-(i-1)\rho,\qquad i=1,2,3 .
\]
Indeed, for each point the equality of its $q$-value with the
prescribed value on $S$ imposes $m_0-3$ independent conditions.
The jet evaluation is smooth off $V$, so
\eqref{eq:incidence-dimension} applies. Requiring $t=0$ or
requiring the value in $C$ to lie on the discriminant decreases
the bound by at least one. Each independent equality of $a$- or
$y$-values decreases it by one as well. Failure of injectivity
of the differential of $q$ at an additional point imposes
$m_0-3-n_0+1=r$ conditions on the first jets.

It follows that each geometric fiber of $\Gamma$ over
$\operatorname{Spec}R$ has dimension at most one. Every
additional point is reduced in its $q$-fiber, and $a$ is nonzero
at each additional point over $t=0$. There are at most two
additional points over any value. Values with two form a finite
set on each geometric fiber, disjoint from $t=0$ and lying over
the \'etale locus of $\pi$. At each such value the two $a$-values
are distinct, as are the two $y$-values, and neither $y$-value
is $y_S$. The set
\[
 W_1=\{q(x)\mid x\in\Gamma,\ y(x)=y_S(q(x))\}\subset S
\]
is finite on each geometric fiber, avoids $t=0$ and the values
with two additional points, and lies over the \'etale locus of $\pi$.

Put $p_0=(q,a)$ and $A=R[\A^{n_0}_R]$. Let $Z_3$ be the
reduced image of $\mathcal H_3(p_0)$ in $\operatorname{Spec}R_0$.
This image is closed since the relative Hilbert scheme is
projective over the image of $p_0$, which is finite over
$\operatorname{Spec}R_0$. Off $S$ each geometric fiber over $R$
has dimension at most $3n_0-2(m_0-2)=0$, as in
Lemmas~\ref{lem:triple-count} and~\ref{lem:further-projection}.
Over $S$ the restriction of $a$ to the distinguished pair is
$tw_0$. For $t\ne0$ this function generates the algebra of the
pair, and at most one additional point has any given $a$-value.
For $t=0$ no additional point has $a$-value zero. Thus
$Z_3\cap S=\varnothing$.

Let $J=I(Z_3)\subset R_0$ and put
$R_{p_0}=p_0^*R[\A^{m_0-2}_R]$ and $D_0=R_{p_0}+R_{p_0}y\subset A$.
For some $e_0\ge1$ we have
\begin{equation}\label{eq:boundary-6}
 J^{e_0}A\subset D_0\quad\text{on }\operatorname{Spec}R_0\setminus S .
\end{equation}
In fact, off $S\cup Z_3$, every nonempty geometric fiber of $p_0$
has length at most two. Adjoining $y$ leaves only nonempty fibers of
length one there, since $\mathcal H_2(f)$ lies over $S$.
Thus $1,y$ span the algebra of each such fiber. Nakayama's lemma
gives $A=D_0$ off $S\cup Z_3$. On the quasi-compact complement
of $S$ the finite $R_0$-module $A/D_0$ is therefore annihilated
by a single power of $J$.

\smallskip
\noindent\emph{Two choices of the omitted coordinate.}
Put $Y_0=p_0(V)$.
Use indeterminates $Z=(Z_1,\ldots,Z_{3r-1})$ and $T$ for $q$
and $a$, and let $\widetilde J$ be the inverse image of $J$
in $R[Z]$. For
\[
 Q\in I(Y_0)^2\cap \widetilde J^{\,e_0+1}R[Z,T]
\]
put $y_1=y$, $y_2=y+Q(q,a)$ and $g_i=(q,y_i)$.
Define $W_2$ as $W_1$ with $y_2$ in place of $y_1$.
We can choose $Q$ so that $W_2$ satisfies the same conditions
as $W_1$ and
\begin{equation}\label{eq:boundary-7}
                        W_1\cap W_2=\varnothing\quad\text{in }S .
\end{equation}

Take the $\Bbbk$-linear span of generators of the intersection ideal
and their products with the coordinate functions. At an additional
point $x$ with $p_0(x)\in Y_0$, we have $y(x)\ne y_S(q(x))$,
since $y(x)=y_S(q(x))$ would imply $f(x)\in Y$ and hence
$x\in V$. At any other additional point
the evaluation of $Q$ is surjective after extension of the field,
since $Z_3\cap S=\varnothing$. Thus the condition $y_2=y_S$
imposes one equation on the parameters wherever it is possible.
As the fibers of $\Gamma$ over $\operatorname{Spec}R$ have
dimension at most one, the fibers of $W_2$ have dimension at most
zero for general parameters. On each geometric fiber we may avoid
the finitely many additional points over $W_1$, over $t=0$, over
the discriminant and over values with two additional points.
At a value with two such points their distinct $a$-values let
us vary the two evaluations independently when both can vary.
If one is fixed, choose the other distinct from it. If both are
fixed, the two $y$-values are already distinct. We can therefore
also require distinct $y_2$-values at these two points. All these
choices can be made simultaneously over $\Bbbk$ as in
Subsection~\ref{subsec:boundary-projections}.

The morphisms $g_i$ agree on the first infinitesimal neighborhood
of $V$, and $(q,y_2,a)$ is obtained from $f$ by a shear. The
calculation of the normal homomorphism in
Lemma~\ref{lem:boundary-translate} therefore identifies $S$ with
an open and closed subscheme of each $\mathcal H_2(g_i)$.
Let $T_i$ be the reduced image of the complement in
$\operatorname{Spec}R_0$. The description of the additional points
gives $T_i\cap S=W_i$ as sets. Put $I_i=I(T_i)$ and define
\[
 M_i=A/g_i^*R[\A^{m_0-2}_R],\qquad
 N_i=\ker\bigl(M_i\longrightarrow R[S],\ [v]\longmapsto\mu_v\bigr).
\]
The map is well defined since $g_i|_V$ factors through $\lambda$.
It is surjective since $R_0\to R[S]$ is surjective and
$\mu_{w_1}=1$. Off $T_i$ it is an isomorphism by the relative
form of Lemma~\ref{lem:pr1-1}. Indeed, there all geometric
fibers of $g_i$ have length at most two and their pairs are
precisely the part of $S$ over that open subset.
As $N_i$ is finite over $R_0$, there is an $e_1\ge1$ such that
$I_i^{e_1}N_i=0$ for both $i$.

Let $\Lambda$ be the reduced image in $\operatorname{Spec}R_0$
of the closed locus in $\mathcal H_3(q)$ where the restrictions
of $1,a,w_1$ are linearly dependent. We may add to $w_1$ a
function of $f$ vanishing on $Y$ so that $\Lambda\cap S$ has
finite geometric fibers over $R$ and avoids $t=0$. Indeed,
the values with two additional points already form such a set.
With just one additional point $x$, dependence means
$a(x)=tw_1(x)$ by \eqref{eq:boundary-5}. This is impossible for
$t=0$. For $t\ne0$ it imposes one condition on the correction at
$f(x)\notin Y$. Use the $\Bbbk$-linear span of generators of $I(Y)$
and apply the incidence estimate of Lemma~\ref{lem:dependent-restrictions}
on both geometric fibers. This preserves \eqref{eq:boundary-5}.

\smallskip
\noindent\emph{Interpolation on the translated family.}
In $R_0$ put
\[
 \mathfrak a=I_1^{e_1}\cap I_2^{e_1}\cap I(\Lambda)\cap J^{e_0+1}.
\]
Choose $\mu\in R[S]=R[C][t]$ such that
\[
 \mu-\eta_i\in I_i^{e_1}R[S]\quad(i=1,2),\qquad
 \mu\bmod\mathfrak aR[S]\in (R[S]/\mathfrak aR[S])^\times.
\]
The two congruences are compatible by \eqref{eq:boundary-7}.
The support of $R[S]/\mathfrak aR[S]$ is
$W_1\cup W_2\cup(\Lambda\cap S)$. It has finitely many points,
since $\operatorname{Spec}R$ has just two points and each fiber
has finitely many points. At maximal ideals on $W_i$, the
congruence to the unit $\eta_i$ suffices. Prescribe the value
one at the other maximal ideals of the quotient and apply the
Chinese remainder theorem. This argument does not require the
quotient to be finite as an $R$-module.

The function $t$ is also a unit in the quotient. Lift
$(t-1)/(t\mu)$ from it to $L\in R[S]$. Since $R_0\to R[S]$
is surjective, $1-t+t\mu L$ lifts to $\gamma\in\mathfrak a$.
For $a'=a+\gamma w_1$ we have
\begin{equation}\label{eq:boundary-8}
                  \mu_{a'}=t+\gamma|_S=1+t\mu L .
\end{equation}
A shear gives $a'$ in the first embedding. In the second,
first replace $y$ by $y_2$. Choose $\sigma_i\in R_0$ lifting
$\eta_i^{-1}$, with $\sigma_1=1$. The class of
$w_1-\sigma_2w_2$ belongs to $N_2$, so
$\gamma(w_1-\sigma_2w_2)\in g_2^*R[\A^{m_0-2}_R]$. Adding this function and
$\gamma\sigma_2 w_2$ to $a$ gives $a'$ in the second embedding
as well.

Put $C'=V_S(1+t\mu L)$ and $f'_i=(q,y_i,a')$ for $i=1,2$.
For both indices we have $\mathcal H_2(f'_i)=C'$, and the
universal family is $V\times_S C'\to C'$. On
$\mathcal H_2(g_i)\setminus S$ the classes of $a'$ and $a$ agree
at each geometric point since $\gamma$ vanishes on $T_i$.
The class of $a$ is nonzero there since $(g_i,a)$ has the same
pairs as $f$. On $S$ the vanishing of the class of $a'$ is
given by \eqref{eq:boundary-8}, and on $W_i$ its coefficient is
$t\ne0$. Hence $C'\cap W_i=\varnothing$ and for every
geometric point $s_0$ of $C'$ we have
\[
 g_i^{-1}(j(s_0))=\lambda^{-1}(s_0).
\]
It follows that $f'_i$ is finite with geometric fibers of length
at most two. On $C'$ the function $\mu$ is invertible.

Take $\tau\in R_0$ lifting $tL$ and $\lambda_i\in I_i^{e_1}$
lifting $\mu-\eta_i$. Over $g_i$ make the three shears
\[
 A_i=a'-\tau(1+\sigma_i\lambda_i)w_i,\qquad
 w_i^*=w_i+\lambda_i A_i,\qquad a_i^*=A_i+\tau w_i^* .
\]
By \eqref{eq:boundary-8}, $\mu_{A_i}=1$ and $\mu_{w_i^*}=\mu$.
Since the class of $A_i-\sigma_iw_i$ lies in $N_i$,
\[
 a_i^*-a'=\tau\lambda_i(A_i-\sigma_iw_i)\in g_i^*R[\A^{m_0-2}_R].
\]
A shear restores $a'$. After permutation the two embeddings
are $(q,a',y_i,w_i^*)$.

\smallskip
\noindent\emph{Exchange of the two omitted coordinates.}
Put $p'=(q,a')$, $P=(p')^*R[\A^{m_0-2}_R]$, $M=A/P$ and
$\overline P=P/\operatorname{Ann}_P M$. Since $\mu_{a'}|_{C'}=0$,
the restriction of $a'$ to $V\times_S C'$ comes from $C'$.
Together with $j_q|_{C'}$ this gives a homomorphism
$P\to R[C']$. It is surjective since $R_0\to R[S]$ is
surjective and $C'$ is closed in $S$.
Let $J_*$ be its kernel and put $\mathfrak b=JP$.
For $v\in A$ write $[v]$ for its class in $M$. We claim that
\begin{equation}\label{eq:boundary-9}
                 [y_2]-[y_1]\in\mathfrak b J_*[y_1].
\end{equation}

On any length-three subscheme of a geometric fiber of $p'$,
the restrictions of $1,a,w_1$ are dependent. Its $q$-value lies
in $\Lambda$, where $\gamma$ vanishes. Hence it also lies in
a fiber of $p_0$, over $Z_3$. Conversely $\gamma$ vanishes on
$Z_3$, so every length-three subscheme of a geometric fiber of
$p_0$ lies in a fiber of $p'$.

Off the inverse image of $Z_3$, the relative form of
Lemma~\ref{lem:pr1-1} identifies $M$ with the direct image
of an invertible sheaf on $\mathcal H_2(p')$. The zero scheme of
each section $[y_i]$ is $C'$, since adjoining $y_i$ gives $f'_i$.
Thus $J_*M=P\cdot[y_i]$ locally. By the description of the
universal family in Lemma~\ref{lem:pr1-1}, we have
\[
 \A^{n_0}_R\times_{\operatorname{Spec}P}C'=V\times_S C'.
\]
Hence the equations of $Y_0$ evaluated at $(q,a)$ belong to $J_*A$ on
this open subset. As $Q\in I(Y_0)^2$, the class of $Q(q,a)$
lies in $J_*^2M=J_*[y_1]$. This proves \eqref{eq:boundary-9}
there, since the ideal sheaf associated to $\mathfrak b$
is the structure sheaf off $Z_3$.

At any prime of $R_0$ in $Z_3$, localize over $R_0$ and put
$D'=P+Py_1$. Since $a'-a\in J^{e_0+1}A$, the images of
$D_0$ and $D'$ agree modulo $J^{e_0+1}A$.
As $Z_3\cap S=\varnothing$, \eqref{eq:boundary-6} gives
\[
                     J^{e_0}A\subset D'+J^{e_0+1}A .
\]
Apply Nakayama's lemma to the image of $J^{e_0}A$ in $A/D'$.
We obtain $J^{e_0}A\subset D'$, whence
$Q(q,a)\in J^{e_0+1}A\subset JD'$. Here $J_*$ is the unit
ideal, so \eqref{eq:boundary-9} holds everywhere.

\begin{proof}[Proof of Proposition~\ref{prop:boundary-local}]
By the induction of Subsections~\ref{subsec:boundary-projections}--%
\ref{subsec:boundary-translate}, it remains to compare $(f,w_1)$
and $(f,w_2)$. If $C$ is empty, one shear suffices.
Otherwise make the changes leading to $(q,a',y_i,w_i^*)$.
By \eqref{eq:boundary-9} choose $u\in 1+\mathfrak b J_*$
with $[y_2]=u[y_1]$. Its image $\bar u$ in $\overline P$ is a unit.
Indeed, $u=1$ along $C'$ and over $Z_3$. Elsewhere on the support
of $M$ both classes generate $M$ locally, so $u$ is a unit there.

Factor $\operatorname{diag}(\bar u,\bar u^{-1})$ over
$\overline P$ as in \eqref{eq:diag-factor}. Lift the off-diagonal
entry of each elementary factor to a polynomial in $(q,a')$ and
apply the corresponding shears to $(y_1,w_1^*)^\top$.
The first entry has class $[y_2]$, so a shear over $p'$ makes
it equal to $y_2$. The homomorphism
$M\to R[C']$, $[v]\mapsto\mu_v|_{C'}$, is surjective since
$\mu_{w_1}=1$ and $P\to R[C']$ is surjective. Thus the action
of $P$ factors through $\overline P$, and $\bar u^{-1}$ acts
as the identity on $R[C']$. The second entry still has
coefficient $\mu$ on $C'$, just as $w_2^*$ does.
Apply \eqref{eq:boundary-descent} to $f'_2$ to make the second
entry equal to $w_2^*$ by a shear. Undo the preparatory changes
on the second embedding. All $n_0$ coordinates of $\A^{n_0}_R$ are now
components of the embedding. Subtract the remaining components
by shears and extend the inverse automorphism of
$\A^{n_0}_R$ by the identity on the remaining coordinates of $\A^{m_0}_R$.
\end{proof}

\subsection{Gluing normalized changes of coordinates by dilation}
\label{subsec:boundary-glue}

We shall use dilation twice. First we modify two local changes
of coordinates so that they agree on the intersection of their
domains. This gives a change of coordinates over the whole base.
We then use its two local factorizations to write it as a
composition of shears over the base. To do this in the given
dimension we restrict the number of variables in each shear.

Let $\Bbbk$ be an infinite field and $A$ a $\Bbbk$-algebra. Write
$Z=(Z_1,\ldots,Z_N)$ for the coordinates on $\A^N_A$ and
$e_i$ for the $i$th standard basis vector. For
$F\in A[Z_j\mid j\ne i]$ let
\[
                  E_i(F)(Z)=Z+F(Z)e_i.
\]
Write $\mathcal E_N(A)$ for the group generated by the shears
$E_i(F)$ in which $F$ involves at most two of the variables $Z_j$.
In particular, translations belong to $\mathcal E_N(A)$.
Let $\mathcal G_N(A)$ be the group generated by $\mathcal E_N(A)$
and the invertible diagonal matrices. In a product of changes
of coordinates we apply the rightmost factor first.

If $A$ is a localization of $\Bbbk[s]$, then
$\operatorname{GL}_N(A)\subset\mathcal G_N(A)$. Indeed, clear
the denominators in the first column of an invertible matrix
by multiplying the column by a unit of $A$.
The Euclidean algorithm over $\Bbbk[s]$ reduces
the column to one nonzero entry. This entry is a unit of $A$
since the column generates the unit ideal. Scale it to one,
clear the rest of the first row and apply induction. Row
interchanges are products of elementary and diagonal matrices,
as one sees from \eqref{eq:diag-factor}.

For a specified list of variables, call a monomial
\emph{admissible} in characteristic $p>0$ if at least one of
its exponents is not congruent to $p-1$ modulo $p$. We include
the zero exponents. In characteristic zero every monomial is
admissible. A polynomial is admissible if all its monomials
are admissible. For $E_i(F)$ the list consists of the $N-1$
variables other than $Z_i$. Elements of $A$ are coefficients.

\begin{lemma}\label{lem:boundary-shear}
Let $A$ be an algebra over an infinite field $\Bbbk$ and $N\ge4$.
If $F\in A[Z_j\mid j\ne i]$ is admissible, then
$E_i(F)\in\mathcal E_N(A)$. In particular this holds if $F$
is independent of some $Z_j$ with $j\ne i$.
\end{lemma}

\begin{proof}
Since $E_i(F+G)=E_i(F)E_i(G)$, it suffices to treat a
single monomial with its coefficient. Suppose first that it
is independent of $Z_j$ for some $j\ne i$. For $P,Q$
independent of both $Z_i$ and $Z_j$ we have
\begin{equation}\label{eq:boundary-commutator}
 E_i(PQ)=[E_i(Z_jP),E_j(Q)],\qquad
 [\alpha,\beta]=\alpha\beta\alpha^{-1}\beta^{-1}.
\end{equation}
Indeed, the two changes of $Z_j$ cancel and the increment of
$Z_i$ is $Z_jP-(Z_j-Q)P$. If the monomial involves $u\ge3$
variables, put the powers of two of them in $Q$ and the
remaining factors in $P$. The two increments in
\eqref{eq:boundary-commutator} involve $u-1$ and two variables,
respectively. Both omit a variable besides the one they change.
Induction on $u$ proves this case.

For an arbitrary admissible monomial write it as $cZ_j^a M$
where $c\in A$, $M$ is independent of $Z_i,Z_j$ and
$a+1\ne0$ in $\Bbbk$. For each $\lambda\in \Bbbk$,
\[
 E_i\bigl(c(Z_j+\lambda M)^{a+1}\bigr)
   =E_j(-\lambda M)E_i(cZ_j^{a+1})E_j(\lambda M)
   \in\mathcal E_N(A),
\]
since $M$ is independent of $Z_i$. The coefficient of $\lambda$
in $c(Z_j+\lambda M)^{a+1}$ is $c(a+1)Z_j^aM$.
Interpolation at $a+2$ distinct elements of $\Bbbk$, followed by
division by $a+1$, expresses $cZ_j^aM$ as a $\Bbbk$-linear
combination of these increments. We realize each scalar
multiple by replacing $c$ by that multiple of $c$.
\end{proof}

\smallskip
\noindent\emph{Conjugation after clearing denominators.}
We use the commutator construction of Berson, van den Essen
and Wright \cite[Lemma~3.16]{BEW}. The restriction to two
variables in each increment leaves a coordinate available
in \eqref{eq:boundary-commutator}.

\begin{lemma}\label{lem:boundary-conjugation}
Let $A$ be a domain over $\Bbbk$, let $0\ne t\in A$ and $N\ge7$.
Fix a factorization of $\theta\in\mathcal G_N(A_t)$ into
diagonal matrices and shears with increments in at most two
variables. For integers $D,q\ge0$ there is
an integer $K_0\ge0$ with the following property.
Let $K\ge K_0$ and let $G\in A[Z_i\mid i\ne j]$ have degree
at most $D$ and coefficients in $t^K A$. If $G$ involves at
most two variables, then $\theta E_j(G)\theta^{-1}$ is a product of
generators of $\mathcal E_N(A)$ whose increments have
coefficients in $t^q A$. Their degrees are bounded in terms
of $D$ and the fixed factorization alone.
\end{lemma}

\begin{proof}
First suppose that $\theta=E_i(F)$ and $F$ involves at most
two variables. If $i=j$, the shears commute and we can
take $K_0=q$. Otherwise choose $l\notin\{i,j\}$ such that
neither $F$ nor $G$ involves $Z_l$. At most six indices are
excluded. For $0\le m\le K$ write $G=t^mH$ with
$H\in t^{K-m}A[Z_\nu\mid \nu\ne j]$.
Then \eqref{eq:boundary-commutator} gives
$E_j(G)=[E_j(t^mZ_l),E_l(H)]$. We have
\[
 \begin{aligned}
 \theta E_j(t^mZ_l)\theta^{-1}
   &=E_j(t^mZ_l)E_i\bigl(F(Z+t^mZ_l e_j)-F(Z)\bigr),\\
 \theta E_l(H)\theta^{-1}
   &=E_l\bigl(H(Z-F(Z)e_i)\bigr).
 \end{aligned}
\]
Indeed, $F$ is independent of $Z_i$ and $Z_l$, and $H$ is
independent of $Z_j$ and $Z_l$.

Choose $M\ge0$ so that the coefficients of $F$ lie in
$t^{-M}A$. The difference has coefficients in $t^{m-M}A$,
and those of $H(Z-F(Z)e_i)$ lie in $t^{K-m-DM}A$.
Take $m\ge M+4q$ and $K\ge m+DM+4q$. All three increments
have coefficients in $t^{4q}A$ and involve at most four
variables. Separate their monomials. Each application of
\eqref{eq:boundary-commutator} reduces the number of variables
in a monomial involving at least three. In splitting a
coefficient in $t^{2a}A$ between $P$ and $Q$, take both
coefficients in $t^aA$. At most two successive splittings
give increments in at most two variables with coefficients
in $t^qA$. The substitutions have degrees bounded in terms
of $D$ and $\deg F$, and each splitting increases the degree
by at most one.

If $\theta$ is diagonal with entries $u_i\in A_t^\times$,
the new increment is $u_jG(u_1^{-1}Z_1,\ldots,u_N^{-1}Z_N)$.
The finitely many products $u_j\prod_i u_i^{-a_i}$ with
$\sum_i a_i\le D$ have a common denominator which is a power
of $t$. This proves the assertion for diagonal matrices.

For a product $\theta=\theta'\theta''$ with $\theta''$ a
generator, let $D'$ bound the degrees of the increments after
conjugation by $\theta''$. We have seen that $D'$ is independent
of $q$. Apply induction to $\theta'$ with $D'$ and $q$ to
obtain an exponent $K'$. Choose $K_0$ for $\theta''$ with
degree bound $D$ and exponent $K'$. Then every increment
after conjugation by $\theta''$ has degree at most $D'$ and
coefficients in $t^{K'}A$, so we may conjugate each factor
by $\theta'$.
\end{proof}

\smallskip
\noindent\emph{Dilation.}
For a change of coordinates $\psi$ fixing the origin, put
\begin{equation}\label{eq:boundary-dilation}
                 \psi_T(Z)=T^{-1}\psi(TZ).
\end{equation}
Each component is a polynomial in $T$ and $Z$ since
$\psi(0)=0$. Applying the same construction to $\psi^{-1}$
gives the inverse over the polynomial ring in $T$. We have
$\psi_0=d_0\psi$ and $\psi_1=\psi$. If $\psi$ fixes the
standard copy of $\A^d$ pointwise, so does $\psi_T$.

\begin{lemma}\label{lem:boundary-dilation}
Let $A$ be a domain over $\Bbbk$, $0\ne t\in A$ and $N\ge7$.
Suppose $\psi\in\mathcal G_N(A_t)$ fixes the origin. For
indeterminates $U,W$ and every sufficiently large integer $L$,
\[
       \psi_{U+t^L W}\psi_U^{-1}\in\mathcal E_N(A[U,W]).
\]
\end{lemma}

\begin{proof}
In a factorization of $\psi$ move all translations to the left.
If $T_c$ denotes translation by $c$, then
\[
 E_i(F)T_c=T_{c+F(c)e_i}E_i\bigl(F(Z+c)-F(c)\bigr).
\]
This operation does not increase the number of variables in
$F$. A diagonal matrix $D$ satisfies $DT_c=T_{Dc}D$.
The translation on the left is zero since $\psi(0)=0$ and
all other factors fix the origin. Apply
\eqref{eq:boundary-dilation} to every factor. This gives a
factorization of $\psi_T$ over $A_t[T]$ with constant diagonal
matrices and increments in at most two of the $Z_i$.

Write $g_1\cdots g_m$ and $h_1\cdots h_m$ for the products at
$T=U$ and $T=U+t^LW$, respectively. For $1\le j\le m$ put
$\theta_j=g_1\cdots g_{j-1}$, with $\theta_1=1$. Then
\[
  (h_1\cdots h_m)(g_1\cdots g_m)^{-1}
  =\prod_{j=1}^m\theta_j(h_jg_j^{-1})\theta_j^{-1},
\]
with the factors ordered from left to right by increasing $j$.
For a diagonal factor $h_jg_j^{-1}=1$. For a shear its
increment is a difference of two evaluations of the same
polynomial in $T$. After clearing a fixed denominator $t^c$,
each difference is divisible by $t^L$. Thus its coefficients
lie in $t^{L-c}A[U,W]$ for $L\ge c$, and the degree in $Z$
is bounded independently of $L$. Since the $\theta_j$ do not
depend on $L$, Lemma~\ref{lem:boundary-conjugation} over
$A[U,W]$ with $q=0$ applies to all these factors for all large $L$.
\end{proof}

\begin{proposition}\label{prop:boundary-glue}
Let $A$ be a localization of $\Bbbk[s]$ over an infinite field
$\Bbbk$, let $N\ge7$ and let $F\colon\A^d_A\hookrightarrow\A^N_A$
be an embedding over $A$. Suppose that for each maximal ideal
$\mathfrak m$ of $A$ a change of coordinates in
$\mathcal G_N(A_{\mathfrak m})$ rectifies $F$ over
$A_{\mathfrak m}$. Then a change of coordinates in
$\mathcal G_N(A)$ rectifies $F$ over $A$.
\end{proposition}

\begin{proof}
\emph{Normalization.}
Write $J(x)=(x,0)$ for the standard embedding. Translate by
$-F(0)$ and still denote the embedding by $F$. Lift the $d$
coordinates on $\A^d_A$ to functions on $\A^N_A$. Their
differentials at the origin give a left inverse to $d_0F$.
The kernel of this left inverse is free since $A$ is a
principal ideal domain. Thus a linear change of coordinates
makes $d_0F=J$. Both changes belong to $\mathcal G_N(A)$.
For this $F$, every $\phi$ such that $\phi F=J$ fixes the
origin and satisfies $(d_0\phi)J=J$. Replacing $\phi$ by
$(d_0\phi)^{-1}\phi$ therefore preserves $\phi F=J$ and makes
$d_0\phi=1$. We call such a $\phi$ normalized. This replacement
is possible over every localization of $A$.

\smallskip
\noindent\emph{Gluing over two principal open sets.}
Suppose $a,b\in A$ are nonzero and generate the unit ideal.
Let $\phi_a\in\mathcal G_N(A_a)$ and $\phi_b\in\mathcal G_N(A_b)$
be normalized changes rectifying $F$. Over $A_{ab}$ put
$\alpha=\phi_b\phi_a^{-1}$. Then $\alpha J=J$ and
$d_0\alpha=1$. Apply Lemma~\ref{lem:boundary-dilation} to
$\alpha$ over $A_a$ with $t=b$ and over $A_b$ with $t=a$.
For a common sufficiently large $L$ choose
$u=a^L u_0$ and $v=b^L v_0$ with $u_0,v_0\in A$ and $u+v=1$.
This is possible since $a^L,b^L$ generate the unit ideal.
Taking $(U,W)=(0,v_0)$ and $(v,u_0)$, respectively, gives
\[
 \beta_a=\alpha_v\in\mathcal E_N(A_a),\qquad
 \beta_b=\alpha_1\alpha_v^{-1}\in\mathcal E_N(A_b),\qquad
 \alpha=\beta_b\beta_a.
\]
Both factors fix $J$ pointwise and have identity differential
at zero. These identities hold over $A_{ab}$ by
\eqref{eq:boundary-dilation}, hence over $A_a$ and $A_b$,
respectively, since both rings inject into $A_{ab}$.
Now $\beta_a\phi_a$ and $\beta_b^{-1}\phi_b$ agree over
$A_{ab}$. They glue, together with their inverses, to a
normalized change $\Phi$ over $A$ with $\Phi F=J$.

\smallskip
\noindent\emph{Factorization over $A$.}
The two restrictions of $\Phi$ belong to $\mathcal G_N(A_a)$
and $\mathcal G_N(A_b)$, respectively. Apply
Lemma~\ref{lem:boundary-dilation} to them, this time over $A$
with $t=a$ and
$t=b$, respectively. Choose a possibly larger $L$ and write
$1=u'+v'$ with $u'\in a^LA$ and $v'\in b^LA$.
For $t=a$ take $U=v'$ and $W=u'/a^L$, and for $t=b$
take $U=0$ and $W=v'/b^L$. Since $\Phi_0=1$, we obtain
\[
      \Phi=(\Phi_1\Phi_{v'}^{-1})(\Phi_{v'}\Phi_0^{-1})
                        \in\mathcal E_N(A).
\]
Indeed each factor agrees with its expression in shears after
localizing at a nonzero element of the domain $A$, so the
equality holds over $A$.

Let $\mathfrak a$ consist of zero and all $a\ne0$ for which
a normalized change in $\mathcal G_N(A_a)$ rectifies $F$.
Restriction to smaller principal open sets shows that
$\mathfrak a$ is closed under multiplication by elements of
$A$. If $a,b\in\mathfrak a$ are nonzero and $a+b\ne0$, they
generate the unit ideal over $A_{a+b}$. The gluing and
factorization over that ring give $a+b\in\mathfrak a$.
Thus $\mathfrak a$ is an ideal. At each maximal ideal
$\mathfrak m$ the finitely many coefficients of a local
factorization and the inverses of its diagonal entries belong
to some $A_a$ with $a\notin\mathfrak m$. The equations for
normalization and rectification hold there since $A_a$
injects into $A_{\mathfrak m}$. Hence $\mathfrak a$ lies in
no maximal ideal and $1\in\mathfrak a$. Composing with the
translation and linear change used to normalize $F$ proves
the proposition.
\end{proof}

\subsection{Admissible representatives in positive characteristic and local factorizations}
\label{subsec:boundary-admissible}

Let $A$ be a $\Bbbk$-algebra and let
$(f,w)\colon\A^d_A\hookrightarrow\A^m_A\times_A\A^1_A$
be an embedding over $A$. For $P,P'\in A[\A^m_A]$ we have
\[
  (f,w+P(f))=(f,w+P'(f))\quad\Longleftrightarrow\quad
  P'-P\in\ker f^*.
\]
For two embeddings we may choose the representatives
separately.
In characteristic zero Lemma~\ref{lem:boundary-shear} applies
to every polynomial. In positive characteristic we shall
use equations of the image of $f$ to choose admissible
representatives.

\begin{lemma}\label{lem:boundary-representative}
Let $A$ be a $\Bbbk$-algebra, $\operatorname{char} \Bbbk=p>0$,
$P=A[Z_1,\ldots,Z_m]$ and $I\subset P$ an ideal.
For each geometric point $z$ of $V(I)$ with values in an
algebraically closed field $K$, suppose that the image of $I$
generates a nonzero ideal in
\[
 K[Z_1,\ldots,Z_m]/
       \bigl((Z_1-z_1)^p,\ldots,(Z_m-z_m)^p\bigr),
\]
where the map $A\to K$ is given by $z$. Then every element
of $P/I$ has a representative admissible in $Z_1,\ldots,Z_m$.
\end{lemma}

\begin{proof}
Over $P_0=A[Z_1^p,\ldots,Z_m^p]$ the module $P$ is free with
basis $Z^\nu$ for $0\le\nu_i<p$. The admissible polynomials
form the $P_0$-submodule $D$ spanned by all these monomials
except $\prod_i Z_i^{p-1}$. We show that the finite
$P_0$-module $P/(D+I)$ has zero geometric fibers.

At a geometric point of $\operatorname{Spec}P_0$ with values
in $K$, each prescribed value of $Z_i^p$ has a unique $p$th
root $z_i\in K$. Put $X_i=Z_i-z_i$. The fiber algebra of $P$
is $K[X_1,\ldots,X_m]/(X_1^p,\ldots,X_m^p)$. The image of
$D$ after extension to $K$ is the hyperplane of elements with
zero coefficient of $\prod_iX_i^{p-1}$, since translation
preserves this coefficient in the given basis.
Every nonzero ideal of the fiber algebra contains
$\prod_iX_i^{p-1}$. Indeed, take the largest power of the
maximal ideal whose product with the given ideal is nonzero.
This product lies in the socle, which is spanned by
$\prod_iX_i^{p-1}$. If $z\in V(I)$ the extended ideal of
$I$ is nonzero by hypothesis. Otherwise it is the whole
algebra. In both cases the ideal and the hyperplane span
the algebra. Nakayama's lemma now gives $P=D+I$.
\end{proof}

\begin{lemma}\label{lem:boundary-finite}
Let $\mathfrak p$ be a maximal ideal of $\Bbbk[s]$ and
$R=\Bbbk[s]_{\mathfrak p}$. Let $f\colon\A^d_R\to\A^m_R$
be a finite morphism of $R$-schemes, with $m-d\ge2$.
Suppose that each nonempty geometric fiber of $f$ either has
length at most two or consists of three distinct reduced points
at which the relative conormal spaces of the three branches
in $\A^m_R$ are in direct sum. Then every element of $f^*R[\A^m_R]$
has an admissible representative in the $m$ coordinates
on $\A^m_R$.
\end{lemma}

\begin{proof}
Suppose $\operatorname{char}\Bbbk=p>0$. We apply
Lemma~\ref{lem:boundary-representative} to the kernel $I$ of
the homomorphism
$R[Z_1,\ldots,Z_m]\to R[x_1,\ldots,x_d]$ defined by $f$.
We need equations in $I$ over $R$, since an equation of the
image on the special fiber need not lift to $I$.

Let $z$ be a geometric point of $V(I)$ with values in an
algebraically closed extension $K/\Bbbk$, and let $s_0\in K$ be
the value of $s$. After extending scalars from $\Bbbk$ to $K$,
the base ring is a localization of $K[s]$. Put $\sigma=s-s_0$
and center the $Z_i$ at $z$. The completed local ring of
$\A^m_R$ after this extension is $K[[\sigma,Z]]$. Since
$f$ is finite, tensoring the algebra of $\A^d_R$ with this
completed ring gives the product of the completed local rings
at the points over $z$. Each is a power series ring
$K[[\sigma,x_1,\ldots,x_d]]$ in centered coordinates.
Field extension, localization and completion of the Noetherian
local ring are flat, so the kernel of the homomorphism to
this product is the extension of $I$.
It suffices to find in this kernel an element nonzero modulo
\[
                (\sigma,Z_1^p,\ldots,Z_m^p).
\]
Indeed, reduction modulo this ideal gives precisely the
algebra of Lemma~\ref{lem:boundary-representative}.
Linear changes in $Z$ preserve the ideal. This description
also applies when $s_0$ is transcendental over $\Bbbk$ or when
the residue extension at $\mathfrak p$ is inseparable.

At a reduced point of the fiber the relative differential of
$f$ is injective. Choose $d$ linear coordinates whose pullbacks
have independent relative differentials there. The formal
inverse function theorem expresses the branch as a graph over
these coordinates and $\sigma$. Hence every relative conormal
vector of the branch is the linear part modulo $\sigma$ of a
formal equation of the branch.
If the fiber is reduced, choose one such nonzero vector per
branch so that the vectors are linearly independent. For two
branches this is possible since each conormal space has
dimension $m-d\ge2$, and for three it follows from the
direct sum assumption. The product of the branch equations
lies in the kernel. Its lowest homogeneous part modulo
$\sigma$ becomes a product of distinct coordinates after a
linear change in $Z$. This monomial survives modulo
$(Z_1^p,\ldots,Z_m^p)$, even for $p=2$.

There remains a fiber of length two supported at one point.
Its tangent space has dimension one, so the relative
differential of $f$ has rank $d-1$. Choose $d-1$ linear
coordinates $U_1,\ldots,U_{d-1}$ with independent pullback
differentials and complete their pullbacks and $\sigma$ to
parameters by adding $v$. After setting $\sigma$ and
$U_1,\ldots,U_{d-1}$ equal to zero, the images in $K[[v]]$
of the remaining coordinates generate $(v^2)$.
Choose one of them, $U_d$, whose image has order two.
Write its pullback as $g(\sigma,U_1,\ldots,U_{d-1},v)$.
Over $C=K[[\sigma,U_1,\ldots,U_d]]$ the completed local ring
of the branch is $C[[v]]/(U_d-g)$. Weierstrass division in
$v$ makes it free with basis $1,v$.

Write $v^2=\alpha v+\beta$ with $\alpha,\beta\in C$.
Since $m-d\ge2$, we can choose two further coordinates
$Y_1,Y_2$ with pullbacks $a_i+b_iv$, $a_i,b_i\in C$.
The kernel contains
\[
       (Y_1-a_1)(Y_2-a_2)-\alpha b_1(Y_2-a_2)-\beta b_1b_2 .
\]
The coefficient of $Y_1Y_2$ is one, so this element too
survives the reduction. Lemma~\ref{lem:boundary-representative}
now gives an admissible representative of each element of
$f^*R[\A^m_R]$.
\end{proof}

\begin{lemma}\label{lem:boundary-local-factorization}
Let $\Bbbk$ be infinite, $\mathfrak p$ a maximal ideal of $\Bbbk[s]$,
$R=\Bbbk[s]_{\mathfrak p}$ and $r\ge2$.
Every embedding $\A^{2r}_R\hookrightarrow\A^{3r+2}_R$ over $R$
can be rectified by a change of coordinates in
$\mathcal G_{3r+2}(R)$.
\end{lemma}

\begin{proof}
We consider the automorphisms in the proof of
Proposition~\ref{prop:boundary-local}. We have $m_0=3r+2\ge8$.
The $m_0$ coordinates on $\A^{m_0}_R$ include $b_1,\ldots,b_b$.
The parameter $s$ belongs to the coefficient ring $R$.
Linear automorphisms over $R$ belong to $\mathcal G_{m_0}(R)$.
The shears on $\A^{n_0}_R$ extend to $\A^{m_0}_R$ fixing the last
$m_0-n_0$ coordinates, independently of those coordinates.
Their extensions therefore belong to $\mathcal E_{m_0}(R)$ by
Lemma~\ref{lem:boundary-shear}. The same lemma applies to every
shear in characteristic zero. Assume from now on that
$\operatorname{char} \Bbbk=p>0$.

\smallskip
\noindent\emph{The first projection and the monic equations.}
For the embedding in Lemma~\ref{lem:boundary-projection}, use
the projection along a two-plane constructed in
Subsection~\ref{subsec:boundary-projections}. We retained
the coordinates $b_1,\ldots,b_b$ and projected the other $h+r+2$
coordinates along two directions. A shear along the first
direction has increment a polynomial in the coordinates
retained by this projection. In linear coordinates adapted to
the two directions the increment is independent of the second
coordinate. Thus these shears belong to $\mathcal G_{m_0}(R)$.

The two monic corrections in the proof of
Lemma~\ref{lem:boundary-projection} have increments
$\tau^2P^e$ and $\tau^2Q^{e'}$ with $p\mid e,e'$. In each
monomial of either power all exponents are divisible by $p$.
The two corrections are therefore admissible. Between them
we apply the original shear in the current coordinates.
Its increment still omits a second variable after a linear
change of the retained coordinates. These three shears give
the modified change in the proof of Lemma~\ref{lem:pr1-3},
so the differential with respect to $\tau$ at zero and the
preservation of the finite morphisms used in
Lemma~\ref{lem:boundary-projection} are unchanged.

For interpolation over $f$ in
Subsection~\ref{subsec:boundary-projections} the morphism
$f$ is finite with geometric fibers of length at most two,
and
\[
                        m_0-1-n_0=r+1\ge2 .
\]
Thus Lemma~\ref{lem:boundary-finite} gives an admissible
representative of the increment in $f^*R[\A^{m_0-1}_R]$ supplied by
\eqref{eq:boundary-descent}. The replacement
$w'=w+P_j(L_j)^e$ in Lemma~\ref{lem:boundary-lists} uses
the same argument. Alternatively, since $P_j(L_j)\in f^*R[\A^{m_0-1}_R]$
and $p\mid e$, the $e$th power of any representative is
admissible. All shears changing $f$ alone in
Lemmas~\ref{lem:boundary-lists} and~\ref{lem:boundary-translate}
are independent of $w$, including the shears used to vary jets
outside $V$. To arrange $w|_V=w_0$ we again use
Lemma~\ref{lem:boundary-finite} for $f$.

\smallskip
\noindent\emph{The three shears over $g$.}
We choose the polynomials $P_1,Q_1$ in
\eqref{eq:boundary-shears}. In the notation of
Lemma~\ref{lem:boundary-translate}, $S$ is closed in
$\A^{m_0-2}_R$ and smooth over $R$ of relative dimension
$r<m_0-2$. At each geometric point of $S$ some equation of $S$ has
nonzero relative differential. Its linear term in centered
coordinates is nonzero, so its image in the algebra of
Lemma~\ref{lem:boundary-representative} is nonzero.
Every function on $S$ therefore has an admissible lift to
$R[\A^{m_0-2}_R]$. For $Q_1$ we must also ensure vanishing on $E_g$.

Write $I(E_g)=(e_1,\ldots,e_v)$ in $R[\A^{m_0-2}_R]$. In
\eqref{eq:boundary-thickening} the ideal of $W^+$ on $S$
is generated by the $(e_\nu|_S)^p$. The proof in
Subsection~\ref{subsec:boundary-translate} that the projection
embeds $V^+$ applies to this thickening since the estimate at
infinity depends only on the support and the tangent space
calculation applies to $V$ itself over $W$.
The equality $u|_{V^+}=w_0|_{V^+}$
gives $\mu_u|_{W^+}=1$. Thus there are $h_\nu\in R[S]$ with
\[
           \mu_u-1=\sum_{\nu=1}^v(e_\nu|_S)^p h_\nu .
\]
Take admissible lifts $P_1,H_\nu$ of $1-t,h_\nu$, respectively,
and put $Q_1=\sum_{\nu=1}^v e_\nu^p H_\nu$.
Then $Q_1$ vanishes on $E_g$ and restricts to $\mu_u-1$ on $S$.
Multiplication by a $p$th power preserves admissibility since
it adds multiples of $p$ to the exponents. Multiplying $P_1$
or $Q_1$ by the other coordinate in each shear in
\eqref{eq:boundary-shears} leaves the exponents of the $m_0-2$
retained coordinates unchanged. Hence all three increments
are admissible, including when $p=2$. The shear replacing
$w^*$ by $u$ uses Lemma~\ref{lem:boundary-finite} for
$(g,a^*)$, which is finite with geometric fibers of length
at most two. If $C$ is empty we use that lemma directly for $f$.

\smallskip
\noindent\emph{Comparison of the last components.}
We return to Subsection~\ref{subsec:boundary-comparison}.
The changes of $w_i$ in \eqref{eq:boundary-5} and the change
of $w_1$ in the choice of $\Lambda$ are shears over $f$,
so Lemma~\ref{lem:boundary-finite} applies.
The shear changing $y$ to $y_2$ is independent of $w_2$.
In the construction of $a'$ in \eqref{eq:boundary-8} the
increments involving $w_i$
have coefficients in $q^*R[\A^{m_0-3}_R]$ and omit $y_i$, while the
correction in $g_2^*R[\A^{m_0-2}_R]$ omits $w_2$. The three shears involving
$\tau,\sigma_i,\lambda_i$ also omit $y_i$, and the shear
restoring $a'$ omits $w_i^*$. Lemma~\ref{lem:boundary-shear}
applies in each case.

For the factorization of the diagonal matrix after
\eqref{eq:boundary-9} we need admissible representatives of
elements of $P=(p')^*R[\A^{m_0-2}_R]$. We first check the fibers of
$p_0=(q,a)$. In the choice of the further projection in
Subsection~\ref{subsec:boundary-comparison}, use
Lemma~\ref{lem:boundary-translate}(\ref{lem:boundary-translate:4})
for jets of order two at up to four distinct points outside
$V$. All points mapping under $q$ outside $S$ lie outside
$V$. There the differential of joint jet evaluation for the
$3r$ components of $p_0$ is surjective. On each geometric
fiber over $R$, the dimension estimate
\eqref{eq:incidence-dimension} for four distinct points in
one fiber of $p_0$ is
\[
                         4n_0-3(3r)=-r<0 .
\]

Nonreduced subschemes of length three in $\A^{n_0}$ vary in
dimension at most $3n_0-1$. Indeed a double point and a
separate point give $2n_0+(n_0-1)$ parameters. For a
curvilinear triple at one point choose a coordinate which,
after translation, generates the maximal ideal of the triple.
Each of the other $n_0-1$ coordinates is determined on the
triple by its value and its linear and quadratic coefficients
in this parameter. This gives $n_0+2(n_0-1)$ parameters.
For a triple whose maximal ideal has square zero, the point
and a tangent two-plane give $n_0+2(n_0-2)$ parameters.
By Lemma~\ref{lem:triple-count}, constancy of $p_0$ on any
such subscheme imposes $2(3r)=3n_0$ independent conditions
on the jets. Thus no such triple occurs for general parameters.

Three distinct points in a fiber of $p_0$ give the dimension
bound $3n_0-2(3r)=0$. Failure of injectivity of one of the
three differentials imposes at least one further condition on
the first jets. At full rank the relative conormal spaces
have dimension $r$. They can be three complementary coordinate
subspaces of a space of dimension $3r$ since the first jets
are independent. Failure of their sum to be direct therefore
also imposes at least one further condition. We may exclude
both loci on the two geometric fibers over $R$ at the same
time as we impose the open conditions of
Subsection~\ref{subsec:boundary-comparison}.
Over $S$ the proof that $Z_3\cap S=\varnothing$ in
Subsection~\ref{subsec:boundary-comparison} excludes triples
for $p_0$. A finite scheme of length at least three over an
algebraically closed field with a nonreduced local factor
contains a nonreduced subscheme of length three. Indeed, take
a quotient of length three of that factor if possible, and
otherwise adjoin a reduced point to the factor of length two.
Consequently every fiber of $p_0$ of length at least three
consists of exactly three reduced points with the stated
condition on the conormal spaces.

As proved in the verification of \eqref{eq:boundary-9},
every triple for $p'=(q,a')$ lies over $Z_3$. There
$a'-a=\gamma w_1$ vanishes on the whole $q$-fiber.
Moreover $\gamma\in J^{e_0+1}$ with $J=I(Z_3)$ and $e_0\ge1$,
so $a'$ and $a$ have equal differentials there.
Thus $p'$ has the same triples as $p_0$, with the same
relative conormal spaces. Since $p'$ is finite and
$m_0-2-n_0=r\ge2$, Lemma~\ref{lem:boundary-finite} applies.

For each elementary factor of
$\operatorname{diag}(\bar u,\bar u^{-1})$ in
\eqref{eq:diag-factor}, lift its off-diagonal entry first to
$P$, then to an admissible polynomial in the $m_0-2$ coordinates
retained by $p'$. Multiplication by the other member of the
pair being changed preserves the exponents in these coordinates.
Thus each elementary factor acts by a shear in $\mathcal E_{m_0}(R)$.
The shear making the first component of the pair equal to $y_2$
omits its second component. The last shear is over $f'_2$,
which has fibers of length at most two, so we apply
Lemma~\ref{lem:boundary-finite} once more.
After all $n_0$ coordinates of $\A^{n_0}_R$ have been recovered, each
final subtraction involves only these coordinates and omits
$m_0-n_0-1=r+1$ others besides the one being changed.
All these changes and their inverses belong to $\mathcal G_{m_0}(R)$.
\end{proof}

\subsection{The relative result over \texorpdfstring{$\Bbbk[s]$}{k[s]} and conclusion for \texorpdfstring{$r\ge2$}{r at least two}}
\label{subsec:boundary-conclusion}

\begin{proof}[Proof of Proposition~\ref{prop:boundary-relative}]
For every maximal ideal $\mathfrak p$ of $\Bbbk[s]$,
Lemma~\ref{lem:boundary-local-factorization} gives a change
of coordinates in $\mathcal G_{3r+2}(\Bbbk[s]_{\mathfrak p})$
rectifying $i$ over $\Bbbk[s]_{\mathfrak p}$. Since $3r+2\ge8$,
Proposition~\ref{prop:boundary-glue} with $A=\Bbbk[s]$ gives a
change of coordinates in $\mathcal G_{3r+2}(\Bbbk[s])$ rectifying
$i$ over $\Bbbk[s]$. This group is generated by shears and
invertible diagonal matrices over $\Bbbk[s]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:infinite} for $n=2r+1$, $m=3r+3$, $r\ge2$]
Let $i\colon\A^{2r+1}_{\Bbbk}\hookrightarrow\A^{3r+3}_{\Bbbk}$ be an
embedding over the infinite field $\Bbbk$. By
Lemma~\ref{lem:boundary-first}, there are compositions
$\alpha,\beta$ of linear changes of coordinates and shears
on $\A^{2r+1}_{\Bbbk}$ and $\A^{3r+3}_{\Bbbk}$, respectively, with
\[
           \beta\circ i\circ\alpha(s,z)=(s,F(s,z)).
\]
Apply Proposition~\ref{prop:boundary-relative} to the
embedding defined by $F$ over $\Bbbk[s]$. Its proof gives a
change in $\mathcal G_{3r+2}(\Bbbk[s])$. Each of its generating
shears is a shear on $\A^{3r+3}_{\Bbbk}$ fixing $s$, and each
invertible diagonal matrix has entries on the diagonal in
$\Bbbk^\times$ since $\Bbbk[s]^\times=\Bbbk^\times$.
Thus a composition $\Phi$ of linear changes of coordinates
and shears over $\Bbbk$ gives
\[
        \Phi\circ\beta\circ i\circ\alpha(s,z)=(s,z,0).
\]
Extending $\alpha$ to $\A^{3r+3}_{\Bbbk}$ by fixing the last
$r+2$ coordinates gives a composition $\widetilde\alpha$
of the same kind. Then $\widetilde\alpha\circ\Phi\circ\beta$
rectifies $i$.
\end{proof}

\section{Rectifications of \texorpdfstring{$\A^3\hookrightarrow\A^6$}{A³ into A⁶}}\label{sec:geometry}\label{thm:infinite:2}

Let $\Bbbk$ be an infinite field. We prove Theorem~\ref{thm:infinite}
for $(n,m)=(3,6)$. Lemma~\ref{lem:boundary-first} gives a
coordinate $s$ on $\A^3_{\Bbbk}$ as the first component of the embedding.
Our aim is to make the other five components independent of $s$.
We first arrange that only two of them depend on $s$, both
linearly. The other three parametrize a surface in $\A^3_{\Bbbk}$.
To remove the two linear terms we study the differences of
the corresponding functions on the branches of this surface.

\subsection{The normal form, pinch points and descent on the double curve}\label{subsec:six-normal}

We describe the local models used in dimensions two and three
over an algebraic closure of $\Bbbk$.

For $d=2,3$ let $P\in\A^d$ and let $g\colon\A^d\to\A^{2d-1}$
be finite. We call $P$ a pinch point of $g$ if it is alone in
its geometric fiber and, in formal coordinates centered at $P$
and $g(P)$, the morphism has the form
\begin{equation}\label{eq:six-pinch}
 (x,v)\longmapsto (x,u,x_1v,\ldots,x_{d-1}v),\qquad
 v^2=a(x,u)v+u .
\end{equation}
Here $x=(x_1,\ldots,x_{d-1})$, $a$ is a power series in $x,u$
with $a(0,0)=0$, and $u$ on the right is the unique power
series in $x,v$ with zero constant term satisfying this relation.
In characteristic two we require $a(0,u)$ to have order one
in $u$. In particular the degree-two map on
$x=0$ is generically separable in every characteristic. By a
transverse double or triple value we mean an image point with two or
three distinct preimages, respectively, immersed there, such
that the conormal spaces of the branches are in direct sum.

\begin{proposition}\label{normal}
Let $\Bbbk$ be an infinite field. By composing linear changes of
coordinates and shears over $\Bbbk$ on $\A^3_{\Bbbk}$ and $\A^6_{\Bbbk}$, we can
bring every embedding
$\A^3_{\Bbbk}\hookrightarrow\A^6_{\Bbbk}$ to the form
\[
           (s,t,w)\longmapsto
           (s,st+K(Y),sw+B(Y),F(Y),G(Y),H(Y)),\qquad Y=(t,w).
\]
Here $K,B,F,G,H\in \Bbbk[t,w]$, and $Q=(F,G,H)$ is finite and
birational onto its image. The only singularities of the
surface parametrized by $Q$ over an algebraic closure are transverse double values,
transverse triple values and images of pinch points as
in \eqref{eq:six-pinch}.
The reduced image of the morphism
$\operatorname{Conf}_3(Q)\to\A^3_{\Bbbk}$, $(P_1,P_2,P_3)\mapsto Q(P_1)$,
is finite \'etale over $\Bbbk$.
The three geometric preimages of each triple value are noncollinear.
\end{proposition}

We prove Proposition~\ref{normal} in
Subsections~\ref{subsec:six-normal}--\ref{subsec:six-poles}.
To explain one substitution, write the embedding as $(g,h)$,
where $g\colon\A^3_{\Bbbk}\to\A^5_{\Bbbk}$ is finite and has first component
$s$. Complete $s$ to coordinates $(s,t,w)$ and put $Y=(t,w)$.
For $b\in\{st,sw,0\}$ we seek $J\in \Bbbk[t,w]$ such that
$h-b-J(Y)\in g^*\Bbbk[\A^5]$.
Writing $h-b-J(Y)=P(g)$, we subtract $P(g)$ from the last
component by a shear over $g$ and obtain $b+J(Y)$.

Lemma~\ref{ordinary} reduces membership in $g^*\Bbbk[\A^5]$ to an equality
on the double curve $\Gamma$ in $\A^3_{\Bbbk}$. We determine the singularities
of $Y(\Gamma)$ in Lemma~\ref{incidence}. This gives a solution $J$
in Lemma~\ref{interpolate}. To repeat the construction we need
a family of solutions for which the differential of the jet
evaluation remains surjective. Lemmas~\ref{lem:six-jet-extension}
and~\ref{jets} give such a family.

Subsection~\ref{sec:six-growth} describes the five substitutions
that give $st+K(Y)$, $sw+B(Y)$ and $F,G,H$.
If the first two functions take the same values at $(s,Y)$
and $(s,U)$ with $Y\ne U$, then $Y,U$ determine $s$ uniquely
by \eqref{eq:six-pair}. In Subsection~\ref{subsec:six-poles}
we combine this observation with estimates for the orders of
poles to prove finiteness of the projections.

\begin{lemma}\label{lem:pinch-criterion}
Let $g\colon\A^d_{\Bbbk}\to\A^{2d-1}_{\Bbbk}$ be finite, where $d=2$ or $3$
and $\Bbbk$ is algebraically closed. Let $P\in\A^d(\Bbbk)$ be the only point
of its fiber and assume $\rk d_Pg=d-1$. Take coordinates centered at $P$
and $g(P)$. Choose $d-1$ components $x$ of $g$ whose Jacobian
has rank $d-1$ at $P$, and complete them to formal coordinates
$(x,v)$ at $P$. Subtract the linear parts of the remaining $d$
components, which are linear forms in $x$.
Suppose that in these $d$ components the coefficient columns of
\[
                 v^2,\ x_1v,\ldots,x_{d-1}v
\]
form a basis of $\Bbbk^d$. Change the components linearly so that
the columns are the standard basis, and denote the first new
component by $T$. In characteristic two suppose also that the
coefficient of $v^3$ in $T$ is nonzero.
Then $g$ has the form \eqref{eq:six-pinch} in completed local
coordinates at $P$ and $g(P)$.
\end{lemma}

\begin{proof}
Since $T(0,v)$ has order two in $v$, the Weierstrass division
theorem gives a basis
$1,v$ of $\Bbbk[[x,v]]$ over $\Bbbk[[x,T]]$, with
$v^2=a_0(x,T)v+b_0(x,T)$. The linear part of $b_0$ is $T$.
The coefficients of $x_iv$ in $T$ vanish, so the linear part
of $a_0$ is a multiple of $T$, and the multiplier is the negative
of the coefficient of $v^3$ in $T$. Write the remaining components
as $c_i(x,T)+b_i(x,T)v$. The coefficients of $x_jv$ show that the matrix of the
$x$-derivatives of the $b_i$ at the origin is the identity. Subtract the $c_i$ and take $b_1,\ldots,b_{d-1},b_0$
as coordinates in place of $x,T$. This change is invertible,
and the linear part of $a_0$ in the new coordinates is the same multiple of
$b_0$. Taking $u=b_0$ now gives \eqref{eq:six-pinch}, including
the order condition in characteristic two.
\end{proof}

\begin{lemma}\label{ordinary}
Let $\Bbbk$ be an algebraically closed field and let
$g\colon\A^3_{\Bbbk}\to\A^5_{\Bbbk}$ be finite. Suppose that every geometric
fiber with more than one point lies over a transverse double
value, and that the differential of $g$ fails to be injective
only at finitely many points, all of which are pinch points.
Let $\Gamma\subset\A^3_{\Bbbk}$ be the double curve of $g$, that is, the reduced
closure of the points in fibers consisting of two distinct points.
Then $\Gamma$ is a smooth affine curve, possibly empty or disconnected,
and interchanging the two points over each double value extends
to an involution $\tau$ of $\Gamma$ whose fixed points are precisely
the pinch points. Moreover
\[
          g^*\Bbbk[\A^5]=\{f\in \Bbbk[\A^3_{\Bbbk}]\mid f|_\Gamma=\tau^*(f|_\Gamma)\}.
\]
The scheme-theoretic closure of $\operatorname{Conf}_2(g)$
in $\A^3_{\Bbbk}\times_{\A^5}\A^3_{\Bbbk}$ is the graph of $\tau$ on $\Gamma$.
\end{lemma}

\begin{proof}
Since all fibers of $g$ have length at most two,
Lemma~\ref{lem:pr1-1} applies with $U=g(\A^3_{\Bbbk})$.
Let $D\to C$ be the universal family over $C=\mathcal H_2(g)$.
We compute the conductor after completion, which is
permissible since it is the annihilator of a finite module.

At a closed point $P$ with singleton fiber and injective $d_Pg$, the
completed local ring of $g(\A^3_{\Bbbk})$ at $g(P)$ coincides with that
of $\A^3_{\Bbbk}$ at $P$. At a double value the completed image ring is the
fiber product of the two branch rings over their intersection,
which is a smooth curve since the four local equations of the
two branches have Jacobian of rank four. The conductor consists of pairs
vanishing on this curve, so $D\to C$ is formally two copies of
the curve there. At a pinch point put $R=\Bbbk[[x,u]]$ and
$I=(x_1,x_2)R$. The conductor of
\[
             R\oplus Iv\ \subset\ R\oplus Rv
\]
is $I\oplus Iv$, as one sees by multiplying by $v$. Thus $D$ is
formally the smooth curve $x=0$ and $C$ has parameter $u$.
The cover $D\to C$ is generically separable. Indeed, the
relation in \eqref{eq:six-pinch} on $x=0$ has derivative
$2v-a(0,u)$ with respect to $v$. In characteristic two,
$a(0,u)$ has order one in $u$ by the definition of a pinch
point.

It follows that $D=\Gamma$ and $C=g(\Gamma)$. The quadratic
involution $z\mapsto\operatorname{Tr}_{D/C}(z)-z$ exchanges the
two sheets and sends $v$ to $a(0,u)-v$ at a pinch point. In
both models its invariants are exactly the base ring, so
Lemma~\ref{lem:pr1-1} gives the stated criterion. Moreover,
$\operatorname{Conf}_2(g)$ is the graph of this involution away
from the pinch points. It is reduced since the two branches
meet transversely.
Its closure in $\A^3_{\Bbbk}\times_{\A^5}\A^3_{\Bbbk}$
is therefore the graph of $\tau$ on $\Gamma$.
\end{proof}

\subsection{Projection to the plane, interpolation and preservation of jet conditions}\label{subsec:six-families}\label{sec:freedom}

In each substitution we use the double curve of a different projection.
To control its projection to the plane we vary the components
still to be replaced together with the functions of $t,w$
already chosen.

Let $\Bbbk$ be an infinite field and let $\Omega$ be a nonempty open
subset of an affine space over $\Bbbk$. We combine two
evaluations of the form \eqref{eq:joint-jet-evaluation},
one on $\A^2$ and one on $\A^3_{\Bbbk}$, with the same parameter. Consider lists of regular functions
$A_\lambda$ on $\A^2$ and $D_\lambda$ on $\A^3_{\Bbbk}$ of lengths $n_A,n_D$
respectively, with coefficients regular on $\Omega$. For an
algebraically closed extension $\kappa/\Bbbk$ and finite sets
$U\subset\A^2(\kappa)$, $V\subset\A^3_{\Bbbk}(\kappa)$, the joint evaluation is
\begin{equation}\label{eq:six-jet-evaluation}
 \Omega_\kappa\longrightarrow
 \prod_{P\in U}(J_P^3)^{n_A}\times\prod_{Q\in V}(J_Q^3)^{n_D},\qquad
 \lambda\longmapsto
 \left((A_\lambda\bmod\mathfrak m_P^4)_{P\in U},(D_\lambda\bmod\mathfrak m_Q^4)_{Q\in V}\right).
\end{equation}
Here restriction means reduction modulo the fourth power of the
maximal ideal on the respective space. In assertions about
\eqref{eq:six-jet-evaluation} with parameter $M$, we take every such
$\kappa,U,V$ with $|U|,|V|\le M$, allowing empty sets. We require the differential to be surjective at every geometric
parameter.
A plane function contributes only one jet at each plane point,
even when several points of $V$ lie above it.

For Lemmas~\ref{lem:six-general-map}--\ref{incidence} fix
a family $g\colon\Omega\times\A^3_{\Bbbk}\to\A^5$ with $g_\lambda$ finite
for general $\lambda$.
Fix coordinates $(s,Y)$ on $\A^3_{\Bbbk}$, where $Y=(t,w)$, and an
integer $0\le j\le4$. Let $K,B,F,G$ be functions on the
plane and $z_1,\ldots,z_{4-j}$ functions on $\A^3_{\Bbbk}$, all with
coefficients regular on $\Omega$. Only the first $j$ plane
functions enter $g_\lambda$. Suppressing $\lambda$ in these
functions, write
\begin{equation}\label{eq:six-list}
 \begin{aligned}
 g_\lambda&=(s,L_1,\ldots,L_j,z_1,\ldots,z_{4-j}),\qquad 0\le j\le4,\\
 (L_1,L_2,L_3,L_4)&=(st+K(Y),sw+B(Y),F(Y),G(Y)).
 \end{aligned}
\end{equation}
Take $A_\lambda$ to be the first $j$ entries of $(K,B,F,G)$
and $D_\lambda=(z_1,\ldots,z_{4-j})$.
Assume that the differential of
\eqref{eq:six-jet-evaluation} is surjective for $M=8$.
The evaluation is then smooth, so \eqref{eq:incidence-dimension}
applies to conditions on these jets.

Write $g=(s,g^\circ)$. For $a=2,3$ the scheme
$\operatorname{Conf}_a(s)$ parametrizes ordered tuples of $a$
distinct points of $\A^3_{\Bbbk}$ with a common $s$-coordinate.
Let $\mathcal D_a$ be the inverse image of the diagonal under
$(\lambda,P_1,\ldots,P_a)\mapsto
(g^\circ_\lambda(P_1),\ldots,g^\circ_\lambda(P_a))$ on
$\Omega\times \operatorname{Conf}_a(s)$, and let
$\mathcal R$ be the subscheme defined by the maximal minors
of the Jacobian of $g_\lambda$. Thus
\[
 \begin{aligned}
 \mathcal D_a
  &=\{(\lambda,P_1,\ldots,P_a)\in\Omega\times \operatorname{Conf}_a(s)
       \mid g_\lambda^\circ(P_i)=g_\lambda^\circ(P_1),\ 2\le i\le a\},\\
 \mathcal R
  &=\{(\lambda,P)\in\Omega\times\A^3_{\Bbbk}\mid
                         \rk d_Pg_\lambda\le2\}.
 \end{aligned}
\]
The fiber of $\mathcal D_a\to\Omega$ at $\lambda$ is
$\operatorname{Conf}_a(g_\lambda)$. For $a=2$ this parametrizes
ordered pairs of distinct points in a fiber. The double curve
$\Gamma$ of Lemma~\ref{ordinary} also contains the pinch points.

\begin{lemma}\label{lem:six-general-map}
Let $g$ be a family over an infinite field as in
Subsection~\ref{subsec:six-families}, with the differential of
\eqref{eq:six-jet-evaluation} surjective for $M=8$.
For general $\lambda$, every geometric fiber of $g_\lambda$
with more than one point lies over a transverse double value.
The differential fails to be injective only at finitely many
points, all of which are pinch points.
For every
$((s,Y),(s,U))\in\operatorname{Conf}_2(g_\lambda)$ the column
\[
                 \partial_s g_\lambda^\circ(s,Y)-\partial_s g_\lambda^\circ(s,U)
\]
is nonzero.
\end{lemma}

\begin{proof}
For each incidence the following table gives the dimension of
the configuration space, the codimension in the jet space
at a fixed configuration and the upper bound for
the dimension of the fiber over a general parameter.
\[
\begin{array}{lccc}
\toprule
 &\dim &\text{conditions}&\text{bound}\\
\midrule
 \mathcal D_2 &5&4&1\\
 \mathcal D_3 &7&8&-1\\
 \mathcal R   &3&3&0\\
\bottomrule
\end{array}
\]

The plane coordinates in $\operatorname{Conf}_a(s)$ are distinct. Hence the
equations on the values in the jet space have rank $4(a-1)$.
Since $s$ is a component of $g_\lambda$, the condition
$\rk dg_\lambda\le2$ means that the $4\times2$ matrix
$\partial_Yg_\lambda^\circ$ has rank at most one.
This locus has codimension three in the matrix space.
The zero matrix has codimension eight. For either projection
$\mathcal D_2\to\Omega\times\A^3_{\Bbbk}$ the inverse image of
$\mathcal R$ has dimension at most $\dim\Omega+1-3$,
since these minors concern only first derivatives.

\smallskip
\noindent\emph{Double values.}
On $\mathcal D_2$ let $J$ be the Jacobian of the differences
$g_\lambda^\circ(P)-g_\lambda^\circ(Q)$ in the coordinates of
$\operatorname{Conf}_2(s)$. Transversality means that $J$ has full row rank.
Take $P=(s,Y)$ and $Q=(s,U)$.
Write $J=(c,J_Y,J_U)$, where $c$ is the column for $s$ and
\[
 J_Y=d_Y(g_\lambda^\circ(s,-)),\qquad
 J_U=-d_U(g_\lambda^\circ(s,-)).
\]
If $j\ge2$ then $c$ begins with $Y-U\ne0$.
Otherwise the equations $c=0$ include $4-j\ge3$ conditions
of rank $4-j$ on the $s$-derivatives of the $z_i$. Thus the zero scheme
of $c$ has dimension at most $\dim\Omega-2$.
For fixed $c\ne0$, the entries of $(J_Y,J_U)$ have no restrictions
in the first jet space. The composite of $(J_Y,J_U)$ with the quotient
by the line spanned by $c$ is represented by a $3\times4$ matrix.
The subscheme of such matrices of rank at most two has codimension
two. Thus the subscheme of $\mathcal D_2$ cut out by
the maximal minors of $J$ has dimension at most $\dim\Omega-1$.

\smallskip
\noindent\emph{Pinch points.}
On $\mathcal R$ where $\rk dg_\lambda=2$, use charts defined by
a nonzero $2\times2$ minor containing the row and column of $s$.
On each chart take the corresponding
two components as the coordinates $x$ of
Lemma~\ref{lem:pinch-criterion} and the remaining coordinate on $\A^3_{\Bbbk}$
as $v$, after centering. The coefficient tests in that lemma
define locally closed subschemes, since the coefficients in the
expansions to order three are polynomials in the third jets
and the inverse of the chosen minor. Form the determinant of the three
coefficient columns of $v^2,x_1v,x_2v$ in the remaining
components after subtraction of their linear parts.
We show that its zero locus has dimension at most $\dim\Omega-1$.
In characteristic two, where this determinant is
nonzero, we normalize the columns as in
Lemma~\ref{lem:pinch-criterion}. We show that the zero locus
of the coefficient of $v^3$ in $T$ also has dimension at most
$\dim\Omega-1$.

Write $b$ for a generator of
$\ker\partial_Yg_\lambda^\circ$ and $L$ for the image line of
$\partial_Yg_\lambda^\circ$. Take $s$ and a component with nonzero
$Y$-differential as $x$, subtracting a multiple of $s$ from the
latter so its $s$-derivative vanishes at the point. Scale $b$
so that $dv(b)=1$. Modulo $L$, the column for $sv$ is
$\partial_s\partial_Yg_\lambda^\circ(b)$. Indeed, the second derivatives
of the inverse coordinate change contribute vectors in $L$, by
the chain rule.

When $j\ge2$ this vector begins with the two entries of $b$.
For fixed kernel the rank-one matrices $\partial_Yg_\lambda^\circ$
realize all image lines, and the condition that $L$ contain
this vector has positive codimension. Here the mixed derivatives
of the $z_i$ can be fixed before choosing $L$. If $j\le1$,
these mixed derivatives already fill at least three coordinates,
so membership in $L$ again has positive codimension. Off this
locus the two remaining columns can be any pair modulo $L$,
using the quadratic terms in $Y$. Hence the determinant vanishes
in positive codimension. With the lower coefficients fixed,
the cubic terms in $Y$ along $b$ give every value of the cubic
coefficient in the condition for characteristic two. These computations use
coefficients of powers, so require no division by $2$ or $3$.
\end{proof}

\smallskip
\noindent\emph{The graph of the double curve.}
For general $\lambda$, work over an algebraic closure.
Since $g_\lambda$ is finite, Lemma~\ref{lem:six-general-map}
gives the remaining hypotheses of Lemma~\ref{ordinary}.
Let $\Gamma$ and $\tau$ be the double curve and involution
of Lemma~\ref{ordinary}, and put $p=Y|_\Gamma\colon \Gamma\to\A^2$. Form a graph on the geometric
points of the plane by assigning to each nonfixed $\tau$-orbit
$\{P,\tau P\}$ an edge with ends $p(P)$ and $p(\tau P)$.

For a finite graph $T$ with at most three edges and no isolated
vertices, we describe the incidence scheme $\mathcal I_T$ of
realizations of $T$ in these graphs. Give each vertex $i$ a plane
coordinate $Y_i$, with $Y_i\ne Y_{i'}$ for $i\ne i'$. For each edge
$a$ introduce a scalar $s_a$. Order the ends of $a$, denote
their vertices by $i,i'$ and assign to them the points
\[
 P_a=(s_a,Y_i),\qquad Q_a=(s_a,Y_{i'}).
\]
Require the points of $\A^3_{\Bbbk}$ assigned to all the ends to be
distinct, as they are for distinct orbits. This excludes loops
and forces adjacent edges to have distinct $s_a$.
Let $U_T$ be the open set of these configurations in the affine
space of the $Y_i,s_a$. Define the closed subscheme
\[
 \mathcal I_T=
 \{(\lambda,(P_a,Q_a)_a)\in\Omega\times U_T
       \mid g_\lambda^\circ(P_a)=g_\lambda^\circ(Q_a)
                         \text{ for every edge }a\}.
\]

\begin{lemma}\label{lem:six-graphs}
For a family $g_\lambda\colon\A^3\to\A^5$ as in
Subsection~\ref{subsec:six-families} over an infinite field,
suppose that the differential of \eqref{eq:six-jet-evaluation}
is surjective for $M=8$. Then for general $\lambda$ the fiber
$(\mathcal I_T)_\lambda$ is finite for a tree $T$ with two
edges and empty for a tree with three edges, a loop, a pair
of parallel edges or a triangle.
\end{lemma}

\begin{proof}
If $T$ is a tree with $e$ edges, then it has $e+1$ vertices.
Thus $\dim U_T=2(e+1)+e$. At each configuration the
differences of the $4-j$ functions in $D_\lambda$ impose
$(4-j)e$ independent conditions on values at $2e$ distinct
points of $\A^3_{\Bbbk}$. For each of the $j$ plane functions the differences
along the edges have rank $e$ on the vertex values, as one sees
by removing the leaves of the tree successively. Hence
\[
 \dim\mathcal I_T-\dim\Omega\le 2(e+1)+e-4e=2-e.
\]
For general $\lambda$
there are only finitely many realizations of trees with two
edges and none with three.

Two parallel edges with
ends $Y,U$ would give distinct $s$-values satisfying the same
equations. For $j\ge2$ this is impossible, since by
\eqref{eq:six-list} the coefficient of $s$ in the first two
differences is $Y-U\ne0$. For $j=1$
the two edges require equality of the $t$-coordinates and of the $K$-values,
besides six equations on the values of the $z_i$. Thus on the
hypersurface of $U_T$ given by equality of the $t$-coordinates,
the equations on values have rank seven. For $j=0$ they have
rank eight on $U_T$. Since $\dim U_T=6$, both cases give
$\dim\mathcal I_T\le\dim\Omega-2$.

For a triangle write $s_i$ for the scalar on the edge from $Y_i$
to $Y_{i+1}$, with indices modulo three. There are nine variables.
Each polynomial in $Y$ contributes differences of rank two
on the vertex values and each function in $D_\lambda$ contributes
differences of rank three. This gives
$2j+3(4-j)=12-j$ conditions before imposing consistency around
the cycle. For $j\ge2$
consistency also gives
\[
                      \sum_{i=1}^3s_i(Y_i-Y_{i+1})=0,\qquad Y_4=Y_1.
\]
When $j\ge2$ and the distinct $s_i$ are fixed, these equations cut out a linear subspace
of codimension two in the six vertex coordinates. Consequently
$\dim\mathcal I_T\le\dim\Omega+9-(12-j)-2$ for $j\ge2$.
For $j\le1$ the bound $\dim\Omega+9-(12-j)$ already suffices.
\end{proof}

\begin{lemma}\label{incidence}
Let $g_\lambda\colon\A^3_{\Bbbk}\to\A^5_{\Bbbk}$ and $Y\colon\A^3_{\Bbbk}\to\A^2$ be
as in Subsection~\ref{subsec:six-families} over an infinite field $\Bbbk$,
with $g_\lambda$ finite for general $\lambda$ and the differential
of \eqref{eq:six-jet-evaluation} surjective for $M=8$.
For general $\lambda$, work over an algebraic closure. Then
$g_\lambda$ satisfies the hypotheses of Lemma~\ref{ordinary}.
Let $\Gamma$ be its double curve, $\tau$ the involution
and $p=Y|_\Gamma$. The graph with one edge joining $p(P)$ and
$p(\tau P)$ for each two-point orbit has no loops or parallel
edges. Every connected component has at most two edges and
only finitely many have two.
If $p$ is finite, it is unramified and birational onto its
image. The only singularities of $p(\Gamma)$ are finitely many
nodes. No pinch point lies above a node.
\end{lemma}

\begin{proof}
For general $\lambda$ the morphism $g_\lambda$ is finite, and
Lemma~\ref{lem:six-general-map} gives the remaining hypotheses
of Lemma~\ref{ordinary}. The assertions about
the graph follow from Lemma~\ref{lem:six-graphs}, since a
connected simple graph with at least three edges contains a
triangle or a tree with three edges. We check the differential of $p$,
the position of the pinch points and the tangent lines at coincident
images, working throughout with general parameters.

\smallskip
\noindent\emph{The differential of $p$.}
At a pinch point $\Gamma$ is given in the completed local
coordinates of \eqref{eq:six-pinch} by $x=0$, as shown in
the proof of Lemma~\ref{ordinary}. Hence its tangent line
is $\ker dg_\lambda$.
Since $s$ is a component of $g_\lambda$, this kernel lies in
the $Y$-plane. Thus $dp$ is injective at the pinch points.

Elsewhere use the description of $\operatorname{Conf}_2(g_\lambda)$
in Lemma~\ref{ordinary}. A tangent vector at $(P,Q)$ is a
pair of vectors with equal images under $dg_\lambda$. If the vector
at $P$ is nonzero and projects to zero under $dY$, scale its
first coordinate to one. The vector at $Q$ then has first
coordinate one as well. Write the vectors as $(1,0)$ and $(1,u)$ with $u$
a plane vector. Use $J=(c,J_Y,J_U)$ from the proof of
Lemma~\ref{lem:six-general-map}. In
$\mathcal D_2\times(\A^2\setminus\{0\})$ the scheme defined by
$c+J_Uu=0$ has dimension at most $\dim\Omega+1+2-4$, since
$u\ne0$ and the entries of $J_U$ are unrestricted in the jet space.
The case $u=0$ is excluded by $c\ne0$. Thus for general
$\lambda$ no nonzero vector belongs to $\ker dp$.

\smallskip
\noindent\emph{Images of pinch points.}
To exclude a pinch point over a vertex of an edge take the
locally closed subscheme
\[
 \{(\lambda,P,Q,R)\in\mathcal D_2\times\A^3_{\Bbbk}\mid R\notin\{P,Q\},\
 Y(R)=Y(P),\ \rk d_Rg_\lambda\le2\}.
\]
The choice of $R$ adds one variable. The rank condition at $R$
has codimension three even after imposing the value equations
at $P,Q$, since these use only the constant terms of the jets
of the plane functions at $Y(P)$. Thus the dimension is at most
$\dim\Omega+1+1-3$.

For two pinch points use the subscheme of
$\Omega\times\operatorname{Conf}_2(Y)$, where
$\operatorname{Conf}_2(Y)\simeq\A^2\times((\A^1)^2\setminus\Delta_{\A^1})$,
defined by the rank
conditions $\rk d_Pg_\lambda\le2$ and $\rk d_Qg_\lambda\le2$.
For $j=0$ the two matrices
use disjoint jet coordinates, so the bound is $\dim\Omega+4-6$.
For $j\ge1$ adjoin lines $\ell_P,\ell_Q\in\PP^1$ and require
the two $Y$-differentials of $g_\lambda^\circ$ to vanish on the
respective lines. Off the diagonal of $(\PP^1)^2$ the eight
equations have rank eight, since a linear form on the plane
is determined by its values on generators of distinct lines.
The bound is $\dim\Omega+4+2-8$. On the diagonal, subtracting
the first two equations at $P,Q$ for $j\ge2$ forces the common
line to be annihilated by $(s(P)-s(Q))I_2$, which is impossible.
For $j=1$ the line must be $\ker dt$. This leaves seven equations
of rank seven in the first derivatives of $K$ and the three $z_i$,
giving the bound $\dim\Omega+4-7$.

\smallskip
\noindent\emph{Tangent lines at a common vertex.}
For a two-edge tree $T$ order each edge so that its first
vertex is the common one. For each edge on $\mathcal I_T$
form the Jacobian of its difference equations in its own
point variables as in the proof of Lemma~\ref{lem:six-general-map}.
Where both Jacobians have full row rank, project each kernel
line onto the plane coordinates of the first end. Restrict
to the open set where both projections are nonzero.
Lemma~\ref{lem:six-general-map}
and injectivity of $dp$ show that this open set contains the
entire fiber for general $\lambda$. The two
lines define a morphism to $\PP^1\times\PP^1$. We bound the
dimension of the inverse image of the diagonal.

The two edges have distinct parameters $s_1,s_2$
but share the derivatives of the plane polynomials at the vertex.
Write the linearized equations of edge $i$, with common vertex
$Y$ and other vertex $Y_i$, as
\[
               c_i\,ds_i+A_i\,dY+B_i\,dY_i=0,\qquad i=1,2.
\]
Here $c_i$ is the difference of the two $s$-derivative columns,
and $A_i,B_i$ are the derivatives of the difference with respect
to $Y,Y_i$, respectively. Restrict further to the open
set where $c_1,c_2\ne0$. It contains every point of the general
fiber by Lemma~\ref{lem:six-general-map}. For each edge the matrix
$A_i$ has rank two modulo $c_i$ on a dense open set of first jets.
Indeed, for each edge separately this is a nonempty open
condition on the derivatives of the plane functions and the functions in $D_\lambda$,
since the entries of $A_i$ can take all values with $c_i$ fixed.
The two open subsets of this affine space meet.
With these data fixed, $(B_1,B_2)$ ranges over the product
of two matrix spaces, since $Y_1,Y_2$ are distinct from each
other and from $Y$. In the three-dimensional
quotient by $c_i$, a general image plane of $B_i$ cuts the
image plane of $A_i$ in a general line. The two intersection lines pull back under the $A_i$
to lines in $T_Y\A^2$. The locus on which these coincide has
positive codimension since the two matrices $B_i$ can be chosen
separately. For a tree with two edges, the count in the proof of
Lemma~\ref{lem:six-graphs} gives $\dim\mathcal I_T\le\dim\Omega$.
Adding the condition that the two lines
coincide increases the codimension in the jet space by at
least one. Thus \eqref{eq:incidence-dimension} bounds the
dimension of the inverse image of the diagonal by $\dim\Omega-1$.

Thus $p$ has injective differential and only finitely many
coincidences, each of which gives two transverse branches.
If $p$ is finite, it is an isomorphism onto its image away
from these coincidences, by Nakayama's lemma. The completed
image ring at each coincidence is the fiber product of the
two smooth branch rings over the residue field, so the image
has a node there.
\end{proof}

\smallskip
\noindent\emph{Changing a function along the double curve.}
For Lemmas~\ref{interpolate} and \ref{lem:six-jet-extension}
we allow an arbitrary field $\Bbbk$.
Let $g\colon\A^3_{\Bbbk}\to\A^5_{\Bbbk}$ be finite and let $Y=(t,w)$
be part of a coordinate system on $\A^3_{\Bbbk}$. For the following
geometric hypotheses and diagram, extend scalars to an algebraic
closure of $\Bbbk$. Assume that $g$ satisfies the hypotheses of
Lemma~\ref{ordinary}. Let $\Gamma$ be its double curve, let
$\tau$ be the involution of that lemma, and put $p=Y|_\Gamma$.
Assume that $p$ is finite and unramified, birational onto
its image, with only nodes as singularities and no pinch point
over a node. Assume the graph defined in Lemma~\ref{incidence}
has no loops or parallel edges and every component has at most
two edges.
We have the commutative diagram
\[
\begin{tikzcd}[column sep=large,row sep=large]
 g(\Gamma) \arrow[d,hook] & \Gamma \arrow[l,"g|_\Gamma"'] \arrow[r,"p"]
                     \arrow[d,hook] & p(\Gamma)\arrow[d,hook]\\
 g(\A^3_{\overline{\Bbbk}}) & \A^3_{\overline{\Bbbk}} \arrow[l,"g"] \arrow[r,"Y"'] & \A^2 .
\end{tikzcd}
\]
By Lemma~\ref{ordinary}, over an algebraic closure a function
on $\A^3_{\overline{\Bbbk}}$ belongs to the algebra generated by $g$ precisely when
its restriction to $\Gamma$ is invariant under $\tau$. A function
on $\Gamma$ descends to $p(\Gamma)$ precisely when its values
at the two preimages of
each node agree. Indeed, the completed local ring at a node is
the fiber product of the two branch rings over the residue
field, as in the proof of Lemma~\ref{incidence}. Let $\Sigma$
be the set of nodes of $p(\Gamma)$ and put
$\Sigma_\Gamma=p^{-1}(\Sigma)$. We use the same notation after
extension to any algebraically closed field containing $\Bbbk$.

\begin{lemma}\label{interpolate}
Let $g\colon\A^3_{\Bbbk}\to\A^5_{\Bbbk}$ be finite and let $Y=(t,w)$
be part of a coordinate system on $\A^3_{\Bbbk}$. Assume that over $\overline{\Bbbk}$
the conclusions of Lemma~\ref{incidence} hold for $g,Y$ and that
$p=Y|_\Gamma$ is finite.
For any $h,b\in \Bbbk[\A^3_{\Bbbk}]$ there are polynomials $J\in \Bbbk[t,w]$ and
$P\in \Bbbk[Z_1,\ldots,Z_5]$ such that
\begin{equation}\label{eq:six-change}
                         h=b+J(Y)+P(g).
\end{equation}
Via $Y^*$ we identify $\Bbbk[t,w]$ with a subalgebra of $\Bbbk[\A^3_{\Bbbk}]$.
The algebra $\mathcal B_g=\Bbbk[t,w]\cap g^*\Bbbk[\A^5]$ is finitely generated.
For any choice of generators $W_1,\ldots,W_m$ the morphism
\[
 W_g=(W_1,\ldots,W_m)\colon\A^2_{\Bbbk}\to\A^m_{\Bbbk}
\]
is finite. Its nonempty geometric fibers, as sets, are precisely
the connected components of the
graph in Lemma~\ref{incidence}. Thus the only pairs of distinct
points identified besides the edges are the outer vertices of
the finitely many components with two edges.
\end{lemma}

\begin{proof}
Put $\kappa=\overline{\Bbbk}$ and work first over $\kappa$. If $\Gamma$ is empty
then $g^*\kappa[\A^5_\kappa]=\kappa[\A^3_\kappa]$ by Lemma~\ref{ordinary}. Hence
$g^*\Bbbk[\A^5]=\Bbbk[\A^3_{\Bbbk}]$ since $\kappa/\Bbbk$ is faithfully flat, so
$\mathcal B_g=\Bbbk[t,w]$ and $W_g$ is an embedding.
Otherwise use the pullbacks by $g|_\Gamma$ and $p$,
respectively, to identify
\[
 R=\kappa[g(\Gamma)],\qquad S=\kappa[p(\Gamma)]
 \qquad\text{with subalgebras of } \kappa[\Gamma].
\]
The map $g$ is injective on $\Sigma_\Gamma$. Otherwise
there would be a loop or an edge joining two nodes. In the
latter case a second edge would meet each end. These two
additional edges must be distinct since parallel edges are
excluded. This would give at least three edges in one component.

We claim that $\kappa[\Gamma]=R+S$. Given a function on $\Gamma$, subtract
an element of $R$ with the same values on $\Sigma_\Gamma$,
using the Chinese remainder theorem on $g(\Gamma)$. The difference
vanishes over each node and hence descends to $p(\Gamma)$.
Applying this to $(h-b)|_\Gamma$ and lifting the $S$-summand
to $J\in \kappa[t,w]$, we obtain $h-b-J(Y)\in g^*\kappa[\A^5_\kappa]$ by
Lemma~\ref{ordinary}. This proves \eqref{eq:six-change} over
$\kappa$ and hence over $\Bbbk$, since the class of $h-b$ in
$\Bbbk[\A^3_{\Bbbk}]/(\Bbbk[t,w]+g^*\Bbbk[\A^5])$ vanishes after tensoring with $\kappa$.

Put $R_0=R\cap S$. For each node $z\in\Sigma$, order the two
points of $p^{-1}(z)$ as $P_z,Q_z$. The criterion for descent
through a node gives an exact sequence of $\kappa$-vector spaces
\[
  0\longrightarrow R_0\longrightarrow R
    \xrightarrow{\ \Delta\ }\kappa^\Sigma\longrightarrow0,\qquad
  (\Delta r)_z=r(P_z)-r(Q_z).
\]
Indeed, all these $g$-images are distinct, so the Chinese
remainder theorem gives surjectivity and shows that $R_0$
identifies no further pairs. Compare the construction for one
pair in \cite[proof of Lemma~2.3]{Fedorov}.
Since $\kappa[t,w]\to S$ is surjective, Lemma~\ref{ordinary}
and exactness of tensoring with $\kappa$ give
\[
 \mathcal B_g\otimes_{\Bbbk} \kappa
   = \kappa[t,w]\cap g^*\kappa[\A^5_\kappa]
   = \{J\in \kappa[t,w]\mid J|_{p(\Gamma)}\in R_0\}.
\]
Two points on $p(\Gamma)$ thus have the same values for this
algebra precisely when their lifts to $\Gamma$ are related by a
chain of steps in fibers of $g$ or $p$. On the plane these
are exactly the paths in the graph. The ideal of $p(\Gamma)$
is contained in the algebra and separates points off the curve
from each other and from the curve.

Since $R/R_0$ is a finite-dimensional $\kappa$-vector space,
$R$ is finite over $R_0$. Also $\kappa[\Gamma]$ is finite over $R$, since
$g$ is finite. Hence $S$ is integral over $R_0$ and therefore
finite, being of finite type. It follows that
$\kappa[t,w]/(\mathcal B_g\otimes_{\Bbbk} \kappa)\simeq S/R_0$ is a finite module
over $\mathcal B_g\otimes_{\Bbbk} \kappa$. Thus $\Bbbk[t,w]$ is finite over
$\mathcal B_g$ since finite generation of modules descends along
the faithfully flat extension $\mathcal B_g\to\mathcal B_g\otimes_{\Bbbk}\kappa$.
The Artin--Tate lemma gives
finite generation, and the description of the fibers follows.
\end{proof}

\smallskip
\noindent\emph{The differential of jet evaluation after a shear.}
Given an element of $\mathcal B_g$, write it as $R(g)$ with
$R\in \Bbbk[Z_1,\ldots,Z_5]$. In \eqref{eq:six-change} we may add
this element to $J$ and replace $P$ by $P-R$. We first determine
which third jets on the plane can be obtained from $\mathcal B_g$.

\begin{lemma}\label{lem:six-jet-extension}
Let $g\colon\A^3_{\Bbbk}\to\A^5_{\Bbbk}$ be finite and let $Y=(t,w)$
be part of a coordinate system on $\A^3_{\Bbbk}$. Assume that over $\overline{\Bbbk}$
the conclusions of Lemma~\ref{incidence} hold for $g,Y$ and that
$p=Y|_\Gamma$ is finite. Over an
algebraically closed extension $\kappa/\Bbbk$, let $A\subset\A^2(\kappa)$
be a finite union of connected components of the graph of
Lemma~\ref{incidence}. Let $T_A\subset\A^2_\kappa$ be the closed
subscheme defined by $\bigcap_{P\in A}\mathfrak m_P^4$.
On $\Gamma\times_{\A^2_\kappa}T_A$ we also write $p$ for the
projection to $T_A$ obtained by base change.
If $\xi\in\kappa[T_A]$ and $P_0\in\kappa[Z_1,\ldots,Z_5]$
satisfy
\[
  p^*\xi=P_0(g)\quad\text{on }\Gamma\times_{\A^2_\kappa}T_A,
\]
then $\xi$ is the restriction of an element of
$\mathcal B_g\otimes_{\Bbbk}\kappa$.
\end{lemma}

\begin{proof}
If $\Gamma=\varnothing$, then $\mathcal B_g=\Bbbk[t,w]$, so every
$\xi$ lifts.
Otherwise, via the pullbacks under $g|_\Gamma$ and $p$, we
regard $\kappa[g(\Gamma)]$ and $\kappa[p(\Gamma)]$ as
subalgebras of $\kappa[\Gamma]$. The sets
$g(p^{-1}(A))$ and $g(\Sigma_\Gamma\setminus p^{-1}(A))$ are
disjoint, since no edge leaves $A$. By the Chinese remainder
theorem choose $r\in\kappa[g(\Gamma)]$ agreeing with $P_0$
modulo the fourth powers of the maximal ideals of the first set
and vanishing on the second. For $P\in p^{-1}(A)$ we have
$\mathfrak m_{p(P)}\OO_{\Gamma,P}=\mathfrak m_{\Gamma,P}$
since $p$ is unramified. Thus $r=p^*\xi$ on
$\Gamma\times_{\A^2}T_A$.
At each node the two values
of $r$ agree, being either the value of $\xi$ or both zero.
Hence $r\in\kappa[g(\Gamma)]\cap\kappa[p(\Gamma)]$.

As functions on $p(\Gamma)\cap T_A$, $r$ and $\xi$ agree.
Indeed, this can be checked on the branches. At a node choose
formal coordinates $a,b$ in which the branches are $b=0$ and
$a=0$. The restriction map obtained by setting $b=0$ and
$a=0$, respectively,
\[
 \kappa[[a,b]]/(ab,(a,b)^4)
       \longrightarrow \kappa[[a]]/(a^4)\oplus \kappa[[b]]/(b^4)
\]
is injective. The exact sequence for the union $p(\Gamma)\cup T_A$
now gives a polynomial restricting to both functions. It belongs
to $\mathcal B_g\otimes_{\Bbbk} \kappa$ by the description of this algebra
in the proof of Lemma~\ref{interpolate}.
\end{proof}

\begin{lemma}\label{jets}
Let $\Bbbk$ be infinite and $\Omega$ a nonempty open subset of an
affine space over $\Bbbk$. Let $(g_\lambda,h_\lambda)\colon
\A^3_{\Bbbk}\hookrightarrow\A^6_{\Bbbk}$ be a family of embeddings over
$\Omega$ with $g_\lambda$ as in \eqref{eq:six-list}. Assume
$g_\lambda$ and the projection $Y|_{\Gamma_\lambda}$ of its
double curve are finite for general $\lambda$.
Let $M'\ge1$ and $M\ge\max\{8,5M'\}$ be integers. Write $A_\lambda$
for the first $j$ entries of $(K,B,F,G)$ and
$D_\lambda=(z_1,\ldots,z_{4-j})$ in \eqref{eq:six-list}.
Assume the differential of \eqref{eq:six-jet-evaluation} for
$A_\lambda$ and $(D_\lambda,h_\lambda)$ is surjective for $M$.

For $b\in\{st,sw,0\}$ there exist an integer $e\ge0$, a nonempty
open subset $\Omega'\subset\Omega\times\A^e$ and a family of
shears over $g_\lambda$, parametrized by $\omega=(\lambda,u)\in\Omega'$,
that replace $h_\lambda$ by $b+J_\omega(Y)$ with the following
property. The differential of \eqref{eq:six-jet-evaluation} on
$\Omega'$ for $(A_\lambda,J_\omega)$ and $D_\lambda$ is
surjective for $M'$.

More precisely, let $(g,h)$ be the embedding over $\Bbbk(\Omega)$
at the generic point of $\Omega$. Choose
$W_g=(W_1,\ldots,W_m)$ as in Lemma~\ref{interpolate} for $g$.
Take any solution $(J_0,P_0)$ of \eqref{eq:six-change} for
$g,h,b$, possibly after adjoining finitely many independent
parameters to $\Bbbk(\Omega)$. For every multi-index $\beta\in\ZZ_{\ge0}^m$
of degree at most $10M'-1$ adjoin an independent
parameter $u_\beta$. Put
\[
 J=J_0+\sum_{|\beta|\le10M'-1}u_\beta W_g^\beta,
\]
where $W_g^\beta=\prod_{i=1}^m W_i^{\beta_i}$. Let $u$ collect
all the parameters adjoined in these two steps, and let $e$ be
their number. On the open subset where the coefficients of $J$ and of
the shear are regular, evaluate the coefficients of $J$ at
$\omega=(\lambda,u)$ to obtain $J_\omega$.
\end{lemma}

\begin{proof}
Apply Lemmas~\ref{incidence} and~\ref{interpolate} to the
generic projection $g$ to obtain $W_g$ and a solution
$(J_0,P_0)$ over $\Bbbk(\Omega)$. Since $W_i\in g^*\Bbbk(\Omega)[\A^5_{\Bbbk(\Omega)}]$,
choose $R_i\in \Bbbk(\Omega)[Z_1,\ldots,Z_5]$ with $R_i(g)=W_i$
for $1\le i\le m$. For any solution as in the statement put
$R=(R_1,\ldots,R_m)$ and
$P=P_0-\sum_{|\beta|\le10M'-1}u_\beta R^\beta$.
Thus $h-P(g)=b+J(Y)$, so a shear over $g$ replaces $h$ by
$b+J(Y)$.

At any set of at most $M'$ geometric plane points the images of
these monomials span the image of $\mathcal B_g$ after extending
scalars in the product of the third jet algebras. Indeed, this
product has dimension at most $10M'$. Starting with the constants,
the spans of monomials of degree at most $d$ stabilize as soon
as one inclusion is an equality.

After clearing denominators the coefficients of $J,P$ are regular
on a nonempty open subset of the enlarged parameter space. For
$0\le i,j'\le M'$ consider its product with the open subschemes
of $(\A^2)^i$ and $(\A^3_{\Bbbk})^{j'}$ obtained by removing the pairwise
diagonals. On this product take the closed subscheme where the
Jacobian of \eqref{eq:six-jet-evaluation} in the parameters has
less than full row rank. Its projection to the parameter space
has constructible image. It therefore suffices to prove surjectivity
for all tuples at the geometric generic parameter.

Let $\kappa$ be an algebraic closure of the function field of
the enlarged parameter space. Over $\kappa$ let $\Gamma$ be
the double curve of $g$ and put $p=Y|_\Gamma$. Take $U,V$ as in
\eqref{eq:six-jet-evaluation} with bound $M'$. Prescribe
variations of the third jets of $(A_\lambda,J)$ at the points
of $U$ and of $D_\lambda$ at the points of $V$.
Let $A$ be the union of the components of the graph of
Lemma~\ref{incidence} meeting $U$. For the next evaluation use
the larger sets $A$ and $V\cup p^{-1}(A)$.
Each component has at most three vertices
and at most four preimages on $\Gamma$. Indeed, each edge accounts
for two preimages, and a pinch point projects to an isolated vertex
by Lemma~\ref{incidence}. The enlarged sets therefore have at most
$3M'$ and $5M'$ points respectively. Extend this vector of
variations by zeros on the added factors.

Let $T_A$
be the subscheme defined by $\bigcap_{P\in A}\mathfrak m_P^4$
as in Lemma~\ref{lem:six-jet-extension}. Write
$J_1\in\kappa[T_A]$ for the entry belonging to $J$ in the
extended vector. At each point of $p^{-1}(A)$ pull back the
variations of the jets of $A_\lambda$ by $Y$ and use the variations of
the jets of $D_\lambda$ for the remaining functions. With zero
variation of $s$, this gives the third jet $\dot g$ on $\A^3_\kappa$
by \eqref{eq:six-list}. For the $h$-entry there take the
third jet
\[
                  \dot h=J_1(Y)+dP(g)\dot g.
\]
Use zero for the $h$-entry elsewhere. Since $5M'\le M$, the
assumed surjectivity of the differential of
\eqref{eq:six-jet-evaluation} for $A_\lambda$ and
$(D_\lambda,h_\lambda)$ gives a tangent vector to the original
parameter space realizing these entries. Lift it to
the enlarged space by keeping the added parameters fixed.
Let $\dot J,\dot P$ be the derivatives of the coefficients
along this lift. Differentiating \eqref{eq:six-change} gives
\[
               J_1(Y)-\dot J(Y)=\dot P(g)
\]
on the third neighborhoods in $\A^3_\kappa$ of the points of $p^{-1}(A)$,
hence on $\Gamma\times_{\A^2}T_A$ since $p$ is unramified.
Lemma~\ref{lem:six-jet-extension} now shows that $J_1-\dot J$
on $T_A$ comes from $\mathcal B_g$ after extension to $\kappa$.
On the original set $U$ its jets thus lie in the span of the
monomials $W_g^\beta$ with $|\beta|\le10M'-1$. Adding the corresponding linear combination
of the vectors $\partial/\partial u_\beta$ changes only the
$J$-entry. The differential of \eqref{eq:six-jet-evaluation}
now sends the sum to the prescribed variations.
\end{proof}

\subsection{The five substitutions with \texorpdfstring{$s$}{s} fixed}\label{sec:six-growth}\label{sec:construct}

Apply Lemma~\ref{lem:boundary-first} with $r=1$ over $\Bbbk$.
Write the embedding in the coordinates given by that lemma as
\[
 (s,Y)\longmapsto (s,z_1,\ldots,z_5),\qquad Y=(t,w).
\]
We now keep $s$ fixed and construct the other five components
of Proposition~\ref{normal} by means of Lemma~\ref{jets}.

At each step we replace the parameter space $\Omega$ by a
nonempty open subset $\Omega'$ of $\Omega\times\A^e$ for some
$e\ge0$. We check the geometric conditions over an algebraic
closure of $\Bbbk(\Omega')$ and specialize to $\Bbbk$ at the end of
the construction.

We retain the notation $z_1,\ldots,z_5$ after the changes
of Lemma~\ref{lem:six-first-surface}. Before row~3 of \eqref{eq:six-rows}
we use the pair $(z,z_j)$ with $j\in\{1,2\}$ as in
Lemma~\ref{lem:six-second-surface}. The pair is obtained by a
permutation and a shear fixing $s$. In row $i$ let $g_i$ consist of $s$ and
the four retained functions. By \eqref{eq:six-change} each
replacement subtracts a polynomial in $g_i$ from the omitted
component. The five polynomials $K,B,F,G,H$ depend
only on $Y$.
\begin{equation}\label{eq:six-rows}
\begin{array}{clll}
\toprule
 i&\text{Retained besides }s&\text{Omitted}&\text{Replacement}\\
\midrule
 1&z_1,z_2,z_3,z_4&z_5&L_1=st+K(Y)\\
 2&L_1,z_1,z_2,z_3&z_4&L_2=sw+B(Y)\\
 3&L_1,L_2,z,z_j&z_3&F\\
 4&L_1,L_2,F,z&z_j&G\\
 5&L_1,L_2,F,G&z&H\\
\bottomrule
\end{array}
\end{equation}
For $0\le i\le5$ put $M_i=8\cdot5^{5-i}$. Apply
Lemma~\ref{lem:inf-jets} to $(s,z_1,\ldots,z_5)$ with
$q=3$ and $M=M_0$. The kernel of $ds$ has dimension two.
After row $i$ we use \eqref{eq:six-jet-evaluation} with $M=M_i$,
taking as the two lists the first $i$ entries of $(K,B,F,G,H)$
and the functions among $z_1,\ldots,z_5,z$ still present.
The list on the plane is empty for $i=0$. Since $M_{i-1}=5M_i$,
Lemma~\ref{jets} applies at each substitution once we know
that $g_i$ is finite and that $Y$ is finite on its double curve.

\smallskip
\noindent\emph{Finiteness before each substitution.}
Over the geometric generic point, for a map $\gamma$ retaining
$s$, let $\mathcal E(\gamma)$
be the reduced closure of $\operatorname{Conf}_2(\gamma)$
in $\A^1\times\A^2\times\A^2$, where we identify
$\operatorname{Conf}_2(\gamma)$ with the locus
\[
 (s,Y,U),\qquad Y\ne U,\qquad \gamma(s,Y)=\gamma(s,U).
\]
We write $U=(U_1,U_2)$ and use $Y,U$ also for the two plane
projections. Once $g_i$ is finite, the projection to $(s,Y)$ identifies
$\mathcal E(g_i)$ with the double curve $\Gamma_i\subset\A^3$ by
Lemmas~\ref{incidence} and~\ref{ordinary}.
Write $p_i=Y|_{\Gamma_i}$ and, when $p_i$ is finite,
let $S_i=p_i(\Gamma_i)$. If $g_i$ retains
the components of $\gamma$,
we have the commutative diagram
\[
\begin{tikzcd}[column sep=large]
 \mathcal E(g_i) \arrow[r,hook] \arrow[d,"\sim"']
      & \mathcal E(\gamma) \arrow[d,"Y"] \\
 \Gamma_i \arrow[r,"p_i"'] & \A^2 .
\end{tikzcd}
\]
Thus finiteness of $Y$ on $\mathcal E(\gamma)$ suffices for
finiteness of $p_i$. We use one such $\gamma$ for the first two
rows and another for the next two. In rows~1 and~2 we make $(s,L_1,L_2)$ finite,
and in rows~3 and~4 we make $(F,G)$ finite.
We then use both morphisms to prove finiteness of $g_5$ and $p_5$.

\smallskip
\noindent\emph{Finiteness over the parameter space.}
It suffices to check finiteness of $g_i$ and $p_i$ at the geometric
generic point. Indeed, for $p_i$ take the scheme-theoretic closure
of the ordered pairs of distinct points in the relative fiber
product of the family $g_i$ with itself. This closure commutes
with extension of the function field \cite[Tag~\href{https://stacks.math.columbia.edu/tag/081I}{081I}]{Stacks}.
Project to the product of the parameter space with the plane
by retaining the parameter and sending $(P,Q)$ to $Y(P)$.
Over the geometric generic point the closure is the graph in
Lemma~\ref{ordinary}, so this projection agrees there with $p_i$.
Its finiteness descends to the function field. Clearing denominators in monic
equations for the coordinates gives finiteness over a nonempty
open subset of the parameter space. Each fiber of the closure
contains the closure of the distinct pairs in that fiber, so
the same assertion holds for the projection $p_i$ there whenever
Lemma~\ref{ordinary} applies. For $g_i$ itself one uses the monic
equations for the coordinates on $\A^3_{\Bbbk}$ directly.

For each substitution, Lemma~\ref{interpolate} gives a solution
of \eqref{eq:six-change} and a finite morphism $W_{g_i}$ over the
current function field. Suppose that $g_i$ and $p_i$ are finite.
Over this field consider the
scheme-theoretic image of
\[
 \operatorname{Conf}_2(g_i)\longrightarrow\A^2,\qquad
 (P,Q)\longmapsto Y(P).
\]
Its formation commutes with field extension
\cite[Tag~\href{https://stacks.math.columbia.edu/tag/081I}{081I}]{Stacks}.
Over the geometric generic point, $\operatorname{Conf}_2(g_i)$
is the graph of the involution on the complement of the pinch
points in $\Gamma_i$ by Lemma~\ref{ordinary}. This open subset
is dense in the smooth curve $\Gamma_i$. Hence the image after
extension to the algebraic closure is $S_i=p_i(\Gamma_i)$.
Thus the image over the function field is empty or a
geometrically reduced plane curve.

\subsection{Pole estimates, finite projections and completion of the normal form}\label{subsec:six-poles}

We choose $K$ so that it has large pole order on $S_2$ and then
vary $B$ without changing its restriction to $S_2$. This gives
finiteness of $(s,L_1,L_2)$. The same two estimates applied
to $F,G$ and $S_4$ will give finiteness of $(F,G)$.

In the next two lemmas the ground field is algebraically closed.
We allow points over any field extension equipped with a discrete
valuation $\nu$ trivial on the ground field. When an extension of
a valuation is needed, we scale it to agree with the given one.
Consider a morphism between affine schemes of finite type
over the ground field. To prove that it is proper, we may
test the generic point of each irreducible component of the
first scheme and the discrete valuation rings of its function
field containing the ground field
\cite[Tag~\href{https://stacks.math.columbia.edu/tag/0208}{0208}, condition~(4)]{Stacks}.
Whenever the pullbacks of the coordinates on the second scheme
are integral, it suffices to show that all coordinates on the
first scheme are integral. They then extend the point to a morphism from the spectrum
of the valuation ring. This extension is unique since the morphism
is separated. An affine proper morphism is finite
\cite[Tag~\href{https://stacks.math.columbia.edu/tag/01WN}{01WN}]{Stacks}.

For a valuation $\nu$ of this kind and a tuple $V$ of elements
of the valued field put
\[
 h_\nu(V)=\max\bigl(\{0\}\cup\{-\nu(v)\mid v\text{ is an entry of }V\}\bigr).
\]
We use the convention $\nu(0)=+\infty$. For a tuple of functions
we evaluate the tuple at the point under consideration before
taking $h_\nu$. For a single function we use the one-entry tuple.
If $V$ gives a finite map on an affine variety and $f$ is a
regular function there,
then for some positive integer $c$ we have
\begin{equation}\label{eq:six-pole-bound}
                       h_\nu(f)\le c h_\nu(V).
\end{equation}
Indeed, take a monic equation for $f$ over the algebra generated
by $V$. Express its coefficients as polynomials in $V$ of
degree at most $c$. Their pole orders are at most $c h_\nu(V)$.
If $h_\nu(f)>c h_\nu(V)$, the leading term of the equation
would have strictly greater pole order than every other term.

\begin{lemma}\label{growth}
Let $E$ be a reduced affine scheme of dimension at most two
and of finite type over an algebraically closed field $\kappa$.
Let $Y,U\colon E\to\A^2$ and $W\colon\A^2\to\A^m$ be finite
morphisms. Fix $a_1,a_2\in\kappa[E]$ and a positive integer $l$.
For a polynomial $P$ on $\A^m$ put
\[
 E_P=V_E(a_1+P(W(Y))-a_2-P(W(U)))
             \setminus V_E(W(Y)-W(U)),\qquad f=a_1+P(W(Y)).
\]
For every sufficiently large integer $N$ and general $P$ of
degree at most $N$, every point of $E_P$ over a discretely
valued extension of $\kappa$ satisfies
\[
             h_\nu(Y)>0\quad\Longrightarrow\quad
             h_\nu(f)>l h_\nu(Y),
\]
where $\nu$ is trivial on $\kappa$.
\end{lemma}

\begin{proof}
Write $V_1=W(Y)$, $V_2=W(U)$. Apply \eqref{eq:six-pole-bound}
to each coordinate of $Y$ on each irreducible component of $E$,
first with the finite morphism $V_1$ and then with $V_2$.
Since $E$ has finitely many irreducible components, there is
an integer $c>0$ such that $h_\nu(Y)\le c h_\nu(V_i)$ for $i=1,2$.
Choose an integer $q>cl$ and take $N\ge2q$. Let $v$ be the row of all
monomials of degree at most $N$ in $m$ variables, including the
constant, and let $d$ be their number. On the open subset $E^\circ$
where $V_1\ne V_2$, the two rows
\[
                  (v(V_1),a_1),\qquad (v(V_2),a_2)
\]
form a matrix of rank two. They define a morphism
$E^\circ\to\operatorname{Gr}(2,d+1)$ by taking their span.
Choose a projective completion $\overline E$ of $E$. Let
$\mathcal G$ be the closure of the graph of this morphism in
$\overline E\times\operatorname{Gr}(2,d+1)$ and let
$\partial\mathcal G$ be the complement of the graph in
$\mathcal G$. Since the graph is dense and open in
$\mathcal G$ and $\dim E^\circ\le2$, we have
$\dim\partial\mathcal G\le1$.

Identify the polynomials of degree at most $N$ with their rows
of coefficients $p\in\A^d$. We must avoid the incidence
\[
 \mathcal I=\{((x,\Pi),p)\in\partial\mathcal G\times\A^d
              \mid r\,(p,1)^{\top}=0\text{ for every row }r\in\Pi\},
\]
where $(p,1)^{\top}$ denotes the column obtained by appending
$1$ to the coefficients. The equations express vanishing
of the restriction of the column to the tautological plane.
For each $\Pi$ the fiber is empty or an affine subspace of
codimension two. Indeed, if the linear parts have rank less
than two, $\Pi$ contains a nonzero row supported in the last
position and the equations have no solution. Since $\dim\partial\mathcal G\le1$, we obtain
$\dim\mathcal I\le1+d-2<d$. Thus for general $P$ its augmented
column annihilates no boundary plane.

Take a point of $E_P$ with $h_\nu(Y)>0$. Since it lies in
$E^\circ$, it determines a point of the graph. Extend this
point over the valuation ring using the projectivity of
$\mathcal G$. The closed point maps to $\partial\mathcal G$,
since a specialization in $E$ would make $Y$ integral. Pull
back the tautological plane from the Grassmannian to the
valuation ring. Its generic fiber is the span of the two rows,
and we call its special fiber the limiting plane.
For $i=1,2$ choose a coordinate of $V_i$
with pole of order $h_\nu(V_i)$ and divide the corresponding
coordinate function by its value there to obtain a linear form
$\mu_i$ over the valued field with $\mu_i(V_i)=1$. All coefficients
of the polynomial
\[
                  1-(1-\mu_1^q)(1-\mu_2^q)
\]
have valuation greater than $l h_\nu(Y)$, and the polynomial takes
value one at both $V_i$. Hence every integral vector in the
plane, written as a linear combination of the two rows with
coefficients $\alpha,\beta$, has
$\nu(\alpha+\beta)>l h_\nu(Y)$ by pairing with this polynomial
augmented by zero. Its pairing with the augmented coefficient
column of $P$ is $(\alpha+\beta)f$. If $h_\nu(f)\le l h_\nu(Y)$,
all these pairings vanish on reduction.
The pullback of the tautological plane is a direct summand of
the free module of rank $d+1$ over the valuation ring. Reducing
a basis thus gives a basis of the limiting plane. The augmented
coefficient column of $P$ would annihilate this boundary plane,
contrary to the choice of $P$.
\end{proof}

\begin{lemma}\label{outside}
Let $\kappa$ be an algebraically closed field, let $Y=(t,w)$
and take $\rho,K,B_0\in\kappa[t,w]$ with $\rho\ne0$ and
$\deg K>3$. Put $S=V_{\A^2}(\rho)$, allowing $S=\varnothing$.
For every point $Y$ of $S$ over a discretely valued extension of
$\kappa$, with valuation $\nu$ trivial on $\kappa$, assume that
$h_\nu(K)>3h_\nu(Y)$ whenever $h_\nu(Y)>0$.
For a general linear form $L$ on the plane and all sufficiently
large integers $N$, the polynomial $B=B_0+\rho L^N$ satisfies
$\deg B>\deg K$ and
\[
 h_\nu(Y)>0,\quad h_\nu(K)\le2h_\nu(Y)\quad\Longrightarrow\quad
 h_\nu(B)>3h_\nu(Y)
\]
at every point of $\A^2$ over every such valued field.
\end{lemma}

\begin{proof}
Assume $h_\nu(Y)>0$ and suppose $h_\nu(K)\le2h_\nu(Y)$. We have
$\nu(\rho(Y))\le ch_\nu(Y)$ for a constant $c$ depending only on the
degrees of $K,\rho$. For nonconstant $\rho$ choose linear
coordinates on the plane so that the highest homogeneous part
of $\rho$ is nonzero on the first coordinate vector. This
change preserves $h_\nu(Y)$, and $\rho$ has degree $\deg\rho$
in the first coordinate and is monic up to a scalar. If
$\nu(\rho(Y))>(\deg \rho)(\deg K+1)h_\nu(Y)$, factoring in this coordinate
over an algebraic extension of the valued field gives a root
differing from that coordinate by an element of valuation
greater than $(\deg K+1)h_\nu(Y)$. Replacing the coordinate by
this root gives a point $Y'$ of $S$ with $h_\nu(Y')=h_\nu(Y)$.
Expanding the monomials shows that $\nu(K(Y')-K(Y))>0$. This contradicts the hypothesis on $S$.
For constant $\rho$ the bound is immediate.

Let $u$ be a coordinate of $Y$ with pole order $h_\nu(Y)$.
The reduction of $Y/u$ is a nonzero vector, and its class belongs
to the finite scheme $V_{\PP^1}(K_{\rm top})$, where $K_{\rm top}$
is the highest homogeneous part of $K$. Indeed,
$\nu(K(Y)/u^{\deg K})\ge(\deg K-2)h_\nu(Y)>0$. Choose $L$ with no zero on this scheme. Then $h_\nu(L)=h_\nu(Y)$, so
\[
 -\nu(\rho L^N)=Nh_\nu(Y)-\nu(\rho)\ge(N-c)h_\nu(Y) .
\]
For $N$ sufficiently large this bound exceeds both $3h_\nu(Y)$ and
$h_\nu(B_0)$, since $h_\nu(B_0)\le bh_\nu(Y)$ for any nonnegative degree
bound $b$ for $B_0$. Taking also $N>\max(b,\deg K)$ gives the
degree inequality.
\end{proof}

\smallskip
\noindent\emph{Ordered pairs in the fibers of $(s,z_1,z_2,z_3)$.}
For the rest of this subsection the families are defined on nonempty
open subsets of affine spaces over the infinite field $\Bbbk$.
New parameters extend the family to a nonempty open subset of
a product with an affine space. We impose geometric conditions at the geometric generic point.
All valuations considered below are discrete and trivial on
the algebraic closure of the current function field, which we
use as the geometric parameter field. For jet evaluation
we use all geometric parameters as in \eqref{eq:six-jet-evaluation}.
We use $\mathcal E(\gamma)$ as defined in Subsection~\ref{sec:construct}.

\begin{lemma}\label{lem:six-first-surface}
Let $(s,z_1,\ldots,z_5)\colon\A^3_{\Bbbk}\hookrightarrow\A^6_{\Bbbk}$
be a family of embeddings, with coordinates $(s,Y)$ on $\A^3_{\Bbbk}$,
where $Y=(t,w)$. Suppose the differential of \eqref{eq:six-jet-evaluation}
for the five functions on $\A^3_{\Bbbk}$ is surjective for $M=M_0$.
After adjoining parameters we can choose linear automorphisms
and shears of $\A^3_{\Bbbk}$ and $\A^6_{\Bbbk}$ fixing $s$
so that the following assertions hold. We retain the notation
$z_1,\ldots,z_5$ for the five functions after these changes.
The jet evaluation still has surjective differential for $M_0$.
The morphism $\gamma=(s,z_1,z_2,z_3)$ is finite and birational
onto its image, $\dim\mathcal E(\gamma)\le2$, and the two
projections $Y,U\colon\mathcal E(\gamma)\to\A^2$ are finite.

There are positive integers $a,e_1,e_2$ and a basis
$\ell_1,\ell_2$ of the dual of the $Y$-plane over the geometric
parameter field such that, for every point $(s,Y,U)$ of
$\A^1\times\A^2\times\A^2$
over a discretely valued extension of the geometric parameter
field with $h_\nu(s)>0$ and
$\max(h_\nu(Y),h_\nu(U))<a h_\nu(s)$, there exist covectors
$\epsilon_1,\epsilon_2$ with entries in the maximal ideal of the
valuation ring such that
\begin{equation}\label{grad}
 z_i(s,U)-z_i(s,Y)=s^{e_i}(\ell_i+\epsilon_i)(U-Y),
 \qquad i=1,2.
\end{equation}
\end{lemma}

\begin{proof}
Fix a geometric parameter and write $\mathbf z=(z_1,\ldots,z_5)^\top$.
For general $A$ in the space $P$ of $3\times5$ matrices the
map $(s,A\mathbf z)$ is finite. Indeed, the boundary of the closure
of the image of $(s,\mathbf z)$ in $\A^1\times\PP^5$ has dimension at
most two, so Subsection~\ref{subsec:linear-projections} applies.
Consider the closed subscheme
\[
 I=\{(A,x,x')\in P\times\operatorname{Conf}_2(s)
                         \mid A(\mathbf z(x)-\mathbf z(x'))=0\}.
\]
The base $\operatorname{Conf}_2(s)$ is the open $Y\ne U$
in $\A^1\times\A^2\times\A^2$. The column $\mathbf z(x)-\mathbf z(x')$
is nonzero, so $I$ is a vector bundle of rank $\dim P-3$
over this base. Thus $\dim I=\dim P+2$, and
$\dim\operatorname{Conf}_2(s,A\mathbf z)\le2$ for general $A$.
At a fixed point of $\A^3$ the restriction of $d\mathbf z$ to the kernel
of $ds$ has rank two. The same holds for $A\,d\mathbf z$ for general $A$,
since the matrices for which all two-row minors vanish form a
proper closed subscheme. Thus $(s,A\mathbf z)$ is generically one-to-one
and separable, hence birational onto its image.

Adjoin the entries of a general invertible $5\times5$ matrix
as parameters and take $A$ to consist of its last three rows.
Apply this matrix to the five functions. Let $\Bbbk'$ be the
function field of the enlarged parameter space and let $R$
be the $\Bbbk'$-algebra generated by $s$ and the last three
functions. The extension $R\subset \Bbbk'[s,t,w]$ is finite and
the two rings have the same fraction field. Choose a common
nonzero denominator $h_0\in R$ for a finite set of $R$-module
generators of $\Bbbk'[s,t,w]$, so that $h_0 \Bbbk'[s,t,w]\subset R$.
For $i=1,2$ let $P_i$ be the sum of a general binary form
in $Y$ of sufficiently high degree and a general polynomial
in $(s,Y)$ of total degree at most $20M_0-1$, smaller than
the degree of the binary form. Adjoin their coefficients
as independent parameters and extend scalars in $R$ to
the new function field, retaining the notation $R$. Add
$h_0^5P_i$ to function $i$.
The additions to the first two functions are shears since
$h_0^5P_i\in R$. At a point where $h_0=0$ the parameter
derivative of $h_0^5 P_i$ belongs to the fourth power of the
point ideal. At the other points multiplication by $h_0^5$ is
invertible on third jets. The extra coefficients of the terms of
degree at most $20M_0-1$ suffice there, since the algebra of the
union of at most $M_0$ third neighborhoods in $\A^3$ has dimension
at most $20M_0$ and the spans of monomials of degree at most $d$ stabilize at
the first equality, as in the proof of Lemma~\ref{jets}.
Thus the original parameters give all prescribed
jets of the unchanged functions and of the first two functions at
$h_0=0$, and the extra coefficients correct the remaining jets.

For each new function take the part of highest $Y$-degree
and in this part the coefficient of the highest power of $s$.
Choose the binary degrees of $P_1,P_2$ so that
$m_i=5\deg_Y h_0+\deg_Y P_i$ satisfy $m_1>m_2$, exceed all
five original $Y$-degrees and are nonzero in $\Bbbk$. At a general $c\in\A^2$ the common
factor of the new binary forms coming from $h_0^5$ is nonzero.
On the space of binary forms of any fixed positive degree,
evaluation at $c$ and differentiation at $c$ along a vector
linearly independent of $c$ over the geometric parameter field
define a map of rank two. This follows by taking coordinates
with $c=(1,0)$. Multiplication by
the common factor preserves this rank. The radial derivative of
the $i$th form of degree $m_i$ equals $m_i$ times its value.
Thus the matrix of the two gradients has nonzero determinant
for general choices. Now make a further general invertible linear
change of all five functions. Row reduction on the first three
combinations puts the two dominant terms in the first two
positions, without mixing the first into the second.
The row operations depend only on the new linear change matrix,
so the differential of jet evaluation remains surjective. The two leading gradients still form a basis.
After the additions the five functions together with $s$ still
give an embedding. The first three rows span a general
three-dimensional space of linear combinations. Applying the
boundary estimate, the dimension estimate for $I\to P$ and
the rank argument for $A\,d\mathbf z$ to the modified functions shows
that $\gamma$ is finite and birational onto its image and that
$\dim\operatorname{Conf}_2(\gamma)\le2$.

Since $\dim\operatorname{Conf}_2(\gamma)\le2$, we have $\dim \mathcal E(\gamma)\le2$.
Since $\gamma$ is finite, both projections of
$\A^3\times_{\A^4}\A^3$ onto $\A^3$ are finite, where both
morphisms to $\A^4$ are $\gamma$. Their restrictions
to the closed subscheme $\mathcal E(\gamma)$ are therefore finite. Since $\gamma$ is birational onto its
image, write $t,w$ as
fractions in the algebra generated by the components of
$\gamma$, with a common nonzero denominator. Where this
denominator is nonzero, the value of $\gamma$ determines
$(s,Y)$. The denominator therefore vanishes on the images
of the distinct pairs and hence on both images of
$\mathcal E(\gamma)$. Choose an integer $a$ larger than the
$s$-degrees of the functions and of the denominator. Choose a
general plane vector $c$ at which the two leading gradients
are independent. Require also that the coefficient of the
highest $s$-power in the part of highest $Y$-degree of the
denominator be nonzero at $c$. For the automorphism
\[
  (s,Y)\longmapsto (s,Y+cs^a)
\]
of $\A^3$, the pullback of the denominator is monic in $s$
up to a nonzero scalar.
Thus both plane projections $Y,U$ of $\mathcal E(\gamma)$ are finite.
The automorphism is a product of two shears fixing $s$.
For fixed $c$ it induces an isomorphism on third neighborhoods. The
differential of jet evaluation therefore remains surjective.

Put $e_i=a(m_i-1)+b_i$, where $b_i$ is the highest $s$-power
in the old part of $Y$-degree $m_i$ for $i=1,2$. Let $\ell_i$
be the differential at $c$ of the corresponding binary form.
To obtain \eqref{grad}, take the differences of the translated
functions along the two steps
\[
             Y=(t,w),\qquad (U_1,w),\qquad U=(U_1,U_2).
\]
Use polynomial divided differences in the varying coordinate
at each step, including when its two values coincide. For
function $i$, divide the row of these two divided differences
by $s^{e_i}$ and subtract $\ell_i$ to define $\epsilon_i$.
After division, the terms of lower degree or lower $s$-power in
that degree vanish on reduction. Both $c+U/s^a$ and $c+Y/s^a$
reduce to $c$, so the remaining coefficients reduce to $\ell_i$.
\end{proof}

\begin{lemma}\label{lem:six-mixed}
Let $(s,z_1,\ldots,z_5)$ be a family of embeddings of
$\A^3_{\Bbbk}$ into $\A^6_{\Bbbk}$ with the properties in the conclusion
of Lemma~\ref{lem:six-first-surface}. After adjoining parameters,
two shears as in rows 1 and 2 of \eqref{eq:six-rows} give
$L_1=st+K(Y)$, $L_2=sw+B(Y)$ such that $(s,L_1,L_2)$ is finite
and the differential of \eqref{eq:six-jet-evaluation} for
$(K,B)$ and $(z_1,z_2,z_3)$ is surjective for $M=M_2$.
We can require $\deg B>\deg K>3$ and, for all plane points over
discretely valued extensions of the geometric parameter field,
\begin{equation}\label{joint}
 h_\nu(Y)>0,\quad h_\nu(K)\le2h_\nu(Y)
       \quad\Longrightarrow\quad h_\nu(B)>3h_\nu(Y).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:six-rows}, both $g_1$ and $g_2$ retain
$\gamma=(s,z_1,z_2,z_3)$. Lemma~\ref{lem:six-first-surface}
gives finiteness of $\gamma$ and of $Y$ on $\mathcal E(\gamma)$.
Thus each $g_i$ is finite before its substitution, and the
closed immersion $\mathcal E(g_i)\hookrightarrow\mathcal E(\gamma)$
of Subsection~\ref{sec:construct} gives finiteness of $p_i$. Apply Lemmas~\ref{interpolate}
and~\ref{jets} to $g_1$ with $b=st$. In choosing the replacement
$L_1=st+K(Y)$, we require $\deg K>3$ and
\[
              h_\nu(K)>3h_\nu(Y)\quad\text{if }h_\nu(Y)>0
\]
on the plane curve $S_2$ of the \emph{next} projection.

To obtain these bounds, start with a solution $K_0$, including
the terms in $W_{g_1}$ from Lemma~\ref{jets}. Choose a degree
bound for a polynomial $P$ in the components of $W_{g_1}$
as specified below and adjoin its coefficients as independent
parameters. Over the enlarged function field $\Bbbk'$ put
\[
 K(Y)=K_0(Y)+P(W_{g_1}(Y)).
\]
The added term belongs to $g_1^*\Bbbk'[\A^5_{\Bbbk'}]$ by Lemma~\ref{interpolate}.
We may include it in the particular solution of Lemma~\ref{jets}
while retaining the full set of coefficients used there.
By Lemma~\ref{lem:six-first-surface}, $\mathcal E(\gamma)$
has dimension at most two and both its plane projections are
finite. Apply Lemma~\ref{growth} on $\mathcal E(\gamma)$ with
$W=W_{g_1}$ and
\[
                a_1=st+K_0(Y),\qquad a_2=sU_1+K_0(U).
\]
The estimate \eqref{eq:six-pole-bound},
applied to $st$ and the finite projection $Y$, allows us to take
$l>3$ with $h_\nu(st)\le l h_\nu(Y)$ for all such valuations. Choose the degree
bound for $P$ large enough also to give $\deg K>3$, possible
since $W_{g_1}$ is finite.

For $(s,Y,U)\in\operatorname{Conf}_2(g_2)$ the common value in Lemma~\ref{growth}
is $L_1$. Thus if $W_{g_1}(Y)\ne W_{g_1}(U)$ and $h_\nu(Y)>0$, its pole
order exceeds both $3h_\nu(Y)$ and $h_\nu(st)$. Subtracting $st$
gives $h_\nu(K)>3h_\nu(Y)$.

By Lemma~\ref{interpolate} the pairs of distinct plane points
identified by $W_{g_1}$ consist of edges for $g_1$ and at most finitely many
other pairs. The latter have finite inverse image in $\mathcal E(\gamma)$.
To exclude a common edge for $g_1$ and $g_2$ with different
$s$-values, write $\Omega$ for the parameter space before the
first substitution. On the open subscheme $T$ of
$\A^1\times\A^1\times\A^2\times\A^2$ given by $s\ne s'$,
$Y\ne U$, take the closed subscheme of $\Omega\times T$ defined by
\[
 \mathcal R_{12}\colon\qquad
 g_1(s,Y)=g_1(s,U),\qquad \gamma(s',Y)=\gamma(s',U).
\]
The four points of $\A^3$ are distinct. For each tuple in $T$
the two equalities cut out a linear subspace of codimension
$4+3$ in the space of values of the $z_i$ at these points.
By \eqref{eq:incidence-dimension} the dimension of
$\mathcal R_{12}$ is at most $\dim\Omega+6-7$.
Its projection to $\Omega$ therefore misses a nonempty open subset.
At the same
$s$ the new function $L_1$ separates the two points since the transformed map is an embedding.

To test a pole on $S_2$ we may lift the point over the valued field
to $\mathcal E(g_2)$ after a finite field extension, since $p_2$ is
finite and surjective onto $S_2$. A point with a pole in $Y$
avoids the finitely many additional identifications by $W_{g_1}$
and the pinch points.
This proves the bound on every component of $S_2$.

Now apply Lemmas~\ref{interpolate} and~\ref{jets} to $g_2$ with
$b=sw$, obtaining $sw+B_0(Y)$. Over the current function field
let $\rho$ generate the ideal of the scheme-theoretic image of
$\operatorname{Conf}_2(g_2)\to\A^2$, $(P,Q)\mapsto Y(P)$.
By Subsection~\ref{sec:construct}, after extension to an
algebraic closure we have $V_{\A^2}(\rho)=S_2$.
If $S_2=\varnothing$, take $\rho=1$.
Adjoin the coefficients of a general linear form $L$ on the
plane as independent parameters. Choose $N$ sufficiently large
for Lemma~\ref{outside} applied to $K,\rho,B_0$ and $L$.
The correction $\rho L^N$ vanishes along $\Gamma_2$. Hence its class
modulo the algebra generated by $g_2$ vanishes after extension
to an algebraic closure by Lemma~\ref{ordinary}, and therefore
over the field of definition, as in the proof of
Lemma~\ref{interpolate}. The equation $\rho$ depends only on the parameters
before row 2. Including $\rho L^N$ in the particular solution
in Lemma~\ref{jets} leaves
the parameters for polynomials in $W_{g_2}$ available.
Thus $B=B_0+\rho L^N$ satisfies the degree inequality and
\eqref{joint}, and the jet evaluation has surjective differential.

If $s,L_1,L_2$ are integral along a valuation with $h_\nu(Y)>0$,
then $h_\nu(K),h_\nu(B)\le h_\nu(Y)$, contrary to \eqref{joint}.
Thus $(s,L_1,L_2)$ is finite.
\end{proof}

\smallskip
\noindent\emph{Ordered pairs in the fibers of $(s,L_1,L_2,z)$.}
In rows~3 and~4 of \eqref{eq:six-rows} we shall retain
$\gamma'=(s,L_1,L_2,z)$, with $z$ chosen in
Lemma~\ref{lem:six-second-surface}. The first two substitutions
give the identity
\begin{equation}\label{eq:six-pair}
                 s(U-Y)=-(K(U)-K(Y),B(U)-B(Y))
\end{equation}
whenever $(s,Y)$ and $(s,U)$ have the same image under $(s,L_1,L_2)$.

\begin{lemma}\label{lem:six-second-surface}
Let $(s,L_1,L_2,z_1,z_2,z_3)$ be a family over $\Bbbk$ as in
the conclusion of Lemma~\ref{lem:six-mixed}. Suppose that
$z_1,z_2$ satisfy \eqref{grad} with $\ell_1,\ell_2$ a basis.
Choose $i,j$ with $\{i,j\}=\{1,2\}$ and $e_i\ge e_j$
in \eqref{grad}. Adjoin a scalar parameter $\alpha$ and put
\[
 z=z_i+\alpha s^{e_i-e_j}z_j.
\]
At the geometric generic point of the enlarged parameter
space the morphism
$\gamma'=(s,L_1,L_2,z)$ satisfies $\dim\mathcal E(\gamma')\le2$
and the two projections $Y,U\colon\mathcal E(\gamma')\to\A^2$
are finite. At every geometric parameter the differential
of \eqref{eq:six-jet-evaluation} for $(K,B)$ and $(z,z_j,z_3)$
is surjective for $M=M_2$.
\end{lemma}

\begin{proof}
Interchanging $z_1,z_2$ if necessary and applying a shear
fixing $s$ gives the pair $(z,z_j)$. Put
$\ell=\ell_i+\alpha\ell_j$.
At the geometric generic point, $\alpha$ is transcendental
over the earlier parameter field. Since $\ell_i,\ell_j$ span
the dual plane, $\ell$ has no
zero on $V_{\PP^1}(tB_{\rm top})$, where $B_{\rm top}$ is
the highest homogeneous part of $B$. Indeed, each point of this
finite scheme excludes at most one $\alpha$. For fixed $\alpha$
the change induces an isomorphism on jets of the two functions.
With $\Omega$ the enlarged parameter space, form
\[
 I'=\{(\omega,s,Y,U)\in\Omega\times\operatorname{Conf}_2(s)
    \mid (L_1,L_2,z)_\omega(s,Y)=(L_1,L_2,z)_\omega(s,U)\}.
\]
At a fixed tuple with $Y\ne U$ the three differences have rank
three on the values of $K,B,z$. Thus \eqref{eq:incidence-dimension}
gives $\dim I'\le\dim\Omega+2$. Since the geometric generic
fiber of $I'\to\Omega$ is $\operatorname{Conf}_2(\gamma')$,
we have $\dim\mathcal E(\gamma')\le2$.

Take $(s,Y,U)\in\operatorname{Conf}_2(\gamma')$ over a discretely
valued field with $Y$ integral. If $s$ is integral, so is $U$,
since $(s,L_1,L_2)$ is finite and takes the same value at
$(s,Y)$ and $(s,U)$. If $s$ has a pole then $U$
cannot be integral. Indeed, for integral $U,Y$ the right side of
\eqref{eq:six-pair} is a matrix with integral entries times $U-Y$,
by taking divided differences. Since $U-Y\ne0$, the scalar $s$
would be an eigenvalue of this matrix and hence integral.

If $h_\nu(U)\ge a h_\nu(s)>0$, then \eqref{eq:six-pair} gives
$h_\nu(K(U)),h_\nu(B(U))\le2h_\nu(U)$, contradicting
\eqref{joint}. Hence $0<h_\nu(U)<a h_\nu(s)$. Divide $U$
by a coordinate of greatest pole order and denote its
reduction by $v=(v_1,v_2)$. Since $Y$ is integral, equality
of the $z$-values implies $\ell(v)=0$ by \eqref{grad}.
Taking the determinant of $U-Y$ with the right side of
\eqref{eq:six-pair} gives
\[
 (U_1-t)(B(U)-B(Y))=(U_2-w)(K(U)-K(Y)).
\]
Divide by the $(\deg B+1)$st power of the chosen coordinate
of $U$. Since $\deg K<\deg B$, reduction gives
$v_1B_{\rm top}(v)=0$.
This contradicts the choice of $\ell$. The generic point of
each irreducible component of $\mathcal E(\gamma')$ belongs to
$\operatorname{Conf}_2(\gamma')$. Thus $Y\colon\mathcal E(\gamma')\to\A^2$ is proper by
\cite[Tag~\href{https://stacks.math.columbia.edu/tag/0208}{0208}, condition~(4)]{Stacks}.
Since it is affine, it is finite. Interchanging
$Y$ and $U$ proves finiteness of the other projection.
\end{proof}

\begin{lemma}\label{lem:six-plane-functions}
Let $(s,L_1,L_2,z,z_j,z_3)$ be a family of embeddings over $\Bbbk$
with $j$ and $z$ as in Lemma~\ref{lem:six-second-surface}, with $(s,L_1,L_2)$
finite, both projections of $\mathcal E(\gamma')$ finite and
$\dim\mathcal E(\gamma')\le2$. Assume the differential of
\eqref{eq:six-jet-evaluation} for $(K,B)$ and $(z,z_j,z_3)$
is surjective for $M=M_2$. After adjoining parameters, shears
in rows 3--5 of \eqref{eq:six-rows} give functions $F,G,H$
on the plane such that $(F,G)$ is finite and the differential
of the joint evaluation of third jets of $F,G,H$ is surjective
at every geometric parameter for every set of at most eight
distinct geometric points of the plane.
\end{lemma}

\begin{proof}
All three projections $g_3,g_4,g_5$ retain $(s,L_1,L_2)$,
which is finite by Lemma~\ref{lem:six-mixed}. The first two also
retain $\gamma'$, so $\mathcal E(\gamma')$ gives finiteness of $p_3$ and $p_4$.
In these rows we use Lemmas~\ref{interpolate} and~\ref{jets}
with $b=0$.

For $g_3$ choose $F_0$ including the terms in $W_{g_3}$ of
Lemma~\ref{jets}. Apply Lemma~\ref{growth} on $\mathcal E(\gamma')$
with $W=W_{g_3}$, $a_1=F_0(Y)$, $a_2=F_0(U)$ and $l=3$.
For a sufficiently large degree bound as in that lemma,
adjoin the coefficients of a general polynomial $P$ in the
components of $W_{g_3}$ as independent parameters. Put
$F(Y)=F_0(Y)+P(W_{g_3}(Y))$. Since $W_{g_3}$ is finite, we can take
the bound large enough that $\deg F>3$.
By Lemma~\ref{interpolate}, $W_{g_3}$
identifies only finitely many pairs other than edges of $g_3$.
As in the proof of Lemma~\ref{lem:six-mixed}, their inverse
image is finite since $Y$ is finite on $\mathcal E(\gamma')$. Here a common edge for $g_3$ and $g_4$ would have
the same $s$ for both projections by \eqref{eq:six-pair},
since $Y\ne U$. The function $F$ separates the two points in the
$g_3$-fiber, so such a common edge cannot occur.
Since $p_4$ is finite and surjective onto $S_4$, a point of
$S_4$ with a pole in $Y$ lifts after a finite field extension
to $\Gamma_4$. The lift avoids the finitely many pinch points,
so Lemma~\ref{ordinary} gives a pair in
$\operatorname{Conf}_2(g_4)$. Its plane coordinates avoid the
finitely many other identifications by $W_{g_3}$.
Lemma~\ref{growth} therefore gives
$h_\nu(F)>3h_\nu(Y)$ on $S_4$ whenever $h_\nu(Y)>0$.

For $g_4$ choose $G_0$ including the terms of Lemma~\ref{jets}.
Over the function field before row~4 let $\rho$ generate the
ideal of the scheme-theoretic image of
$\operatorname{Conf}_2(g_4)\to\A^2$, $(P,Q)\mapsto Y(P)$.
By Subsection~\ref{sec:construct}, after extension to an
algebraic closure we have $V_{\A^2}(\rho)=S_4$.
If $S_4=\varnothing$, take $\rho=1$.
Adjoin the coefficients of a general linear form $L$ on the
plane as independent parameters and choose $N$ sufficiently large
for Lemma~\ref{outside} applied to $F,\rho,G_0$ and $L$.
Put $G=G_0+\rho L^N$. The correction $\rho L^N$ vanishes
along $\Gamma_4$.
By Lemma~\ref{ordinary} and the descent argument for row~2
in the proof of Lemma~\ref{lem:six-mixed}, it belongs to the
algebra generated by $g_4$ and can therefore be added by a shear.
The analogue of \eqref{joint} excludes a pole of $Y$ when
both $F$ and $G$ are integral. Hence $(F,G)$ is finite.

Finally, for $(s,Y,U)\in\operatorname{Conf}_2(g_5)$, integral $Y$ gives
integral $U$ since $(F,G)$ is finite. As in the proof of
Lemma~\ref{lem:six-second-surface}, \eqref{eq:six-pair} makes
$s$ an eigenvalue of a matrix of integral divided differences,
so $s$ is integral. Thus $Y$ is finite on $\mathcal E(g_5)$,
and the identification of $\mathcal E(g_5)$ with $\Gamma_5$
in Subsection~\ref{sec:construct} gives finiteness of $p_5$. One last application of Lemmas~\ref{interpolate}
and~\ref{jets} gives $H(Y)$. For $M_5=8$ the conclusion about jets follows
by retaining only the factors for $F,G,H$ in
\eqref{eq:six-jet-evaluation}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{normal}]
The construction through Lemma~\ref{lem:six-plane-functions}
gives the embedding $(s,st+K,sw+B,F,G,H)$. Over the current
function field $Q=(F,G,H)$ is finite since $(F,G)$ is finite.
Write $\Omega$ for the final parameter space and
$Q_\lambda=(F_\lambda,G_\lambda,H_\lambda)$ for the morphism
at $\lambda\in\Omega$.
For $2\le j\le4$ put
\[
 \begin{aligned}
 T_j&=(\A^2)^j\setminus\bigcup_{a<b}\Delta_{ab},\\
 I_j&=\{(\lambda,Y_1,\ldots,Y_j)\in\Omega\times T_j
           \mid Q_\lambda(Y_i)=Q_\lambda(Y_1),\ 2\le i\le j\}.
 \end{aligned}
\]
The fiber $(I_j)_\lambda$ is $\operatorname{Conf}_j(Q_\lambda)$.
At a fixed tuple the value diagonal has codimension $3(j-1)$,
so \eqref{eq:incidence-dimension} gives
\[
 \dim I_j\le\dim\Omega+3-j,\qquad
 \dim\operatorname{Conf}_j(Q_\lambda)\le 3-j
                 \quad\text{for general }\lambda.
\]
Thus for general $\lambda$ the morphism $Q_\lambda$ is generically
one-to-one, there are only finitely many triples, and no fiber
contains four distinct points.

\smallskip
\noindent\emph{The differential.}
In $\Omega\times\A^2$ let $R_i$ be the locally closed rank-$i$
stratum of the $3\times2$ Jacobian matrix of $Q_\lambda$,
for $i=0,1$. In the matrix space these strata have codimensions
six and two, so $\dim R_0\le\dim\Omega-4$ and
$\dim R_1\le\dim\Omega$. On $I_2$ impose $\rk d_{Y_1}Q_\lambda<2$.
This condition has codimension two in the first derivatives,
independently of the three equations on values. Thus
\eqref{eq:incidence-dimension} with $e=4$ and $c=5$ bounds
the dimension of this subscheme by $\dim\Omega-1$. For general $\lambda$ all rank drops
therefore occur at isolated points in one-point fibers. In
particular $Q_\lambda$ is generically separable and hence birational
onto its image.

On each open chart of $R_1$ with a fixed nonzero Jacobian entry,
take the coordinates $(x,v)$ of Lemma~\ref{lem:pinch-criterion}.
Failure of the basis condition is the zero scheme of the determinant
of the two coefficient columns of $v^2,xv$. For fixed first jets
this determinant is a nonzero polynomial in the second jets.
On its complement, in characteristic two, the coefficient of
$v^3$ in the normalized component $T$ of that lemma is a nonconstant
affine linear function of the third-order coefficients. On each chart, failure of either applicable condition
imposes one further equation on the rank-one stratum.
By \eqref{eq:incidence-dimension} with $e=2$ and $c=3$,
each of these loci has dimension at most $\dim\Omega-1$.
Lemma~\ref{lem:pinch-criterion} therefore shows that all rank
drops are pinch points for general $\lambda$.

\smallskip
\noindent\emph{Double and triple values.}
For $j=2,3$ work on the open subset of $I_j$ where the
differentials have rank two. For $1\le i\le j$ let $n_i$
be the vector of signed maximal minors of the Jacobian of
$Q_\lambda$ at $Y_i$. It spans the conormal line. The tuple
$([n_1],\ldots,[n_j])$ defines a morphism from this open
subset to $(\PP^2)^j$. On $I_2$ the equations
$n_1\wedge n_2=0$ pull back the diagonal of
$(\PP^2)^2$, of codimension two. On $I_3$ the equation
$\det(n_1,n_2,n_3)=0$ pulls back a hypersurface of $(\PP^2)^3$.
The morphism from the space of rank-two matrices to the space
of their conormal lines is smooth, since it is the bundle of
ordered bases of the corresponding planes. The two incidence
schemes thus have dimension at most $\dim\Omega-1$.
Finally $\det(Y_2-Y_1,Y_3-Y_1)=0$ defines a hypersurface of
$T_3$, so the restriction of $I_3$ to this hypersurface also
has dimension at most $\dim\Omega-1$. This gives transversality
and noncollinearity for general parameters.

For general $\lambda$, at every point of
$\operatorname{Conf}_3(Q_\lambda)$ the differential of the six defining
equations in the point variables has zero kernel. Indeed, the three
tangent vectors would have a common image in the intersection of
the three tangent planes, which is zero. Thus $\operatorname{Conf}_3(Q_\lambda)$ is finite
\'etale and its image in $\A^3$ is finite \'etale as well.

\smallskip
\noindent\emph{Specialization.}
The changes of coordinates in Lemma~\ref{lem:boundary-first}
were made over $\Bbbk$. With $s$ fixed, the only changes on
$\A^3$ are the two shears of Lemma~\ref{lem:six-first-surface}.
On $\A^6$,
Lemmas~\ref{lem:inf-jets}, \ref{lem:six-first-surface}
and~\ref{lem:six-second-surface} use only linear changes and
shears. Each of the five substitutions in \eqref{eq:six-rows}
is a shear by \eqref{eq:six-change}.
We used the pole estimates only at the geometric generic point.
Clear the denominators in the monic equations proving finiteness
and in the coefficients of the shears and linear changes, and
restrict to the open set where the determinants are units.
By \eqref{eq:incidence-dimension}, on a nonempty open
subset of $\Omega$ the fibers of $I_2$ have dimension at most
one, those of $I_3$ and $R_1$ have dimension at most zero,
and those of $I_4$ and $R_0$ are empty. The loci where a rank
drop occurs in a multiple fiber, the pinch point criterion
fails, transversality fails or three preimages are collinear
have dimension less than $\dim\Omega$. Their images in
$\Omega$ are constructible by Chevalley's theorem
\cite[Tag~\href{https://stacks.math.columbia.edu/tag/054K}{054K}]{Stacks}
and their closures are proper. Removing these closures leaves
a nonempty open subset with a $\Bbbk$-point since $\Bbbk$ is infinite. The factors at this point
give the assertion over $\Bbbk$.
\end{proof}

\subsection{The conductor of the surface and projection of its double curve}\label{sec:endgame}\label{subsec:end-projection}\label{sec:matrixlift}

After permuting the components in Proposition~\ref{normal},
we may write the embedding as
\begin{equation}\label{eq:end-form}
 (s,t,w)\longmapsto (s,Q,W+sV),\qquad
 Q=(F,G,H),\qquad V=(t,w)^{\top},\qquad W=\binom KB,
\end{equation}
where $F,G,H,K,B\in \Bbbk[t,w]$. Write $(s,X_1,X_2,X_3,x,y)$ for
the coordinates on $\A^6_{\Bbbk}$. Once the term $sV$ has been removed,
restriction to $s=0$ gives an embedding $\A^2_{\Bbbk}\hookrightarrow\A^5_{\Bbbk}$.
Subsection~\ref{sec:infinite} then gives the desired rectification.

\begin{proposition}\label{prop:end-elimination}
Let $\Bbbk$ be an infinite field and let $Q\colon\A^2_{\Bbbk}\to\A^3_{\Bbbk}$ be finite
and birational onto its image. Suppose that every geometric
singular point of the image is a transverse double value, a
transverse triple value or the image of a pinch point as in
\eqref{eq:six-pinch}.
Assume that the reduced image $Z$ of the morphism
\[
 \operatorname{Conf}_3(Q)\longrightarrow\A^3_{\Bbbk},\qquad
 (P_1,P_2,P_3)\longmapsto Q(P_1)
\]
is finite \'etale over $\Bbbk$ and that the three points above
each geometric point of $Z$ are noncollinear. Write $t,w$ for
the coordinates on $\A^2_{\Bbbk}$, put $V=(t,w)^{\top}$ and let
$W\in \Bbbk[t,w]^2$.
Give $\A^6_{\Bbbk}$ coordinates $(s,X_1,X_2,X_3,x,y)$.
Suppose that the morphism
\[
 i\colon\A^3_{\Bbbk}\longrightarrow\A^6_{\Bbbk},\qquad
 (s,t,w)\longmapsto (s,Q,W+sV)
\]
is an embedding. There exists a composition $\Phi$ of linear changes
of coordinates and shears of $\A^6_{\Bbbk}$ over $\Bbbk$ that fixes
$s,X_1,X_2,X_3$ and satisfies
\[
              \Phi\circ i(s,t,w)=(s,Q,W).
\]
\end{proposition}

The first step is to remove $s$ from the differences of the last
two functions on pairs of branches of the image of $Q$. On the
normalization of the double curve $D$ in the image of $Q$,
defined in Lemma~\ref{lem:end-conductor}, a single matrix
achieves this.
At a triple value, however, one change of coordinates must account
for all three pairs of branches. A further difficulty is to realize
the matrix by shears in six variables. Individual shears may move
$s,X_1,X_2,X_3$ provided that their composite fixes all four
coordinates. We project $D$ to the $(X_1,X_2)$-plane so that $X_3$ can be used in the
factorization. We shall determine the singularities of this plane
curve that require a correction before constructing the change at
the triple values.

\begin{lemma}\label{lem:end-conductor}
Let $Q\colon\A^2_{\Bbbk}\to\A^3_{\Bbbk}$ satisfy the hypotheses of
Proposition~\ref{prop:end-elimination} over an infinite field $\Bbbk$.
Put $S=Q(\A^2_{\Bbbk})\subset\A^3_{\Bbbk}$.
We identify $\Bbbk[S]$ with $Q^*\Bbbk[\A^3_{\Bbbk}]\subset \Bbbk[t,w]$.
Let $Z\subset S$ be the
finite \'etale scheme of triple values. Let $D\subset S$ and
$E\subset\A^2_{\Bbbk}$ be the closed subschemes defined in the two
rings by their common conductor ideal
\[
        \mathfrak c=\{b\in \Bbbk[t,w]\mid b\,\Bbbk[t,w]\subset \Bbbk[S]\}.
\]
Then $D$ and $E$ are reduced curves, possibly empty, containing
$Z$ and $Q^{-1}(Z)$, respectively. The morphism $Q^{-1}(Z)\to Z$
is finite \'etale of rank three. The blowups
$\widetilde D=\operatorname{Bl}_Z D$ and
$\widetilde E=\operatorname{Bl}_{Q^{-1}(Z)}E$ are the
normalizations of $D$ and $E$.
The morphism $Q|_E$ lifts to a finite locally free morphism
$\pi$ of rank two in the following commutative diagram,
in which the right-hand square is Cartesian.
\[
 \begin{tikzcd}[column sep=large,row sep=large]
  \widetilde E \arrow[r] \arrow[d,"\pi"'] & E \arrow[r,hook]
       \arrow[d,"Q|_E"] & \A^2_{\Bbbk} \arrow[d,"Q"]\\
  \widetilde D \arrow[r] & D \arrow[r,hook] & S .
 \end{tikzcd}
\]
Put $N=\Bbbk[\widetilde D]$ and $\mathcal B=\Bbbk[\widetilde E]$.
Regard $N$ as a subalgebra of $\mathcal B$ via $\pi^*$.
The $N$-module $L=\mathcal B/N$ is invertible.
For the composite
\[
 \delta\colon \Bbbk[t,w][s]\longrightarrow\mathcal B[s]
                 \longrightarrow L[s]
\]
of pullback along $\widetilde E\to E\hookrightarrow\A^2_{\Bbbk}$
and passage to the quotient, both extended to polynomials
in $s$, we have
\begin{equation}\label{eq:end-descent}
 \ker\bigl(\delta\colon \Bbbk[t,w][s]\longrightarrow L[s]\bigr)=\Bbbk[S][s].
\end{equation}
\end{lemma}

\begin{proof}
The morphism $Q\colon\A^2_{\Bbbk}\to S$ is finite and birational and
$\A^2_{\Bbbk}$ is normal, so $Q$ is the normalization. The equality
$\mathfrak c\,\Bbbk[t,w]=\mathfrak c$ gives the Cartesian square.
Formation of $\mathfrak c$, the annihilator of $\Bbbk[t,w]/\Bbbk[S]$
over $\Bbbk[S]$, commutes with flat base change, as does blowing up.
We can therefore compute the conductor and the blowups on completed
local rings after extension to $\overline{\Bbbk}$.

At a transverse double value, the two smooth branches meet in a
smooth curve. The conductor cuts out this intersection on each
branch, as in the proof of Lemma~\ref{ordinary}. At a pinch point
in \eqref{eq:six-pinch} with $d=2$, put $R=\overline{\Bbbk}[[x_1,u]]$.
The conductor of $R\oplus x_1Rv\subset R\oplus Rv$ equals
$x_1(R\oplus Rv)$, as one sees by multiplying by $v$. Thus away
from $Z$ the curves $D,E$ are smooth and $E\to D$ is finite
locally free of rank two. At a triple value the three branches
have local equations forming a regular system of parameters.
The completed ring of $S$ there is $\overline{\Bbbk}[[x,y,z]]/(xyz)$.
Its conductor is $(xy,xz,yz)$, since a function supported on just one plane
descends precisely when it vanishes on both intersection axes.
Thus $D$ consists locally of three axes and $E$ of two axes on
each plane. The fiber of $Q$ consists of the three reduced origins.
Since $Z$ is finite \'etale over $\Bbbk$, this proves the assertion
about $Q^{-1}(Z)\to Z$. Blowing up the origins separates the axes,
leaving two copies above each branch of $D$.

These descriptions show that both blowups are smooth over $\Bbbk$.
The blowup morphisms are proper with finite fibers, hence finite.
They are birational and therefore give the normalizations.
The ideal of $Z$ pulls back to an invertible ideal on $\widetilde E$,
so the universal property of the blowup gives $\pi$. The local
descriptions show that $\pi$ is finite locally free of rank two.
Its unit section spans a direct summand locally, so $L$ is invertible.

To prove \eqref{eq:end-descent}, consider one coefficient
$b\in \Bbbk[t,w]$ at a time. Over $S\setminus Z$ the geometric fibers of $Q$ have
length at most two. By Lemma~\ref{lem:pr1-1}, the conductor
curve $D$ and its inverse image $E$ restrict there to the
relative Hilbert scheme and its universal family, respectively.
Both blowups are isomorphisms there, so \eqref{eq:pr1-descent}
identifies descent of $b$ over $S\setminus Z$ with the vanishing
of $\delta b$ over this open subset. The hypersurface $S$ has depth two at every point of $Z$.
Consequently
$\Gamma(S\setminus Z,\OO_S)=\Bbbk[S]$ by
\cite[Tag~\href{https://stacks.math.columbia.edu/tag/0E9I}{0E9I}]{Stacks}. The pullback of the extension agrees
with $b$ on the dense open set $\A^2\setminus Q^{-1}(Z)$, hence
everywhere. Conversely, every element of $\Bbbk[S]$ has zero class.
\end{proof}

For the proof of Proposition~\ref{prop:end-elimination}, fix
$\Bbbk,Q,V,W,i$ as in its statement and use $S,D,E,Z,\pi,N,\mathcal B,L$
and $\delta$ from Lemma~\ref{lem:end-conductor}. We call $D$
the double curve of $S$. If $D=\varnothing$, then
\eqref{eq:end-descent} gives $\Bbbk[t,w]=\Bbbk[S]$, and we can
subtract $sV$ by two shears. Until the proof of
Proposition~\ref{prop:end-elimination}, suppose $D\ne\varnothing$.

On a geometric fiber of $\pi$ consisting of two points,
choose an ordering of the points. Taking the first value
of a function $b$ minus the second identifies the fiber of $L$
with the field of the chosen geometric point of $\widetilde D$.
At a pinch point choose a nonzero
vector $\xi\in\ker dQ$ and identify $\delta b$
with $db(\xi)$.
For a column $u=(u_1,u_2)^{\top}$ write $u^\perp=(-u_2,u_1)$,
so $u^\perp u'=\det(u,u')$. Define two columns with entries
in $L$ by
\[
             v=\delta V,\qquad h=\delta W\qquad\text{in }L^{\oplus 2} .
\]
The column $v$ is nonzero at every geometric point of
$\widetilde D$ since $t,w$ are coordinates. The embedding $i$
separates points and its differential is injective. Hence
$h+sv$ is nonzero at each such point for every geometric value
of $s$. It follows that $\det(v,h)$ generates $L^{\otimes 2}$,
since proportionality would give $h+sv=0$ for some $s$.
Using $v^\perp v=0$ and $v^\perp h=\det(v,h)$ we obtain
\begin{equation}\label{eq:mat-T}
 T(s):=I-\frac{s\,vv^\perp}{\det(v,h)}
        \in\operatorname{SL}_2(N[s]),\qquad
 T(s)(h+sv)=h .
\end{equation}
Each entry of $vv^\perp$ belongs to $L^{\otimes 2}$, as does
$\det(v,h)$. Changing a local basis of $L$ therefore leaves the
quotient unchanged.

\smallskip
\noindent\emph{Lifting matrices from a curve.}
The coefficients of $T(s)$ are functions on $\widetilde D$.
Our aim is to obtain a matrix on a plane curve and then lift it
to the plane. We first give a criterion for the lifting step.
For a column $u$ of length two over a commutative ring and
an element $a$ of that ring, consider the matrices
\[
  I+a uu^\perp,\qquad
  E_{12}(a)=\begin{pmatrix}1&a\\0&1\end{pmatrix},\qquad
  E_{21}(a)=\begin{pmatrix}1&0\\a&1\end{pmatrix}.
\]
All three have determinant one. The last two are elementary
matrices. A product of elementary matrices can be lifted through any
surjection of rings by lifting the coefficients.
At a singular point, condition~(\ref{lem:matrixlift:2}) of
Lemma~\ref{lem:matrixlift} compares an elementary factorization
of the matrix on the normalization with one of the identity.
This comparison allows us to lift the matrix even if its
individual factors do not descend to the curve.

\begin{lemma}\label{lem:matrixlift}
Let $P=\Bbbk[z_1,\ldots,z_m]$ over a field $\Bbbk$ with $m\ge1$.
Let $P\twoheadrightarrow A$ present the coordinate ring of a
reduced equidimensional affine curve over $\Bbbk$, and let
$M(s)\in\operatorname{SL}_2(A[s])$ satisfy $M(0)=I$.
Suppose that at each closed point $p$ of $\operatorname{Spec}A$
one of the following conditions holds.
\begin{enumerate}
\item\label{lem:matrixlift:1} Over $A_p[s]$ the matrix $M$ is a product of matrices
$I+a uu^\perp$ with $a\in A_p[s]$ and $u\in A_p[s]^2$.
\item\label{lem:matrixlift:2} Let $N$ be the normalization of $A_p$. There is an ideal
$J$ of $N$ contained in $A_p$ and containing a nonzerodivisor
of $N$, and there are factorizations over $N[s]$
\[
 M=\prod_{j=1}^r e_j(a_j),\qquad
 I=\prod_{j=1}^r e_j(b_j),\qquad
 e_j\in\{E_{12},E_{21}\},\quad a_j-b_j\in J^3[s].
\]
\end{enumerate}
Then $M$ lifts to a matrix in $\operatorname{SL}_2(P[s])$.
\end{lemma}

\begin{proof}
Fix $p$ and let $P_p$ be the localization of $P$ at the inverse image of the
maximal ideal of $p$. In (\ref{lem:matrixlift:1}) we lift the coefficients and the two
entries of each column to $P_p[s]$ and use the same formula.
In (\ref{lem:matrixlift:2}) the ring $N$ is a product of semilocal Dedekind domains.
Since $J$ is nonzero on each factor, $J=\lambda N$ for a
nonzerodivisor $\lambda$. Change the
coefficients of the second product to those of the first, one at
a time. If $e_j=E_{12}$, this multiplies the product on the left by
$C E_{12}(a_j-b_j)C^{-1}$ where $C$ is the product of the factors with indices less than $j$.
Write $a_j-b_j=\lambda^2 c$ with $c\in J[s]$ and put
$u=\lambda C(1,0)^{\top}$. We obtain
\[
 C E_{12}(a_j-b_j)C^{-1}=I+c uu^\perp .
\]
Since $u$ and $c$ have entries in $J[s]\subset A_p[s]$, the matrix
lifts as in (\ref{lem:matrixlift:1}). For $e_j=E_{21}$ take $u=\lambda C(0,1)^{\top}$
and replace $c$ by $-c$. Thus $M(s)$ lifts over $P_p[s]$.

To pass from local to global lifts, set $R_0=P\times_A P$.
Write a bar for reduction from $P[s]$ to $A[s]$. Glue two
copies of $P[s]^2$ by identifying the reduction of the second
with that of the first by $M(s)$. By Milnor patching
\cite[Theorem~I.2.7]{Weibel} the $R_0[s]$-module
\[
 E=\{(u_1,u_2)\in P[s]^2\times P[s]^2\mid
                    \overline u_1=M(s)\overline u_2\}
\]
is projective. Each lift over $P_p[s]$ gives a trivialization
of $E$ over $(R_0\otimes_P P_p)[s]$. Off $\operatorname{Spec} A$
the two copies of $\operatorname{Spec} P$ are disjoint, and the
module is free on each. Thus $E$ is locally extended from $R_0$.
The ring $R_0$ is Noetherian since it is finite over the diagonal
copy of $P$. Quillen's patching theorem \cite[Theorem~1]{Quillen}
gives
\[
           E\simeq (E/sE)\otimes_{R_0} R_0[s]\simeq R_0[s]^2 ,
\]
where the second isomorphism uses $M(0)=I$. Restricting a basis
to the two copies gives $B_1,B_2\in\operatorname{GL}_2(P[s])$
with $\overline B_1=M\overline B_2$ over $A[s]$.
Thus $B_1B_2^{-1}$ lifts $M$. Its determinant is a scalar
and reduces to one, so the lift has determinant one.
\end{proof}

\Needspace{10\baselineskip}
\smallskip
\noindent\emph{Projection of the double curve.}
The plane projection determines where we must compare elementary
factors and to what order their coefficients must agree. Write
$\nu\colon\widetilde D\to D$ for the normalization.
For a linear projection onto the first two coordinates, let
$p$ denote its restriction to $D$, $D'$ the reduced closure
of $p(D)$ and $\nu'=p\circ\nu$. These morphisms fit into the diagram
\[
\begin{tikzcd}[row sep=large,column sep=large]
 \widetilde D \arrow[r,"\nu"] \arrow[dr,"\nu'"']&
 D \arrow[r,hook] \arrow[d,"p"]&
 \A^3 \arrow[d,"{(X_1,X_2)}"]\\
 &D' \arrow[r,hook]&\A^2 .
\end{tikzcd}
\]

\begin{lemma}\label{lem:end-projection}
Let $D\subset\A^3_{\Bbbk}$ be the nonempty double curve of
Lemma~\ref{lem:end-conductor}, let $Z$ be the scheme of triple
values and let $\mathfrak a\subset \Bbbk[D]$ be its ideal.
There exist linear coordinates $X_1,X_2,X_3$ over $\Bbbk$ such
that $p=(X_1,X_2)|_D$, its image $D'$ and the composite
$\nu'=p\circ\nu$ have the following properties.
\begin{enumerate}
\item\label{lem:end-projection:1} The projection $p$ is finite and birational onto $D'$.
For each geometric point $z\in Z$ the only point of $D$ over
$p(z)$ is $z$.
\item\label{lem:end-projection:2} Let $\Sigma$ be the reduced
closed subscheme of $D'\setminus p(Z)$ supported at the points
where $\nu'$ is not an isomorphism. It is finite over $\Bbbk$.
The function $X_1$ separates the geometric points of
$p(Z)\cup\Sigma$, and $d(X_1\circ\nu)$ is nonzero at every
geometric point of $\nu^{-1}(Z)$.
\item\label{lem:end-projection:3} For every $j\ge1$ restriction induces a surjection of
$\Bbbk$-vector spaces
\begin{equation}\label{eq:end-jets}
 \mathcal V:=\Bbbk[X_1]+X_2\Bbbk[X_1]+X_3\Bbbk[X_1]
                  \longrightarrow \Bbbk[D]/\mathfrak a^j .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Work over $\overline{\Bbbk}$. Let $\overline D\subset\PP^3$ denote the
projective closure and $H_\infty\simeq\PP^2$ the plane at
infinity. Since $\dim D=1$, the intersection
$\overline D\cap H_\infty$ is finite. By the description of $D$ as three axes at each triple
value in the proof of Lemma~\ref{lem:end-conductor}, the
differential of
$\iota\colon\widetilde D\xrightarrow{\nu}D\hookrightarrow\A^3$
has rank one over $Z$. It also has rank one off $Z$,
where $D$ is smooth. Its image defines a morphism
\[
 \tau\colon\widetilde D\longrightarrow\PP^2,\qquad
       \widetilde z\longmapsto d_{\widetilde z}\iota(T_{\widetilde z}\widetilde D) ,
\]
where the point in $\PP^2$ corresponds to the indicated line
in $\overline{\Bbbk}^3$. To exclude secants through $Z$, consider
\begin{gather*}
 \mathcal S_D=(D\times D)\setminus\Delta_D,\qquad
 \mathcal S_Z=(Z\times D)\cap\mathcal S_D,\\
 \sigma\colon\mathcal S_D\to\PP^2,\qquad (u,v)\mapsto [u-v].
\end{gather*}
Since $\dim\widetilde D=1$, $\dim\mathcal S_Z\le1$ and
$\dim\mathcal S_D=2$, we have
\[
  \dim\overline{\tau(\widetilde D)}\le1,\qquad
  \dim\overline{\sigma(\mathcal S_Z)}\le1,\qquad
  \dim\sigma^{-1}(a)\le0\quad\text{for general }a\in\PP^2 .
\]
Indeed, each component of $\mathcal S_D$ dominating $\PP^2$
has zero-dimensional general fiber under $\sigma$. We exclude
the closures of the images of the other components. Choose the center $a$
outside $\overline D\cap H_\infty$, $\overline{\tau(\widetilde D)}$
and $\overline{\sigma(\mathcal S_Z)}$, with $\sigma^{-1}(a)$
finite or empty. Project $\A^3$ onto the quotient by the line
represented by $a$, and let $p$ be the restriction to $D$.

The projection is finite because its center misses $\overline D$.
As $a$ lies outside $\tau(\widetilde D)$, the restriction of $p$
to each component is generically separable. The scheme of pairs
of distinct points identified by $p$ is $\sigma^{-1}(a)$. Since
it is finite, distinct components have distinct images and the
degree on each component is one. The choice
$a\notin\sigma(\mathcal S_Z)$ ensures that no point of $Z$ has
the same image as another point of $D$.

Consequently $\nu'$ is the normalization of $D'$ and $\Sigma$
is finite. The differential of $p$ is nonzero on each branch
at $Z$. A general linear form $X_1$ on the quotient plane
therefore satisfies the finitely many conditions
in~(\ref{lem:end-projection:2}). We can choose $a$ and $X_1$
over the infinite field $\Bbbk$. Complete $X_1$ to linear coordinates
$X_1,X_2$ on the plane and their pullbacks to linear coordinates
$X_1,X_2,X_3$ on $\A^3_{\Bbbk}$.

For (\ref{lem:end-projection:3}) view $\Bbbk[D]/\mathfrak a^j$
as a finite $\Bbbk[X_1]$-module. By Nakayama's lemma it suffices to
show that $1,X_2,X_3$ span every geometric fiber. Each nonempty
fiber is supported at a single $z\in Z$ since $X_1$ separates
the triple values. In the completed local ring of the three axes
at $z$, the maximal ideal $\mathfrak m$ is the direct sum of
the three branch maximal ideals. As $u=X_1-X_1(z)$ is a local
parameter on each branch, $\mathfrak m^2=u\mathfrak m$.
Thus the maximal ideal of the fiber has square zero. It is
generated by the images of $X_2-X_2(z)$ and $X_3-X_3(z)$, which
proves the assertion.
\end{proof}

Fix coordinates as in Lemma~\ref{lem:end-projection}. Write $Q$
for the morphism in these coordinates and $\mathfrak a$ for the
ideal of $Z$ in $\Bbbk[D]$. For each closed point $a\in p(Z)\cup\Sigma$
let $N_a$ be the semilocal normalization of $\OO_{D',a}$ and
$J_a$ its Jacobson radical. The conductor
$\{b\in N_a\mid bN_a\subset\OO_{D',a}\}$ of
$\OO_{D',a}\subset N_a$ has finite colength in $N_a$.
We can therefore choose a single integer $d\ge1$ with
\begin{equation}\label{eq:end-order}
          J_a^d\subset\OO_{D',a}\quad(a\in p(Z)\cup\Sigma).
\end{equation}
To apply Lemma~\ref{lem:matrixlift}(\ref{lem:matrixlift:2})
with $J=J_a^d$, we shall compare the elementary factors
modulo $J_a^{3d}[s]$. If $\Sigma\ne\varnothing$,
write $N_\Sigma$ for the semilocal ring of $\widetilde D$ at
the points of $(\nu')^{-1}(\Sigma)$.

\subsection{The change of coordinates at triple values and its factorization into shears}
\label{subsec:six-triple}

Each branch of $D$ over $Z$ gives a pair of the three preimages
under $Q$. We first construct one change of coordinates for all
three points, allowing for the possibility that their residue
fields differ from that of the triple value. To treat points of
$\widetilde D$ over all the triple values at once, we work over
a semilocal ring.

For a ring $R$, an element $c\in R$ and polynomials
$q,P_0\in R[T]$, put $r=s-c$ and $f=rx-q(y)$. Consider the
change of coordinates over $R[s]$
\begin{equation}\label{eq:mat-change}
 (x,y)\longmapsto
 \left(x+\frac{q(y-rP_0(f))-q(y)}r,\ y-rP_0(f)\right).
\end{equation}
The quotient is a polynomial. The map fixes $f$, and replacing
$P_0$ by $-P_0$ gives its inverse.

\begin{lemma}\label{lem:end-three}
Let $N$ be a semilocal algebra over an infinite field $\Bbbk$ with
Jacobson radical $J$, and let $R\subset N$ be a $\Bbbk$-subalgebra
containing $J$, such that $R/J$ is a product of fields.
Let $C$ be a finite \'etale $N$-algebra of rank
three. Fix two columns $V,W\in C^2$. Suppose that $C/JC$ with
the reductions of $V,W$ is obtained by base change from a finite
\'etale algebra of rank three with two columns over $R/J$.
Suppose also that on each geometric closed fiber of $C$ over $N$
the three values of $V$ are noncollinear and the three values of
$W+sV$ are pairwise distinct for every geometric value of $s$.

There are $A_{\mathrm{lin}}\in\operatorname{SL}_2(R)$,
$b_0(s)\in R[s]^2$, $c\in R$ and $q,P_0\in R[T]$ of degree
at most two with the following properties. Write
\[
 (x,y)^{\top}=A_{\mathrm{lin}}(W+sV)+b_0(s)\in C[s]^2 .
\]
Then $f=(s-c)x-q(y)$ belongs to $C\subset C[s]$ and separates
the three points of each geometric closed fiber of
$\operatorname{Spec} C\to\operatorname{Spec}N$.
The image of $(x,y)$ under \eqref{eq:mat-change} belongs to
$C^2\subset C[s]^2$.

More precisely, for a general linear form $\ell$ on $\Bbbk^2$ put
$a=\ell(W)$ and $b=\ell(V)$. There are a linear form $\ell_1$
over $R$ and $d_*,\lambda,e\in R$ such that
\begin{equation}\label{eq:end-three-coeff}
 b^2=d_*+\ell_1(V),\qquad \ell_1(W)-2ab=cb^2+\lambda b+e .
\end{equation}
The determinant $z$ of the matrix with rows $\ell_1,\ell$ is a
unit in $R$ and one can take $q(T)=(T^2+\lambda T)/z$.
\end{lemma}

\begin{proof}
\emph{The two linear forms.}
Choose a general linear form $\ell$ over $\Bbbk$ and put
$b=\ell(V)$, $a=\ell(W)$. The three geometric values of $b$ on
each closed fiber are distinct. Hence $1,b,b^2$ form a basis
of $C$ over $N$. The unit and the two entries of $V$ form another
basis since the points of each geometric closed fiber have
noncollinear images under $V$.
Write
\[
 b^2=d_*+\ell_1(V),\qquad \ell_1(W)-2ab=cb^2+\lambda b+e ,
\]
where $\ell_1$ is a linear form over $N$. All the scalar
coefficients $d_*,c,\lambda,e$ and those of $\ell_1$ belong to $R$.
Indeed, modulo $J$ these basis expansions are defined over $R/J$
by the hypothesis on the columns. The ring $N/J$ is faithfully
flat over the product of fields $R/J$. Since $1,b,b^2$ and
the unit with the two entries of $V$ are bases, the determinant
$z$ of the matrix with rows $\ell_1,\ell$ is a unit in $N$.
Its inverse belongs to $R$ since it reduces to the inverse in $R/J$.
Put
\[
 A_{\mathrm{lin}}=\begin{pmatrix}\ell_1/z\\ \ell\end{pmatrix},
 \qquad b_0(s)=\binom{(d_*s-e)/z}{0}.
\]
Thus $\det A_{\mathrm{lin}}=1$. For a column $X$ of length two
write $(x,y)^\top=A_{\mathrm{lin}}X+b_0(s)$ and put
$q(T)=(T^2+\lambda T)/z$.
On substituting $X=W+sV$ we have $x=(\ell_1(W)-e+b^2s)/z$ and $y=a+bs$,
so both the quadratic and linear terms in $f=(s-c)x-q(y)$ vanish.

\emph{Separation of the three points.}
We verify that the three values of $f$ are distinct for general
$\ell$. Work on a geometric closed fiber and denote the
three pairs by $(V_i,W_i)$, $1\le i\le3$. Use the same
subscripts for the values of $a,b$ at these points, before
and after translation. It suffices that the
three values of $y$ at $s=c$ be distinct. Indeed, at the unique
$s$ where the $y$-coordinates of any given pair coincide, the two
$x$-coordinates are distinct and $s-c\ne0$, so the values of $f$
differ. To check the condition at $c$, translate $V$ and $W$ by
$-V_3$ and $-W_3$. This preserves $c$. In fact adding a scalar
$\eta$ to $b$ changes $\ell_1$ to $\ell_1+2\eta\ell$ and changes
$\ell_1(W)$ by $2\eta a$ up to a scalar. Translating $W$ changes
$a$ and $\ell_1(W)$ by scalars, so the coefficient of $b^2$ in
$\ell_1(W)-2ab$ is unchanged.

After the translations, $b_3=0$. Since $V_1,V_2$ form a basis
of the plane, $b_1,b_2$ are coordinates on its dual.
Write
\[
 W_1=\alpha V_1+\beta V_2,\qquad W_2=\gamma V_1+\epsilon V_2 .
\]
In particular $\gamma\ne0$, since otherwise the second and third
sections would meet. Then $a_1=\alpha b_1+\beta b_2$,
$a_2=\gamma b_1+\epsilon b_2$, and $\ell_1(W_1),\ell_1(W_2)$
are given by the same expressions with $b_1,b_2$ replaced by
$b_1^2,b_2^2$. Since $a_3=b_3=\ell_1(W_3)=0$, we now have $e=0$.
The second identity in \eqref{eq:end-three-coeff} gives
$(\ell_1(W_i)-2a_i b_i)/b_i=cb_i+\lambda$ for $i=1,2$.
Subtracting the two identities and simplifying gives
\[
 (b_1-b_2)b_2(c+a_1/b_1)=-\gamma b_1^2+2\gamma b_1 b_2+
                         (\epsilon-\alpha-\beta)b_2^2 .
\]
The coefficient of $b_1^2$ is nonzero in every characteristic. Hence the
first and third values of $y(c)$ differ for general $\ell$.
Permuting the indices gives the other two inequalities.
There are only finitely many closed fibers, and all these open
conditions can be met by a linear form over the infinite field $\Bbbk$.

Thus $1,f,f^2$ form a basis of $C$ over $N$. The expansion
$b=P_0(f)$ with $\deg P_0\le 2$ reduces modulo $J$ to one
defined over $R/J$, so $P_0$ has coefficients in $R$. Under
\eqref{eq:mat-change}, $y$ becomes $a+cb$. Since $f=-q(a+cb)$
at $s=c$ and $f$ belongs to $C$, the new first coordinate
$x'$ satisfies $(s-c)x'=0$ in $C[s]$. Hence $x'=0$.
\end{proof}

\smallskip
\noindent\emph{Differences in a quadratic algebra.}
We compute the effect of \eqref{eq:mat-change} on a subscheme
of length two, including a nonreduced one.

\begin{lemma}\label{lem:end-difference}
Let $N$ be a commutative ring, $\mathcal B$ a finite locally free
$N$-algebra of rank two, $\delta\colon\mathcal B\to\mathcal B/N$
the quotient map and $\operatorname{Tr}\colon\mathcal B\to N$
the trace. Extend both maps $N[s]$-linearly to $\mathcal B[s]$.
Let $c\in N$ and let $q=q_0+q_1 T+q_2 T^2$ and
$P_0=p_0+p_1 T+p_2 T^2$ be polynomials over $N$.
For $x,y\in\mathcal B[s]$ put $r=s-c$, $f=rx-q(y)$ and $u=P_0(f)$.
Denote by $x',y'$ the images of $x,y$ under \eqref{eq:mat-change}.
Put
\[
 H_q=q_1+q_2\operatorname{Tr}(y),\qquad
 D_0=p_1+p_2\operatorname{Tr}(f),\qquad
 \rho=(H_q,r)^{\top}.
\]
Then
\begin{equation}\label{eq:mat-difference}
 \binom{\delta x'}{\delta y'}
 =
 \begin{pmatrix}1&-q_2\operatorname{Tr}(u)\\0&1\end{pmatrix}
 (I+D_0\rho\rho^\perp)
 \binom{\delta x}{\delta y}.
\end{equation}
If $H_q(c)$ is a unit of $N$, the matrix on the right admits
a factorization into elementary matrices over $N[s]$ whose
coefficients are compatible with reduction modulo every ideal of $N$.
\end{lemma}

\begin{proof}
For $z,z'\in\mathcal B[s]$ the characteristic polynomial of $z$ and
polarization give
\[
 \delta(z^2)=\operatorname{Tr}(z)\delta z,\qquad
 2\delta(zz')=\operatorname{Tr}(z)\delta z'+\operatorname{Tr}(z')\delta z.
\]
In particular, $\delta u=D_0(r\delta x-H_q\delta y)$.
Expanding \eqref{eq:mat-change} gives
\[
 y'=y-ru,\qquad x'=x-(2q_2y+q_1)u+rq_2u^2.
\]
Using the two trace identities we find
\[
 \delta y'=\delta y-r\delta u,\qquad
 \delta x'=\delta x-H_q\delta u-q_2\operatorname{Tr}(u)\delta y'.
\]
These equalities give \eqref{eq:mat-difference} without division
by two.

If $h_*=H_q(c)$ is a unit of $N$, write
$g=(H_q-h_*)/(s-c)$. We have
\begin{align*}
 \rho&=E_{12}(g)E_{21}(r/h_*)\binom{h_*}{0},\\
 I+D_0\rho\rho^\perp
 &=E_{12}(g)E_{21}(r/h_*)E_{12}(h_*^2D_0)E_{21}(-r/h_*)E_{12}(-g).
\end{align*}
As the quotient defining $g$ uses division
by a monic polynomial, all the displayed factors are compatible
with reduction modulo every ideal of $N$.
\end{proof}

\smallskip
\noindent\emph{The choice of the third section.}
Return to the embedding in Proposition~\ref{prop:end-elimination}
and the plane projection of Lemma~\ref{lem:end-projection}.
We now treat $Z\ne\varnothing$. If $Z=\varnothing$, we pass
directly to Subsection~\ref{subsec:end-inversion}, where the
correction over $\Sigma$ may still be necessary.

Let $R$ be the semilocal ring of $D$ at $Z$. Use the rings and
module of Lemma~\ref{lem:end-conductor} to put
\begin{equation}\label{eq:end-semilo}
 N_*=N\otimes_{\Bbbk[D]}R,\qquad
 \mathcal B_*=\mathcal B\otimes_N N_*,\qquad
 L_*=L\otimes_N N_*,\qquad J=\operatorname{rad}(N_*),
\end{equation}
where $\operatorname{rad}$ denotes the Jacobson radical.
We have
\begin{equation}\label{eq:mat-branches}
 J=\mathfrak a R\subset R,\qquad R/J=\Bbbk[Z].
\end{equation}
Indeed, the computation with the three axes in the proof of
Lemma~\ref{lem:end-conductor} shows that each geometric fiber of
$\nu^{-1}(Z)\to Z$ consists of the three reduced origins on the
normalized branches. Since $Z$ is finite \'etale over $\Bbbk$,
$\nu^{-1}(Z)$ is finite \'etale over $Z$. Thus its ideal in $N_*$ is $J$. After
geometric completion, a function on the three axes is a triple
of power series with equal constant terms. Since geometric
completion is faithfully flat, this gives \eqref{eq:mat-branches}.

The algebra $\mathcal B_*$ is finite locally free of rank two
and all of its closed fibers over $N_*$ are \'etale. It follows
that $\mathcal B_*$ is \'etale over $N_*$.
We use $\delta$ also for the quotient map
$\mathcal B_*[s]\to L_*[s]$. On each branch above a triple
value, we can choose the lift of the third point while leaving
the other two fixed. We use this choice to obtain $q\in \Bbbk[X_1][T]$
in \eqref{eq:mat-change}.

\begin{lemma}\label{lem:end-section}
Let $i=(s,Q,W+sV)$ satisfy the hypotheses of
Proposition~\ref{prop:end-elimination}
and suppose that the scheme $Z$ of triple values is nonempty.
Fix $X_1,\Sigma$ as in Lemma~\ref{lem:end-projection} and
$R,\mathcal B_*,N_*$ as in \eqref{eq:end-semilo}.
There is a change of coordinates $\psi_{*,s}$ of the plane over
$R[s]$ that sends the restriction of $W+sV$ to an element of
$\mathcal B_*^2\subset\mathcal B_*[s]^2$. It consists of a change
of the form
\[
 (x,y)^{\top}\longmapsto A_{\mathrm{lin}}(x,y)^{\top}+b_0(s),
 \qquad A_{\mathrm{lin}}\in\operatorname{SL}_2(R),\quad b_0(s)\in R[s]^2,
\]
followed by \eqref{eq:mat-change} with $c\in R$, $P_0\in R[T]$
of degree at most two and
\[
 q(T)=\widehat q_2 T^2+\widehat q_1 T,\qquad \widehat q_2,\widehat q_1\in \Bbbk[X_1],
\]
where we use the images of the coefficients in $R$. We can
choose these polynomials so that
\begin{equation}\label{eq:end-q-sigma}
             \widehat q_2=0,\qquad \widehat q_1=1\qquad\text{on }\Sigma .
\end{equation}
For $(x,y)^\top=A_{\mathrm{lin}}(W+sV)+b_0(s)$ the element
$f=(s-c)x-q(y)$ belongs to $\mathcal B_*$ and separates
the two points of each geometric closed fiber of
$\operatorname{Spec}\mathcal B_*\to\operatorname{Spec}N_*$.
\end{lemma}

\begin{proof}
Choose $\gamma\in \Bbbk^2$ so that no two values of $V+\gamma$
over any geometric triple value sum to zero.
In characteristic two we can take $\gamma=0$, since the three
values are distinct. Otherwise each pair excludes only one
choice over $\overline{\Bbbk}$. Add $s\gamma$ to $(x,y)^\top$ by two
shears. On the embedding this replaces $W+sV$ by
$W+s(V+\gamma)$ and leaves $v=\delta V$ unchanged.

We apply Lemma~\ref{lem:end-three} to
$C=\mathcal B_*\times N_*$. On the first factor take the
restrictions of $V+\gamma,W$ from $\A^2_{\Bbbk}$. To specify the residues
on the second factor, use the isomorphism
\[
 \Bbbk[Q^{-1}(Z)]\otimes_{\Bbbk[Z]}(N_*/J)
     \ \simeq\ (\mathcal B_*/J\mathcal B_*)\times(N_*/J).
\]
Indeed, $\widetilde E\to E\hookrightarrow\A^2_{\Bbbk}$ and $\pi$
give a morphism
\[
 \operatorname{Spec}(\mathcal B_*/J\mathcal B_*)
 \longrightarrow Q^{-1}(Z)\times_Z\operatorname{Spec}(N_*/J).
\]
On each geometric fiber it includes the two points corresponding
to the branch in the set of three preimages. Both schemes are
finite \'etale over $N_*/J$, so this is an open and closed
immersion. Its complement is finite \'etale of degree one
and hence isomorphic to $\operatorname{Spec}(N_*/J)$. Lift the values of $V+\gamma,W$ on the complement
arbitrarily to $N_*^2$ and denote the two columns in $C^2$ by
$V_C,W_C$. The three geometric values of $V_C$ on each closed
fiber are noncollinear by the hypothesis on $Q$ in
Proposition~\ref{prop:end-elimination}. For each geometric value of $s$, the three values of
$W+sV$ above a triple value of $Q$ are pairwise distinct,
since $i=(s,Q,W+sV)$ is the embedding of
Proposition~\ref{prop:end-elimination}.
The values of $W_C+sV_C$ are obtained by adding $s\gamma$
to all three, so they too are pairwise distinct.

\emph{The two coefficients of $q$.}
In Lemma~\ref{lem:end-three} choose $\ell=(\alpha,\beta)$ over $\Bbbk$ so that the three values $b_i$
of $b=\ell(V_C)$ also satisfy $b_i+b_j\ne0$ for $i\ne j$.
By the choice of $\gamma$ this excludes only finitely many
additional lines in the space of linear forms. Put $a=\ell(W_C)$
and take $\ell_1,d_*,\lambda$ from \eqref{eq:end-three-coeff}
for these columns. Thus
\[
 b^2=d_*+\ell_1(V_C),\qquad
 z=\det\begin{pmatrix}\ell_1\\ \ell\end{pmatrix},\qquad
 q_2=1/z,\qquad q_1=\lambda/z.
\]
By parts~(\ref{lem:end-projection:1}) and~(\ref{lem:end-projection:2})
of Lemma~\ref{lem:end-projection}, $X_1$ separates the geometric
points of $Z$ and its values on $Z$ and $\Sigma$ are disjoint.
Since $Z$ is finite \'etale, $\Bbbk[X_1]\to \Bbbk[Z]$ is surjective. By the Chinese remainder
theorem we can choose $\widehat q_i\in \Bbbk[X_1]$ satisfying
\eqref{eq:end-q-sigma} and reducing to $q_i$ modulo $J$ for
$i=1,2$. We shall change the lifts on the second factor of $C$
so that the recomputed $q_i$ equal the images of $\widehat q_i$
in $N_*$.

Let $\theta,\mu\colon C\to N_*$ extract the coefficients of
$b^2,b$, respectively, in the basis $1,b,b^2$. For the idempotent
$\epsilon=(0,1)$ of $C$, both $\theta(\epsilon)$ and
$\mu(\epsilon)$ are units. Indeed, on a geometric closed fiber,
labeling the auxiliary point by $3$, we have
\[
 \epsilon=\frac{(b-b_1)(b-b_2)}{(b_3-b_1)(b_3-b_2)}.
\]
The $b_i$ are distinct and $b_1+b_2\ne0$.

Put $u_0=(\beta,-\alpha)^{\top}$. We have $\ell(u_0)=0$
and $\ell_1(u_0)=z$. Applying $\theta$ to $\ell(V_C)=b$ and
$\ell_1(V_C)=b^2-d_*$ gives $\theta(V_C)=q_2u_0$. Replace
\[
 V_C\quad\text{by}\quad
 V_C+\epsilon\,\frac{\widehat q_2-q_2}{\theta(\epsilon)}\,u_0 .
\]
This leaves $b$ and hence $\theta,\mu$ unchanged. The coefficient
of $\epsilon u_0$ lies in $J$, so all basis expansions are
unchanged modulo $J$. Recomputing $\ell_1,z$ from the new column,
we see from the identity for $\theta(V_C)$ that the new quadratic
coefficient is $\widehat q_2$.

Applying $\mu$ to the second identity in \eqref{eq:end-three-coeff}
for the modified columns gives the linear coefficient
\[
 q_1=\frac{\mu(\ell_1(W_C)-2ab)}{z}.
\]
Replacing $W_C$ by $W_C+\epsilon\,t_0u_0$ for $t_0\in J$ fixes
$a$ and adds $\mu(\epsilon)t_0$ to $q_1$, since $\ell_1(u_0)=z$.
We can therefore take $t_0=(\widehat q_1-q_1)/\mu(\epsilon)\in J$.
The linear coefficient is then $\widehat q_1$, while the quadratic
coefficient and the residues of the columns are unchanged.

Neither adjustment changes the columns on $\mathcal B_*$.
The conditions on $\ell$ concern only the geometric closed fibers
and are unchanged. Apply Lemma~\ref{lem:end-three} with this
$\ell$ and the adjusted lifts, then restrict to $\mathcal B_*$.
Since the initial translation precedes the linear change,
replace the vector $b_0(s)$ of Lemma~\ref{lem:end-three} by
$b_0(s)+sA_{\mathrm{lin}}\gamma$. With this translation vector
the two changes in the statement give $\psi_{*,s}$.
\end{proof}

\smallskip
\noindent\emph{Factorization into shears at the triple values.}
To factor the change \eqref{eq:mat-change} into shears, we
shall use two restrictions on its coefficients. Those of $q$
belong to $\Bbbk[X_1]$ and those of $P_0$ belong to the vector space
$\mathcal V$ in \eqref{eq:end-jets}. We apply the Second Commutator
Formula of Berson, van den Essen and Wright \cite[Lemma~3.16]{BEW}.
For a related commutator construction see Miasnikov and Shestakov
\cite[\S3]{MS}.

\begin{lemma}\label{lem:end-commutator}
Let $\Bbbk$ be a field and $P=\Bbbk[X_1,X_2,X_3]$. Take $c\in P$,
$q\in \Bbbk[X_1][T]$ and $P_0\in P[T]$ with every coefficient of
$P_0$ in $\Bbbk[X_1]+X_2\Bbbk[X_1]+X_3\Bbbk[X_1]$.
The change \eqref{eq:mat-change} with $r=s-c$ fixes
$s,X_1,X_2,X_3$ and is a composition of linear changes of
coordinates and shears over $\Bbbk$ in the six variables
$(s,X_1,X_2,X_3,x,y)$. The same holds for
its specialization at $s=0$ extended by the identity on $s$.
\end{lemma}

\begin{proof}
For $F\in P[T]$ write $\Psi_F$ for the change
\eqref{eq:mat-change} with $P_0=F$.
If an auxiliary coordinate $z$ occurs in none of $r,q,F$, apply
\cite[Lemma~3.16]{BEW} after inverting $r$, with the polynomials
$q(T)/r$, $F(rT)$ and scalar $-r$. Explicitly, let $A,B$ be
the changes
\begin{align*}
 A(x,y,z)&=\left(x+\frac{q(y-rz)-q(y)}r,y-rz,z\right),\\
 B(x,y,z)&=(x,y,z+F(rx-q(y))).
\end{align*}
Both fix $rx-q(y)$, and
$A\circ B\circ A^{-1}\circ B^{-1}$ acts by $\Psi_F$ on $x,y$
and fixes $z$. In fact $A$ is a composition of two shears
and $B$ is a shear before localization. Taking $r$ indeterminate
first proves the identity under every specialization.

Conjugate by the shear $s\mapsto s-c$ to reduce to $r=s$.
Write $P_0=P_{12}+P_{13}$ with $P_{1i}\in \Bbbk[X_1,X_i][T]$.
Since $\Psi_F$ fixes $rx-q(y)$, we have
$\Psi_{P_0}=\Psi_{P_{12}}\circ\Psi_{P_{13}}$. Use $z=X_3$ for the
first factor and $z=X_2$ for the second. For the specialization
$r=-c$ use $z=s$ for the entire polynomial $P_0$.
\end{proof}

In the remainder of the proof of Proposition~\ref{prop:end-elimination}
put $P=\Bbbk[X_1,X_2,X_3]$. Let $\psi_s$ be an automorphism of
$\A^2_{P[s]}$ with coordinates $x,y$. To form $\psi_s(W+sV)$,
substitute $Q$ for
$(X_1,X_2,X_3)$ in its coefficients and $W+sV$ for
$(x,y)^\top$. Write $\psi_0$ for the specialization of $\psi_s$
at $s=0$, extended by the identity on $s$.

\begin{lemma}\label{lem:end-correction}
Let $i=(s,Q,W+sV)$ satisfy the hypotheses of
Proposition~\ref{prop:end-elimination}
and suppose $Z\ne\varnothing$. Fix coordinates as in
Lemma~\ref{lem:end-projection}, put $P=\Bbbk[X_1,X_2,X_3]$ and
choose $d$ as in \eqref{eq:end-order}. Use $N,L,\delta$ from
Lemma~\ref{lem:end-conductor} and $N_*,L_*,J$ from
\eqref{eq:end-semilo}. Set $h=\delta W$ and $v=\delta V$.
There exists a change $\psi_s$ of the coordinates $x,y$
over $P[s]$ such that both $\psi_s$
and $\psi_0$ are compositions of linear changes of coordinates
and shears over $\Bbbk$ in the six variables $(s,X_1,X_2,X_3,x,y)$.
For this choice of $\psi_s$ there are matrices
$A(s)\in\operatorname{SL}_2(N[s])$ and
$A_*(s)\in\operatorname{SL}_2(N_*[s])$ satisfying
\begin{align*}
 \delta\bigl(\psi_s(W+sV)\bigr)&=A(s)(h+sv)
                        &&\text{in } L[s]^{\oplus 2},\\
 A_*(s)(h+sv)&=A_*(0)h &&\text{in } L_*[s]^{\oplus 2} .
\end{align*}
Write $A(s)$ also for its image over $N_*[s]$.
The matrix $A_*(s)$ is constructed separately from $\psi_{*,s}$ of Lemma~\ref{lem:end-section}.
The matrices admit the following factorizations.
\begin{enumerate}
\item\label{lem:end-correction:1} Over $N[s]$ the matrix $A(s)$ is a product of matrices
$I+a uu^\perp$ with $a\in N[s]$ and $u\in N[s]^2$.
\item\label{lem:end-correction:2} Over $N_*[s]$ there are factorizations
\[
 A(s)=\prod_{j=1}^l e_j(a_j),\qquad
 A_*(s)=\prod_{j=1}^l e_j(b_j),\qquad
 e_j\in\{E_{12},E_{21}\},\quad a_j-b_j\in J^{3d}[s].
\]
\item\label{lem:end-correction:3} If $\Sigma\ne\varnothing$, let
$N_\Sigma$ be the semilocal ring of $\widetilde D$ over $\Sigma$
for the projection $\nu'=p\circ\nu$. Then $A(s)$ is a product of
elementary matrices over $N_\Sigma[s]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $\psi_{*,s}$ and its coefficients as in
Lemma~\ref{lem:end-section}. Regard the coefficients in $R$
as elements of $N_*$. Apply Lemma~\ref{lem:end-difference}
over $N_*$ with the algebra $\mathcal B_*$ and the two entries
of $A_{\mathrm{lin}}(W+sV)+b_0(s)$.
The class of each entry of $b_0(s)$ is zero.
Let $A_*(s)$ be the product of the matrix in
\eqref{eq:mat-difference} and $A_{\mathrm{lin}}$, in that order.
Since $\psi_{*,s}(W+sV)$ belongs to $\mathcal B_*^2$, it equals
$\psi_{*,0}(W)$. Thus
\begin{equation}\label{eq:mat-exact}
 \delta\bigl(\psi_{*,s}(W+sV)\bigr)
             = A_*(s)(h+sv)=A_*(0)h.
\end{equation}

\emph{Lifting the coefficients.}
Over a semilocal ring every $2\times2$ matrix of determinant
one is a product of elementary matrices. Indeed, by the Chinese
remainder theorem we can add a multiple of the second row to the
first to make the first pivot a unit. Gaussian elimination and
\eqref{eq:diag-factor} then give the factorization.

Factor $A_{\mathrm{lin}}$ over $R$ in this way. Lift the coefficients of
the elementary factors and $c$ modulo $J^{3d}$ to $P$, and lift
$b_0(s)$ modulo $J^{3d}[s]$ to $P[s]^2$.
In fact $\mathfrak a R=J$ by \eqref{eq:mat-branches} and
\[
                    R/J^{3d}=\Bbbk[D]/\mathfrak a^{3d} ,
\]
since the quotient is supported on $Z$. Use the polynomials
$\widehat q_1,\widehat q_2$ of Lemma~\ref{lem:end-section} for the
coefficients of $q$. By \eqref{eq:end-jets} we can lift each
coefficient of $P_0$ modulo $J^{3d}$ in $\mathcal V$.

Use these lifts in the first change of coordinates and in
\eqref{eq:mat-change} to define $\psi_s$. Each lifted elementary
factor acts by a shear. Adding the lift of $b_0(s)$ takes two
shears. The same holds after specialization at $s=0$.
The proof of Lemma~\ref{lem:end-commutator} expresses the remaining
change and its specialization as compositions of shears.
In the lifted formulas substitute $Q$ for $(X_1,X_2,X_3)$
and pull back the two entries of the affine change evaluated
at $W+sV$ to $\widetilde E$. Apply \eqref{eq:mat-difference}
over $N$ with the algebra $\mathcal B$. Define $A(s)$ as the
product of the matrix in that formula and the restriction
of the lifted $A_{\mathrm{lin}}$ to $\widetilde D$, in that
order. This gives the difference formula for $\psi_s$. Since elementary matrices have
the form $I+a uu^\perp$, \eqref{eq:mat-difference} gives
(\ref{lem:end-correction:1}).

\emph{The two sets of exceptional values.}
On a geometric closed fiber of $\mathcal B_*$ over $N_*$
let $y_1,y_2$ be the two values of the second entry of
$A_{\mathrm{lin}}(W+sV)+b_0(s)$. In the notation of
Lemma~\ref{lem:end-difference},
\[
 (y_1(c)-y_2(c))H_q(c)
       =q(y_1(c))-q(y_2(c))\ne0 .
\]
Indeed, at $s=c$ the two values of $f=-q(y)$ are distinct by
Lemma~\ref{lem:end-section}. Thus $H_q(c)$ is a unit of $N_*$.
For the lifted change, compute $H_q(c)$ using the lifted $c$
and the second entry of the lifted affine change at $W+sV$.
Its residue modulo $J$ is unchanged, so it too is a unit of $N_*$.
In what follows $H_q(c)$ refers to the lifted change.
The elementary factors in Lemma~\ref{lem:end-difference} are
compatible with reduction modulo $J^{3d}$, which proves~(\ref{lem:end-correction:2}).
Above $\Sigma$, \eqref{eq:end-q-sigma} gives $H_q(c)=1$ in each
residue field. Thus $H_q(c)$ is a unit of $N_\Sigma$, and the
same factorization proves~(\ref{lem:end-correction:3}).
\end{proof}

\subsection{Descent and lifting of the matrix, elimination of \texorpdfstring{$st$ and $sw$}{st and sw}, and reduction to \texorpdfstring{$(2,5)$}{(2,5)}}\label{subsec:end-inversion}

If $Z\ne\varnothing$, use $\psi_s,A(s),A_*(s)$ from
Lemma~\ref{lem:end-correction}. If $Z=\varnothing$, put
$\psi_s=\mathrm{id}$ and $A(s)=I$. In both cases we have
$\delta(\psi_s(W+sV))=A(s)(h+sv)$.

By \eqref{eq:mat-T}, $T(s)$ takes $h+sv$ to $h$. We may therefore
multiply $T(s)$ on the left by any matrix fixing $h$. We use this
freedom to arrange the congruences at the triple values. For
$\lambda(s)\in sN[s]$ put
\begin{equation}\label{eq:end-matrix}
 U(s)=I+\lambda(s)\frac{hh^\perp}{\det(v,h)},\qquad
 M(s)=A(0)U(s)T(s)A(s)^{-1}.
\end{equation}
Changing a local basis of $L$ multiplies the numerator and
denominator of the quotient by the same unit. Both matrices
belong to $\operatorname{SL}_2(N[s])$.
Since $U(0)=T(0)=I$ and $U(s)h=h$, we have
\begin{equation}\label{eq:end-matrix-action}
 M(0)=I,\qquad M(s)A(s)(h+sv)=A(0)h .
\end{equation}

\begin{lemma}\label{lem:end-matrix}
Let $i=(s,Q,W+sV)$ satisfy the hypotheses of
Proposition~\ref{prop:end-elimination}.
Suppose $D\ne\varnothing$ and choose a projection as in
Lemma~\ref{lem:end-projection} and $d$ as in \eqref{eq:end-order}.
Use $N,\delta$ from Lemma~\ref{lem:end-conductor} and put
$h=\delta W$, $v=\delta V$. If $Z\ne\varnothing$, take
$N_*,J$ from \eqref{eq:end-semilo} and $A(s),A_*(s)$ satisfying
Lemma~\ref{lem:end-correction}. Otherwise put $A(s)=I$.
There is a choice of $\lambda(s)\in sN[s]$, with $\lambda=0$ if
$Z=\varnothing$, so that $M(s)$ in \eqref{eq:end-matrix} has
the following properties.
\begin{enumerate}
\item\label{lem:end-matrix:1} If $Z\ne\varnothing$, the matrices $M(s)$ and $I$ have
factorizations over $N_*[s]$ into elementary matrices of the same
types in the same order, with corresponding coefficients congruent
modulo $J^{3d}[s]$.
\item\label{lem:end-matrix:2} If $\Sigma\ne\varnothing$, then
$M(s)$ is a product of elementary matrices over $N_\Sigma[s]$,
where $N_\Sigma$ is the semilocal ring of $\widetilde D$ at
$(\nu')^{-1}(\Sigma)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Over any semilocalization of $N$ at finitely many closed points,
choose a basis of $L$ after extension of scalars. In this basis
$\Delta=\det(v,h)$ is a unit. The matrix $G_0$ with columns
$h,-v/\Delta$ has determinant one, and
\[
 G_0^{-1}U(s)G_0=E_{12}\bigl(\lambda(s)/\Delta\bigr),\qquad
 G_0^{-1}T(s)G_0=E_{21}(s\Delta).
\]
Since the coefficient ring is semilocal, we can factor $G_0$
into elementary matrices as in the proof of
Lemma~\ref{lem:end-correction}, using \eqref{eq:diag-factor}.

Suppose $Z\ne\varnothing$. Over $N_*[s]$ put
\[
 U_*(s)=A_*(0)^{-1}A_*(s)T(s)^{-1}.
\]
By \eqref{eq:mat-T} and the identity for $A_*$ in
Lemma~\ref{lem:end-correction}, proved in \eqref{eq:mat-exact},
we have
$T(s)^{-1}h=h+sv$ and $A_*(s)(h+sv)=A_*(0)h$, so $U_*(s)$
fixes $h$. Thus $G_0^{-1}U_*(s)G_0$ fixes the
first basis vector and has determinant one. It equals
$E_{12}(\lambda_*(s)/\Delta)$ for some $\lambda_*(s)\in sN_*[s]$,
since $U_*(0)=I$. Choose $\lambda(s)\in sN[s]$ congruent to
$\lambda_*(s)$ modulo $J^{3d}[s]$ by the Chinese remainder theorem
on $\widetilde D$.

Compare \eqref{eq:end-matrix} with
\[
 I=A_*(0)U_*(s)T(s)A_*(s)^{-1}.
\]
For $U$ and $U_*$ use the same elementary factorization of $G_0$
in the two conjugations. The coefficients in the middle factors
differ by $(\lambda-\lambda_*)/\Delta$. For $T$ use the same
factorization in both products. The comparison for $A(s)$ and
$A_*(s)$ in part~(\ref{lem:end-correction:2}) of
Lemma~\ref{lem:end-correction} also holds upon setting
$s=0$ or taking inverses. This proves~(\ref{lem:end-matrix:1}).

If $Z=\varnothing$, take $\lambda=0$, so $M=T$. In either case
the formulas with $G_0$ give elementary factorizations of $U$ and
$T$ over $N_\Sigma[s]$ when $\Sigma\ne\varnothing$. For $A(s)$
we have such a factorization by part~(\ref{lem:end-correction:3})
of Lemma~\ref{lem:end-correction} if $Z\ne\varnothing$, and otherwise $A(s)=I$. This proves~(\ref{lem:end-matrix:2}).
\end{proof}

Fix $M(s)$ as in Lemma~\ref{lem:end-matrix}. We want to lift a
matrix from the plane curve $D'$ so that $X_3$ is available for
the factorization into shears. The points of $\widetilde D$
identified by the projection over $\Sigma$ are still distinct on
$D$. We use the restriction homomorphisms in the diagram
\[
 \begin{tikzcd}[column sep=large,row sep=large]
 \Bbbk[X_1,X_2,s] \arrow[r,hook] \arrow[d,two heads] &
 P[s] \arrow[d,two heads] \\
 \Bbbk[D'][s] \arrow[r,hook,"p^*"'] &
 \Bbbk[D][s] \arrow[r,hook,"\nu^*"'] & N[s].
 \end{tikzcd}
\]
The surjection $P[s]\to \Bbbk[D][s]$ allows us to correct $M(s)$
above $\Sigma$ by a product of elementary matrices. Once the
corrected matrix descends to $D'$, we lift it through
$\Bbbk[X_1,X_2,s]\to \Bbbk[D'][s]$.

\begin{lemma}\label{lem:end-lift}
Let $i=(s,Q,W+sV)$ satisfy the hypotheses of
Proposition~\ref{prop:end-elimination}
with $D\ne\varnothing$. Use coordinates $X_1,X_2,X_3$ as in
Lemma~\ref{lem:end-projection} and put $P=\Bbbk[X_1,X_2,X_3]$.
With $N$ as in Lemma~\ref{lem:end-conductor}, let
$M(s)\in\operatorname{SL}_2(N[s])$ be of the form
\eqref{eq:end-matrix}, with $A(s)$ and $\lambda(s)$
chosen as in Lemma~\ref{lem:end-matrix}.
There is a matrix $\widehat M(s)\in\operatorname{SL}_2(P[s])$
whose restriction to $\widetilde D$ is $M(s)$ and whose action
on the column $(x,y)^{\top}$, fixing $s,X_1,X_2,X_3$,
is a composition of linear automorphisms and shears
of $\A^6_{\Bbbk}$ over $\Bbbk$.
\end{lemma}

\begin{proof}
\emph{The correction over $\Sigma$.}
Fix the integer $d$ in \eqref{eq:end-order} used in
Lemma~\ref{lem:end-matrix} to choose $M(s)$.
If $\Sigma\ne\varnothing$, choose a factorization
\[
 M(s)=\prod_{j=1}^r e_j(b_j(s)),\qquad
 e_j\in\{E_{12},E_{21}\},\quad b_j(s)\in N_\Sigma[s],
\]
as in Lemma~\ref{lem:end-matrix}(\ref{lem:end-matrix:2}).
For each $j$ choose $\widehat b_j(s)\in P[s]$ whose restriction
to $\widetilde D$ satisfies, for every closed point
$a\in\Sigma\cup p(Z)$,
\[
 \widehat b_j(s)\equiv
 \begin{cases}
 b_j(s)&\text{if }a\in\Sigma,\\
 0&\text{if }a\in p(Z)
 \end{cases}
 \pmod{J_a^{3d}[s]} .
\]
Indeed, $\nu$ is an isomorphism over $D\setminus Z$.
Thus over $\Sigma$ the classes of the coefficients of $b_j(s)$
modulo the $(3d)$th powers of the maximal ideals are classes in
the corresponding quotients of $\Bbbk[D]$. At every point of $Z$
take zero in the analogous quotient. The Chinese remainder theorem
on $D$ and the surjection $P\twoheadrightarrow \Bbbk[D]$ give the lifts.

Write $\widehat B(s)=\prod_{j=1}^r e_j(\widehat b_j(s))$ and
put $C(s)=\widehat B(s)\widehat B(0)^{-1}$. If $\Sigma=\varnothing$,
take $C(s)=I$. Restricting $C$ to $\widetilde D$, put
\[
 M_1(s)=C(s)^{-1}M(s).
\]
Then $M_1(0)=I$.

\emph{Descent to the plane curve.}
At $a\in\Sigma$ use the chosen factorization of $M(s)$ to
compare the elementary products over $N_a[s]$
\[
 M_1(s)=\widehat B(0)\widehat B(s)^{-1}M(s),\qquad
 I=M(0)M(s)^{-1}M(s).
\]
The second equality holds since $M(0)=I$.
Corresponding coefficients agree modulo $J_a^{3d}[s]$.

For $a\in p(Z)$ the only point of $D$ over $a$ is a triple
value by part~(\ref{lem:end-projection:1}) of
Lemma~\ref{lem:end-projection}. Hence $N_a$ is the
semilocal ring of $\widetilde D$
at the branches over that value, and $JN_a=J_a$. Use the
factorizations of $M$ and $I$ in Lemma~\ref{lem:end-matrix}(\ref{lem:end-matrix:1}),
prepending the factors of $C^{-1}$ to the first and factors
of the same types with zero coefficients to the second.
This gives the same congruences at $a$.

In particular, $M_1(s)\equiv I$ modulo $J_a^{3d}[s]$ at every
$a\in p(Z)\cup\Sigma$. By \eqref{eq:end-order} we have
$J_a^{3d}\subset J_a^d\subset\OO_{D',a}$. Since $\nu'$ is an
isomorphism elsewhere, the coefficients of $M_1$ belong to $\Bbbk[D']$.
In the product of semilocal Dedekind domains
$N_a$, the ideal $J_a^d$ contains a nonzerodivisor, and
$(J_a^d)^3=J_a^{3d}$. Thus the comparisons of factors
give condition~(\ref{lem:matrixlift:2}) of Lemma~\ref{lem:matrixlift} at all these
points.

For each remaining closed point $a$ of $D'$, the morphism
$\nu'$ is an isomorphism near $a$. Choose a basis of $L$
at the unique point of $\widetilde D$ above $a$.
By \eqref{eq:mat-T} and \eqref{eq:end-matrix}, $T$ and
$U$ have the form $I+b uu^\perp$. If $Z\ne\varnothing$,
part~(\ref{lem:end-correction:1}) of Lemma~\ref{lem:end-correction}
expresses $A$ as a product of such matrices. Otherwise $A=I$. The same form includes all elementary
factors of $C$ and is preserved under inversion, since
$(uu^\perp)^2=0$. Hence $M_1$ satisfies condition~(\ref{lem:matrixlift:1})
of Lemma~\ref{lem:matrixlift} there.

\emph{The action in six coordinates.}
Applying Lemma~\ref{lem:matrixlift} to
$\Bbbk[X_1,X_2]\twoheadrightarrow \Bbbk[D']$ gives a lift
$P_1(s)\in\operatorname{SL}_2(\Bbbk[X_1,X_2,s])$ of $M_1(s)$.
By Suslin's theorem \cite[Corollary~6.7]{Suslin}, the matrix
\[
 \operatorname{diag}(P_1(s),1)
 \in\operatorname{SL}_3(\Bbbk[X_1,X_2,s])
\]
is a product of elementary matrices. Let these matrices act on
$(x,y,X_3)^{\top}$. Each adds to one coordinate a multiple
of another with coefficient in $\Bbbk[X_1,X_2,s]$, hence acts by
a shear. Their product restores $X_3$ identically. We can now
apply $C(s)$ to $(x,y)^{\top}$ by shears with $X_3$ fixed.
The composite acts by $\widehat M(s)=C(s)P_1(s)$, whose
restriction to $\widetilde D$ is $C(s)M_1(s)=M(s)$.
\end{proof}

\Needspace{9\baselineskip}
\begin{proof}[Proof of Proposition~\ref{prop:end-elimination}]
If $D=\varnothing$, then $\Bbbk[t,w]=\Bbbk[S]$ by
\eqref{eq:end-descent} and two shears subtract $sV$.
Otherwise choose coordinates as in Lemma~\ref{lem:end-projection}.
For $Z\ne\varnothing$ take $\psi_s,A(s),A_*(s)$ from
Lemma~\ref{lem:end-correction}. For $Z=\varnothing$ take
$\psi_s=\mathrm{id}$ and $A(s)=I$. Choose $M(s)$ by
Lemma~\ref{lem:end-matrix} and its lift $\widehat M(s)$ by
Lemma~\ref{lem:end-lift}. Put
\[
 W'=\widehat M(s)\big|_{(X_1,X_2,X_3)=Q}\,\psi_s(W+sV).
\]
Since $\widehat M(s)$ restricts to $M(s)$ on $\widetilde D$,
\eqref{eq:end-matrix-action} gives
\[
 \delta W'=M(s)A(s)(h+sv)=A(0)h=\delta\bigl(\psi_0(W)\bigr).
\]
For $Z\ne\varnothing$, the last equality follows by setting
$s=0$ in the formula for $\delta(\psi_s(W+sV))$ in
Lemma~\ref{lem:end-correction}. For $Z=\varnothing$, it follows
from $\psi_0=\mathrm{id}$ and $A(0)=I$.
By \eqref{eq:end-descent} the entries of $W'-\psi_0(W)$
belong to $\Bbbk[S][s]$. Lift them to $P[s]$ and subtract them by
two shears. Applying $\psi_0^{-1}$ gives $W$.

The composite of $\psi_s$, the action of $\widehat M(s)$, the
two subtractions and $\psi_0^{-1}$ fixes $s,X_1,X_2,X_3$.
Lemma~\ref{lem:end-lift} expresses the action of $\widehat M(s)$
as a composition of linear changes of coordinates and shears
over $\Bbbk$. The same holds for $\psi_s$ and $\psi_0^{-1}$ by
Lemma~\ref{lem:end-correction} when $Z\ne\varnothing$.
Otherwise both are the identity. The two subtractions are shears.
To obtain $\Phi$ in the original coordinates, first make the
linear change of the three middle coordinates used for the
projection, then apply this composite and finally undo the
linear change.
\end{proof}

\Needspace{8\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:infinite} for $(n,m)=(3,6)$]
Let $i\colon\A^3_{\Bbbk}\hookrightarrow\A^6_{\Bbbk}$ be the given embedding.
By Proposition~\ref{normal} there are changes of coordinates
$\alpha$ on $\A^3_{\Bbbk}$ and $\beta$ on $\A^6_{\Bbbk}$ such that
$\beta\circ i\circ\alpha$ has the form \eqref{eq:end-form}.
Both are compositions of linear changes and shears over $\Bbbk$.
By Proposition~\ref{prop:end-elimination} a composition $\Phi$
of linear changes and shears over $\Bbbk$ takes this map to $(s,Q,W)$.

Restricting to $s=0$ gives an embedding
$(Q,W)\colon\A^2_{\Bbbk}\hookrightarrow\A^5_{\Bbbk}$. By the case
$m=2n+1$ proved in Subsection~\ref{sec:infinite}, a composition $\tau$
of linear changes of coordinates and shears of $\A^5_{\Bbbk}$ over $\Bbbk$
takes $(Q,W)$ to
$(t,w,0,0,0)$. Thus for the
standard embedding $j\colon\A^3_{\Bbbk}\hookrightarrow\A^6_{\Bbbk}$ we have
\[
 (\mathrm{id}_{\A^1}\times\tau)\circ\Phi\circ\beta\circ i\circ\alpha=j .
\]
Since $j\circ\alpha=(\alpha\times\mathrm{id}_{\A^3})\circ j$,
postcomposing $(\mathrm{id}_{\A^1}\times\tau)\circ\Phi\circ\beta$
with $\alpha\times\mathrm{id}_{\A^3}$ takes $i$ to $j$. Extending
a linear change or a shear by the identity gives a linear change
or a shear, respectively. This proves the theorem.
\end{proof}

\section{Rectifications of \texorpdfstring{$\A^1\hookrightarrow\A^3$}{A¹ into A³} over \texorpdfstring{$\overline{\FF}_p$}{an algebraic closure of a finite field}}
\label{sec:finite}

Let $\Bbbk=\overline{\FF}_p$, and let $t$ be the coordinate on $\A^1_{\Bbbk}$.
To prove Theorem~\ref{thm:finite}, we shall choose coordinates on
$\A^3_{\Bbbk}$ in which the projection of the embedded line to the first
two coordinates has only ordinary nodes. If Frobenius permutes the
nodes transitively, an equality of differences at one node gives
the corresponding equality at every node. Lemma~\ref{lem:line-parameter}
uses this observation to recover $t$. We construct a pencil of plane
projections in Lemma~\ref{lem:line-pencil} and select a member over a
finite subfield in Lemma~\ref{lem:line-arithmetic}.

\subsection{Recovering the parameter at the nodes}

Let $(F,h)\colon\A^1_{\Bbbk}\to\A^2_{\Bbbk}$ be finite and birational onto its
image. We call the image a nodal curve if its only singularities
are ordinary nodes. Equivalently, $(F,h)$ is unramified and every
multiple geometric fiber consists of two points at which the
images of the differentials are distinct lines in the tangent space
of the plane. At each node choose an ordering
$(u,v)$ of its preimages and write $\Delta f=f(u)-f(v)$ for
$f\in \Bbbk[t]$, using this ordering for all the differences.
For a nodal image we have
\begin{equation}\label{eq:line-descent}
 f\in (F,h)^*\Bbbk[\A^2]\quad\Longleftrightarrow\quad
 \Delta f=0\text{ at every node}.
\end{equation}
Indeed, in the completed local ring of a node a function on
the normalization descends precisely when its two constant
terms agree. Away from the nodes the normalization is an
isomorphism. Since completion of a Noetherian local ring is faithfully
flat, these local conditions give \eqref{eq:line-descent}.

\begin{lemma}\label{lem:line-parameter}
Let $\Bbbk=\overline{\FF}_p$ and let $F,h,y\in\FF_q[t]$ for a finite
subfield $\FF_q\subset \Bbbk$. Suppose $(F,h,y)\colon\A^1_{\Bbbk}\to\A^3_{\Bbbk}$
is an embedding and $(F,h)$ is finite and birational onto a nodal
curve with $N>0$ nodes. Assume that the nodes form a single orbit
under $q$-power Frobenius. Let $\alpha\in\FF_q$ satisfy
$h-t\in(F-\alpha)\Bbbk[t]$. If the first coordinate $x$ of one node is
different from $\alpha$ and the class of $x-\alpha$ generates
$\FF_{q^N}^{\times}/\FF_q^{\times}$, then the embedding is
rectifiable over $\Bbbk$.
\end{lemma}

\begin{proof}
At the chosen node $\Delta y\ne0$ since $(F,h,y)$ is an embedding.
The ratio $\Delta t/\Delta y$ is nonzero and unchanged on reversing
the ordering. Since the $N$th power of Frobenius preserves the unordered
pair, this ratio belongs to $\FF_{q^N}^{\times}$. Write it as
$c(x-\alpha)^e$ with $c\in\FF_q^{\times}$ and $e\ge1$. The same
equality holds at every node, with $x$ replaced by its first
coordinate, since Frobenius fixes $F,h,y,c,\alpha$.
By \eqref{eq:line-descent} we can therefore choose
$D(X,Z)\in \Bbbk[X,Z]$ such that
\[
 D(F,h)=\frac{t-h}{F-\alpha}-c(F-\alpha)^{e-1}y.
\]
Put $a(X)=c(X-\alpha)^e$ and $B(X,Z)=Z+(X-\alpha)D(X,Z)$.
Then
\[
 t=B(F,h)+a(F)y,\qquad B(X,Z)\equiv Z\pmod{X-\alpha}.
\]
Modulo $a$ the polynomial $B(X,Z)-Z$ is nilpotent, so $B$ is a
coordinate in $(\Bbbk[X]/(a))[Z]$ by Nagata's criterion. Since $a\ne0$,
the Russell--Sathaye criterion makes $B(X,Z)+a(X)Y$ a
$\Bbbk[X]$-coordinate of $\Bbbk[X][Y,Z]$ \cite[Theorems~1 and~2]{Edo}.
In the order $(X,Y,Z)=(F,y,h)$ this coordinate restricts to $t$.
After moving it to the first position, two shears subtract the
other two components as functions of $t$.
\end{proof}

\subsection{The first projection and its monodromy}

We apply Lemma~\ref{lem:line-monodromy} first to $F$ on
$\PP^1_{\Bbbk}$ in the proof of Lemma~\ref{lem:line-first} and then
to $\pi$ on the curve of unordered pairs in the proof of
Lemma~\ref{lem:line-branching}.

\begin{lemma}\label{lem:line-monodromy}
Let $\Bbbk$ be an algebraically closed field, $C$ a smooth projective
integral curve over $\Bbbk$, and $U\subset C$ a nonempty open subset.
Let $\Omega$ be an affine space over $\Bbbk$ and let $f$ be a regular
function on $\Omega\times U$, affine linear in the coordinates of
$\Omega$. Write $f_\omega=f(\omega,-)$. For all distinct
$P,Q\in U(\Bbbk)$ assume that the evaluation
\[
 \Omega(\Bbbk)\longrightarrow
 \OO_{C,P}/\mathfrak m_P^3\oplus\OO_{C,Q}/\mathfrak m_Q^3,\qquad
 \omega\longmapsto(f_\omega\bmod\mathfrak m_P^3,
                    f_\omega\bmod\mathfrak m_Q^3)
\]
is surjective. Suppose that for general $\omega$ the extension
$f_\omega\colon C\to\PP^1_{\Bbbk}$ is separable of degree $m>0$,
tamely ramified over infinity and unramified at every point of
$C\setminus U$ with finite image. Then for general $\omega$
each finite branch fiber contains just one ramification point,
of index two, and the monodromy group of $f_\omega$ in its
action on the $m$ points of the geometric generic fiber is $S_m$.
\end{lemma}

\begin{proof}
On an open subset of $U$ with an \'etale coordinate $z$, let
$c_i(\omega,P)$ be the coefficient of $(z-z(P))^i$ in the
expansion of $f_\omega$ at $P$. The conditions $c_1=0$ and
$c_1=c_2=0$ express constancy on the first and second infinitesimal
neighborhoods of $P$, respectively. They therefore define closed
subschemes regardless of the choice of $z$. In $\Omega\times U$
and $\Omega\times (U^2\setminus\Delta_U)$, respectively, form
\[
\begin{aligned}
 \mathcal R_3
 &=\{(\omega,P)\mid c_1(\omega,P)=c_2(\omega,P)=0\},\\
 \mathcal R_{2,2}
 &=\{(\omega,P,Q)\mid c_1(\omega,P)=c_1(\omega,Q)=0,\
                         f_\omega(P)=f_\omega(Q)\}.
\end{aligned}
\]
The two evaluation maps to the spaces of jets at $P$ and at
$(P,Q)$ are surjective and affine linear. Thus the fibers of the
projections to $U$ and $U^2\setminus\Delta_U$ are affine subspaces
of $\Omega$ of codimensions two and three, respectively. Hence
\[
 \dim\mathcal R_3=\dim\Omega+1-2,\qquad
 \dim\mathcal R_{2,2}=\dim\Omega+2-3.
\]
Neither scheme dominates $\Omega$. This proves the assertion
about finite branch fibers, including in characteristic two.

In the permutation action on the sheets of $f_\omega$, each inertia
group at a finite branch value has a single orbit of size two and
fixes the other sheets. It is therefore generated by a transposition.
Taking the quotient of the Galois closure by the normal subgroup
generated by these inertia groups gives a tame cover of $\PP^1$
branched at most at infinity. By Riemann--Hurwitz this cover is
trivial. Thus the monodromy group is transitive and generated by
transpositions, so it equals $S_m$.
\end{proof}

\begin{lemma}\label{lem:line-first}
Let $\Bbbk=\overline{\FF}_p$ and let $i\colon\A^1_{\Bbbk}\hookrightarrow\A^3_{\Bbbk}$
be an embedding. There are coordinates on $\A^3_{\Bbbk}$ whose pullbacks
$(F,y,w)$ under $i$ have the following properties.
\begin{enumerate}
\item\label{lem:line-first:1}
$F$ is monic of degree $d_F=\rho^r$ for some integer $r\ge2$,
where $\rho=2$ for odd $p$ and $\rho=3$ for $p=2$.
Each finite branch fiber of $F$ contains just one ramification
point, of index two. The monodromy group of $F$ is $S_{d_F}$.
\item\label{lem:line-first:2}
The morphism $(F,y)$ is finite and birational onto a nodal plane
curve. The first coordinates of its nodes are distinct regular
values of $F$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Projection to the plane.}
Let $\Delta_{\A^1_{\Bbbk}}$ be the diagonal of $\A^1_{\Bbbk}\times\A^1_{\Bbbk}$. Consider
the morphisms
\[
 \A^1_{\Bbbk}\longrightarrow\PP^2_{\Bbbk},\quad t\longmapsto[i'(t)],
 \qquad
 \A^2_{\Bbbk}\setminus\Delta_{\A^1_{\Bbbk}}\longrightarrow\PP^2_{\Bbbk},\quad
 (u,v)\longmapsto[i(u)-i(v)].
\]
A general point of $\PP^2_{\Bbbk}$ lies outside the closure of the
first image, of dimension at most one. Its fiber under the second
morphism is finite or empty since both $\A^2_{\Bbbk}\setminus\Delta_{\A^1_{\Bbbk}}$
and $\PP^2_{\Bbbk}$ have dimension two. Choose such a point outside
the finite intersection of the projective closure of $i(\A^1_{\Bbbk})$
with the plane at infinity. Choose two independent linear forms
vanishing on the line represented by this point and complete them
to linear coordinates on $\A^3_{\Bbbk}$. Denote their pullbacks under
$i$, in order, by $a,b,c$. The projection $(a,b)$ is finite
and unramified and identifies only finitely many pairs.
It is therefore separable and birational onto its image.

\emph{Choice of $F$.}
Choose $0\ne f\in \Bbbk[t]$ with $f \Bbbk[t]\subset (a,b)^*\Bbbk[\A^2]$ by clearing
denominators for a set of module generators. Choose $\lambda,\mu\in \Bbbk$
so that $c+\lambda a+\mu b$ has nonzero derivative at all roots of $f$.
This is possible since $(a,b)$ is unramified. Choose $r\ge2$ with
$d_F=\rho^r\ge2\deg f+6$. In the affine space
of monic polynomials $F$ of degree $d_F$ such that
\[
 F\equiv c+\lambda a+\mu b\pmod{f^2},
\]
we have $F-c\in (a,b)^*\Bbbk[\A^2]$. Choose a polynomial in the first two
coordinates whose pullback under $(a,b)$ is $F-c$. Adding it
to the third coordinate replaces $c$ by $F$.
The derivative $F'$ is nonzero at every root of $f$, and
$F\colon\PP^1\to\PP^1$ is separable and tame over infinity since
$p\nmid d_F$. At any distinct $u,v\in\A^1_{\Bbbk}\setminus V(f)$,
the evaluation of second jets is surjective. Indeed, the product
$f^2(t-u)^3(t-v)^3$ has degree at most $d_F$, so the Chinese
remainder theorem applies to $F-t^{d_F}$ of degree less than $d_F$.
Lemma~\ref{lem:line-monodromy} gives (\ref{lem:line-first:1})
for a general $F$.

\emph{Choice of $y$.}
Fix such an $F$ and permute the coordinates to obtain $(F,a,b)$.
Apply Lemma~\ref{lem:inf-jets} to this embedding with $M=4$ and $q=1$,
fixing $F$, since $\dim\ker d_PF\le1<2$ for all $P\in\A^1_{\Bbbk}$.
Write $(F,y_\omega,w_\omega)$ for the family over its open
parameter space $\Omega$. The differential of the evaluation of
first jets of $y_\omega$ is surjective at each parameter for
every tuple of at most four distinct points. Hence, for general
$\omega$, $y_\omega$ separates the distinct points in each finite
branch fiber and $y_\omega'$ is nonzero at all ramification points.
Indeed, each excluded condition is a single linear equation on
the jets at one or two points, and there are only finitely many
such conditions.

Let $B\subset\A^1_{\Bbbk}$ be the open set of regular values of $F$.
For $j=2,3,4$ put $T_j=\operatorname{Conf}_j(F|_{F^{-1}(B)})$.
Each $T_j$ is finite \'etale over $B$ of positive degree since
$d_F\ge4$, so $\dim T_j=1$. In $\Omega\times T_j$ use the
coordinates $(u_1,\ldots,u_j)$ of a tuple and put
$y_i=y_\omega(u_i)$ and $b_i=y_\omega'(u_i)/F'(u_i)$.
Consider the closed subschemes
\[
\begin{aligned}
 D_2&=V(y_1-y_2)\subset\Omega\times T_2,\qquad
 R_2=V(y_1-y_2,b_1-b_2)\subset\Omega\times T_2,\\
 R_3&=V(y_1-y_2,y_1-y_3)\subset\Omega\times T_3,\\
 R_4&=V(y_1-y_2,y_3-y_4)\subset\Omega\times T_4.
\end{aligned}
\]
For a fixed tuple the equations for $D_2$ have rank one on the
space of jets, and those for each $R_j$ have rank two.
By \eqref{eq:incidence-dimension},
$\dim D_2\le\dim\Omega$ and $\dim R_j\le\dim\Omega-1$.
Thus for general $\omega$ the fiber of $D_2$ is finite or empty
and the fibers of $R_2,R_3,R_4$ are empty. The morphism $(F,y_\omega)$
is finite since $F$ is finite. It is unramified and identifies only
finitely many pairs, hence is birational onto its image. The
exclusion of $R_2$ gives distinct slopes at each double value,
and the exclusions of $R_3$ and $R_4$ give at most one pair
above each first coordinate. Choose $\omega\in\Omega(\Bbbk)$
satisfying these conditions and those over the finite branch
values, and put $y=y_\omega$, $w=w_\omega$.
\end{proof}

\subsection{A pencil of plane projections}

For a separable morphism $F\colon\A^1_{\Bbbk}\to\A^1_{\Bbbk}$ of degree
$d_F\ge2$ with monodromy group
$S_{d_F}$, let $B\subset\A^1_{\Bbbk}$ be its open set of regular values.
The quotient
\begin{equation}\label{eq:line-pairs}
  \operatorname{Conf}_2(F|_{F^{-1}(B)})/S_2\ \longrightarrow B
\end{equation}
by the interchange of the two entries is finite \'etale of
degree $L=\binom{d_F}{2}$. The group $S_{d_F}$ acts transitively
on unordered pairs, so this cover is connected. Let $Y_F$ be
its smooth projective completion. The morphism
$x\colon Y_F\to\PP^1_{\Bbbk}$ extending \eqref{eq:line-pairs} takes
$\{u,v\}$ to $F(u)=F(v)$ on $x^{-1}(B)$.

\begin{lemma}\label{lem:line-pencil}
Let $\Bbbk=\overline{\FF}_p$ and let $(F,y,w)$ be an embedding of
$\A^1_{\Bbbk}$ in $\A^3_{\Bbbk}$ satisfying
(\ref{lem:line-first:1}) and (\ref{lem:line-first:2}) of
Lemma~\ref{lem:line-first}. Fix a regular value $\alpha\in \Bbbk$ of
$F$ distinct from the first coordinates of the nodes of $(F,y)$.
Let $x\colon Y_F\to\PP^1_{\Bbbk}$ be the morphism of degree
$L=\binom{d_F}{2}$ defined by \eqref{eq:line-pairs}.
There exist polynomials $h_0,H\in \Bbbk[t]$, a finite separable morphism
$\pi\colon Y_F\to\PP^1$ of degree $N$ and a nonempty open
$I\subset\A^1_{\Bbbk}$ with the following properties. Put
$h_\lambda=h_0+\lambda H$.
\begin{enumerate}
\item\label{lem:line-pencil:1} For every $\lambda\in \Bbbk$ we have
$h_\lambda-t\in(F-\alpha)\Bbbk[t]$ and $h_\lambda-w\in (F,y)^*\Bbbk[\A^2]$.
\item\label{lem:line-pencil:2} For $\lambda\in I(\Bbbk)$ the morphism
$(F,h_\lambda)$ is finite and birational onto a nodal curve.
The nodes of its image correspond to the points of the
\'etale fiber $\pi^{-1}(\lambda)$ via their unordered pairs of
preimages. Their first coordinates are distinct regular values
of $F$ different from $\alpha$.
\item\label{lem:line-pencil:3}
The monodromy group of $\pi$ is $S_N$. The fiber over infinity
is unramified. At $L$ of its points $x-\alpha$ has a simple zero
and at the others it is regular and nonzero. Moreover $N>L$ and
$\gcd(N,L)=1$.
\end{enumerate}
\end{lemma}

We construct $\pi$ on the curve of unordered pairs so that its
fiber over $\lambda$ records the pairs identified by $(F,h_\lambda)$.
The poles of $\pi$ determine both $N$ and the behavior of $x-\alpha$
needed in Lemma~\ref{lem:line-arithmetic}.

\smallskip
\noindent\emph{The two spaces of coefficients.}
Throughout Lemmas~\ref{lem:line-poles} and~\ref{lem:line-branching},
fix $(F,y,w)$ and $\alpha$ as in the hypotheses of
Lemma~\ref{lem:line-pencil}.
Let $S\subset\A^1_{\Bbbk}$ be the reduced subscheme consisting of $\alpha$
and the first coordinates of the nodes of $(F,y)$. Choose
$b_S\in \Bbbk[F^{-1}(S)]$ equal to $t$ on
$F^{-1}(\alpha)$, separating the points in each fiber over $S$,
and satisfying $\Delta b_S=\Delta w$ at every node of $(F,y)$.
Indeed, over each point of $S\setminus\{\alpha\}$ there is
just one pair of preimages of a node. On that pair give $b_S$
the values of $w$, which are distinct since $(F,y,w)$ is
an embedding. Assign distinct values different from these two
to the remaining points of the fiber. This defines $b_S$
since $F^{-1}(S)$ is finite and reduced.

Write $|S|$ for the number of points of $S$. Choose an integer
$a\ge d_F(|S|+1)+16$ with $\gcd(a,d_F)=\rho$, where $\rho$ is the
prime dividing $d_F$.
Write $\Bbbk[t]_{\le a}$ for the space of polynomials of degree at most
$a$, and take the affine spaces
\begin{equation}\label{eq:line-spaces}
\begin{aligned}
 \Omega_0&=\{h_0\in \Bbbk[t]_{\le a}\mid h_0|_{F^{-1}(S)}=b_S\},\\
 \Omega_H&=\{H\in \Bbbk[t]_{\le a}\mid H|_{F^{-1}(S)}=0\}.
\end{aligned}
\end{equation}
Every $h_\lambda=h_0+\lambda H$ satisfies
(\ref{lem:line-pencil:1}). Indeed, $F^{-1}(\alpha)$ is reduced,
and \eqref{eq:line-descent} applies to $h_\lambda-w$ on $(F,y)$.
In either space we may fix the four coefficients of degrees
$a-3,\ldots,a$ and still realize every restriction to a subscheme
of $\A^1_{\Bbbk}$ of length at most twelve compatible with the values on
$F^{-1}(S)$. The union with $F^{-1}(S)$ has length at most
$d_F|S|+12\le a-3$, so the terms of degrees less than $a-3$
suffice for interpolation.

\smallskip
\noindent\emph{The morphism to the pencil.}
For $b\in \Bbbk[t]$ let $b^{[1]}$ be the rational function on $Y_F$
given by the divided difference
\[
  b^{[1]}(\{u,v\})=\frac{b(u)-b(v)}{u-v}.
\]
For a pair $\{u,v\}$ in \eqref{eq:line-pairs}, both $u$ and
$v$ satisfy the monic equation $F(T)-x=0$. The divided
difference is a symmetric polynomial in $u,v$, hence is
integral over $\Bbbk[x]$. Since $Y_F$ is smooth, $b^{[1]}$ is
regular over finite $x$.
For $(H,h_0)\in\Omega_H\times\Omega_0$ with $H^{[1]}\ne0$ in
$\Bbbk(Y_F)$, define $\pi$ by
\begin{equation}\label{eq:line-pencil-map}
 \PP^1_x\xleftarrow{\ x\ }Y_F\xrightarrow{\ \pi\ }\PP^1_\lambda,
 \qquad \pi=-\frac{h_0^{[1]}}{H^{[1]}}.
\end{equation}
For a pair above a regular value of $F$ with $H^{[1]}\ne0$, its
$\pi$-value is the unique parameter for which the two points have
the same $h_\lambda$-value. The poles of $H^{[1]}$ lie over $x=\infty$.
For general $H,h_0$, Lemma~\ref{lem:line-poles} shows that the
zero divisor of $H^{[1]}$ equals $\pi^*(\infty)$.

\begin{lemma}\label{lem:line-poles}
Let $\Bbbk=\overline{\FF}_p$. For general $H\in\Omega_H$ and general
$h_0\in\Omega_0$ in \eqref{eq:line-spaces}, the morphism
$\pi\colon Y_F\to\PP^1_{\Bbbk}$ of \eqref{eq:line-pencil-map}
has finite values and is unramified at every point over $x=\infty$.
The function $H^{[1]}$ has only simple zeros, none above branch
values of $F$, and $h_0^{[1]}$ is nonzero at each of them.
These zeros are exactly the poles of $\pi$, all simple.
For $d_F=\deg F$, $\rho=\gcd(a,d_F)$ and $L=\deg x$, we have
\begin{equation}\label{eq:line-degree}
 N:=\deg\pi=\frac{(d_F-1)(a-1)-(\rho-1)}2.
\end{equation}
Moreover $N>L$ and $\gcd(N,L)=1$. Exactly $L$ poles of $\pi$ lie over
$x=\alpha$. At these points $x-\alpha$ has a simple zero, and it is
regular and nonzero at all the other poles.
\end{lemma}

\begin{proof}
Choose a formal parameter $z$ at infinity on the original line such that
$F=z^{-d_F}$. This is possible since $p\nmid d_F$. The sheets over the
punctured formal neighborhood of infinity are indexed by the
substitutions $z\mapsto\zeta z$, $\zeta^{d_F}=1$. The points at infinity
on $Y_F$ correspond to orbits of unordered pairs under simultaneous
multiplication by $d_F$th roots of unity. Represent an orbit by
$\{1,\zeta\}$, $\zeta\ne1$. Let $e$ be the number of $d_F$th
roots of unity whose multiplication preserves this unordered pair.
We have $e=1$ except for $\zeta=-1$ in odd characteristic, when
$e=2$. A parameter on $Y_F$ at this point is $z^e$.

By the interpolation argument following \eqref{eq:line-spaces},
we can prescribe the four highest coefficients of each of
$h_0,H$ independently. For $b=h_0,H$ these coefficients map to the
coefficients of $z^{-a},\ldots,z^{-a+3}$ by a triangular linear
isomorphism, since $t$ has a simple pole in $z$.
In the difference on the two sheets the coefficient of $z^{-j}$ is
multiplied by $1-\zeta^{-j}$. Hence the first two possible nonzero
terms have exponents $-j$ and $-j+e$, where
\[
 j=\begin{cases}
 a&\text{if }\zeta^\rho\ne1,\\
 a-1&\text{if }\zeta^\rho=1.
 \end{cases}
\]
Indeed $\gcd(a,d_F)=\rho$. For $\zeta^\rho\ne1$ the next exponent
uses $a-1$, which is prime to $d_F$. For $\zeta^\rho=1$ the next
exponent uses $a-3$ if $\rho=2$ and $a-2$ if $\rho=3$.
The denominator in the divided difference has pole order one in
$z$. Thus $H^{[1]}$ and $h_0^{[1]}$ both have pole order $(j-1)/e$ on
$Y_F$ for general choices. The two coefficients at the exponents
$-j,-j+e$ in the difference can take all values in $\Bbbk^2$ for
each of $h_0,H$. Thus for general choices the two rows of
coefficients form an invertible matrix. The ratio of the two
differences has nonzero linear coefficient in $z^e$, so $\pi$
has a finite value and is unramified at the point.

The orbit of the pair has size $d_F/e$. Among all $L$ pairs exactly
$d_F(\rho-1)/2$ have ratio a nontrivial $\rho$th root of unity.
Writing $(H^{[1]})_\infty$ for the pole divisor on $Y_F$, we obtain
\[
 \deg (H^{[1]})_\infty
 =\sum_{\text{orbits}}\frac{j-1}{e}
 =\frac{1}{d_F}\left(L(a-1)-\frac{d_F(\rho-1)}{2}\right)=N.
\]
The bound on $a$ gives $N>L$. When $\rho=2$ we have
$4\mid d_F$ and $a\equiv2\bmod 4$, so $N$ is odd and $2N$ is prime
to $d_F-1$. When $\rho=3$ we have $N\equiv-1\bmod (d_F-1)/2$ and
$2N\equiv-1\bmod3$. In both cases $\gcd(N,L)=1$.

At every point of $x^{-1}(S)$ the function $H^{[1]}$ has a simple
zero for general $H$. Indeed, the values of $H'/F'$ at any two
points of the same fiber over $S$ are distinct for general $H$,
since the two first derivatives can take arbitrary values.
Consider the closed subscheme
\[
 \mathcal D=\{(H,P)\in\Omega_H\times x^{-1}(B\setminus S)\mid
               H^{[1]}\bmod\mathfrak m_P^2=0\}.
\]
For $P=\{u,v\}$ the value and first derivative of $H^{[1]}$ in $x$
give two linear forms of rank two on $\Omega_H$. Indeed, $F$ is
\'etale at $u$ and $v$, and the restriction to their first
infinitesimal neighborhoods is surjective by \eqref{eq:line-spaces}
and $a\ge d_F(|S|+1)+16$. Hence $\dim\mathcal D=\dim\Omega_H+1-2$.
Its image in $\Omega_H$ is contained in a proper closed subset.

Over the branch values of $F$ in $\A^1_{\Bbbk}$, a general $H$
separates distinct points of each fiber and has nonzero derivative
at each ramification point. These are finitely many nonvanishing
conditions on restrictions of length at most two off $F^{-1}(S)$.
Thus $H^{[1]}$ is a unit there, since at a pair specializing to
a repeated root the divided difference specializes to the derivative.
We have counted $N$ simple zeros of $H^{[1]}$. At those over $S$,
$h_0^{[1]}$ is nonzero because $b_S$ separates points of a fiber.
At any other zero the equality $h_0^{[1]}=0$ cuts out a proper
hyperplane of $\Omega_0$, so a general $h_0$ avoids all of them.
It follows that $\pi$ has degree $N$
and is unramified over infinity. The $L$ pairs over $\alpha$ are
exactly its poles where $x-\alpha$ vanishes, and these zeros are
simple since $x$ is \'etale there.
At all other poles of $\pi$ the function
$x-\alpha$ is regular and nonzero since $\pi$ is finite-valued
above $x=\infty$.
\end{proof}

\begin{lemma}\label{lem:line-branching}
Let $\Bbbk=\overline{\FF}_p$. For general $H\in\Omega_H$ and general
$h_0\in\Omega_0$ in \eqref{eq:line-spaces}, the morphism
$\pi\colon Y_F\to\PP^1_{\Bbbk}$ of \eqref{eq:line-pencil-map} is separable
with monodromy group $S_N$, where $N$ is given by
\eqref{eq:line-degree}. For the morphism $(x,\pi)\colon Y_F\to\PP^1_{\Bbbk}\times\PP^1_{\Bbbk}$
the scheme $\operatorname{Conf}_2(x,\pi)$ is finite over $\Bbbk$.
\end{lemma}

\begin{proof}
Fix a general $H$. By Lemma~\ref{lem:line-poles}, for general
$h_0$ the map $\pi$ has simple poles, hence is separable.
To check that $d\pi$ is nonzero above the finite branch values
of $F$, put $R(X)=\prod_{c\in S}(X-c)$.
Since $a\ge d_F(|S|+1)+16$, adding any linear combination of
$R(F)t$, $R(F)tF$ and $R(F)t^2$ to $h_0$ leaves it in $\Omega_0$.
This adds to $\pi$ the same linear combination of the entries of
\[
              -\frac{R(x)}{H^{[1]}}\,(1,\ x,\ u+v),
\]
where $u+v$ denotes the symmetric function
$\{u,v\}\mapsto u+v$ on $x^{-1}(B)$. It is integral over $\Bbbk[x]$
since both roots satisfy $F(T)-x=0$, so it extends regularly
over finite $x$ on the smooth curve $Y_F$. The common
factor is a unit above each finite branch value of $F$
by Lemma~\ref{lem:line-poles} and the choice of $S$.

By part~(\ref{lem:line-first:1}) of Lemma~\ref{lem:line-first}
and the inertia argument in the proof of
Lemma~\ref{lem:line-monodromy}, inertia at a finite branch value
of $F$ is generated by a transposition on the sheets of $F$.
If inertia fixes the unordered pair, $x$ is \'etale
at the corresponding point of $Y_F$. This includes the pair
formed by the two roots specializing to the ramification point.
Otherwise one root specializes to the ramification point and
the other to a simple point. Over the completed base the simple
root is a section, so a parameter at the ramification point is
a parameter on $Y_F$. The simple root has zero differential
there since $dx=0$, whereas the other root has nonzero
differential. Thus $d(u+v)\ne0$. In either case the three
entries span the space of first jets at the point. A general
$h_0$ therefore gives $d\pi\ne0$ at all these finitely many points.

Put
\[
 U=\{P\in x^{-1}(B\setminus S)\mid H^{[1]}(P)\ne0\}.
\]
On $U$ the
function $\pi$ is affine linear in $h_0$. For distinct unordered
pairs $P,Q\in U(\Bbbk)$, choose one root in $P\setminus Q$ and one
in $Q\setminus P$. The second jets of $h_0$ at all roots of
$P\cup Q$ have total length at most twelve. Since these roots
lie outside $F^{-1}(S)$, the interpolation argument following
\eqref{eq:line-spaces} gives surjectivity of their joint
evaluation on $\Omega_0$. With the jets at the other
roots fixed, the jets at the two chosen roots give all second jets
of $\pi$ at $P$ and $Q$. Indeed, $F$ is \'etale at these roots
and the denominators in \eqref{eq:line-pencil-map} are nonzero at $P$ and $Q$.
By Lemma~\ref{lem:line-poles}, all zeros of $H^{[1]}$,
including all points over $S$, are simple poles of $\pi$,
and $\pi$ is unramified over $x=\infty$. At the points over
finite branch values of $F$ we have just proved $d\pi\ne0$
for general $h_0$. Thus $\pi$ is unramified outside $U$.
Lemma~\ref{lem:line-monodromy} now gives the monodromy group $S_N$.

The degree of $(x,\pi)$ onto its image divides both
$\deg x=L$ and $\deg\pi=N$, which are coprime by
Lemma~\ref{lem:line-poles}. Thus $(x,\pi)$ is finite and
birational onto its image, hence an isomorphism over the smooth
locus of the image. This leaves only finitely many pairs of
distinct points in its fibers, so $\operatorname{Conf}_2(x,\pi)$
is finite over $\Bbbk$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:line-pencil}]
Choose $H\in\Omega_H$ and then $h_0\in\Omega_0$ so that
both Lemma~\ref{lem:line-poles} and Lemma~\ref{lem:line-branching}
apply. Take $h_\lambda=h_0+\lambda H$ and define $\pi$ by
\eqref{eq:line-pencil-map}. Part~(\ref{lem:line-pencil:1})
holds for every such $h_\lambda$ by \eqref{eq:line-spaces}
and \eqref{eq:line-descent}.
Lemmas~\ref{lem:line-poles} and~\ref{lem:line-branching} give
(\ref{lem:line-pencil:3}). By Lemma~\ref{lem:line-branching},
$\operatorname{Conf}_2(x,\pi)$ is finite. To obtain $I$, remove
from $\A^1_\lambda$ the finite $\pi$-values of these pairs,
the finite branch
values of $\pi$ and the finite images under $\pi$ of the points over
$x=\infty$ and the branch values of $F$. For every $\lambda\in I(\Bbbk)$
the zeros of $h_\lambda^{[1]}$ over finite $x$ are exactly the points
of $\pi^{-1}(\lambda)$ since $h_0^{[1]}$ and $H^{[1]}$ have no common
zero. At such a point $h_\lambda^{[1]}=(\lambda-\pi)H^{[1]}$ has a simple
zero with respect to $x$. Thus the two branches at each multiple
value have distinct slopes. Distinct unordered pairs of preimages
have distinct $x$-values by the choice of $I$, so no fiber contains
three points. At a ramification point $c$ of $F$ the derivative of
$h_\lambda$ is nonzero, since it is the value of $h_\lambda^{[1]}$
at the point of $Y_F$ where both roots specialize to $c$.
Since $F$ is finite, $(F,h_\lambda)$ is finite. It is
unramified and generically one-to-one, hence birational onto
its image. This proves (\ref{lem:line-pencil:2}).
\end{proof}

\subsection{A rational member of the pencil and the proof of \texorpdfstring{Theorem~\ref{thm:finite}}{Theorem B}}

In applying Lemma~\ref{lem:line-arithmetic} to the pencil
of Lemma~\ref{lem:line-pencil}, we work over a finite field $\FF_q$ of definition of the pencil and
seek $\lambda\in I(\FF_q)$ such that Frobenius acts transitively
on the geometric points of $\pi^{-1}(\lambda)$. This fiber then
consists of a single closed point of degree $N$. We also require
the class of $x-\alpha$ at that point to generate
$\FF_{q^N}^{\times}/\FF_q^{\times}$.
We state the criterion for an arbitrary curve and rational
function over a finite field.

\begin{lemma}\label{lem:line-arithmetic}
Let $C$ be a smooth projective geometrically integral curve over
a finite field $\Bbbk_0$ of characteristic $p$. Let
$\pi\colon C\to\PP^1_{\Bbbk_0}$ be a finite separable morphism of
degree $N$ with geometric monodromy group $S_N$, unramified over
infinity. Let $I\subset\A^1_{\Bbbk_0}$ be a nonempty open subset over
which $\pi$ is \'etale. Suppose $v\in \Bbbk_0(C)^\times$ is a unit on
$\pi^{-1}(I)$ and has a simple zero at exactly $L$ geometric
points above infinity. Assume $v$ is regular and nonzero at all
other points above infinity, $0<L<N$ and $\gcd(L,N)=1$.

For every sufficiently large finite extension $\FF_q/\Bbbk_0$ there
is a $\lambda\in I(\FF_q)$ such that $q$-power Frobenius acts
transitively on the geometric points of $\pi^{-1}(\lambda)$ and
the class of $v(P)$ generates
$\FF_{q^N}^{\times}/\FF_q^{\times}$ at one of these points $P$.
\end{lemma}

\begin{proof}
\emph{The twist of the cover of orderings.}
Fix a finite extension $\FF_q/\Bbbk_0$. Let
$T=\operatorname{Conf}_N(\pi|_{\pi^{-1}(I)})$. The finite
\'etale morphism $T\to I$ parametrizes orderings
$(P_i)_{i\in\ZZ/N\ZZ}$ of the geometric fibers of $\pi$. The
group $S_N$ acts transitively on the orderings, so $T$ is
geometrically connected.
Write $\operatorname{Fr}_q$ for the action of $q$-power Frobenius
on geometric points. Over $\FF_q$ twist this cover by the cyclic
shift to obtain a curve $W$ on which $\operatorname{Fr}_q$ acts by
\[
           (P_i)_i\longmapsto(\operatorname{Fr}_q P_{i-1})_i .
\]
This descent is defined over $\FF_{q^N}/\FF_q$ since the shift has
order $N$ and commutes with Frobenius. A point of $W(\FF_q)$ gives
a fiber in Frobenius order. Let $g$ be the genus of the smooth
completion of $W$ and $s$ the number of geometric points added.
Neither $g$ nor $s$ depends on $q$ since $W$ and $T$ become
isomorphic over an algebraic closure.

\emph{The character sum.}
Over $\FF_{q^N}$ identify $W$ with the cover $T$ of orderings
by the isomorphism fixed in the descent construction. For $j\in\ZZ/N\ZZ$ let
$\operatorname{pr}_j\colon W_{\FF_{q^N}}\to C_{\FF_{q^N}}$ send an ordering
to its $j$th entry $P_j$. Put $r_j=v\circ\operatorname{pr}_j$. These functions are
units since $v$ is a unit on $\pi^{-1}(I)$.
Put $M=(q^N-1)/(q-1)$. Regard each character $\chi$ of the
cyclic quotient $\FF_{q^N}^{\times}/\FF_q^{\times}$ as a
character of $\FF_{q^N}^{\times}$ by composition with the quotient
map. For every nontrivial $\chi$ we claim that
\begin{equation}\label{eq:line-character}
 \left|\sum_{w\in W(\FF_q)}\chi(r_0(w))\right|
       \le (2g-2+s)\sqrt q .
\end{equation}
Let $d>1$ be the order of $\chi$.
Fix a prime $\ell\ne p$ and an embedding of the cyclotomic field
of the character values in $\overline{\QQ}_\ell$. The Kummer sheaf
attached to $\chi$
and $r_0$ on $W_{\FF_{q^N}}$ is lisse of rank one, tame and
punctually pure of weight zero. By Fu and Wan's estimate for curves
\cite[Theorem~4.2]{FuWan}, it suffices to prove that its tensor
induction to $W$ has no nonzero constant subsheaf over
$\overline{\FF}_q$. Since the tensor induction has rank one, this
amounts to geometric nonconstancy.

\emph{Ramification at infinity.}
Let $\sigma$ act on the coefficients by $a\mapsto a^q$.
With the indices taken modulo $N$, the functions
$r_j$ satisfy
\[
  (\sigma r_j)(w)=r_j(\operatorname{Fr}_q^{-1}w)^q
                =r_{j+1}(w)
\]
for every geometric point $w$ of $W$, by the formula for
Frobenius on the twist.
Over $\FF_{q^N}$ the tensor induction is the Kummer sheaf for
$\chi$ and
\[
           \prod_{i=0}^{N-1}(\sigma^{-i} r_0)^{q^i}
              =\prod_{i=0}^{N-1} r_{-i}^{q^i}
\]
by \cite[Proposition~2.1]{FuWan}. Indeed, $W$ is finite over $I$,
hence affine. Embed it as a closed subscheme of affine space over
$\FF_q$. Lift $r_0$ to a polynomial over $\FF_{q^N}$ and remove
the zero loci of all its conjugates. This open subset is defined
over $\FF_q$ and contains $W$, since $r_0$ and all its conjugates
are units. To restrict the formula to $W$, use the description in
\cite[Proposition~1.2(ii)]{FuWan} after extension of constants
to $\FF_{q^N}$. Choose a lift of Frobenius in the fundamental
group of $W$ and use its image as the lift for the open subset.
Precomposing the conjugate representations with the homomorphism
of fundamental groups induced by the inclusion of $W$ gives
the corresponding conjugate representations on $W$. Their
tensor product therefore gives the stated formula on $W$.

The open subset of $\PP^1$ over which $\pi$ is \'etale contains
both $I$ and infinity. Forming the cover of orderings there and
applying the same cyclic shift gives a finite \'etale cover
extending $W\to I$. The geometric fiber of this extension at
infinity consists of all orderings of $\pi^{-1}(\infty)$.
Thus the orders of the product above infinity include all
sums of $L$ distinct powers among $1,q,\ldots,q^{N-1}$.
If $d$ divided all these sums, interchanging $1$ and $q$ would
give $d\mid q-1$ since $0<L<N$. Then $d\mid L$ and also $d\mid N$
since $d\mid M$, contrary to $\gcd(L,N)=1$. At some point over infinity,
the order of the product is therefore not divisible by $d$.
The Kummer sheaf of a character of order $d$ has nontrivial
inertia at such a point. This proves \eqref{eq:line-character}.

\emph{Counting generators.}
For $d\mid M$ let $B_d$ count $w\in W(\FF_q)$ for which $r_0(w)$
is a $d$th power in $\FF_{q^N}^{\times}$. For the trivial character the sum is $\#W(\FF_q)$.
By the Hasse--Weil bound \cite[Corollary~7.2.1]{Poonen},
the smooth projective completion of $W$ has
$q+1+O_g(\sqrt q)$ rational points. At most $s$ of them
lie outside $W$. Character orthogonality and
\eqref{eq:line-character} for the nontrivial characters now give
\[
 B_d=\frac1d\sum_{\chi^d=1}\sum_{w\in W(\FF_q)}\chi(r_0(w))
     =\frac qd+O_{g,s}(\sqrt q).
\]
Since $d\mid M$, every scalar in $\FF_q^\times$ is a $d$th power
in $\FF_{q^N}^{\times}$. The same $B_d$ therefore counts $d$th
powers in the cyclic quotient of order $M$. Applying M\"obius inversion
to the formula for $B_d$, we find that the number of points of $W(\FF_q)$
giving generators is
\[
 \sum_{d\mid M}\mu(d)B_d
   =q\frac{\varphi(M)}M+O_{g,s}\bigl(\tau(M)\sqrt q\bigr),
\]
where $\mu$ is the M\"obius function, $\varphi$ is Euler's
function and $\tau$ counts positive divisors.
We have $M/\varphi(M)\le\tau(M)$ and $\tau(M)=M^{o(1)}$.
For the latter estimate, given $\epsilon>0$, one has
$b+1\le r^{\epsilon b}$ for every $b\ge0$ at all sufficiently
large primes $r$, and for each remaining prime the ratio is
bounded. Since $M<q^N$ and $N$ is fixed, the count is positive for
all sufficiently large $q$.
For each such $w\in W(\FF_q)$ let $\lambda\in I(\FF_q)$
be its image. The points in the fiber over $\lambda$ satisfy
$\operatorname{pr}_j(w)=\operatorname{Fr}_q^j\operatorname{pr}_0(w)$,
and the class of $r_0(w)=v(\operatorname{pr}_0(w))$ generates the quotient.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Fix an embedding $i\colon\A^1_{\Bbbk}\hookrightarrow\A^3_{\Bbbk}$.
Choose coordinates on $\A^3_{\Bbbk}$ whose pullbacks $(F,y,w)$
under $i$ satisfy Lemma~\ref{lem:line-first}. Choose a regular value
$\alpha$ of $F$ distinct from the first coordinates of the nodes
of $(F,y)$. Take the pencil of Lemma~\ref{lem:line-pencil}. All these data,
including the coordinate changes and the open set $I$, are defined
over a finite subfield $\Bbbk_0\subset \Bbbk$. Apply
Lemma~\ref{lem:line-arithmetic} with
\[
  C=Y_F,\qquad v=x-\alpha,\qquad L=\deg x,\qquad N=\deg\pi.
\]
Indeed, Lemma~\ref{lem:line-pencil}(\ref{lem:line-pencil:2})
ensures that $\pi$ is \'etale over $I$ and $v$ is a unit on
$\pi^{-1}(I)$. Part~(\ref{lem:line-pencil:3}) gives the monodromy of $\pi$, the
orders of $v$ at the points over infinity, and the conditions on
$N$ and $L$. Choose $\FF_q/\Bbbk_0$ sufficiently large and take
$\lambda\in I(\FF_q)$ given by Lemma~\ref{lem:line-arithmetic}.

By part~(\ref{lem:line-pencil:1}) of Lemma~\ref{lem:line-pencil},
$h_\lambda-t\in(F-\alpha)\Bbbk[t]$ and $h_\lambda-w\in (F,y)^*\Bbbk[\A^2]$.
Choose a polynomial in the first two coordinates whose
pullback under $(F,y)$ is $h_\lambda-w$. Add it to the third
coordinate and interchange the last two coordinates to obtain
$(F,h_\lambda,y)$.
By Lemma~\ref{lem:line-pencil}(\ref{lem:line-pencil:2}),
$(F,h_\lambda)$ is finite and birational onto a nodal curve. Its nodes correspond
to the points of $\pi^{-1}(\lambda)$ via unordered pairs of
preimages, so this correspondence commutes with Frobenius.
By Lemma~\ref{lem:line-arithmetic}, the nodes form a single
orbit and for some $P=\{u,v\}\in\pi^{-1}(\lambda)$ the class
of $x(P)-\alpha$ generates $\FF_{q^N}^{\times}/\FF_q^{\times}$.
Since $x(P)=F(u)=F(v)$ is the first coordinate of the corresponding
node, Lemma~\ref{lem:line-parameter} proves rectifiability over $\Bbbk$.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{rectifications_v1_hexagon}
\end{document}